\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,tabularx,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[unicode]{hyperref}
\usepackage{xurl,placeins}
\hypersetup{
  pdftitle={Odd moments of Apery-like polynomials at arbitrary prime-power precision},
  pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
  colorlinks=true,
  linkcolor=red,
  citecolor=blue,
  urlcolor=blue,
  pdfkeywords={Apery-like polynomials, odd moments, supercongruences, Christoffel-Darboux kernel, Bernoulli polynomials, periodicity}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Zloc}{\mathbb Z_{(p)}}
\newcommand{\M}{\mathcal M}
\newcommand{\Mom}{\mathsf M}
\newcommand{\Kern}{\mathcal K}
\newcommand{\chiThree}{\chi_{-3}}
\newcommand{\chiFour}{\chi_{-4}}

\title[Odd moments of Ap\'ery-like polynomials]{Odd moments of Ap\'ery-like polynomials at arbitrary prime-power precision}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 25, 2026}
\definecolor{externalgreen}{RGB}{0,100,60}
\hypersetup{colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=externalgreen}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\begin{abstract}
Let $p$ be an odd prime and $x,y$ be $p$-adic integers. Starting with
$v_{-1}=0$ and $v_0=1$, define Sun's Ap\'ery-like polynomials for $n\ge0$ by
\[
 (n+1)^3v_{n+1}(x)=(2n+1)\bigl(n(n+1)+x\bigr)v_n(x)-n^3v_{n-1}(x).
\]
For every integer $m\ge0$
we evaluate the bilinear moment
$\sum_{n=0}^{p-1}(2n+1)^{2m+1}v_n(x)v_n(y)$ modulo $p^2$.
When both $2x-1$ and $2y-1$ are squares modulo $p$ (zero allowed), a single
coefficient of the product of two prime-independent series gives the answer.
On the diagonal $y=x$ call $x$ admissible if $2x-1$ is a nonzero
square modulo $p$ and $x\not\equiv\pm1/2\pmod p$. Sun's Conjecture~4.1
predicts vanishing on every admissible class for $m\ge1$ and $p>4m$.
It holds at $m=1$.
For every $m\ge2$ and every prime $p>4m$ we construct a counterexample.
More generally, for $p\ge5$ and $m\ge1$, vanishing modulo $p^2$
on every admissible class holds precisely for
$m\equiv1\pmod{p(p-1)/2}$, with the extra class
$m\equiv3\pmod{55}$ at $p=11$.
At $x=2t(t+1)+1$ with $t$ a $p$-adic integer, one rational function
for each $m<p$ determines the diagonal moment modulo $p^4$ for $p>3$.
We prove all ten cubic and quintic clauses of Sun's Conjectures~4.2 and~4.3,
with refinements modulo $p^5$ in nine cases and modulo $p^8$ in the
remaining cubic case. At $t=1/2$ the cubic moment plus three times the
first moment is evaluated modulo $p^{10}$ for every odd prime.
We prove the five first-moment evaluations
in Sun's Remark~4.3. Seven of the ten cubic and quintic clauses follow in
their original ranges from work of Li and Sun. The three further cases are
the cubic at $t=-1/2$ and the quintics at $t=\pm1/2$.

For arbitrary truncation lengths we reduce diagonal moments with
polynomial weights to two consecutive endpoint polynomials and their
derivatives. For independent arguments we obtain a polynomial kernel
at every precision and an additional digit at every odd truncation
order $e\ge3$ when $2x-1$ is a square modulo $p$. Modulo $p^e$, $e\ge2$, we
determine the onset and least eventual period in $m$. The latter
has exact $p$-part $p^{e-1}$. We also count zeros on residue disks
and give the natural densities of degrees with zero, one and two
roots on $1+7\mathbb Z_7$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}
Z.-H.~Sun~\cite{Sun2026} proposed congruences for odd quadratic
moments of a family of Ap\'ery-like polynomials. We determine where
his vanishing conjecture holds, prove his cubic and quintic evaluations,
and give formulas for independent arguments at arbitrary precision.

The arithmetic of such recurrences goes back to Ap\'ery's irrationality results~\cite{Apery} and Beukers's congruences~\cite{Beukers}. Zagier~\cite{Zagier} studied integral solutions of related recurrence equations, and Gorodetsky~\cite{Gorodetsky} obtained representations for sporadic Ap\'ery-like sequences. Earlier weighted sums of Ap\'ery polynomials and Legendre-polynomial congruences are treated by Z.-W.~Sun~\cite{ZWSun} and Z.-H.~Sun~\cite{ZHSunLegendre}. Li and Sun~\cite{LiSun2026} express the cubic and quintic moments through the polynomial values at the last summation index and its successor, and obtain cubic and quintic congruences under conditions on the argument~\cite[Theorems~3.1--3.3]{LiSun2026}. Yang and Liu~\cite{YangLiu2022} obtained an earlier divisibility result for the first moment at Sun's ordinary parameters. For related orthogonal-polynomial identities see~\cite{SunSeptember}, for congruences at the ordinary parameters see~\cite{Mao2025}, and for the classical Christoffel--Darboux boundary identity see Simon~\cite{SimonCD}.

\subsection{Setting and notation}\label{sec:setting}
Except in the explicitly dyadic result, $p$ is an odd prime and $h=(p-1)/2$. We write $\Zloc=\{a/b:a,b\in\Z,\ p\nmid b\}$, $\mathbb Q_p$ for the field of $p$-adic numbers, $\Zp$ for its ring of integers, $\Zp^\times$ for the group of units of $\Zp$, and $\Fp=\Z/p\Z$. A congruence between elements of $\mathbb Q_p$ modulo $p^e$ means that their difference belongs to $p^e\Zp$. An element of $\Zp$ is a unit precisely when its residue in $\Fp$ is
nonzero. For $a\in\Zp$ and $e\ge1$, the residue disk $a+p^e\Zp$ consists
of all $x\in\Zp$ congruent to $a$ modulo $p^e$.
We normalize the valuation by $\operatorname{ord}_p(p)=1$ and set $\operatorname{ord}_p(0)=+\infty$. A bar denotes reduction modulo $p$ unless another modulus is given.
Reduction and congruences of polynomials and formal series are coefficientwise.
When a rational function is reduced, we first choose an integral
numerator and an integral denominator with nonzero denominator
polynomial modulo $p$. Evaluation of the reduced fraction requires
a nonzero denominator at the argument after cancellation.

We record how division affects the precision. For $a-b=p^e c$ with
$c\in\Zp$, and $d=p^\nu u$ with $u\in\Zp^\times$, we have
\[
 \frac{a}{d}-\frac{b}{d}=p^{e-\nu}cu^{-1}\in p^{e-\nu}\Zp.
\]
Thus a unit preserves the modulus and division by $p^\nu$ lowers
its exponent by $\nu$. If $a$ and $b$ are units then
$a^{-1}-b^{-1}=(b-a)/(ab)$ has the same valuation as $a-b$.
In a product, a factor known modulo $p^e$ and multiplied by
$p^j c$ contributes an error in $p^{e+j}\Zp$.

We use $[Y^j]$ for coefficient extraction and give it value zero outside the degree range of a polynomial, or for a negative exponent in a power series. For a Laurent series, a power series with finitely many additional terms of negative degree, the same notation allows negative exponents.
We write $f'$ for the formal derivative in the displayed variable,
and $\partial_X$ for the derivative in $X$ with other variables fixed.
Empty products equal one and empty sums equal zero.

We write $\Z[1/2]=\{a/2^j:a\in\Z,\ j\ge0\}$ for the dyadic rationals. For a ring $A$, $A[[z]]$ denotes the formal power series ring in $z$ over $A$. For $y$ in a field of characteristic zero and an integer $k\ge0$ we use $\binom y0=1$ and $\binom yk=y(y-1)\cdots(y-k+1)/k!$ for $k\ge1$, and the rising factorial $(y)_0=1$, $(y)_k=y(y+1)\cdots(y+k-1)$. In particular $\binom nk=0$ when $0\le n<k$ are integers.
The Bernoulli numbers and the Bernoulli polynomials are defined by
\[
 \frac{u}{e^u-1}=\sum_{j\ge0}B_j\frac{u^j}{j!},\qquad
 \frac{ue^{yu}}{e^u-1}=\sum_{j\ge0}B_j(y)\frac{u^j}{j!},
\]
so that $B_j=B_j(0)$. The constant coefficient gives $B_0=1$.
Multiplication of the first series by $e^u-1$ gives $u$.
For $n\ge1$, its coefficient at $u^{n+1}/(n+1)!$ is therefore zero,
and multiplication of the first series by $e^{yu}$ gives the second.
The coefficient identities are
\[
 (n+1)B_n=-\sum_{k=0}^{n-1}\binom{n+1}{k}B_k,\qquad
 B_j(y)=\sum_{k=0}^j\binom jk B_k y^{j-k}.
\]
In particular $B_j(y)\in\Zloc[y]$ through $j=p-2$, since the
successive divisors $2,\ldots,j+1$ are all units.
Define the Euler numbers by $2/(e^u+e^{-u})=\sum_{j\ge0}E_ju^j/j!$.
Multiplication by $\sum_{i\ge0}u^{2i}/(2i)!$ gives $1$, hence
$E_0=1$ and $E_j=-\sum_{i=1}^{\lfloor j/2\rfloor}
\binom j{2i}E_{j-2i}$ for $j\ge1$. Thus $E_j$ is integral.
For integers $n\ge0$ and $b\ge1$ we write $H_n^{(b)}=\sum_{j=1}^nj^{-b}$ and $H_n=H_n^{(1)}$, with $H_0^{(b)}=0$, and for an integer $a$ prime to $p$ we write $q_p(a)=(a^{p-1}-1)/p$ for the Fermat quotient.
For odd primes $p$, our quadratic characters are
\[
 \chiThree(p)=\left(\frac p3\right),\qquad
 \chiFour(p)=(-1)^{(p-1)/2},
\]
where the Legendre symbol $(\frac p3)$ is $0$ at $p=3$ and takes
the values $1,-1$ at $p\equiv1,-1\pmod3$, respectively.
Likewise $\chiFour(p)$ is $1$ at $p\equiv1\pmod4$ and $-1$ at
$p\equiv-1\pmod4$. All references to numbered conjectures use the cited first versions
of the preprints.

We recall three finite-field facts used in the computations.
For $a\in\Fp^\times$, multiplication by $a$ permutes the nonzero
classes. Equating products and cancelling their nonzero product gives
$a^{p-1}=1$. Pairing each element with its inverse leaves only the
solutions to $(a-1)(a+1)=0$, giving $(p-1)!\equiv-1\pmod p$.
To see why a generator exists, write $p-1=\prod_{\ell}\ell^{a_\ell}$
over the distinct prime divisors $\ell$. For each such $\ell$ at most
$(p-1)/\ell$ elements solve $X^{(p-1)/\ell}=1$. Choose $b_\ell$
outside that set in $\Fp^\times$. Then
$b_\ell^{(p-1)/\ell^{a_\ell}}$ has order dividing $\ell^{a_\ell}$
and its $\ell^{a_\ell-1}$-st power is not $1$, so the order is
$\ell^{a_\ell}$. Their product has order $p-1$. Indeed, if its
$d$-th power is $1$, raising this equality to
$(p-1)/\ell^{a_\ell}$ kills every factor except the one of
$\ell$-power order. Coprimality forces $\ell^{a_\ell}\mid d$ for
each $\ell$.

The Ap\'ery-like polynomials $v_n$ are determined by $v_0(x)=1$, $v_1(x)=x$ and
\begin{equation}\label{eq:vrec}
 (n+1)^3 v_{n+1}(x)=(2n+1)(n(n+1)+x)v_n(x)-n^3v_{n-1}(x)\qquad(n\ge1).
\end{equation}
We set $v_{-1}=0$ when writing boundary terms. For an indeterminate $t$ put
\[
 \xi(t)=2t(t+1)+1,\qquad V_n(t)=v_n(\xi(t)).
\]
Thus $2\xi(t)-1=(2t+1)^2$ and $\xi(-1-t)=\xi(t)$. Proposition~\ref{prop:product} gives the explicit form
\begin{equation}
 V_n(t)=\sum_{k=0}^{n}\binom nk\binom{n+k}{k}
                 \binom tk\binom{t+k}{k},
 \label{eq:Vdef}
\end{equation}
in which Sun states his conjectures. We use the variable $x$ in general statements and Sun's parameter $t$ when the argument is $\xi(t)$.

For each integer $m\ge0$ let
\begin{equation}\label{eq:moment}
 \M_{p,m}(x,y)=\sum_{n=0}^{p-1}(2n+1)^{2m+1}v_n(x)v_n(y),
 \qquad \M_{p,m}(x)=\M_{p,m}(x,x).
\end{equation}
More generally, for a polynomial $F(Z)=\sum_j f_j Z^j$ we put
\begin{align*}
 \M_p(F;x,y)&=\sum_j f_j\M_{p,j}(x,y)
 =\sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)v_n(x)v_n(y),\\
 \M_p(F;x)&=\M_p(F;x,x).
\end{align*}
Here $m$ indexes the power of the squared node $Z=(2n+1)^2$.
Thus the constant weight $F=1$ gives $\M_{p,0}$, while $F=Z$
gives $\M_{p,1}$. In Sun's parameter we write, for an integer $r\ge0$,
\begin{equation}
 \Mom_{r,p}(t)=\sum_{n=0}^{p-1}(2n+1)^rV_n(t)^2,
 \qquad\text{so that}\qquad \Mom_{2m+1,p}(t)=\M_{p,m}(\xi(t)).
 \label{eq:momentdef}
\end{equation}
Call $x\in\Zp$ \emph{split} if $2x-1$ is a square modulo $p$, including zero, and \emph{nonsplit} otherwise. A split $x$ is \emph{admissible} if this square is nonzero and $x\not\equiv\pm1/2\pmod p$. For each integer $s\ge0$ put
\[
 X_s=\frac{4s^2+1}{2}=\xi(s-1/2).
\]
Every square in $\Fp$ has exactly one representative of the form
$(2s)^2$, $0\le s\le h$. Indeed, divide a square root by $2$ and
choose the representative in $[0,h]$ of its pair of opposite classes.
Equality for two indices $r,s$ forces $p\mid (s-r)(s+r)$.
If $p\mid s+r$, then $0\le s+r\le p-1$ gives $s=r=0$.
Otherwise $p\mid s-r$ gives $s=r$. Thus each split class contains
exactly one of $X_0,\ldots,X_h$, called its \emph{center}.

For $x\equiv X_s\pmod p$ with $1\le s\le h$, set $f(W)=W^2-(2x-1)$.
At $w_1=2s$ one has $f(w_1)\equiv0$ and $f'(w_1)=4s\not\equiv0\pmod p$.
To spell out the lift, suppose $f(w_a)\in p^a\Zp$ and $w_a\equiv2s\pmod p$.
Expanding the square shows that
\[
 f(w_a+p^a b)=f(w_a)+2w_ap^a b+p^{2a}b^2
 \equiv f(w_a)+2w_ap^a b\pmod{p^{a+1}} .
\]
The unique digit $b\bmod p$ is $-(f(w_a)/p^a)/(2w_a)\bmod p$.
The compatible residues $w_{a+1}=w_a+p^a b$ determine a unique
$w\in2s+p\Zp$ with $f(w)=0$, and $x=(1+w^2)/2=\xi((w-1)/2)$.
In the class of $X_0=1/2$ the representation $x=\xi(t)$,
$t\in\Zp$, holds precisely when $2x-1$ is a square in $\Zp$,
by the same substitution and its converse $w=2t+1$.

For later use, if $g\in\Zp[W]$ and $c$ is a simple root modulo $p$
(that is, $g(c)\equiv0$ and $g'(c)\not\equiv0\pmod p$),
the binomial expansion of each monomial gives
$g(c+p^a b)\equiv g(c)+p^a b g'(c)\pmod{p^{a+1}}$ for $a\ge1$.
Every term of order at least two contains $p^{2a}$.
Starting with $c_1=c$, the unique next digit at a root $c_a$ modulo
$p^a$ is therefore $b\equiv-(g(c_a)/p^a)/g'(c_a)\pmod p$.
Since $c_a\equiv c\pmod p$, the derivative stays a unit.
The compatible sequence determines the unique root in $c+p\Zp$,
the simple-root form of Hensel's lemma.

Sun's Conjecture~4.1 asks whether, for every $m\ge1$, every prime $p>4m$, and every admissible $x\in\Zloc$,
\begin{equation}\label{eq:ConjB}
 \M_{p,m}(x)\equiv0\pmod{p^2}.
\end{equation}
Here $\Zloc$ is the ring that Sun denotes by $\Zp$. The first possible failure occurs at the second moment parameter. Indeed, for $m=2$, $p=11$ and $x=41$ one has $2x-1=81\equiv4\pmod{11}$, a nonzero square, and $x\equiv8\pmod{11}$, distinct from $1/2\equiv6$ and $-1/2\equiv5$, so $x$ is admissible, while \eqref{eq:vrec} gives $\M_{11,2}(41)\equiv55\pmod{121}$ (Appendix~\ref{sec:appendix}).

\subsection{Moments modulo \texorpdfstring{$p^2$}{p\string^2}}
For $s\ge0$ integral, set $k=s+j$ in the summand of index $j$.
Define a series in $\Z[1/2][[z]]$ by
\begin{equation}\label{eq:intro-series}
 \mathcal A_s(z)=\sum_{j\ge0}\frac{(-1)^j(2k)!}{2^{6k}}\binom{2k}{k}^{\!2}\binom{2k}{j}
             \frac{z^j}{\prod_{i=1}^{k}(1-4i^2z)}.
\end{equation}
Indeed $(1-4i^2z)^{-1}=\sum_{b\ge0}(4i^2)^bz^b$, since multiplication
by $1-4i^2z$ cancels every positive power. In degree $a$ only
$j\le a$ contribute. Each summand has only a power of $2$ as a
constant denominator, so every coefficient reduces at every odd prime.

For integers $m,s,r\ge0$ we abbreviate the entries of the rational table by
\[
 K_{m;s,r}=[z^{m-s-r}]\mathcal A_s(z)\mathcal A_r(z),
 \qquad K_{m,s}=K_{m;s,s}.
\]
The diagonal formulas also use a sequence of rational functions defined by
a finite sum over lattice paths. For an indeterminate $t$ set
\begin{equation}\label{eq:abc}
 \alpha(t)=\frac{2(t+1)^3}{2t+1},\qquad
 \beta(t)=\frac{2t^3}{2t+1},\qquad
 \gamma(t)=-\xi(t).
\end{equation}
These coefficients define the shift operator
$\mathcal D f(t)=\alpha(t)f(t+1)+\gamma(t)f(t)+\beta(t)f(t-1)$
on rational functions; for numerical evaluation the displayed coefficients
require $2t+1\ne0$.
For integers $d\ge0$ and $j$ define rational functions $C_{d,j}(t)$ by
$C_{0,0}=1$, $C_{0,j}=0$ for $j\ne0$, and
\begin{equation}\label{eq:Crec}
 C_{d+1,j}(t)=\alpha(t)C_{d,j-1}(t+1)+\gamma(t)C_{d,j}(t)
              +\beta(t)C_{d,j+1}(t-1).
\end{equation}
Unwinding \eqref{eq:Crec}, $C_{d,j}(t)$ is the sum, over all paths
$0=k_0,k_1,\ldots,k_d=j$ in $\Z$ with steps $k_i-k_{i-1}\in\{-1,0,1\}$, of
the product of the weights of the steps, where a step leaving the
position $k$ has weight $\alpha(t+k)$, $\gamma(t+k)$ or $\beta(t+k)$
according as it goes up, stays or goes down. In particular $C_{d,j}=0$
for $|j|>d$. Define $\rho_m\in\Q(X)$ by
\[
 \rho_m(\xi(t))=C_{m,0}(t).
\]
This is a valid definition. Indeed $\alpha(-1-t)=\beta(t)$ and
$\gamma(-1-t)=\gamma(t)$, so replacing $t$ by $-1-t$ turns the weight of
a path into the weight of its mirror image $k_i\mapsto-k_i$. Closed paths
are permuted by this mirror, hence $C_{m,0}(-1-t)=C_{m,0}(t)$. To see the descent explicitly, write $w=2t+1$ and express $C_{m,0}=P(w)/Q(w)$ with $P,Q\in\Q[w]$. Multiplication by $Q(-w)$ makes the denominator even. Reflection invariance gives $P(w)Q(-w)=P(-w)Q(w)$, so the numerator is also even. Thus
$C_{m,0}$ is an even rational function of $2t+1$, that is, a rational
function of $(2t+1)^2=2\xi(t)-1$. The substitution $X=\xi(t)$ is injective
on $\Q(X)$ since a nonzero polynomial of degree $a$ becomes a nonzero
polynomial of degree $2a$. This gives uniqueness, and the empty path
gives $\rho_0=1$. For a polynomial weight $F(Z)=\sum_j f_jZ^j$ we use
brackets to distinguish the weight itself from an exponent. Thus
\[
 C_{[F],i}=\sum_j f_j C_{j,i},\qquad
 \rho_{[F]}=\sum_j f_j\rho_j,\qquad
 \rho_{[1]}=\rho_0=1,\qquad \rho_{[Z]}=\rho_1=-X .
\]
In the last equality the only closed path of length one is the
stationary step of weight $-\xi(t)$.

\begin{theorem}[Odd moments modulo $p^2$]\label{thm:introA}
Let $p$ be an odd prime, $x,y\in\Zp$ and $m\ge0$ an integer. The residue of $\M_{p,m}(x,y)$ modulo $p^2$ depends only on $x$ and $y$ modulo $p$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $x\equiv X_s$ and $y\equiv X_r\pmod p$ with $0\le s,r\le h$, then
\begin{equation}\label{eq:intro-table}
 \M_{p,m}(x,y)\equiv p\,[z^{m-s-r}]\mathcal A_s(z)\mathcal A_r(z)\pmod{p^2}.
\end{equation}
The coefficient is zero for $m<s+r$ and has sign $(-1)^{m-s-r}$ for $m\ge s+r$.
\item For the preceding prime-independent functions $\rho_m$, every nonsplit $x\in\Zp$ and $0\le m<p$,
\[
 \M_{p,m}(x)\equiv2p\,\rho_m(x)\pmod{p^2}.
\]
The finite poles of $\rho_m$ are simple and occur exactly at $X_s$ for $1\le s\le\lfloor m/2\rfloor$, and for $m\ge1$ the pole at infinity has order $m$.
\end{enumerate}
\end{theorem}

Sections~\ref{sec:residues} and~\ref{sec:resonance} derive the power sums underlying these formulas; a power sum over the residue field determines which coefficients of an explicit polynomial can survive. For arbitrary products at independent arguments, Theorem~\ref{thm:universal-resonance} extracts the residue from a polynomial. Section~\ref{sec:nonsplit-moments} gives the functions $\rho_m$, a reduction to two such functions for $m\ge p$ (Theorem~\ref{thm:nonsplit-classification}), and a bivariate identity for arbitrary pairs (Corollary~\ref{cor:nonsplit-mixed}). At length two the closed paths are two stationary steps,
an up-step followed by a down-step, and a down-step followed by an up-step.
Thus $C_{2,0}=\xi(t)^2+\alpha(t)\beta(t+1)+\beta(t)\alpha(t-1)$.
Expanding these three terms as in Section~\ref{sec:nonsplit-moments}
gives the last entry in the list below.
\[
 \rho_0(X)=1,\qquad \rho_1(X)=-X,\qquad
 \rho_2(X)=\frac{3X^3-5X^2-7X+2}{2X-5}.
\]
Section~\ref{sec:rational-towers} derives \eqref{eq:intro-table} by reversing finite Newton polynomials and proves the sign by a Fourier coefficient calculation; the statement on the poles is Corollary~\ref{cor:rational-poles}.

Theorem~\ref{thm:introA} is compared with the following earlier results. Sun~\cite[Theorems~4.3--4.4]{Sun2026} proved congruences for linear odd moments and for the quadratic moment of weight $2n+1$ at split arguments, and the multivariate result of Chen and Guo~\cite[Sec.~4]{ChenGuo} gives the divisibility of the diagonal moments by $p$. For every odd weight, Theorem~\ref{thm:introA}(i) determines the next digit at two independent split arguments. Part~(ii) gives it on the nonsplit diagonal for $m<p$. For arbitrary $m$ and independent arguments of any residue classes, Theorem~\ref{thm:universal-resonance} supplies the coefficient formula; Theorem~\ref{thm:nonsplit-classification} gives a shorter reduction for the nonsplit diagonal.

\begin{theorem}[Sun's Conjecture 4.1]\label{thm:introB}
In Sun's range $m\ge1$, $p>4m$, the failure set of \eqref{eq:ConjB} among admissible arguments consists exactly of the classes $X_s+p\Zp$ with
\[
 1\le s\le\lfloor m/2\rfloor,\quad
 p\nmid 2s^2+1,\quad
 [z^{m-2s}]\mathcal A_s(z)^2\not\equiv0\pmod p.
\]
For each fixed $m$ all $\lfloor m/2\rfloor$ classes fail simultaneously for every sufficiently large prime. The conjecture holds at $m=1$. For each $m\ge2$ there is at least one failing class at \emph{every} prime $p>4m$. For $m=2,3$, the only failure in the conjectured range is $x\equiv5/2\pmod p$, with residues $p/64$ and $-11p/128$, respectively.
\end{theorem}

Theorem~\ref{thm:introB} replaces the vanishing asserted in Sun's Conjecture~4.1 by the exact residue on every admissible class: the conjecture is confirmed for $m=1$ and the failure set is determined for every $m\ge2$. Section~\ref{sec:classification} gives the rational counterexample with $s=\lfloor m/2\rfloor$ in closed form for each parity of $m$ when that center works, and Corollary~\ref{cor:rational-failure} identifies the entire set. Theorem~\ref{thm:simultaneous} proves existence for every prime in Sun's range by testing at most three centers. More generally, for $m\ge1$ and $p\ge5$, all admissible classes vanish simultaneously modulo $p^2$ exactly for $m\equiv1\pmod{ph}$, with the additional progression $m\equiv3\pmod{55}$ at $p=11$. To see the implication for Sun's range, $p>4m$ gives
$1\le m<p/4<ph$, so $m\equiv1\pmod{ph}$ forces $m=1$.
At $p=11$ the same inequality gives $m\le2$, excluding the extra
progression $3\bmod 55$. For $m=1$ there is no positive index
$s\le\lfloor m/2\rfloor$, and for $m=2,3$ the only candidate is $s=1$.
Equations~\eqref{eq:m2half} and~\eqref{eq:m3half} give the stated residues.
Their numerators after removing $p$ are $1,-11$, respectively, both
units in the indicated ranges because $p>12$ in the second case. An exception to the full count already occurs at $m=4$, $p=709$, where the class of $5/2$ drops out and that of $17/2$ remains. Appendix~\ref{sec:appendix} computes the first counterexamples directly from the recurrence. Corollary~\ref{cor:inverse-admissible-weights} classifies all polynomial linear combinations of these moments that vanish on every admissible class, both at a fixed prime and uniformly in the prime. For two independent admissible arguments the uniform classification admits only affine weights in the squared node.

\begin{theorem}[The residue disk of $1$ modulo $p^3$]\label{thm:introC}
For every odd prime $p$, every $m\ge0$ and $u\in\Zp$, the residue of $\M_{p,m}(1+pu)$ modulo $p^3$ is an explicit affine function of $u$. In particular, if $m\ge1$ and $p>2m+1$, then
\[
 \M_{p,m}(1+pu)\equiv c_m(1+u)p^2\pmod{p^3},\qquad
 c_m=(2m+1)(2-2^{2m})B_{2m}.
\]
In this range, if $c_m$ is a unit in $\Zloc$, the moment has a unique zero $x_*\in1+p\Zp$ and its valuation on that disk is $1+\operatorname{ord}_p(x-x_*)$.
\end{theorem}

The class of $1$ is admissible for $p>3$. In Sun's range $m\ge1$, $p>4m$, Theorem~\ref{thm:introC} confirms vanishing modulo $p^2$ throughout this disk and gives the next digit, even in the larger range $p>2m+1$. Outside that range the affine formula need not vanish modulo $p^2$. For example $p=5$, $m=4$, $x=1$ gives $v_n(1)=1$ by \eqref{eq:Vdef} at $t=0$, and
\[
 \M_{5,4}(1)=1^9+3^9+5^9+7^9+9^9
 \equiv1+8+0+7+14=30\equiv5\pmod{25}.
\] Theorem~\ref{thm:disc-lifts} and Corollary~\ref{cor:disc-roots} give the formulas and root criteria in the other ranges.

Theorem~\ref{thm:disk-support} determines exactly which degrees give
a nonzero residue modulo $p^2$ on this disk for any odd prime.
Proposition~\ref{prop:seven-density} counts the degrees giving zero,
one or two roots at $p=7$ by natural density.

\subsection{Moments modulo \texorpdfstring{$p^4$}{p\string^4} and Sun's Conjectures 4.2 and 4.3}
Sun's Conjectures~4.2 and~4.3 concern the cubic and quintic moments at five rational values of the parameter $t$.

\begin{theorem}[Sun's Conjectures 4.2 and 4.3]
\label{thm:ten}
We call $t=-1/3,-1/4,-1/6$ the ordinary parameters and $t=\pm1/2$ the half-integral parameters. All ten congruences below hold for every prime $p>3$. Sun stated the cubic clauses for $p>3$ and the quintic clauses for $p>7$.
\smallskip
\noindent\emph{Sun's Conjecture 4.2 (cubic moments).}
\begin{align}
 \Mom_{3,p}(1/2)&\equiv6p^4-\frac{143}{3}p^6\pmod{p^7},
 \label{eq:M3plusHalf}\\
 \Mom_{3,p}(-1/2)&\equiv-\frac p2\pmod{p^4},
 \label{eq:M3minusHalf}\\
 \Mom_{3,p}(-1/3)&\equiv-\frac59\chiThree(p)p^2\pmod{p^4},
 \label{eq:M3third}\\
 \Mom_{3,p}(-1/4)&\equiv-\frac58\chiFour(p)p^2\pmod{p^4},
 \label{eq:M3fourth}\\
 \Mom_{3,p}(-1/6)&\equiv-\frac{13}{18}\chiThree(p)p^2\pmod{p^4}.
 \label{eq:M3sixth}
\end{align}

\smallskip
\noindent\emph{Sun's Conjecture 4.3 (quintic moments).}
At the positive half-integral parameter we have
\begin{equation}
 \Mom_{5,p}(1/2)\equiv\frac p{64}\pmod{p^4}.
 \label{eq:M5plusHalf}
\end{equation}
At the negative half-integral parameter we have
\begin{equation}
 \Mom_{5,p}(-1/2)\equiv\frac{19p}{32}\pmod{p^4}.
 \label{eq:M5minusHalf}
\end{equation}
The three ordinary parameters give
\begin{align}
 \Mom_{5,p}(-1/3)&\equiv\frac{709}{945}\chiThree(p)p^2\pmod{p^4},
 \label{eq:M5third}\\
 \Mom_{5,p}(-1/4)&\equiv\frac{1841}{1920}\chiFour(p)p^2\pmod{p^4},
 \label{eq:M5fourth}\\
 \Mom_{5,p}(-1/6)&\equiv\frac{8813}{6912}\chiThree(p)p^2\pmod{p^4}.
 \label{eq:M5sixth}
\end{align}

\end{theorem}
Appendix~\ref{sec:appendix} shows that the displayed precisions are attained simultaneously at $p=19$, including the five first-moment evaluations discussed below. The right-hand sides are $p$-integral. For $p=5$ or $p=7$ the prime may divide the denominator $945=3^3\cdot5\cdot7$ or $1920=2^7\cdot3\cdot5$ in \eqref{eq:M5third} and \eqref{eq:M5fourth}; one factor of $p^2$ then cancels it, and the congruence compares two elements of $\Zp$.

For the nine clauses stated modulo $p^4$, we also compute the
correction modulo $p^5$. See the
\hyperref[par:extra-half]{three half-integral formulas} in
Section~\ref{sec:all-residues} and Corollary~\ref{cor:ord-digit}
for the six ordinary formulas. The latter uses an exact identity
for arbitrary truncation length and weight (Theorem~\ref{thm:exact-endpoints}).
All nine corrected formulas attain their stated precision at $p=11$.

\begin{theorem}[Sun's first-moment clause and the auxiliary half-integral value]
\label{thm:firstmoments}
For every prime $p>3$,
\begin{align}
 \Mom_{1,p}(1/2)&\equiv-2p^4+19p^6\pmod{p^7},
 \label{eq:M1plusHalf}\\
 \Mom_{1,p}(-1/2)&\equiv p\pmod{p^4}.
 \label{eq:M1minusHalf}
\end{align}
\end{theorem}
The first congruence is the $t=1/2$ clause of Sun's Remark~4.3,
also obtained by Li and Sun \cite[Theorem~3.3]{LiSun2026}. The second
is used in the proof of the cubic and quintic moments.
All five first-moment clauses of that remark hold for every $p>3$.
Corollary~\ref{cor:sun-remark-ordinary} evaluates the three ordinary
cases using the Bernoulli polynomial at $1/3$ and the Euler numbers.
Corollary~\ref{cor:negative-half-bernoulli} gives
$\Mom_{1,p}(-1/2)\equiv p-(7/3)p^4 B_{p-3}\pmod{p^5}$.
Corollary~\ref{cor:central-bilinear-fifth} extends the latter formula to the
whole parameter class $-1/2+p\Zp$ and evaluates the corresponding kernel
at independent arguments in $1/2+p^2\Zp$. At $p=3$, the positive
clause \eqref{eq:M1plusHalf} still holds; see the exact values at the
\hyperref[par:first-three]{end of Section~\ref*{sec:all-residues}}.

At $t=1/2$, Corollary~\ref{cor:eighth-half} gives individual
formulas modulo $p^8$ for the first and cubic moments. The
\hyperref[par:extra-ten]{combination $\Mom_{3,p}(1/2)+3\Mom_{1,p}(1/2)$}
admits a formula modulo $p^{10}$. The computation at the end of
Section~\ref{sec:halfIntegral} extends these three formulas to $p=3$.
Sun attributes the conjectures in the remark to \cite{SunTypeAccepted}.

The results for weights of arbitrary order have three domains. Theorem~\ref{thm:allweights} holds at every odd prime and is a congruence modulo $p^4$ between polynomials in two independent variables $x,y$, for the weights $(2n+1)F((2n+1)^2)$ with any $F\in\Zp[Z]$. Theorem~\ref{thm:singular-all-orders} assumes $p>3$ and evaluates the kernel at two arguments $k-1/2+pu$ and $l-1/2+pu$ with a common displacement $pu$, $u\in\Zp$, from half-integral centers, $0\le k,l\le h$. The value is a single shift coefficient, after replacing $F$ by its remainder modulo $\prod_{n=0}^{p-1}(Z-(2n+1)^2)$, which has the same values at the eigenvalues $(2n+1)^2$. With $k=l$ and the reflection $t\mapsto-1-t$ this evaluates every diagonal moment at every $t\in\Zp$. At the exact centers $u=0$, Corollary~\ref{cor:paired-center-lift} lifts the bilinear table \eqref{eq:intro-table} from $p^2$ to $p^4$ for weights of degree $m<p$ in $(2n+1)^2$. Corollary~\ref{cor:center-cube} lifts the same table to $p^3$ for every $m\ge0$ and every odd prime, including $p=3$, and Remark~\ref{rem:center-cube-optimal} shows that $p^3$ cannot be replaced by $p^4$ when $m\ge p$. Corollary~\ref{cor:seventh} gives the seventh moments at all five of Sun's arguments for every $p>3$.

In Sun's original ranges the six ordinary congruences are specializations of Theorem~3.2 of Li and Sun~\cite{LiSun2026}. The unit conditions and the two additional primes for the quintic moments are treated in Section~\ref{sec:ordinary}. Their Theorem~3.3 gives the positive half-integral cubic and first moments, both modulo $p^7$; Corollary~\ref{cor:eighth-half} adds the coefficient of $p^7$, using the endpoint congruences of Mao
\cite[Theorems~1.1 and~1.3]{Mao2021}. Proposition~\ref{prop:mao-independent}
derives these two congruences from the Newton expansion. The three remaining clauses in the original prime ranges are the cubic at $-1/2$ and the quintics at both half-integral parameters. 

For both moments at $-1/2$, their endpoint identities reduce the problem to $\Mom_{1,p}(-1/2)$. At $1/2$ the coefficient of the quintic vanishes in their endpoint identity. Section~\ref{sec:halfIntegral} evaluates this quintic by squaring a shift relation and also explains what follows by differentiating the bilinear identity. In the same section we identify four of our five endpoint formulas in Li and Sun's identities by substituting the specified parameters, rewriting the endpoint values and, in one case, taking a linear combination.

Remark~\ref{rem:half-residue-disks} extends these evaluations to every $p$-adic parameter in the indicated classes. The first moment is congruent to $p$ modulo $p^4$ throughout $-1/2+p\Zp$, and the fifth moment is congruent to an explicit rational expression modulo $p^4$ throughout $1/2+p\Zp$. Section~\ref{sec:ordinary} identifies the small primes already covered by the stated hypotheses of Li and Sun.

\subsection{The functions \texorpdfstring{$\rho_m$}{rho\_m} on all residue classes}
The shift coefficients defining $\rho_m$ in \eqref{eq:Crec} also occur in Part~\ref{part:p4}. For an indeterminate $\theta$, an integer $j>0$ and $b\in\{1,3\}$ put
\[
 \sigma_j^{(b)}(\theta)=\sum_{i=1}^{j}(\theta+i)^{-b},
 \qquad
 \sigma_{-j}^{(b)}(\theta)=-\sum_{i=0}^{j-1}(\theta-i)^{-b}.
\]
Write $w=2\theta+1$. For $m\ge0$ define the correction by the finite sum
\[
 \omega_m(\xi(\theta))=\sum_{0<|j|\le m} C_{m,j}(\theta)
 \frac{2w^2}{j(w+j)}
 \bigl(2\sigma_j^{(1)}(\theta)-w^2\sigma_j^{(3)}(\theta)\bigr).
\]
Under $\theta\mapsto-1-\theta$ one has $w\mapsto-w$. For $j>0$ and odd $b$,
$\sum_{i=1}^j(-1-\theta+i)^{-b}=-\sum_{i=0}^{j-1}(\theta-i)^{-b}$.
Also $C_{m,j}(-1-\theta)=C_{m,-j}(\theta)$ by the path reflection.
The factor $w^2$ is fixed, while $j(-w+j)=(-j)(w-j)$.
Reflection thus exchanges the terms indexed by $j$ and $-j$ (the same mirror of paths as for $\rho_m$). The sum is a rational function of $w^2=2\xi(\theta)-1$, so it defines $\omega_m\in\Q(X)$.

\begin{theorem}[One rational function on every class]\label{thm:introE}
Assume $p>3$ and $0\le m<p$ in parts \textup{(i)} and \textup{(iii)}; parts \textup{(ii)} and \textup{(iv)} have the ranges stated there.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Split classes.} Let $x=\xi(t)$ with $t\in\Zp$. Choose $0\le k\le h$ with $x\equiv X_k\pmod p$ and take a root $w\in\Zp$ of $w^2=2x-1$ satisfying $w\equiv 2k\pmod p$. For $k>0$ this selects one of the two roots. For $k=0$ either root gives the same expression. Then
\[
 \M_{p,m}(x)\equiv p\Bigl(1-\frac{2k}{w}\Bigr)\rho_m(x)\pmod{p^4},
\]
where the factor is $1$ for $k=0$, and at $x=X_k$ with $k\ge1$ the right-hand side is the value $pK_{m,k}$ of its continuation. For every $x$ in the class of $1/2$ one has $\M_{p,m}(x)\equiv p\rho_m(x)\pmod{p^3}$.
\item \emph{Special values.} For every $m\ge0$,
\[
 \rho_m(1/2)=[z^m]\mathcal A_0(z)^2,\qquad
 \rho_m(1)=(2m+1)(2-2^{2m})B_{2m},
\]
and the residue of $\rho_m$ at $X_s$ is $4s^2[z^{m-2s}]\mathcal A_s(z)^2$ for $s\ge1$.
\item \emph{The disk of $1$.} If $m<p-1$, $x\in1+p\Zp$ and $w\in1+p\Zp$ is the square root of $2x-1$, then
\[
 \M_{p,m}(x)\equiv p\,\frac{w-1+p}{w}\,\rho_m(x)\pmod{p^4}.
\]
\item \emph{Nonsplit classes.} For every odd prime $p$, $0\le m<p$, and every nonsplit $x\in\Zp$, the functions just defined satisfy
\[
 \M_{p,m}(x)\equiv\rho_m(x)\,\M_{p,0}(x)+p^2\omega_m(x)\pmod{p^3}.
\]
One has $\omega_0=0$ and $\omega_1(X)=-4X(2X-1)/(X-1)$.
\end{enumerate}
\end{theorem}

Part~(i) is Theorem~\ref{thm:singular-all-orders} on the diagonal, written in the variable $x$ (Proposition~\ref{prop:unified-split} and Corollary~\ref{cor:unified-half}). It contains the six clauses of Theorem~\ref{thm:ten} at the ordinary parameters. For $d=3,4,6$ and $0\le m<p$ it gives $\Mom_{2m+1,p}(-1/d)\equiv\chi(p)p^2\rho_m(\xi(-1/d))\pmod{p^4}$ with $\chi=\chiThree,\chiFour,\chiThree$ for $d=3,4,6$, respectively (Remark~\ref{rem:unified-ordinary}). On an admissible class where Sun's Conjecture~4.1 holds it gives the two following $p$-adic digits of the moment (Remark~\ref{rem:unified-conj41}). 
Corollary~\ref{cor:rational-poles} gives the value at $1/2$ and the residues
at the points $X_s$. For $k\ge1$ the continuation in part~(i) is
obtained by writing
\[
 \left(1-\frac{2k}{w}\right)\rho_m(x)
 =\frac{2(x-X_k)\rho_m(x)}{w(w+2k)} .
\]
At $w=2k$ the denominator is $8k^2$, a unit, and the numerator
is twice the residue $4k^2K_{m,k}$, with residue zero at a regular
point. This gives $K_{m,k}$ in both cases. On the disk of $1$ the
center has index $h$ and $2h=p-1\equiv-1\pmod p$. If $w\equiv1$,
the root in part~(i) is $-w$. Hence the factor becomes
$1+(p-1)/w=(w-1+p)/w$, which gives part~(iii) in its stated range.
At $x=w=1$ comparison with Theorem~\ref{thm:introC} at $u=0$ yields,
for each fixed $m\ge1$ and every sufficiently large prime,
$p^2\rho_m(1)\equiv p^2 c_m\pmod{p^3}$. Division by $p^2$ gives
$\rho_m(1)\equiv c_m\pmod p$. The numerator of the rational
difference is divisible by infinitely many primes and must be zero.
For $m=0$ the formula gives $(2-1)B_0=1=\rho_0(1)$.
Proposition~\ref{prop:unified-one} includes the corresponding
integrality and root statements.
 Part~(iv) is Theorem~\ref{thm:unified-nonsplit}. Since $\M_{p,0}(x)\equiv2p\pmod{p^2}$ at nonsplit arguments, it refines Theorem~\ref{thm:introA}(ii). For $m=1,2$ the factors $\rho_1,\rho_2$ multiply the first moment in exact identities of Li and Sun~\cite[Theorems~2.2 and~2.4]{LiSun2026}, which they use at split arguments. If $x=\xi(t)$ with $t\in\Zp$ and $\rho_m(x)$ is $p$-integral, part~(i) gives $\M_{p,m}(x)\equiv\rho_m(x)\M_{p,0}(x)\pmod{p^4}$. On the entire disk $x=1/2+pv$ the difference is $p^3v$ times the explicit prime-independent constant in \eqref{eq:ramified-d}, modulo $p^4$. Theorem~\ref{thm:ramified-fourth} evaluates the first moment on the same disk.

For a weight given by its values at the spectral nodes, the integral
interpolation criterion in Section~\ref{sec:resonance} specifies exactly
when all the polynomial-weight formulas apply. For independent arguments,
Theorem~\ref{thm:kernel-five-full} gives the fifth digit coefficientwise
and Corollary~\ref{cor:endpoints-any-e} computes both endpoints at any
requested precision. For the two-node truncation at $p=2$,
Proposition~\ref{prop:dyadic-two-nodes} gives the exact sum and least period.
The simple-root test in Corollary~\ref{cor:all-simple-disks} applies even
when intermediate shifts meet an apparent pole. It requires a unit
derivative of the regularized coefficient when its value vanishes modulo $p$.

\subsection{Method of proof and organization}\label{sec:method}
The proofs rest on two complementary descriptions of the moments. In Part~\ref{part:p2} the Newton expansion expresses each summand as
$2n+1$ times a polynomial evaluated at $(2n+1)^2$.
The constant coefficient contributes a multiple of
$\sum_{n=0}^{p-1}(2n+1)=p^2$. For $j\ge1$ the coefficient of
degree $j$ multiplies an odd power sum. By Lemma~\ref{lem:powers}
this sum is $0$ modulo $p^2$ if $h\nmid j$, and is
$-(2j+1)p$ modulo $p^2$ if $h\mid j$. In the latter case it
still vanishes when $p\mid2j+1$. These restrictions turn the
residue into a finite coefficient extraction. Reversing the Newton polynomials at the centers $X_s$ gives the prime-independent table \eqref{eq:intro-table}, and a Fourier computation gives its signs. In Part~\ref{part:p4} the moments are written through the Christoffel--Darboux kernel, which depends only on the two endpoint polynomials $v_{p-1}$ and $v_p$; the operator $\mathcal D$ of Lemma~\ref{lem:dual} transports the weight $(2n+1)^2$ into shifts of the parameter, so that every odd moment is a finite combination of kernel values, controlled by the shift coefficients $C_{d,j}$. Figure~\ref{fig:dependencies} shows which results each main theorem depends on.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={font=\scriptsize, align=center, draw, rounded corners=2pt,
              inner sep=3pt, minimum height=0.95cm},
  base/.style={box, fill=gray!12, text width=14.6cm, minimum height=0.8cm},
  partone/.style={box, fill=blue!7, text width=3.4cm},
  parttwo/.style={box, fill=orange!10, text width=3.4cm},
  main/.style={box, fill=white, line width=0.9pt, text width=1.9cm, minimum height=0.7cm},
  dep/.style={-{Stealth[length=1.6mm]}, gray!60!black, line width=0.45pt}]
 \node[base] (S2) at (-0.25,0) {Section~\ref{sec:product}: Newton expansion (Proposition~\ref{prop:product}), recurrence in the argument and operator $\mathcal D$ (Lemma~\ref{lem:dual}), Christoffel--Darboux identity (Lemma~\ref{lem:CD})};
 \node[partone] (A1) at (-6.0,-1.75) {\S\ref{sec:residues}: lift invariance,\\ power sums\\ Lemmas~\ref{lem:splitparam}--\ref{lem:powers}};
 \node[partone] (A2) at (-6.0,-3.6) {\S\ref{sec:resonance}: resonance, nonsplit classes\\ Thms.~\ref{thm:universal-resonance}, \ref{thm:resonance}, \ref{thm:nonsplit-classification}};
 \node[partone] (A3) at (-6.0,-5.6) {\S\S\ref{sec:classification}--\ref{sec:rational-towers}: failure set, signs and poles of $\rho_m$\\ Thms.~\ref{thm:classification}, \ref{thm:rational-table}, \ref{thm:tower-sign}, \ref{thm:simultaneous}, App.~\ref{sec:special-identities}};
 \node[partone] (A4) at (-6.0,-7.6) {\S\ref{sec:disc-lifts}: residue disk of $1$\\ Thms.~\ref{thm:disc-lifts}, \ref{thm:disk-support}, Prop.~\ref{prop:seven-density}};
 \node[main] (T1) at (-2.65,-5.05) {Theorem~\ref{thm:introA}};
 \node[main] (T2) at (-2.65,-6.15) {Theorem~\ref{thm:introB}};
 \node[main] (T3) at (-2.65,-7.6) {Theorem~\ref{thm:introC}};
 \node[parttwo] (B1) at (1.75,-1.75) {\S\ref{sec:endpoints}: endpoint polynomials\\ Lemmas~\ref{lem:endpoints}, \ref{lem:offdiag}, Props.~\ref{prop:arithmetic-diagonal}, \ref{prop:arithmetic-endpoints}};
 \node[parttwo] (B2) at (1.75,-3.6) {\S\S\ref{sec:ordinary}--\ref{sec:halfIntegral}: cubic and quintic moments\\ Lemmas~\ref{lem:momdecomp}, \ref{lem:confluent}--\ref{lem:telescopers}\\ Prop.~\ref{prop:mao-independent} for extra digits};
 \node[parttwo] (B3) at (5.55,-1.75) {\S\ref{sec:allweights}: polynomial kernel modulo $p^4$\\ Thm.~\ref{thm:allweights}};
 \node[parttwo] (B4) at (5.55,-3.6) {\S\S\ref{sec:all-residues}.1--\ref{sec:all-residues}.4: residue classes, centers, precision\\ Thms.~\ref{thm:singular-all-orders}, \ref{thm:center-fourth-all}, \ref{thm:all-fifth}\\ (uses Thm.~\ref{thm:rational-table})};
 \node[parttwo] (B5) at (5.55,-5.6) {\S\S\ref{sec:unified}--\ref{sec:all-residues}.10: $\rho_m$, $\omega_m$, fifth digits\\ Thms.~\ref{thm:unified-nonsplit}, \ref{thm:ramified-fourth}, \ref{thm:ordinary-fifth}\\ Cors.~\ref{cor:sun-remark-ordinary}, \ref{cor:negative-half-bernoulli} (uses Thm.~\ref{thm:nonsplit-classification}, Cors.~\ref{cor:rational-poles}, \ref{cor:disc-roots})};
 \node[main] (T5) at (2.45,-5.6) {Theorem~\ref{thm:firstmoments}};
 \node[main] (T4) at (0.55,-7.6) {Theorem~\ref{thm:ten}};
 \node[main] (T6) at (5.55,-7.6) {Theorem~\ref{thm:introE}};
 \draw[dep] (S2.south -| A1.north) -- (A1.north);
 \draw[dep] (S2.south -| B1.north) -- (B1.north);
 \draw[dep] (S2.south -| B3.north) -- (B3.north);
 \draw[dep] (A1) -- (A2);
 \draw[dep] (A2) -- (A3);
 \draw[dep] (A1.west) -- ++(-0.3,0) |- (A4.west);
 \draw[dep] (A3.east) -- (T1.west);
 \draw[dep] (A3.east) -- (T2.west);
 \draw[dep] (A4) -- (T3);
 \draw[dep] (B1) -- (B2);
 \draw[dep] (B3) -- (B4);
 \draw[dep] (B4) -- (B5);
 \draw[dep] (B2.south east) -- (B5.north west);
 \draw[dep] (B1.south east) -- (B4.north west);
 \draw[dep] (B2.south -| T4.north) -- (T4.north);
 \draw[dep] (B2.south -| T5.north) -- (T5.north);
 \draw[dep] (T5.south) -- (T4.north east);
 \draw[dep] (B5) -- (T6);
\end{tikzpicture}
\caption{Dependencies among the main results. An arrow points from a group of results to the results whose proofs use it. The gray box contains the tools of Section~\ref{sec:product}, used in both parts; blue boxes contain the results modulo $p^2$ (Part~\ref{part:p2}) and orange boxes the results at higher precision (Part~\ref{part:p4}). The main theorems of the introduction have thick frames. The inputs from Part~\ref{part:p2} to Part~\ref{part:p4} are named in parentheses inside the orange boxes. Uses that already follow from a chain of arrows are not always drawn separately.}
\label{fig:dependencies}
\end{figure}

The figure is read from top to bottom. Theorems~\ref{thm:introA}--\ref{thm:introC} follow from Part~\ref{part:p2}. Its common inputs from Section~\ref{sec:product} are the Newton expansion, the operator $\mathcal D$ and the Christoffel--Darboux identity. The sign computation for the rational table also uses Appendix~\ref{sec:special-identities}.
Proposition~\ref{prop:mao-independent} in Appendix~\ref{sec:arithmetic}
is used for the higher precision in Section~\ref{sec:halfIntegral}
and for the fifth digit at $-1/2$ in Section~\ref{sec:all-residues}.
Its proof starts from the Newton expansion, independently of either application. Theorems~\ref{thm:ten} and~\ref{thm:firstmoments} use the endpoint polynomials, and the two clauses of Theorem~\ref{thm:ten} at $-1/2$ use the value \eqref{eq:M1minusHalf} of Theorem~\ref{thm:firstmoments}. The remaining first moments (Corollaries~\ref{cor:sun-remark-ordinary} and~\ref{cor:negative-half-bernoulli}) are proved later and are not used in either theorem. Theorem~\ref{thm:introE} combines the kernel evaluation of Part~\ref{part:p4} with the poles of $\rho_m$ found in Part~\ref{part:p2}.

Section~\ref{sec:product} contains what is common to Parts~\ref{part:p2} and~\ref{part:p4}: the Newton expansion of $v_n$, the recurrence in the argument and the Christoffel--Darboux kernel. In Part~\ref{part:p2}, Sections~\ref{sec:residues} and~\ref{sec:resonance} prove the resonance formulas and treat the nonsplit classes, Section~\ref{sec:classification} treats Sun's Conjecture~4.1, Section~\ref{sec:rational-towers} proves the rational table and the sign of its entries, Section~\ref{sec:disc-lifts} treats the residue disk of $1$, and Section~\ref{sec:comparison} compares the results with earlier congruences. In Part~\ref{part:p4}, Sections~\ref{sec:endpoints}--\ref{sec:ordinary} prove the endpoint congruences and evaluate the six cubic and quintic moments at the ordinary parameters, Section~\ref{sec:halfIntegral} completes Theorems~\ref{thm:ten} and~\ref{thm:firstmoments}, Section~\ref{sec:allweights} constructs the integral operator for polynomial weights, and Section~\ref{sec:all-residues} evaluates its kernels on residue classes and at pairs of centers; Sections~\ref{sec:unified} and~\ref{sec:ramified-fourth} connect the diagonal formulas and determine the correction on the entire disk of $1/2$. Section~\ref{sec:ordinary-fifth} treats the ordinary fifth digit and the location of simple zeros. Appendix~\ref{sec:appendix} lists the first counterexamples to Conjecture~4.1, Appendix~\ref{sec:special-identities} proves the hypergeometric identities used for the signs, Appendix~\ref{sec:arithmetic} gives the arithmetic used in evaluating the diagonal and endpoint kernels.

The extensions use the same inputs. The
\hyperref[par:third-center]{correction at $p=3$} follows by evaluating
the three spectral nodes. The \hyperref[par:table-period]{period
of a weighted table} uses the separation of pairs in
Corollary~\ref{cor:degree-period-full}. The
\hyperref[par:disk-rule]{test on singular disks} applies directly
to the exact moment polynomial. Equation~\eqref{eq:odd-exponent-digit}
uses the endpoint products and the leading residue of Part~\ref{part:p2}.
Finally, Appendix~\ref{sec:exact-endpoints} constructs an exact
telescoping identity from the recurrence in Section~\ref{sec:product},
identifies its scalar term using \eqref{eq:nonsplit-global}, and
combines it with Corollary~\ref{cor:sun-remark-ordinary} to obtain the
six ordinary corrections. None of these corrections is used in proving
Theorem~\ref{thm:ten}.

\section{The Newton expansion, the recurrence in the argument, and the kernel}\label{sec:product}
This section collects what is used in both Parts~\ref{part:p2} and~\ref{part:p4}.

\subsection{The Newton expansion}
The following Newton expansion is Sun's finite product~\cite[Theorem~3.1]{Sun2026}. We derive it from \eqref{eq:vrec}.

For an integer $k$ define the polynomial
\begin{equation}
 \mathfrak a_k(y)=\binom yk\binom{y+k}{k}\quad(k\ge0),\qquad \mathfrak a_k=0\quad(k<0).
 \label{eq:Ak}
\end{equation}
For integers $n\ge0$ this gives $\mathfrak a_k(n)=0$ for $k\notin[0,n]$. For $k\ge0$ put
\[
 P_k^*(x)=\frac{\prod_{j=0}^{k-1}((x-1)/2-j(j+1))}{(k!)^2}.
\]
Empty products equal one. Since $2(k+1)^2P_{k+1}^*(x)=\bigl(x-1-2k(k+1)\bigr)P_k^*(x)$ by definition, one has
\begin{equation}\label{eq:Newtonmult}
 xP_k^*(x)=(2k(k+1)+1)P_k^*(x)+2(k+1)^2P_{k+1}^*(x).
\end{equation}

\begin{lemma}\label{lem:binomial}
For $n\ge1$ and every $k\ge0$,
\begin{multline}\label{eq:binomialcert}
 (n+1)^3\mathfrak a_k(n+1)+n^3\mathfrak a_k(n-1)\\
 =(2n+1)(n(n+1)+2k(k+1)+1)\mathfrak a_k(n)
   +2(2n+1)k^2\mathfrak a_{k-1}(n).
\end{multline}
\end{lemma}
\begin{proof}
For $0\le k\le n$ the identity
\[
 \mathfrak a_k(n)=\frac{n!}{k!(n-k)!}\frac{(n+k)!}{k!n!}
 =\frac{(n+k)!}{(n-k)!(k!)^2}
\]
shows that $\mathfrak a_k(n)\ne0$. Cancelling the common factorials gives
\[
 \frac{\mathfrak a_k(n+1)}{\mathfrak a_k(n)}=\frac{n+k+1}{n-k+1},\qquad
 \frac{\mathfrak a_k(n-1)}{\mathfrak a_k(n)}=\frac{n-k}{n+k},\qquad
 \frac{\mathfrak a_{k-1}(n)}{\mathfrak a_k(n)}=\frac{k^2}{(n-k+1)(n+k)},
\]
where the second ratio at $k=n$ uses $\mathfrak a_n(n-1)=0$
and the last ratio at $k=0$ uses $\mathfrak a_{-1}(n)=0$.
Let $u=n(n+1)$ and $D=(n-k+1)(n+k)=u+k-k^2$, which is
positive in this range. Multiplying the proposed identity by
$D/\mathfrak a_k(n)$ gives the two polynomials
\begin{align*}
 L&=(n+1)^3(n+k+1)(n+k)+n^3(n-k)(n-k+1),\\
 R&=(2n+1)\bigl((n(n+1)+2k(k+1)+1)D+2k^4\bigr).
\end{align*}
To compare them use
$(n\pm k)(n+1\pm k)=u\pm(2n+1)k+k^2$. The sum
$(n+1)^3+n^3=(2n+1)(u+1)$ multiplies $u+k^2$, whereas
$(n+1)^3-n^3=3u+1$ multiplies $(2n+1)k$. Hence
\begin{align*}
 L/(2n+1)&=(u+1)(u+k^2)+(3u+1)k,\\
 R/(2n+1)&=(u+1)(u+k-k^2)+2uk(k+1)+2k^2(1-k^2)+2k^4\\
 &=(u+1)u+(3u+1)k+(-u-1+2u+2)k^2\\
 &=L/(2n+1).
\end{align*}
At $k=n+1$ the sole remaining terms are $(n+1)^3\binom{2n+2}{n+1}$ on the left and $2(2n+1)(n+1)^2\binom{2n}{n}$ on the right. Dividing by $(n+1)^3$ gives
$\binom{2n+2}{n+1}=2(2n+1)\binom{2n}{n}/(n+1)$.  For $k>n+1$ all terms vanish.
\end{proof}

\begin{proposition}\label{prop:product}
For every $n\ge0$,
\begin{align}
 v_n(x)&=\sum_{k=0}^n \mathfrak a_k(n)P_k^*(x)\label{eq:Newtonv}\\
 &=\sum_{k=0}^n\frac{\prod_{r=1}^k
    \bigl((2n+1)^2-(2r-1)^2\bigr)
    \bigl(2x-1-(2r-1)^2\bigr)}{16^k(k!)^4}.
 \label{eq:product}
\end{align}
\end{proposition}
\begin{proof}
Put $S_n(x)=\sum_{j=0}^n\mathfrak a_j(n)P_j^*(x)$. The polynomials
$P_j^*$ have distinct degrees $j$ and nonzero leading coefficients
$1/(2^j(j!)^2)$. They form a basis over $\Q$, by elimination of
the highest remaining power of $x$. Equation~\eqref{eq:Newtonmult}
and a change of index in the second sum give
\begin{align*}
 xS_n(x)&=\sum_{k=0}^n(2k(k+1)+1)\mathfrak a_k(n)P_k^*(x)
             +\sum_{k=1}^{n+1}2k^2\mathfrak a_{k-1}(n)P_k^*(x).
\end{align*}
In $(n+1)^3 S_{n+1}+n^3 S_{n-1}-(2n+1)(n(n+1)+x)S_n$, the
coefficient of each $P_k^*$ is therefore the left side minus the
right side of \eqref{eq:binomialcert}, including the two boundary
indices $k=0,n+1$. All coefficients vanish. As $S_0=1$ and
$S_1=1+2(x-1)/2=x$, the recurrence determines $S_n=v_n$ by
induction, proving \eqref{eq:Newtonv}. For $r=1,\ldots,k$ we have
\begin{align*}
 (2n+1)^2-(2r-1)^2&=4(n-r+1)(n+r),\\
 2x-1-(2r-1)^2&=4\bigl((x-1)/2-(r-1)r\bigr).
\end{align*}
Multiply these equalities over $r$ and divide each product by
$4^k(k!)^2$ to obtain
\[
 \mathfrak a_k(n)=\frac{\prod_{r=1}^k((2n+1)^2-(2r-1)^2)}{4^k(k!)^2},\qquad
 P_k^*(x)=\frac{\prod_{r=1}^k(2x-1-(2r-1)^2)}{4^k(k!)^2},
\]
which proves \eqref{eq:product}.
\end{proof}

Since $(\xi(t)-1)/2-j(j+1)=(t-j)(t+j+1)$, one has $P_k^*(\xi(t))=\binom tk\binom{t+k}{k}=\mathfrak a_k(t)$, and \eqref{eq:Newtonv} at $x=\xi(t)$ is \eqref{eq:Vdef}, that is, $V_n(t)=\sum_{k=0}^n\mathfrak a_k(n)\mathfrak a_k(t)$.

\subsection{The recurrence in the argument}\label{sec:bispectral}
The symmetry $V_n(m)=V_m(n)$ for nonnegative integers $m,n$ converts the recurrence \eqref{eq:vrec} into a recurrence
in $t$. Lemma~\ref{lem:dual} expresses $(2n+1)^2V_n(t)$ as a linear combination of
$V_n(t-1)$, $V_n(t)$ and $V_n(t+1)$ for $t\ne-1/2$.

\begin{lemma}[Interchanging the index and the argument]
\label{lem:dual}
For each $n\ge0$ the polynomial $V_n(t)$ satisfies $V_n(m)=V_m(n)$
for every integer $m\ge0$. Over any field of characteristic zero,
\begin{equation}
 (t+1)^3V_n(t+1)+t^3V_n(t-1)
 =(2t+1)\left(t(t+1)+\frac{(2n+1)^2+1}{2}\right)V_n(t).
 \label{eq:dualraw}
\end{equation}
For a function $f$ defined at $t-1,t,t+1$, with $t\ne-1/2$, put
\begin{equation}
 \mathcal D f(t)=\alpha(t)f(t+1)+\beta(t)f(t-1)+\gamma(t)f(t),
 \label{eq:Ddef}
\end{equation}
with $\alpha,\beta,\gamma$ as in \eqref{eq:abc}. Then
\begin{equation}
 \mathcal D V_n=(2n+1)^2V_n.
 \label{eq:eigen}
\end{equation}
\end{lemma}

\begin{proof}
For nonnegative integers $m,n$, \eqref{eq:Vdef} gives
$V_n(m)=\sum_{k=0}^{\min(m,n)}\mathfrak a_k(n)\mathfrak a_k(m)=V_m(n)$.
Apply \eqref{eq:vrec} with index $m\ge1$ and argument $\xi(n)$.
On substituting $V_j(n)=V_n(j)$ for $j=m-1,m,m+1$ one gets
\begin{align*}
 &(m+1)^3V_n(m+1)+m^3V_n(m-1)\\
 &\quad=(m+1)^3V_{m+1}(n)+m^3V_{m-1}(n)\\
 &\quad=(2m+1)\bigl(m(m+1)+\xi(n)\bigr)V_n(m).
\end{align*}
Since $\xi(n)=((2n+1)^2+1)/2$, this is \eqref{eq:dualraw} at
$t=m$. For fixed $n$ the difference of the two sides lies in
$\Q[t]$ and has infinitely many roots, hence is the zero polynomial.
For $2t+1\ne0$, multiply by $2/(2t+1)$ and add $\gamma(t)V_n(t)$.
The scalar on the right becomes
$2t(t+1)+(2n+1)^2+1-\xi(t)=(2n+1)^2$, proving \eqref{eq:eigen}.
\end{proof}

Sun \cite[Theorem~3.1]{Sun2026} identified these polynomials in the
classical Wilson family. In the normalization of \cite{Wilson,DLMF}
the specialization needed here is defined by the finite sum
\[
 \frac{W_n(z^2;1/2,1/2,1/2,1/2)}{(n!)^3}
 =\sum_{k=0}^n
 \frac{(-n)_k(n+1)_k(1/2+\mathrm i z)_k(1/2-\mathrm i z)_k}{(k!)^4},
 \qquad \mathrm i^2=-1.
\]
The product of the last two factors is
$\prod_{j=0}^{k-1}((1/2+j)^2+z^2)$, so this is a polynomial in
$z^2$. Sun's identity reads
\[
 v_n(x)=\frac{W_n((1-2x)/4;1/2,1/2,1/2,1/2)}{(n!)^3}.
\]
Put $x=\xi(t)$ and $z=\mathrm i(t+1/2)$. Then
$z^2=(1-2x)/4$, $1/2+\mathrm i z=-t$ and $1/2-\mathrm i z=t+1$.
Using $(-y)_k=(-1)^kk!\binom yk$ and
$(y+1)_k=k!\binom{y+k}k$, the two signs cancel and the summand becomes
\[
 \frac{(-n)_k(n+1)_k(-t)_k(t+1)_k}{(k!)^4}
 =\binom nk\binom{n+k}{k}\binom tk\binom{t+k}{k},
 \qquad 0\le k\le n,
\]
which is term $k$ of \eqref{eq:Vdef}. In Wilson's notation the identity
we have just derived is a special case of the Wilson difference equation
\cite[\S9.1]{KLS2010}.

It follows from $\xi(-1-t)=\xi(t)$ that $V_n(-1-t)=V_n(t)$. More generally,
if $f(t)=g(\xi(t))$ for a polynomial $g$, the numerator
$2(t+1)^3 f(t+1)+2t^3 f(t-1)$ in the shift part of $\mathcal D f$
vanishes at $t=-1/2$. At that point the shifted arguments $1/2$ and
$-3/2$ have the same value of $\xi$, and their coefficients are $1/4$
and $-1/4$. The factor theorem gives divisibility of the numerator by $2t+1$, so the quotient is a polynomial in $t$. Under $t\mapsto-1-t$ its numerator and denominator both change sign. Written in $w=2t+1$, it is an even polynomial and consequently a polynomial in $w^2=2\xi(t)-1$. Its two individual coefficients
$\alpha(t)$ and $\beta(t)$ still cannot be evaluated at $-1/2$ separately.
Section~\ref{sec:halfIntegral} evaluates the resulting limit.

\subsection{The Christoffel--Darboux kernel}\label{sec:kernel}
For each positive integer $N$, define the finite kernel
\begin{equation}
 \Kern_N(t,s)=\sum_{n=0}^{N-1}(2n+1)V_n(t)V_n(s).
 \label{eq:kernel}
\end{equation}

Sun's formula \cite[\S3, between (3.6) and (3.7)]{Sun2026}
expresses the kernel through $V_N$ and $V_{N-1}$. We include the proof
to fix the sign in its diagonal limit.

\begin{lemma}[Christoffel--Darboux identity]
\label{lem:CD}
For $N\ge1$ and $t,s$ in a field of characteristic zero with
$t\ne s$ and $t+s+1\ne0$, one has
\begin{equation}
 \Kern_N(t,s)=\frac{N^3\bigl(V_N(t)V_{N-1}(s)-V_{N-1}(t)V_N(s)\bigr)}
 {2(t-s)(t+s+1)}.
 \label{eq:CD}
\end{equation}
\end{lemma}

\begin{proof}
Let $D_0(t,s)=0$ and, for $n\ge1$, let
\[
 D_n(t,s)=n^3\bigl(V_n(t)V_{n-1}(s)-V_{n-1}(t)V_n(s)\bigr).
\]
Multiply the recurrence at $x=\xi(t)$ by $V_n(s)$ and the recurrence
at $x=\xi(s)$ by $V_n(t)$. Subtract the second equation from the first.
The terms containing $n(n+1)$ cancel. Writing the remaining products
in determinant order gives, for $n\ge1$,
\begin{align*}
 D_{n+1}(t,s)
 &=(2n+1)(\xi(t)-\xi(s))V_n(t)V_n(s)\\
 &\quad-n^3\bigl(V_{n-1}(t)V_n(s)-V_n(t)V_{n-1}(s)\bigr)\\
 &=(2n+1)(\xi(t)-\xi(s))V_n(t)V_n(s)+D_n(t,s).
\end{align*}
Since $\xi(t)-\xi(s)=2(t-s)(t+s+1)$, we have
\[
 2(t-s)(t+s+1)(2n+1)V_n(t)V_n(s)=D_{n+1}(t,s)-D_n(t,s).
\]
For $n=0$ this follows from $V_0=1$ and $V_1(t)=2t(t+1)+1$.
Summing over $0\le n<N$ leaves $D_N-D_0=D_N$ on the right.
Division by $2(t-s)(t+s+1)$ gives \eqref{eq:CD}.
\end{proof}

After clearing the denominator of \eqref{eq:CD}, both sides are polynomials
in $\xi(t),\xi(s)$ because $V_n=v_n\circ\xi$ and $\xi(t)-\xi(s)=2(t-s)(t+s+1)$.
If a polynomial in $X,Y$ is nonzero, substitution of $X=\xi(t)$ and
$Y=\xi(s)$ preserves its leading bidegree term (with lexicographic order)
up to multiplication by a nonzero power of $2$. This substitution is therefore
injective, and the cleared formula gives the polynomial identity
\begin{equation}\label{eq:CDxy}
 (x-y)\sum_{n=0}^{N-1}(2n+1)v_n(x)v_n(y)
 =N^3\bigl(v_N(x)v_{N-1}(y)-v_{N-1}(x)v_N(y)\bigr).
\end{equation}
To specialize on the diagonal, first differentiate \eqref{eq:CDxy}
with respect to $x$ with $y$ fixed. On the left, all terms in
which the derivative hits $v_n(x)$ still have the factor $x-y$.
Putting $y=x$ then gives
\[
 \sum_{n=0}^{N-1}(2n+1)v_n(x)^2
 =N^3\bigl(v_N'(x)v_{N-1}(x)-v_{N-1}'(x)v_N(x)\bigr),
\]
where primes denote differentiation in the argument. For $N=p$
the sum is $\M_{p,0}(x)$, and \eqref{eq:kernel} reads
$\Kern_p(t,s)=\M_{p,0}(\xi(t),\xi(s))$.

\part{Moments modulo \texorpdfstring{$p^2$}{p\string^2}}\label{part:p2}

This part determines every odd moment modulo $p^2$. Its tools are the Newton expansion of Section~\ref{sec:product} and the vanishing of most odd power sums modulo $p^2$; it proves Theorems~\ref{thm:introA}, \ref{thm:introB} and~\ref{thm:introC}.

\section{Split arguments, lifts, and power sums}\label{sec:residues}
This section parametrizes the split residue classes by the integers $\xi(a)=2a(a+1)+1$, $0\le a\le h$, shows that all moments are divisible by $p$ as polynomials, and computes the odd power sums modulo $p^2$. These are the only inputs of the resonance formulas of Section~\ref{sec:resonance}.

For an integer $a\ge0$ define the polynomial
\begin{align}
 R_a(Y)&=\sum_{k=0}^a
 \frac{\prod_{r=1}^k(Y-(2r-1)^2)((2a+1)^2-(2r-1)^2)}{16^k(k!)^4}.
 \label{eq:Ra}
\end{align}
At $x=\xi(a)$ each $P_k^*(\xi(a))$ equals $\mathfrak a_k(a)$ by the product formulas above, so all terms with $k>a$ vanish. Evaluating $R_a$ at $(2n+1)^2$ gives the same sum, with $\mathfrak a_k(n)=0$ for $k>n$. Thus
\begin{equation}\label{eq:splitexact}
 v_n(\xi(a))=R_a((2n+1)^2)
 =\sum_{k=0}^{\min(n,a)}\binom nk\binom{n+k}k\binom ak\binom{a+k}k.
\end{equation}
For a nonzero polynomial $R$ write $\operatorname{lc}(R)$ for
its leading coefficient. Here
\begin{equation}\label{eq:lambda}
 \deg R_a=a,\qquad \operatorname{lc}(R_a):=[Y^a]R_a=\frac{(2a)!}{4^a(a!)^4}.
\end{equation}
Only $k=a$ contributes to degree $a$, since the $k$th summand
has degree at most $k$. For $0\le k\le a$ the constant product is
\[
 \prod_{r=1}^k((2a+1)^2-(2r-1)^2)
 =4^k\frac{a!}{(a-k)!}\frac{(a+k)!}{a!}
 =4^k\frac{(a+k)!}{(a-k)!}.
\]
For $k=a$, dividing $4^a(2a)!$ by $16^a(a!)^4$ yields
\eqref{eq:lambda}.

In the Newton basis $\pi_k(Y)=\prod_{r=1}^k\bigl(Y-(2r-1)^2\bigr)$, this reads
\begin{equation}\label{eq:RaNewton}
 R_a(Y)=\sum_{k=0}^a \nu_k(a)\pi_k(Y),\qquad
 \nu_k(a)=\frac{\mathfrak a_k(a)}{4^k(k!)^2}=\frac{(a+k)!}{(a-k)!4^k(k!)^4}.
\end{equation}

\begin{lemma}[Split parametrization]\label{lem:splitparam}
Let $p$ be an odd prime and $h=(p-1)/2$.  The map $a\mapsto \xi(a)=2a(a+1)+1$ from $\{0,\ldots,h\}$ is a bijection onto the residue classes $x\pmod p$ for which $2x-1$ is a square, with zero included.  We call $2x-1$ the discriminant of the argument, since it occurs under the square root in $2t+1=\pm\sqrt{2x-1}$. This discriminant is zero exactly at $a=h$, so nonzero square discriminants correspond to $0\le a<h$.
\end{lemma}
\begin{proof}
For each $0\le a\le h$ we have
$2\xi(a)-1=4a(a+1)+1=(2a+1)^2$.
For $0\le a,b\le h$ the difference factors as
\[
 \xi(a)-\xi(b)=2(a^2-b^2+a-b)=2(a-b)(a+b+1).
\]
If the left side is divisible by $p$, one of the two factors after
the unit $2$ vanishes modulo $p$. For the first factor, $|a-b|\le h<p$
forces equality. For the second, $1\le a+b+1\le2h+1=p$ forces
$a+b=2h$ and hence $a=b=h$. This proves injectivity.
To see surjectivity explicitly, put $s=h-a$. Then
\[
 2a+1=p-2s,\qquad
 \xi(a)=\frac{1+(p-2s)^2}{2}=X_s-2ps+p^2/2\equiv X_s\pmod p.
\]
As $a$ runs from $0$ to $h$, the index $s$ runs from $h$ to $0$.
These are all split classes by Section~\ref{sec:setting}. The zero
discriminant occurs exactly for $s=0$, or $a=h$.
\end{proof}

For $0\le k\le n<p$ the integer $16^k(k!)^4$ is prime to $p$,
so \eqref{eq:product} gives $v_n\in\Zloc[x]$. Define the common polynomial
\begin{equation}\label{eq:universal}
 \mathcal V_p(Y,X)=\sum_{k=0}^{p-1}
 \frac{\prod_{r=1}^k(Y-(2r-1)^2)(2X-1-(2r-1)^2)}{16^k(k!)^4}
 \in\Zloc[Y,X].
\end{equation}
Then $\mathcal V_p((2n+1)^2,X)=v_n(X)$ for $0\le n<p$, because the terms with $k>n$ vanish. The corresponding moments were defined in \eqref{eq:moment}.

For the diagonal divisibility assertion, one can also specialize the
multivariate Schmidt-polynomial result of Chen and Guo~\cite[Sec.~4]{ChenGuo},
using $\mathfrak a_k(n)=\binom{n+k}{2k}\binom{2k}k$.
The reflection proof below also gives the dependence on the residue class.

\begin{lemma}[Coefficientwise divisibility and lift invariance]\label{lem:lift}
For every odd prime $p$ and every $m\ge0$,
\begin{equation}\label{eq:coefficientdiv}
 \M_{p,m}(X,Y)\in p\Zloc[X,Y],\qquad \M_{p,m}(X)\in p\Zloc[X].
\end{equation}
Consequently, for all $x,y,u,v\in\Zp$,
\begin{equation}\label{eq:lift}
 \M_{p,m}(x+pu,y+pv)\equiv\M_{p,m}(x,y)\pmod{p^2}.
\end{equation}
In particular $\M_{p,m}(x+pu)\equiv\M_{p,m}(x)\pmod{p^2}$.
\end{lemma}
\begin{proof}
Let a bar denote coefficientwise reduction modulo $p$. The nodes $2n+1$ for $0\le n<p$ run once through $\Fp$, since $2$ is a unit. In $\Fp[X,Y]$,
\[
 \overline{\M}_{p,m}(X,Y)
 =\sum_{s\in\Fp}s^{2m+1}
 \overline{\mathcal V}_p(s^2,X)\overline{\mathcal V}_p(s^2,Y)=0.
\]
The term $s=0$ vanishes. For $s\ne0$ the two residues $s,-s$
are distinct and the sum of their terms is
\[
 \bigl(s^{2m+1}+(-s)^{2m+1}\bigr)
 \overline{\mathcal V}_p(s^2,X)\overline{\mathcal V}_p(s^2,Y)=0.
\]
Thus every coefficient of $\M_{p,m}$ is a multiple of $p$. Write
$\M_{p,m}=pN_{p,m}$ with $N_{p,m}\in\Zloc[X,Y]$. For a monomial
$X^iY^j$ in $N_{p,m}$ the corresponding difference is
\[
 (x+pu)^i(y+pv)^j-x^iy^j=
 \sum_{\substack{0\le a\le i,\ 0\le b\le j\\ a+b\ge1}}
 \binom ia\binom jb p^{a+b}x^{i-a}y^{j-b}u^av^b.
\]
The sum belongs to $p\Zp$. Multiplication by the outer factor $p$
proves \eqref{eq:lift}. Putting $y=x$ and $v=u$ proves both
diagonal statements.
\end{proof}

\begin{lemma}[Odd lifted power sums]\label{lem:powers}
If $r\ge3$ is odd, then
\begin{equation}\label{eq:powers}
 \sum_{n=0}^{p-1}(2n+1)^r\equiv
 \begin{cases}-rp\pmod{p^2},&p-1\mid r-1,\\0\pmod{p^2},&p-1\nmid r-1.\end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Write $s_n=2n+1$ and $S_r=\sum_{n=0}^{p-1}s_n^r$. The involution
$n\mapsto p-1-n$ sends $s_n$ to $2p-s_n$. Since $r$ is odd,
\[
 (2p-s_n)^r=-s_n^r+2rp\,s_n^{r-1}
   +\sum_{i=2}^r\binom ri(2p)^i(-s_n)^{r-i}.
\]
Each term with $i\ge2$ lies in $p^2\Z$. Hence
\[
 S_r=\sum_{n=0}^{p-1}(2p-s_n)^r
 \equiv-S_r+2rp\sum_{n=0}^{p-1}s_n^{r-1}\pmod{p^2}.
\]
Since $r-1>0$, the central residue contributes zero modulo $p$. Choose a generator $g$ of $\Fp^\times$ and put $b=g^{r-1}$.
The noncentral sum is $\sum_{i=0}^{p-2}b^i$. If $b=1$ it equals $p-1\equiv-1\pmod p$,
and $b=1$ is equivalent to $p-1\mid r-1$. Otherwise
$(b-1)\sum_{i=0}^{p-2}b^i=b^{p-1}-1=0$, with $b-1$ invertible.
Since $2$ is a unit, adding $S_r$ and dividing by $2$ gives
\[
 S_r\equiv rp\sum_{n=0}^{p-1}s_n^{r-1}\pmod{p^2}.
\]
The prefactor $rp$ allows replacement of the sum by its residue
modulo $p$, namely $-1$ or $0$ as just computed. This proves
\eqref{eq:powers} even when $p\mid r$.
\end{proof}

\section{Resonance formulas and the support of the moments}\label{sec:resonance}
This section turns the power sums of Lemma~\ref{lem:powers} into formulas for the moments modulo $p^2$: a single coefficient extraction for products at independent arguments, a shorter one at split arguments, and a rational function of the argument at nonsplit arguments.

Write $s_n=2n+1$. For $G(Y)$ with coefficients in $\mathcal R=\Zloc[x_1,\ldots,x_\nu]$, where $x_1,\ldots,x_\nu$ are independent indeterminates and $\nu\ge0$, define
\[
 \Lambda_p(G)=\sum_{n=0}^{p-1}s_n G(s_n^2).
\]
The term \emph{resonance} refers to an exponent divisible by $h$ whose odd power sum can contribute modulo $p^2$.

\begin{theorem}[All parameters and polynomial products]\label{thm:universal-resonance}
For every $G\in \mathcal R[Y]$ one has, coefficientwise,
\begin{equation}\label{eq:univ-res}
 \Lambda_p(G)\equiv p\sum_{q\ge2}(q-1)[Y^{qh}]G(Y)\pmod{p^2 \mathcal R}.
\end{equation}
The sum is finite. In particular, for $m\ge0$ the residue of
$\sum_{n=0}^{p-1}s_n^{2m+1}\prod_{i=1}^\nu v_n(x_i)$
is given by \eqref{eq:univ-res} with
$G(Y)=Y^m\prod_{i=1}^\nu\mathcal V_p(Y,x_i)$.
Every specialization of the indeterminates $x_i$ to elements of $\Zp$ is valid, and changing these elements within their residue classes preserves the result modulo $p^2$.
\end{theorem}
\begin{proof}
Write $G(Y)=\sum_{j\ge0}g_jY^j$ with finite support. Then
\[
 \Lambda_p(G)=\sum_{j\ge0}g_j\sum_{n=0}^{p-1}s_n^{2j+1}.
\]
The $j=0$ term vanishes modulo $p^2$ because
$\sum_{n=0}^{p-1}s_n=2p(p-1)/2+p=p^2$. For $j>0$, the condition
$p-1\mid (2j+1)-1$ in Lemma~\ref{lem:powers} is $2h\mid2j$, or
$j=qh$ for an integer $q\ge1$. At such an exponent,
\[
 -p(2j+1)=-p\bigl(q(p-1)+1\bigr)=p(q-1)-qp^2.
\]
Thus the $q=1$ contribution is zero modulo $p^2$, and summing over
$q\ge2$ proves \eqref{eq:univ-res}. For the product in the theorem,
\eqref{eq:universal} gives
$s_nG(s_n^2)=s_n^{2m+1}\prod_{i=1}^{\nu}v_n(x_i)$.
Each polynomial coefficient on the right of \eqref{eq:univ-res}
is evaluated in $\Zp$. Changing the lifts changes each such coefficient
by a multiple of $p$, and the outer factor $p$ makes the change a
multiple of $p^2$.
\end{proof}

For instance, $\deg_Y\mathcal V_p(Y,x)\le p-1=2h$ and hence
$\deg_Y(Y^m\mathcal V_p(Y,x)^2)\le m+4h<5h$ for $0\le m<h$.
Thus $q=2,3,4$ suffice, and removing $Y^m$ shifts each extraction
index from $qh$ to $qh-m$. For every $x\in\Zp$ we obtain
\begin{equation}\label{eq:three-coeff}
 \M_{p,m}(x)\equiv p\sum_{q=2}^{4}(q-1)\,[Y^{qh-m}]\mathcal V_p(Y,x)^2\pmod{p^2}.
\end{equation}
A shorter formula is available when the parameters split.

\begin{theorem}[Split bilinear resonance formula]\label{thm:resonance}
Let $x,y\in\Zp$ satisfy $x\equiv \xi(a)$ and $y\equiv \xi(b)\pmod p$, where $0\le a,b\le h$. Put $c_j=[Y^j]R_a(Y)R_b(Y)$. For all $m\ge0$,
\begin{equation}\label{eq:allresonances}
 \M_{p,m}(x,y)\equiv p\sum_{q\ge2}(q-1)c_{qh-m}\pmod{p^2}.
\end{equation}
\end{theorem}
\begin{proof}
As $a,b\le h<p$, the denominators $16^k(k!)^4$ in \eqref{eq:Ra}
are prime to $p$, so $R_a,R_b\in\Zloc[Y]$. Lemma~\ref{lem:lift},
\eqref{eq:splitexact} and \eqref{eq:univ-res} give, in order,
\begin{align*}
 \M_{p,m}(x,y)
 &\equiv \M_{p,m}(\xi(a),\xi(b))\pmod{p^2}\\
 &=\sum_{n=0}^{p-1}s_n^{2m+1}R_a(s_n^2)R_b(s_n^2)
   =\Lambda_p(Y^mR_aR_b)\\
 &\equiv p\sum_{q\ge2}(q-1)[Y^{qh-m}]R_a(Y)R_b(Y)\pmod{p^2}.
\end{align*}
An index $qh-m$ outside $[0,a+b]$ contributes zero by convention.
\end{proof}

\begin{corollary}[Single coefficient]\label{cor:singlecoeff}
Under the hypotheses of Theorem~\ref{thm:resonance}, if $m+a+b<3h$, only $c_{2h-m}$ can contribute. In particular, for all $0\le m<h$ and every split $x\equiv \xi(a)\pmod p$,
\begin{equation}\label{eq:corrected}
 \M_{p,m}(x)\equiv p[Y^{p-1-m}]R_a(Y)^2\pmod{p^2}.
\end{equation}
\end{corollary}
\begin{proof}
The degree of $R_aR_b$ is $a+b$. Under the stated inequality $qh-m>a+b$ for each $q\ge3$.
On the diagonal $m<h$ gives $m+2a\le m+2h<3h$.
The term $q=2$ has multiplier $p(2-1)=p$ and index $2h-m=p-1-m$,
which proves \eqref{eq:corrected}.
\end{proof}

At the boundary $p=5$, $a=2$, $m=h=2$ we have $\xi(2)=13$.
Using \eqref{eq:RaNewton} and $32^{-1}\equiv3\pmod5$ gives
\begin{align*}
 R_2(Y)
 &=1+\tfrac32(Y-1)+\tfrac3{32}(Y-1)(Y-9)
   =(3Y^2+18Y+11)/32\\
 &\equiv 4Y^2+4Y+3\pmod5,\\
 R_2(Y)^2
 &\equiv16Y^4+32Y^3+40Y^2+24Y+9
   \equiv Y^4+2Y^3+4Y+4\pmod5.
\end{align*}
Here $qh-m=2q-2$ equals $2$ at $q=2$ and $4$ at $q=3$.
For $q\ge4$ it exceeds the degree. Formula~\eqref{eq:allresonances}
therefore gives $\M_{5,2}(13)\equiv5(1\cdot0+2\cdot1)=10\pmod{25}$.
This explains the strict inequality in Corollary~\ref{cor:singlecoeff}.

\begin{corollary}[The cubic case]\label{cor:cubic}
If $p$ is odd, $x\in\Zp$ and $2x-1$ is a nonzero square modulo $p$, then $\M_{p,1}(x)\equiv0\pmod{p^2}$.
\end{corollary}
\begin{proof}
Take $x\equiv\xi(a)\pmod p$ as in Lemma~\ref{lem:splitparam}.
The nonzero discriminant excludes $a=h$, so $a\le h-1$.
In \eqref{eq:RaNewton} each summand has degree at most $a$.
It follows that $\deg R_a^2\le2a\le2h-2$.
For $m=1$ the first coefficient in \eqref{eq:allresonances}
has index $2h-1$. Every $q\ge2$ gives $qh-1\ge2h-1>2a$, so
\[
 \M_{p,1}(x)\equiv
 p\sum_{q\ge2}(q-1)[Y^{qh-1}]R_a(Y)^2
 =p\sum_{q\ge2}(q-1)\cdot0=0\pmod{p^2}.
\]
This includes $p=3$, when $h=1$ and $a=0$.
\end{proof}
At the zero discriminant the same conclusion can fail. At $p=5$, $x=13\equiv1/2\pmod5$, now $qh-m=2q-1$. Only $q=2$ gives an index at most $4$,
so $\M_{5,1}(13)\equiv5[Y^3]R_2^2\equiv5\cdot2=10\pmod{25}$.

\begin{corollary}[Location of admissible exceptions]\label{cor:failureset}
Let $1\le m<h$. Among admissible $x\in\Zp$, the failure set of \eqref{eq:ConjB} consists precisely of the classes $\xi(a)+p\Zp$ such that
\[
 0\le a<h,\qquad \xi(a)\not\equiv-1/2\pmod p,\qquad [Y^{2h-m}]R_a(Y)^2\not\equiv0\pmod p.
\]
Every such class is $X_s+p\Zp$, with $X_s=(4s^2+1)/2$ and $1\le s\le\lfloor m/2\rfloor$. The moment has valuation one on these classes and at least two on the other admissible classes.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:splitparam} represents each split class of nonzero
discriminant by a unique $0\le a<h$. Admissibility excludes exactly
the additional condition $\xi(a)\equiv-1/2\pmod p$. For such an $a$
put $c=[Y^{2h-m}]R_a(Y)^2\in\Zloc$. By \eqref{eq:corrected} there
is a $z\in\Zp$ such that
\[
 \M_{p,m}(x)=pc+p^2z=p(c+pz).
\]
This has valuation one if $c\not\equiv0\pmod p$ and valuation at
least two otherwise. Since $\deg R_a^2=2a$, a failure requires
$2a\ge2h-m$. Writing $s=h-a$ gives $s\ge1$ and $2s\le m$. Finally
\[
 2\xi(a)-1=(2a+1)^2=(p-2s)^2\equiv4s^2=2X_s-1\pmod p.
\]
As $2$ is a unit, $\xi(a)\equiv X_s$. Distinct $a$ give distinct
classes by Lemma~\ref{lem:splitparam}.
\end{proof}

\subsection{A single rational function for all parameters}\label{sec:nonsplit-moments}

For a polynomial $F\in\Zp[Y]$ put
\[
 \mathcal M_p(F;x,y)=\sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)v_n(x)v_n(y),
 \qquad \mathcal M_p(F;x)=\mathcal M_p(F;x,x),
\]
so that $\M_{p,m}(x)=\mathcal M_p(Y^m;x)$.
The following coefficientwise identity evaluates $\mathcal M_p(F;X)/p$
modulo $p$. For weights of fixed degree it uses rational functions of
$X$ independent of the prime. It also yields a criterion for the zeros
on residue classes with nonsquare discriminant.

Recall the operator $\mathcal D$ of \eqref{eq:Ddef} and the rational
functions $C_{d,j}$ of \eqref{eq:Crec}. In characteristic zero, with
$t$ indeterminate and $f$ a rational function, the powers of
$\mathcal D$ have the shift expansion
\begin{equation}\label{eq:Dpower}
 \mathcal D^df(t)=\sum_{j=-d}^d C_{d,j}(t)\, f(t+j)\qquad(d\ge0).
\end{equation}
At $d=0$ the sum is $f(t)$. If the identity holds for $d$, then
\begin{align*}
 \mathcal D^{d+1}f(t)
 &=\alpha(t)\sum_{i=-d}^d C_{d,i}(t+1)f(t+1+i)\\
 &\quad+\beta(t)\sum_{i=-d}^d C_{d,i}(t-1)f(t-1+i)
       +\gamma(t)\sum_{i=-d}^d C_{d,i}(t)f(t+i).
\end{align*}
Taking $i=j-1,j+1,j$ in the three sums, respectively, gives the
coefficient $C_{d+1,j}(t)$ of $f(t+j)$ by \eqref{eq:Crec}, with
$C_{d,i}=0$ for $|i|>d$. These coefficients are unique. If
$\sum_{|j|\le d}c_j(t)f(t+j)=0$ for every polynomial $f$, take
$f(y)=y^i$, $0\le i\le2d$. The resulting matrix has determinant
\[
 \det\big((t+j)^i\big)_{\substack{0\le i\le2d\\-d\le j\le d}}
 =\prod_{-d\le j<k\le d}((t+k)-(t+j))
 =\prod_{-d\le j<k\le d}(k-j)\ne0
\]
in characteristic zero. Thus every $c_j(t)$ vanishes. We use this
uniqueness before reducing any coefficients modulo $p$.
Reflection $t\mapsto-1-t$ interchanges the two translated terms of
$\mathcal D$. More precisely, put $(\iota f)(t)=f(-1-t)$. The substitution
$t\mapsto-1-t$ fixes $\xi(t)$ and exchanges the coefficients
$2(t+1)^3/(2t+1)$ and $2t^3/(2t+1)$, so $\mathcal D\iota=\iota\mathcal D$ and
therefore $\mathcal D^d\iota=\iota\mathcal D^d$. Applying both sides to an arbitrary
polynomial $f$ and comparing the coefficients of $f(-1-t-j)$, which
are determined by the operator, gives
$C_{d,j}(-1-t)=C_{d,-j}(t)$. In particular $C_{d,0}$ is an even
rational function of $w=2t+1$, hence a rational function of
$w^2=2\xi(t)-1$. Indeed, if an even rational function is $P(w)/Q(w)$, it equals
\[
 \frac{P(w)Q(-w)+P(-w)Q(w)}{2Q(w)Q(-w)}.
\]
The numerator and denominator now contain only even powers of $w$. This recovers the functions $\rho_d(X)\in\Q(X)$ of the introduction with
\begin{equation}\label{eq:nonsplit-rho}
 \rho_d(\xi(t))=C_{d,0}(t).
\end{equation}
In a path of $d$ shifts every nonconstant denominator is $2t+1+2k$ with
$|k|\le d-1$. At $d=0$ there is none, and we put $\Pi_0(X)=1$, $e_0=0$. For $d\ge1$ put $e_d=\lceil d/2\rceil$ and define the polynomial in the argument $X$ by
\[
 \Pi_d(X)=(2X-1)\prod_{k=1}^{d-1}(2X-1-4k^2)^2.
\]
Its pullback is
\[
 \Pi_d(\xi(t))=(2t+1)^2\prod_{k=1}^{d-1}\bigl((2t+1)^2-4k^2\bigr)^2
 =\prod_{k=1-d}^{d-1}(2t+1+2k)^2.
\]
Each path has at most $d$ denominators in total. Each allowed linear factor occurs in $\Pi_d(\xi(t))^{e_d}$ with multiplicity $2e_d\ge d$, so $C_{d,0}(t)\Pi_d(\xi(t))^{e_d}$ lies in $\Z[t]$. This product is invariant under reflection. Substitute $t=(w-1)/2$: the resulting polynomial belongs to $\Z[1/2][w]$ and its odd coefficients vanish. Substituting $w^2=2X-1$ therefore yields $\rho_d(X)\Pi_d(X)^{e_d}\in\Z[1/2][X]$. The only constant
denominators are consequently powers of $2$, and the variable
denominator vanishes modulo an odd prime $p$ only where $2x-1$ is zero
or a square. Thus $\rho_d(x)$ is
defined modulo every odd $p$ at every nonsquare $2x-1$.

\begin{theorem}\label{thm:nonsplit-classification}
Let $p$ be an odd prime, $h=(p-1)/2$ and $F\in\Zp[Y]$. Write
$R^\flat(Y)=\sum_{d=0}^{p-1}r^\flat_dY^d$ for its remainder on division by
$Y(Y^h-1)^2$, and put $\rho_{[R^\flat]}=\sum_{d=0}^{p-1}r^\flat_d\rho_d$.
Then $\mathcal M_p(F;X)/p\in\Zp[X]$. Use a bar for
coefficientwise reduction modulo $p$, including the reduction
$\overline{\rho}_{[R^\flat]}\in\Fp(X)$ obtained from the preceding
denominator bound. In $\Fp(X)$ we have
\begin{equation}\label{eq:nonsplit-global}
 \overline{\mathcal M_p(F;X)/p}
  =\bigl(1-(2X-1)^h\bigr)\overline{\rho}_{[R^\flat]}(X).
\end{equation}
The right-hand side is a polynomial after cancellation and may then be
evaluated at every $\bar x\in\Fp$. In particular, for $x\in\Zp$ with
$2x-1$ nonsquare modulo $p$ one has
\begin{equation}\label{eq:nonsplit-polynomial}
 \mathcal M_p(F;x)\equiv 2p\,\rho_{[R^\flat]}(x)\pmod{p^2}.
\end{equation}
For $F=Y^m$ and $0\le m<p$ one has $\rho_{[R^\flat]}=\rho_m$. For
$F=Y^m$ with any $m\ge1$, write $m=b+kh$ with $1\le b\le h$ and an integer $k\ge0$. Then
\begin{equation}\label{eq:nonsplit-arbitrary-degree}
 \rho_{[R^\flat]}=(1-k)\rho_b+k\rho_{b+h}.
\end{equation}
\end{theorem}

\begin{proof}
Since $\mathcal M_p(F;X)=\sum_jf_j\M_{p,j}(X)$ for $F=\sum_jf_jY^j$, Lemma~\ref{lem:lift} and linearity give $\mathcal M_p(F;X)/p\in\Zp[X]$. The kernel identity \eqref{eq:CDxy} with $N=p$ reads
\[
 (X-Y)\M_{p,0}(X,Y)=p^3\big(v_p(X)v_{p-1}(Y)-v_{p-1}(X)v_p(Y)\big).
\]
Let $\Delta=2X-1$. From \eqref{eq:Newtonv} one obtains
$v_{p-1}(X)\equiv1\pmod p$ coefficientwise. Indeed for $1\le k<p$,
\[
 \binom{p-1+k}{k}=\frac{p(p+1)\cdots(p+k-1)}{k!}\in p\Zloc,
 \qquad P_k^*(X)\in\Zloc[X].
\]
In $p^2v_p$ the $k=0$ term is $p^2$. For $1\le k<p$ the factor
$\binom pk=(p/k)\binom{p-1}{k-1}$ lies in $p\Zloc$, and the other factors are integral. Thus these terms belong to $p^3\Zloc[X]$. At $k=p$ use
\[
 \binom{2p}{p}=2\prod_{i=1}^{p-1}\frac{p+i}{i}\equiv2,\qquad
 ((p-1)!)^2\equiv1,\qquad 4^p\equiv4\pmod p,
\]
by Wilson's and Fermat's theorems for the last two congruences.
The residues $2r-1$ for $1\le r\le p$ run once through $\Fp$.
Each nonzero square has two square roots, and each satisfies
$(c^2)^h=c^{p-1}=1$ for $c\in\Fp^\times$. Their number is $h$,
so the monic polynomial with these distinct roots is $T^h-1$.
Thus in $\Fp[X]$
\[
 \prod_{c\in\Fp}(\Delta-c^2)
 =\Delta\!\prod_{u\in(\Fp^\times)^2}(\Delta-u)^2
 =\Delta(\Delta^h-1)^2,
\]
where $(\Fp^\times)^2$ denotes the set of nonzero squares.
The $k=p$ contribution in \eqref{eq:Newtonv} is therefore
\begin{align*}
 p^2\mathfrak a_p(p)P_p^*(X)
 &=\frac{\binom{2p}p}{4^p((p-1)!)^2}
       \prod_{r=1}^p\bigl(\Delta-(2r-1)^2\bigr)\\
 &\equiv\frac24\,\Delta(\Delta^h-1)^2\pmod p .
\end{align*}
Define $\mathfrak J_p(X)=\tfrac12\Delta(\Delta^h-1)^2$ in $\Fp[X]$.
Combining all three ranges gives
\[
\overline{p^2v_p(X)}=\mathfrak J_p(X),\qquad \overline{v_{p-1}(X)}=1.
\]
Divide the kernel identity by $p$ before reducing. Both sides of
\[
 (X-Y)\frac{\M_{p,0}(X,Y)}p
 =(p^2v_p(X))v_{p-1}(Y)-v_{p-1}(X)(p^2v_p(Y))
\]
are integral, the left by Lemma~\ref{lem:lift} and the right by the
endpoint computations. Reduction gives
$(X-Y)\overline{\M_{p,0}(X,Y)/p}=\mathfrak J_p(X)-\mathfrak J_p(Y)$.
For an integer $i\ge1$ we have
\[
 X^i-Y^i=(X-Y)\sum_{j=0}^{i-1}X^{i-1-j}Y^j.
\]
Thus the difference is divisible by $X-Y$ as a polynomial.
Cancellation in the integral domain $\Fp[X,Y]$ gives
\begin{equation}\label{eq:nonsplit-kernel}
 \overline{\M_{p,0}(X,Y)/p}=\frac{\mathfrak J_p(X)-\mathfrak J_p(Y)}{X-Y}.
\end{equation}
On $Y=X$ the monomial sum above is $iX^{i-1}$. Hence the
divided difference on the right specializes to $\mathfrak J_p'(X)$,
where the prime denotes the formal derivative. Since $\Delta'=2$,
in $\Fp[X]$ one obtains
\[
 \mathfrak J'_p(X)=(\Delta^h-1)^2+2h\Delta^h(\Delta^h-1)
        =(\Delta^h-1)\bigl((2h+1)\Delta^h-1\bigr)
        =1-\Delta^h,
\]
since $2h+1=p$.

By \eqref{eq:eigen}, $\mathcal D_t^d V_n(t)=(2n+1)^{2d}V_n(t)$,
where the subscript indicates the variable acted upon. Hold $X$
independent of $t$ during the operation. Then
\begin{align*}
 \mathcal D_t^d \M_{p,0}(X,\xi(t))
 &=\sum_{n=0}^{p-1}(2n+1)v_n(X)\mathcal D_t^d V_n(t)\\
 &=\sum_{n=0}^{p-1}(2n+1)^{2d+1}v_n(X)V_n(t)
   =\M_{p,d}(X,\xi(t)).
\end{align*}
Expand the left side by \eqref{eq:Dpower} and only now put
$X=\xi(t)$. This gives
\[
 \M_{p,d}(\xi(t))=\sum_{j=-d}^d C_{d,j}(t)
                       \M_{p,0}(\xi(t),\xi(t+j)).
\]
Divide by $p$ and reduce in the rational function field $\Fp(t)$.
Each $\M_{p,0}(\xi(t),\xi(t+j))/p$ lies in $\Zloc[t]$,
the coefficients $C_{d,j}$ lie in $\Z[t]$ with the linear forms
$2t+1+2k$, $|k|<d$, inverted, and each of these linear forms is a
nonzero element of $\Fp[t]$. Since $2\xi(t)-1=(2t+1)^2$ and
$(2t+1)^p=2t^p+1$ in $\Fp[t]$, the definition of $\mathfrak J_p$ gives
$\mathfrak J_p(\xi(t))=\tfrac12\bigl((2t+1)^p-(2t+1)\bigr)^2$, that is, the
polynomial identity
\[
 \mathfrak J_p(\xi(t))=2(t^p-t)^2 .
\]
Because $(t+j)^p-(t+j)=t^p-t$ in $\Fp[t]$, this
makes $\mathfrak J_p(\xi(t+j))=\mathfrak J_p(\xi(t))$ for every integer $j$. If
$p\nmid j$, then $\xi(t+j)-\xi(t)=2j(2t+j+1)$ is a nonzero
polynomial in $\Fp[t]$. The divided difference in
\eqref{eq:nonsplit-kernel} is consequently zero in $\Fp(t)$.
If $p\mid j$, the arguments $\xi(t)$ and $\xi(t+j)$ agree in
$\Fp[t]$ and the diagonal rule applies. Thus
\[
 \overline{\M_{p,0}(\xi(t),\xi(t+j))/p}
 =\begin{cases}
 0,&p\nmid j,\\
 1-(2\xi(t)-1)^h,&p\mid j.
 \end{cases}
\]
For $0\le d<p$, the interval $[-d,d]$ contains only one multiple
of $p$, namely $0$. We conclude that
\begin{align*}
 \overline{\M_{p,d}(\xi(t))/p}
  &=\bigl(1-(2\xi(t)-1)^h\bigr)\overline{C}_{d,0}(t)\\
  &=\bigl(1-(2\xi(t)-1)^h\bigr)\overline{\rho}_d(\xi(t))
\end{align*}
by \eqref{eq:nonsplit-rho}. In $\Fp[t]$ a polynomial of degree $j$
in $X$ with leading coefficient $c\ne0$ becomes a polynomial of
degree $2j$ with leading coefficient $2^jc\ne0$ under $X=\xi(t)$.
The substitution is therefore injective on $\Fp(X)$ as well. This
proves \eqref{eq:nonsplit-global} for $F=Y^d$, and the left side
ensures polynomiality after cancellation.

For general $F$ the monic divisor $Y(Y^h-1)^2$ has degree
$1+2h=p$. Polynomial division thus gives
$F-R^\flat=Y(Y^h-1)^2H$ with $H\in\Zp[Y]$ and $\deg R^\flat<p$
for nonzero remainder. At $s=2n+1$ we have
\[
 F(s^2)-R^\flat(s^2)=s^2(s^{p-1}-1)^2H(s^2)\in p^2\Zp.
\]
For $p\nmid s$, Fermat's theorem gives $p\mid s^{p-1}-1$.
For $p\mid s$ we have $s=p$, which supplies the factor $p^2$.
Since $v_n(X)\in\Zloc[X]$ for $n<p$, multiplying by $s v_n(X)^2$
and summing proves
\[
 \mathcal M_p(F;X)-\mathcal M_p(R^\flat;X)\in p^2\Zp[X].
\]
Division by $p$ leaves one power of $p$. Reducing and applying the
degree-$d$ formula to each monomial of the remainder now gives
\[
 \overline{\mathcal M_p(F;X)/p}
 =\sum_{d=0}^{p-1}\bar r^\flat_d\,\overline{\M_{p,d}(X)/p}
 =\bigl(1-(2X-1)^h\bigr)\overline{\rho}_{[R^\flat]}(X).
\]
For a nonsquare $\delta=2\bar x-1$ the denominator bound gives
unit denominators at $x$. Moreover $(\delta^h)^2=1$ and
$\delta^h\ne1$, since the roots of $T^h-1$ are exactly the nonzero
squares. Hence $\delta^h=-1$ and the last equality reads
$\mathcal M_p(F;x)/p\equiv2\rho_{[R^\flat]}(x)\pmod p$.
Multiplying by $p$ yields \eqref{eq:nonsplit-polynomial}.

If $0\le m<p$, division leaves $Y^m$ unchanged. For any $m=b+kh$
as in the statement, the binomial theorem gives
\begin{align*}
 Y^m
 &=Y^b\bigl(1+(Y^h-1)\bigr)^k\\
 &=(1-k)Y^b+kY^{b+h}
   +Y(Y^h-1)^2Y^{b-1}\sum_{i=2}^k\binom ki(Y^h-1)^{i-2}.
\end{align*}
The sum is empty for $k=0,1$. Since $b\ge1$ and $b+h\le p-1$,
the first two terms give the remainder, proving
\eqref{eq:nonsplit-arbitrary-degree}.
\end{proof}

For $p>m$, the nonsplit classes on which $\M_{p,m}$ vanishes modulo
$p^2$ are exactly the nonsplit roots modulo $p$ of the polynomial $\rho_m\Pi_m^{e_m}\in\Z[1/2][X]$, with $\Pi_m$ and $e_m$ as constructed above; indeed $\Pi_m$ is a unit at nonsplit arguments. For higher $m$ the same
criterion uses the linear combination in
\eqref{eq:nonsplit-arbitrary-degree}. For degree two the three closed paths have weights
$\alpha(t)\beta(t+1)$, $\beta(t)\alpha(t-1)$ and $\gamma(t)^2$, in the notation of
\eqref{eq:abc}. Set $w=2t+1$. Their sum is
\[
 \frac{(w+1)^6}{16w(w+2)}+\frac{(w-1)^6}{16w(w-2)}
       +\frac{(w^2+1)^2}{4}.
\]
Over the denominator $16w(w^2-4)$ the first two numerators add to
\begin{align*}
 &(w-2)(w+1)^6+(w+2)(w-1)^6\\
 &\quad=2w(w^6+15w^4+15w^2+1)-4(6w^5+20w^3+6w)\\
 &\quad=2w^7+6w^5-50w^3-22w .
\end{align*}
The last numerator is $4w(w^2-4)(w^2+1)^2=4w^7-8w^5-28w^3-16w$.
Adding and cancelling $2w$ in $\Q(w)$ gives
\[
 \frac{3w^6-w^4-39w^2-19}{8(w^2-4)}.
\]
With $w^2=2X-1$ the numerator becomes
$3(2X-1)^3-(2X-1)^2-39(2X-1)-19=8(3X^3-5X^2-7X+2)$,
and the denominator is $8(2X-5)$.
The empty path and the single stationary step give the first two.
Thus
\[
 \rho_0(X)=1,\qquad \rho_1(X)=-X,\qquad
 \rho_2(X)=\frac{3X^3-5X^2-7X+2}{2X-5}.
\]
The same factors $\rho_1(x)=-x$ and $\rho_2(x)$ multiply the first moment in the identities of Li and Sun~\cite[Theorems~2.2 and~2.4]{LiSun2026}, from which they obtain their cubic and quintic congruences~\cite[Theorem~3.1]{LiSun2026} when $2x-1$ is a nonzero square modulo $p$; here the same factors also govern the nonsplit classes. Thus the nonsplit cubic moment is $-2px$ modulo $p^2$ for every odd
prime. Since $2$ is a unit, $-2px\equiv0\pmod{p^2}$ is
equivalent to $x\equiv0\pmod p$. There the discriminant is $-1$,
which is nonsquare exactly when $(-1)^h=-1$, or $p\equiv3\pmod4$.

The polynomial on the right of \eqref{eq:nonsplit-global} also detects
simple $p$-adic zeros for any polynomial weight. If $\bar x$ is a simple
root of this reduced polynomial, then $\mathcal M_p(F;\cdot)$ has a
unique zero $x_*\in\bar x+p\Zp$, where the disk denotes all lifts
of $\bar x$. For every lift $x$ one has
\[
 \operatorname{ord}_p(\mathcal M_p(F;x))=1+\operatorname{ord}_p(x-x_*),
\]
where $\operatorname{ord}_p$ is normalized as in Section~\ref{sec:setting}.
Put $B(X)=\mathcal M_p(F;X)/p\in\Zp[X]$ and choose a lift $a_1$
of $\bar x$. Then $p\mid B(a_1)$ and $B'(a_1)$ is a unit. Suppose
$j\ge1$, $p^j\mid B(a_j)$ and $a_j\equiv a_1\pmod p$.
Write $B(a_j+T)=\sum_{i\ge0}b_{j,i}T^i$ with $b_{j,i}\in\Zp$.
As $b_{j,0}=B(a_j)$ and $b_{j,1}=B'(a_j)$, we have
\begin{align*}
 \frac{B(a_j+p^ju)}{p^j}
 &=\frac{B(a_j)}{p^j}+uB'(a_j)
       +\sum_{i\ge2}p^{j(i-1)}b_{j,i}u^i\\
 &\equiv \frac{B(a_j)}{p^j}+uB'(a_j)\pmod p
 \qquad(u\in\Zp).
\end{align*}
Here $j(i-1)\ge1$ in the sum. Since $B'(a_j)\equiv B'(a_1)\not\equiv0$,
precisely one $u_j\in\{0,\ldots,p-1\}$ gives a root modulo $p^{j+1}$,
namely $u_j\equiv-(B(a_j)/p^j)/B'(a_j)\pmod p$. Set
$a_{j+1}=a_j+p^ju_j$. The compatible residues converge to a limit
$x_*$ by completeness, and $B(x_*)=0$ by continuity. Any other root
on the disk must have the same residues at every step, hence equals
$x_*$. Monic division gives $B(X)=(X-x_*)U(X)$ in $\Zp[X]$.
Differentiating gives $U(x_*)=B'(x_*)$, so $U(x)$ is a unit for
all $x\equiv x_*\pmod p$. Taking valuations in
$\mathcal M_p(F;x)=p(x-x_*)U(x)$ proves the formula.

To express simplicity in terms of \eqref{eq:nonsplit-global}, set
$A(X)=1-(2X-1)^h$ and $R(X)=\overline{\rho}_{[R^\flat]}(X)$.
At every point of regularity of $R$,
$\overline{B}'=A'R+AR'$ with $A'=-2h(2X-1)^{h-1}$.
At a nonsplit class $A(\bar x)=2$, so the root condition is
$R(\bar x)=0$, and at such a root $\overline B'(\bar x)=2R'(\bar x)$.
For a nonzero square $\delta=2\bar x-1$ we have $A(\bar x)=0$
and $A'(\bar x)=-2h\delta^{-1}=\delta^{-1}$ in $\Fp$.
Thus the root is simple exactly when $R(\bar x)\ne0$ in the latter
case, provided $R$ is regular there. At a pole one must first cancel
in \eqref{eq:nonsplit-global} before applying the polynomial criterion.

\begin{corollary}[Mixed parameters of distinct residue classes]\label{cor:nonsplit-mixed}
For $m\ge0$ and independent indeterminates $X,Y$ define a rational function $\mathfrak G_m(X,Y)$ by
\begin{equation}\label{eq:nonsplit-biv}
 \mathfrak G_m(X,\xi(t))=\mathcal D_t^m\!\left(\frac1{X-\xi(t)}\right)\qquad(m\ge0).
\end{equation}
Here $\mathcal D_t$ acts on the second argument. Let $\mathfrak J_p(X)=\tfrac12(2X-1)\bigl((2X-1)^h-1\bigr)^2\in\Fp[X]$, as in the proof of Theorem~\ref{thm:nonsplit-classification}. For every odd prime $p$ there is a polynomial identity after cancellation in $\Fp(X,Y)$,
\begin{equation}\label{eq:nonsplit-bivariate-polynomial}
 \overline{\M_{p,m}(X,Y)/p}=(\mathfrak J_p(X)-\mathfrak J_p(Y))\overline{\mathfrak G}_m(X,Y)\qquad(m\ge0).
\end{equation}
The bar denotes coefficientwise reduction, and $\mathfrak G_m$ on the right is reduced in the rational function field. In particular, let $x,y\in\Zp$ and suppose $2y-1$ is nonsquare modulo $p$, and $x\not\equiv y\pmod p$. Then for every $m\ge0$ the value $\mathfrak G_m(x,y)$ is $p$-integral, and
\begin{equation}\label{eq:nonsplit-mixed}
 \M_{p,m}(x,y)\equiv
 \begin{cases}
 4p(x-y)\mathfrak G_m(x,y) & \text{if $2x-1$ is nonsquare modulo $p$},\\
 -2p(2y-1)\mathfrak G_m(x,y) & \text{if $2x-1$ is square modulo $p$}
 \end{cases}
 \pmod{p^2}.
\end{equation}
If $2y-1$ is nonsquare and $x\equiv y\pmod p$, Theorem~\ref{thm:nonsplit-classification} computes the mixed moment from the common nonsplit class.
\end{corollary}
\begin{proof}
For $m\ge0$ let $T_m(X,t)$ denote the right side of
\eqref{eq:nonsplit-biv}. Equation~\eqref{eq:Dpower} gives
\[
 T_m(X,t)=\sum_{j=-m}^m\frac{C_{m,j}(t)}{X-\xi(t+j)}.
\]
This is invariant under $t\mapsto-1-t$ because
$C_{m,j}(-1-t)=C_{m,-j}(t)$ and $\xi(-1-t+j)=\xi(t-j)$.
To descend both the numerator and denominator, put
\[
 \mathfrak D_m(X,t)=\Pi_m(\xi(t))^{e_m}\prod_{j=-m}^m(X-\xi(t+j)).
\]
The denominator bound above applies to every $C_{m,j}$, as the
bound on path length did not depend on the final shift. Thus
$\mathfrak D_m$ and $\mathfrak D_m T_m$ belong to $\Z[X,t]$. Both are invariant under
reflection, so expressing them in $w=2t+1$ and then replacing
$w^2$ by $2Y-1$ gives polynomials over $\Z[1/2]$ in $X,Y$.
The descended denominator has nonzero reduction at every odd prime
as a polynomial, since its pullback is a product of nonzero
polynomials modulo $p$. Their quotient therefore defines the unique
$\mathfrak G_m\in\Q(X,Y)$ satisfying \eqref{eq:nonsplit-biv}, and reducing
this representation gives $\overline{\mathfrak G}_m\in\Fp(X,Y)$.

Apply $\mathcal D_t^m$ to $\M_{p,0}(X,\xi(t))/p$ before specializing
any variable. In $\Fp(X,t)$ we have
\[
 \mathfrak J_p(\xi(t+j))=2((t+j)^p-(t+j))^2=\mathfrak J_p(\xi(t))
 \qquad(j\in\mathbb Z).
\]
Applying \eqref{eq:nonsplit-kernel} to each translated term now gives
\begin{align*}
 \overline{\M_{p,m}(X,\xi(t))/p}
 &=\sum_{j=-m}^m\overline C_{m,j}(t)
      \frac{\mathfrak J_p(X)-\mathfrak J_p(\xi(t+j))}{X-\xi(t+j)}\\
 &=\bigl(\mathfrak J_p(X)-\mathfrak J_p(\xi(t))\bigr)\overline{\mathfrak G}_m(X,\xi(t)).
\end{align*}
Injectivity of substitution gives \eqref{eq:nonsplit-bivariate-polynomial}.
The left side is a polynomial by Lemma~\ref{lem:lift}, so the
right side after cancellation specializes at every pair.

For $2\bar y-1$ nonsquare and $\bar x\ne\bar y$, let
$\mathbb F_{p^2}=\Fp[\theta]$ with $\theta^2=2\bar y-1$.
The defining quadratic is irreducible, hence $\theta\notin\Fp$.
Set $\bar t=(\theta-1)/2$ so that $\xi(\bar t)=\bar y$.
The factor $\Pi_m(\bar y)$ is nonzero. For every integer $j$,
\[
 \xi(\bar t+j)-\bar y=2j(2\bar t+1+j)=2j\theta+2j^2.
\]
If $p\nmid j$ this is outside $\Fp$, and if $p\mid j$ it is zero.
In both cases $\bar x-\xi(\bar t+j)\ne0$. Hence
$\mathfrak D_m(\bar x,\bar t)\ne0$ and the descended denominator is a unit
at $(x,y)$. This proves $\mathfrak G_m(x,y)\in\Zp$.

For $w\in\Fp$ put $\delta=2w-1$. If $\delta=0$, the first factor
of $\mathfrak J_p(w)=\delta(\delta^h-1)^2/2$ vanishes. If $\delta$ is a nonzero
square, the second factor vanishes. Otherwise $\delta^h=-1$ and
$\mathfrak J_p(w)=2\delta$. Consequently
\[
 \mathfrak J_p(\bar x)-\mathfrak J_p(\bar y)=
 \begin{cases}
 2(2\bar x-1)-2(2\bar y-1)=4(\bar x-\bar y),&x\text{ nonsplit},\\
 -2(2\bar y-1),&x\text{ split}.
 \end{cases}
\]
Multiplication of \eqref{eq:nonsplit-bivariate-polynomial} by $p$
after lifting the two residues gives \eqref{eq:nonsplit-mixed}
modulo $p^2$. The two multipliers are nonzero in their respective
cases. If instead $x\equiv y\pmod p$, writing $x=y+pu$ in
\eqref{eq:lift} gives $\M_{p,m}(x,y)\equiv\M_{p,m}(y)\pmod{p^2}$.
\end{proof}

\medskip
\noindent\textbf{Which finite tables give integral polynomial weights?}
Let $\lambda_n=(2n+1)^2$ for $0\le n<p$.
A list of values $f_0,\ldots,f_{p-1}\in\Zp$ is of the form
$f_n=F(\lambda_n)$ for an $F\in\Zp[Y]$ if and only if
\begin{equation}\label{eq:integral-weight-tables}
 f_n\equiv f_{p-1-n}\pmod p\qquad(0\le n<h).
\end{equation}
In that case there is a unique such $F$ of degree $<p$.
In particular every formula for an integral polynomial weight applies
to these tables at every precision for which that formula is proved.

To see necessity, set $n'=p-1-n$. Then
\[
 \lambda_{n'}-\lambda_n=(2p-(2n+1))^2-(2n+1)^2
                    =4p\bigl(p-(2n+1)\bigr).
\]
For $n<h$ this has valuation one. Every difference
For $F(Y)=\sum_{d\ge0} f_d^*Y^d$,
\[
 F(\lambda_{n'})-F(\lambda_n)
 =(\lambda_{n'}-\lambda_n)\sum_{d\ge1} f_d^*
     \sum_{j=0}^{d-1}\lambda_{n'}^{d-1-j}\lambda_n^j,
\]
which gives \eqref{eq:integral-weight-tables}.

For sufficiency partition the indices into $\{h\}$ and
$\{n,p-1-n\}$, $0\le n<h$. Different parts have distinct node
residues: equality of two node residues means
$2i+1\equiv\pm(2j+1)\pmod p$, giving $i=j$ or $i=p-1-j$.
For each part $I$ set $Q_I(Y)=\prod_{j\notin I}(Y-\lambda_j)$ and
$g_i=f_i/Q_I(\lambda_i)$ for $i\in I$.
Each denominator is a unit. In a two-element part $I=\{i,i'\}$,
condition \eqref{eq:integral-weight-tables} gives
\[
 g_{i'}-g_i
 =\frac{(f_{i'}-f_i)Q_I(\lambda_i)
      +f_i(Q_I(\lambda_i)-Q_I(\lambda_{i'}))}
      {Q_I(\lambda_i)Q_I(\lambda_{i'})}\in p\Zp,
\]
since $\lambda_i\equiv\lambda_{i'}\pmod p$. The denominator
$\lambda_{i'}-\lambda_i$ in the next formula has valuation one.
Consequently
\[
 L_I(Y)=g_i+\frac{g_{i'}-g_i}{\lambda_{i'}-\lambda_i}(Y-\lambda_i)
 \in\Zp[Y].
\]
For $I=\{h\}$ put $L_I(Y)=g_h$. Then
$F=\sum_I Q_I L_I$ has degree at most $p-1$ since $\deg Q_I=p-|I|$ and
each nonzero $L_I$ has degree at most $|I|-1$.
At node $\lambda_i$ only the part containing $i$ contributes and its
value is $Q_I(\lambda_i)g_i=f_i$. Two such polynomials of degree $<p$
agree at $p$ distinct points of $\mathbb Q_p$, which gives uniqueness.
In particular this covers $f_n=f(\lambda_n)$ for every $1$-Lipschitz
$f:\Zp\to\Zp$, meaning $\operatorname{ord}_p(f(a)-f(b))\ge
\operatorname{ord}_p(a-b)$ for all $a,b\in\Zp$. Indeed
$a\equiv b\pmod p$ then implies $f(a)\equiv f(b)\pmod p$.
The condition is sharp for integral
polynomial interpolation. For example, $f_0=1$, $f_{p-1}=0$ violates it.

\section{Sun's Conjecture 4.1 for fixed moment parameter}\label{sec:classification}
The top and subtop coefficients of $R_a$ give counterexamples in the two parity classes.  We first isolate the Wilson-theorem simplification used in both.

\begin{lemma}[A near-top leading coefficient]\label{lem:wilsonlambda}
Let $s\ge0$ be an integer, let $p>2s$ be an odd prime, and set $a=h-s=(p-1-2s)/2$.  Then
\begin{equation}\label{eq:wilsonlambda}
 \operatorname{lc}(R_a)=[Y^a]R_a(Y)
 \equiv-\frac{((2s)!)^3}{2^{6s}(s!)^4}\pmod p.
\end{equation}
\end{lemma}
\begin{proof}
Since $0\le a=h-s\le h$ and $0\le2s<p$, all factorials below
are units modulo $p$. Pairing $j$ and $p-j$ gives
\[
 -1\equiv(p-1)!=\prod_{j=1}^h j(p-j)
       \equiv(-1)^h(h!)^2\pmod p
\]
by Wilson's theorem. Squaring gives $(h!)^4\equiv1\pmod p$.
Since $h\equiv-1/2\pmod p$,
\[
 \frac{h!}{a!}=\prod_{r=0}^{s-1}(h-r)
 \equiv(-1)^s\prod_{r=0}^{s-1}\left(r+\frac12\right)
 =(-1)^s\frac{(2s)!}{4^s s!}\pmod p,
\]
where $\prod_{r=0}^{s-1}(2r+1)=(2s)!/(2^ss!)$ follows by
removing the even factors. Raising the ratio to the fourth power and
using $(h!)^4\equiv1$ gives
\[
 \frac1{(a!)^4}\equiv\frac1{(h!)^4}
  \left(\frac{(2s)!}{4^ss!}\right)^4
  \equiv\frac{((2s)!)^4}{4^{4s}(s!)^4}\pmod p.
\]
Since $2s$ is even,
\[
 (p-1)!=(p-1-2s)!\prod_{r=1}^{2s}(p-r)
 \equiv(p-1-2s)!\,(2s)!\pmod p,
\]
so $(2a)!=(p-1-2s)!\equiv-1/(2s)!$ by Wilson's theorem.  Finally $4^a=2^{p-1-2s}\equiv2^{-2s}$ by Fermat's theorem.  Substitution into $\operatorname{lc}(R_a)=(2a)!/(4^a(a!)^4)$ from \eqref{eq:lambda} gives
\[
 \operatorname{lc}(R_a)\equiv-\frac{1}{(2s)!}\cdot 2^{2s}\cdot\frac{((2s)!)^4}{4^{4s}(s!)^4}
 =-\frac{((2s)!)^3}{2^{6s}(s!)^4}\pmod p,
\]
which is \eqref{eq:wilsonlambda}.
\end{proof}

\begin{theorem}[Parity families at fixed $m$]\label{thm:classification}
Let $m\ge2$ and $p>m$ be prime. The congruences below hold over $\Zp$. For the conclusion about Sun's conjecture we impose its additional hypothesis $p>4m$.

\smallskip
\noindent\textup{(i) Even $m$.}  If $m=2s$ and $x\equiv X_s=(m^2+1)/2\pmod p$, then
\begin{equation}\label{eq:evenfamily}
 \M_{p,m}(x)\equiv
 p\,\frac{(m!)^6}{2^{6m}(s!)^8}\pmod{p^2}.
\end{equation}
The residue is nonzero.  The parameter is admissible exactly when $p\nmid m^2+2$.

\smallskip
\noindent\textup{(ii) Odd $m$.}  If $m=2s+1\ge3$ and
$x\equiv X_s=((m-1)^2+1)/2\pmod p$, then
\begin{equation}\label{eq:oddfamily}
 \M_{p,m}(x)\equiv
 -p\,\frac{m(m^2+2)((m-1)!)^6}
 {6\,2^{6m-6}(s!)^8}\pmod{p^2}.
\end{equation}
This residue is nonzero exactly when $p\nmid m^2+2$.  Independently, the parameter is admissible exactly when $p\nmid(m-1)^2+2$.  Thus for $p>4m$ this family is an admissible counterexample exactly when $p\nmid(m^2+2)((m-1)^2+2)$.

Consequently, the fixed-$m$ assertion in Sun's Conjecture~4.1 holds for $m=1$ and fails for every $m\ge2$.  For each fixed $m\ge2$, the displayed family gives counterexamples for every prime $p>4m$ except the explicitly described set
\[
 \mathcal P_m=
 \begin{cases}
  \{p>4m\text{ prime}:p\mid m^2+2\},&m\text{ even},\\
  \{p>4m\text{ prime}:p\mid(m^2+2)((m-1)^2+2)\},&m\text{ odd}.
 \end{cases}
\]
At a prime in this finite set, the remaining classes are decided by the coefficient criterion.
\end{theorem}
\begin{proof}
For even $m=2s$, set $a=(p-1-m)/2=h-s$. Then $0\le a<h$ and
$2\xi(a)-1=(2a+1)^2=(p-m)^2\equiv m^2=2X_s-1\pmod p$.
Since $m+2a=2h<3h$, Corollary~\ref{cor:singlecoeff} and
Lemma~\ref{lem:wilsonlambda} give
\begin{align*}
 \M_{p,m}(x)
 &\equiv p[Y^{2h-m}]R_a(Y)^2
 =p[Y^{2a}]R_a(Y)^2=p\operatorname{lc}(R_a)^2\\
 &\equiv p\left(-\frac{((2s)!)^3}{2^{6s}(s!)^4}\right)^2
 =p\frac{(m!)^6}{2^{6m}(s!)^8}\pmod{p^2}.
\end{align*}
The leading coefficient modulo $p$ suffices here because the square
is multiplied by $p$. Since $2s=m<p$, the displayed factorials are
units and the residue has valuation one. Moreover $2X_s-1=m^2$ is a
nonzero square, and $2(X_s+1/2)=m^2+2$, which gives the stated
admissibility criterion.

Now let $m=2s+1\ge3$ and set $a=(p-m)/2=h-s$.  Then
\[
 2a=p-m,\qquad p-1-m=2a-1,
\]
and $(2a+1)^2=(p-2s)^2\equiv(m-1)^2\pmod p$, so $\xi(a)\equiv X_s$. Moreover
$m+2a=2h+1<3h$ because $p>m\ge3$ implies $h>1$. Corollary~\ref{cor:singlecoeff} selects the subleading coefficient of $R_a^2$.  Write
\[
 R_a(Y)=\operatorname{lc}(R_a)Y^a+r_{a,a-1}Y^{a-1}+\cdots.
\]
By \eqref{eq:RaNewton}, with $\nu_k=\nu_k(a)$,
\[
 R_a(Y)=\sum_{k=0}^a \nu_k\prod_{r=1}^k\bigl(Y-(2r-1)^2\bigr),
 \qquad \nu_k=\frac{\mathfrak a_k(a)}{4^k(k!)^2}.
\]
In particular $\nu_a=\operatorname{lc}(R_a)$.  Only $k=a$ and $k=a-1$ contribute to the coefficient of $Y^{a-1}$, so
\[
 r_{a,a-1}=\nu_{a-1}-\operatorname{lc}(R_a)\sum_{r=1}^a(2r-1)^2.
\]
Here $a\ge1$. From the two binomial factors,
\[
 \frac{\mathfrak a_{a-1}(a)}{\mathfrak a_a(a)}
 =\frac{a\binom{2a-1}{a-1}}{\binom{2a}a}
 =a\,\frac{a}{2a}=\frac a2.
\]
Using $\sum_{r=1}^a(2r-1)^2=4a(a+1)(2a+1)/6-4a(a+1)/2+a$, one obtains
\[
 \frac{\nu_{a-1}}{\nu_a}=4a^2\frac a2=2a^3,
 \qquad \sum_{r=1}^a(2r-1)^2=\frac{a(4a^2-1)}3.
\]
It follows that
\begin{equation}\label{eq:sublead}
 r_{a,a-1}=\operatorname{lc}(R_a)\frac{a(2a^2+1)}3.
\end{equation}
There are exactly two pairs of degrees with sum $2a-1$ in $R_a^2$,
namely $(a,a-1)$ and $(a-1,a)$. Hence
\[
 [Y^{2a-1}]R_a(Y)^2=2\operatorname{lc}(R_a) r_{a,a-1}
 =\operatorname{lc}(R_a)^2\frac{2a(2a^2+1)}3 .
\]
Since $p>m\ge3$, the denominator $6$ is a unit and $2a=p-m$
gives
\[
 \frac{2a(2a^2+1)}3
 =\frac{(p-m)((p-m)^2+2)}6
 \equiv-\frac{m(m^2+2)}6\pmod p.
\]
Lemma~\ref{lem:wilsonlambda} with $s=(m-1)/2$ gives
\[
 \operatorname{lc}(R_a)\equiv-\frac{((m-1)!)^3}{2^{3m-3}(s!)^4}\pmod p,
\]
so multiplying the coefficient congruence by $p$ yields
\begin{align*}
 \M_{p,m}(x)&\equiv p[Y^{2a-1}]R_a(Y)^2\\
 &\equiv -p\frac{m(m^2+2)}6
       \frac{((m-1)!)^6}{2^{6m-6}(s!)^8}\pmod{p^2}.
\end{align*}
As $m$ and both factorials are units, the expression is zero modulo
$p^2$ exactly when $p\mid m^2+2$. Separately, $2X_s-1=(m-1)^2$
is a nonzero square since $p>m$, and
$2(X_s+1/2)=(m-1)^2+2$. This proves the second admissibility criterion.

Corollary~\ref{cor:cubic} proves the assertion for $m=1$. For each
fixed $m\ge2$ the integers defining $\mathcal P_m$ are nonzero and have
only finitely many prime divisors. There are infinitely many primes
above $4m$ outside that set. At each of them $X_s$ is admissible
and the moment has valuation one. At a prime in the set we still
have $m<h$ because $p>4m$, so Corollary~\ref{cor:failureset}
applies to all the remaining classes.
\end{proof}

\begin{corollary}[The first two exceptional weights]\label{cor:halftower}
For all odd primes $p$ and all $x\equiv5/2\pmod p$ one has
\begin{align}
 \M_{p,2}(x)&\equiv p/64\pmod{p^2},\label{eq:m2half}\\
 \M_{p,3}(x)&\equiv-11p/128\pmod{p^2}.\label{eq:m3half}
\end{align}
For $m=2,3$ and $p>4m$, the class of $5/2$ is the only admissible failure of \eqref{eq:ConjB}.
\end{corollary}
\begin{proof}
In both cases $s=1$, so $X_s=5/2$. In the range $p>m$ of
Theorem~\ref{thm:classification}, the two coefficients of $p$ are
\[
 \frac{(2!)^6}{2^{12}}=\frac1{64},\qquad
 -\frac{3(3^2+2)(2!)^6}{6\cdot2^{12}}=-\frac{11}{128}.
\]
Only $m=3$, $p=3$ remains. Here $5/2\equiv1\pmod3$ and
$v_n(1)=1$ by \eqref{eq:splitexact} at $a=0$. Since
$5^3\equiv-1\pmod9$ and $128\equiv2\pmod9$,
\[
 \M_{3,3}(1)=1+3^7+5^7\equiv1+0+5=6\pmod9,\qquad
 -33/128\equiv3\cdot5\equiv6\pmod9.
\]
Lemma~\ref{lem:lift} gives every lift. In the conjectured ranges
$p>8$ for $m=2$ and $p>12$ for $m=3$, the respective coefficients
are units and $2X_1-1=4$, $2X_1+1=6$ are both nonzero modulo $p$.
Corollary~\ref{cor:failureset} allows only $1\le s\le\lfloor m/2\rfloor=1$.
\end{proof}

\section{A rational table for every split moment}
\label{sec:rational-towers}

This section proves the table \eqref{eq:intro-table} for every split pair of classes and every $m\ge0$, determines the signs and the exact denominators of its entries, and uses it to locate the poles of $\rho_m$ and to classify the weights for which Sun's vanishing holds.

Put $h=(p-1)/2$ and recall $X_s=(4s^2+1)/2$ for $s\ge0$. Since $2h+1=p$, we have
\[
 \xi(h-s)=\frac{(p-2s)^2+1}{2}=X_s-2ps+\frac{p^2}2
          \equiv X_s\pmod p\qquad(0\le s\le h).
\]
The residues $\pm 2s$, $1\le s\le h$, exhaust $\Fp^\times$, since $2$ is invertible and the residues $\pm s$ exhaust $\Fp^\times$. Thus $4s^2$ for $0\le s\le h$ indexes all square discriminants, including $s=0$ for
discriminant zero. For integers $s,j\ge0$, with the rising factorials
of Section~\ref{sec:setting}, define
\begin{align}
 L_s&=\frac{((2s)!)^3}{2^{6s}(s!)^4},&
 b_{s,j}&=\frac{(-4)^j(s+\tfrac12)_j^4}{j!(2s+1)_j},\label{eq:rational-inputs}\\
 U_s(z)&=\sum_{j\ge0} b_{s,j}
 \frac{z^j}{\prod_{i=1}^{s+j}(1-4i^2z)},&
 \mathcal A_s(z)&=L_sU_s(z).\label{eq:rational-series}
\end{align}
These are formal series over $\Q$. Computing a coefficient of degree $d$
uses only $0\le j\le d$. With the negative-degree convention from the introduction, recall
\[
 K_{m;s,r}=[z^{m-s-r}]\mathcal A_s(z)\mathcal A_r(z),\qquad K_{m,s}=K_{m;s,s}.
\]
To see that both definitions of $\mathcal A_s$ agree, put $k=s+j$.
In $(2k)!/(2s)!$ the even factors contribute $2^jk!/s!$ and
the odd ones contribute $2^j(s+\tfrac12)_j$. Thus
\[
 (s+\tfrac12)_j=\frac{(2k)!\,s!}{4^j(2s)!\,k!},
 \qquad (2s+1)_j=\frac{(2k-j)!}{(2s)!}.
\]
Substitution in \eqref{eq:rational-inputs} gives
\begin{align*}
 L_sb_{s,j}
 &=\frac{((2s)!)^3}{2^{6s}(s!)^4}
 \frac{(-4)^j(2s)!}{j!(2k-j)!}
 \frac{((2k)!)^4(s!)^4}{4^{4j}((2s)!)^4(k!)^4}\\
 &=\frac{(-1)^j((2k)!)^4}{2^{6k}(k!)^4j!(2k-j)!}
 =\frac{(-1)^j(2k)!}{2^{6k}}\binom{2k}{k}^{\!2}\binom{2k}{j}.
\end{align*}
This is the numerator multiplying $z^j$ in \eqref{eq:intro-series}.

\begin{theorem}[Rational formula for all split moments]
\label{thm:rational-table}
Let $p$ be an odd prime and $0\le s,r\le(p-1)/2$. For all
$m\ge0$, $x\in X_s+p\Zp$ and $y\in X_r+p\Zp$,
\begin{equation}\label{eq:rational-table}
 \M_{p,m}(x,y)\equiv pK_{m;s,r}\pmod{p^2}.
\end{equation}
All the series $\mathcal A_s$ have coefficients in $\mathbb Z[1/2]$. In particular,
$\M_{p,m}(x)\equiv pK_{m,s}\pmod{p^2}$ on $X_s+p\Zp$.
\end{theorem}

\begin{proof}
Put $h=(p-1)/2$ and $a=h-s$, so that $\xi(a)\equiv X_s$. Reverse the Newton polynomial in \eqref{eq:Ra},
normalizing its leading coefficient from \eqref{eq:lambda}. Thus
\[
 F_a(z)=\operatorname{lc}(R_a)^{-1}z^a R_a(z^{-1}).
\]
For integers $u,j\ge0$ write $u^{\underline j}=\prod_{i=0}^{j-1}(u-i)$.
In \eqref{eq:Ra} the coefficient of
$\prod_{i=1}^{k}(Y-(2i-1)^2)$ is
$\nu_k=(a+k)!/((a-k)!4^k(k!)^4)$. At $k=a-j$ we obtain
\begin{align*}
 \frac{\nu_{a-j}}{\nu_a}
 &=\frac{(2a-j)!4^a(a!)^4}{j!\,4^{a-j}((a-j)!)^4(2a)!}
 =\frac{4^j(a^{\underline j})^4}{j!(2a)^{\underline j}},\\
 z^a\prod_{i=1}^{a-j}(z^{-1}-(2i-1)^2)
 &=z^j\prod_{i=1}^{a-j}(1-(2i-1)^2z).
\end{align*}
Together these give
\[
 F_a(z)=\sum_{j=0}^a
 \frac{4^j(a^{\underline j})^4}{j!(2a)^{\underline j}}\,
 z^j\prod_{i=1}^{a-j}(1-(2i-1)^2z).
\]
Since $a\equiv-s-1/2\pmod p$, for $0\le j\le a$ the two falling factorials reduce as follows:
\[
 a^{\underline j}\equiv(-1)^j(s+1/2)_j,\qquad
 (2a)^{\underline j}\equiv(-1)^j(2s+1)_j\pmod p .
\]
Here $j!$ and $(2a)^{\underline j}$ contain no multiple of $p$
because $0\le j\le a$ and $2a\le p-1$.
In the fourth power the sign from $a^{\underline j}$ disappears,
and the denominator contributes $(-1)^j$, leaving precisely
$b_{s,j}$. The $h$ residues $2i-1$ for $1\le i\le h$ contain no opposite pair
modulo $p$: the negative of an odd representative in $[1,p-1]$ has
an even representative in that interval. Their squares therefore
exhaust the subgroup of nonzero squares of order $h$.
Every such square $u$ satisfies $u^h=1$, and these $h$ distinct roots
give $\prod_u(T-u)=T^h-1$. Substituting $T=1/z$ gives
$\prod_u(1-uz)=1-z^h$. Reindex the omitted factors by
$i=h+1-l$, so that $2i-1=p-2l$ for $1\le l\le s+j$. It follows that
\[
 \prod_{i=1}^{a-j}(1-(2i-1)^2z)
 \prod_{l=1}^{s+j}(1-4l^2 z)\equiv 1-z^h\pmod p.
\]
The second product has constant term one, hence is invertible in
$\Fp[[z]]$. Dividing there gives
\begin{equation}\label{eq:rational-finite-series}
 F_a(z)\equiv (1-z^h)\sum_{j=0}^a b_{s,j}
 \frac{z^j}{\prod_{i=1}^{s+j}(1-4i^2z)}\pmod p.
\end{equation}

The exact factorial identity, with $k=s+j$,
\begin{equation}\label{eq:dyadic-newton}
 L_s b_{s,j}
 =\frac{(-1)^j}{2^{6k}}\,(2k)!
       \binom{2k}{k}^{\!2}\binom{2k}{j}
\end{equation}
was derived above. The expansion
$(1-4i^2z)^{-1}=\sum_{n\ge0}4^ni^{2n}z^n$ proves coefficientwise
that $\mathcal A_s\in\mathbb Z[1/2][[z]]$ for every $s\ge0$.
For $s\le h$, $L_s$ is a $p$-adic unit. If $j>a$, then
$2k=2(s+j)\ge p+1$, so $p\mid(2k)!$. Thus every $b_{s,j}$ with
$j>a$ vanishes modulo $p$, and \eqref{eq:rational-finite-series} gives
\begin{equation}\label{eq:rational-full-series}
 F_{h-s}(z)\equiv(1-z^h)U_s(z)\pmod{p\Zloc[[z]]}.
\end{equation}
Lemma~\ref{lem:wilsonlambda} with the same $s$, which is allowed because
$2s\le p-1$, gives $\operatorname{lc}(R_{h-s})\equiv-L_s\pmod p$ for every $0\le s\le h$.

Now put $b=h-r$, $S=s+r$, and write $c_j=[Y^j]R_a(Y)R_b(Y)$,
with $c_j=0$ outside $0\le j\le 2h-S$.
The bilinear resonance calculation (Theorem~\ref{thm:universal-resonance}),
applied to $\xi(a),\xi(b)$ using \eqref{eq:splitexact} and then to their lifts,
gives
\[
 p^{-1}\M_{p,m}(x,y)\equiv\sum_{q\ge2}(q-1)c_{qh-m}\pmod p.
\]
Indeed the resonance $q=1$ has weight zero. At $m=0$ the sole term
with $m+j=0$ involves $\sum_{n=0}^{p-1}(2n+1)=p^2$ and also disappears.
By the definition of the reversed polynomials,
$z^{2h-S}R_a(z^{-1})R_b(z^{-1})=\operatorname{lc}(R_a)\operatorname{lc}(R_b)F_a(z)F_b(z)$, so
$c_j$ is the coefficient of $z^{2h-S-j}$ in this product. The two
signs in $\operatorname{lc}(R_a)\equiv-L_s$ and $\operatorname{lc}(R_b)\equiv-L_r$ cancel, and
\eqref{eq:rational-full-series} with $\mathcal A_s=L_sU_s$ gives
$\operatorname{lc}(R_a)\operatorname{lc}(R_b)F_aF_b\equiv(1-z^h)^2\mathcal A_s\mathcal A_r$ modulo $p$. Hence,
for every integer $j$,
\[
 c_j\equiv[z^{2h-S-j}](1-z^h)^2 \mathcal A_s(z)\mathcal A_r(z)\pmod p.
\]
For $j>2h-S$ both sides are zero.
For $j<0$ the coefficient on the right vanishes modulo $p$ because
it agrees with the same coefficient of
$\operatorname{lc}(R_a)\operatorname{lc}(R_b)F_a(z)F_b(z)$, of degree
at most $2h-S$. For $j=qh-m$, the exponent is
$2h-S-j=m-S-(q-2)h$. Thus the resonance sum equals
\[
 [z^{m-S}](1-z^h)^2 \mathcal A_s(z)\mathcal A_r(z)
     \sum_{q\ge2}(q-1)z^{(q-2)h}
 =[z^{m-S}]\mathcal A_s(z)\mathcal A_r(z)
\]
in $\Fp$. Indeed, with $u=z^h$, the formal coefficient of $u^j$ in $(1-u)^{-2}$ is
$\sum_{i=0}^{j}1=j+1$. Consequently $\sum_{q\ge2}(q-1)z^{(q-2)h}=(1-z^h)^{-2}$. The coefficient extraction is finite for every $m$, with no upper bound on $m$ relative to $p$.
\end{proof}

\begin{remark}[Products of arbitrary length]\label{rem:split-many-factors}
Let $e\ge1$, $0\le s_i\le h$ and $x_i\in X_{s_i}+p\Zp$ for
$1\le i\le e$. Put $S=\sum_{i=1}^e s_i$. For every $m\ge0$,
\[
 \frac1p\sum_{n=0}^{p-1}(2n+1)^{2m+1}\prod_{i=1}^e v_n(x_i)
 \equiv (-1)^e[z^{m-S+(e-2)h}]
       (1-z^h)^{e-2}\prod_{i=1}^e \mathcal A_{s_i}(z)\pmod p .
\]
Here $(1-z^h)^{-1}$ for $e=1$ is its formal geometric series.
To justify lifting every argument, apply \eqref{eq:univ-res} to
$Y^m\prod_{i=1}^e\mathcal V_p(Y,X_i)$ in independent indeterminates $X_i$.
Its moment is $p$ times an integral polynomial, so replacing $x_i$
by $\xi(h-s_i)$ changes the moment by a multiple of $p^2$.
Set $a_i=h-s_i$, $D=\sum_i a_i=eh-S$ and $C(Y)=\prod_iR_{a_i}(Y)$.
Formula~\eqref{eq:rational-full-series} gives
\[
 z^D C(z^{-1})\equiv(-1)^e(1-z^h)^e\prod_i\mathcal A_{s_i}(z)\pmod p.
\]
The resonance with index $q\ge2$ uses $[Y^{qh-m}]C$.
This is the coefficient of $z^{D+m-qh}$ in the reversed product,
with value zero outside its degree range. Multiplication by
$\sum_{q\ge2}(q-1)z^{(q-2)h}=(1-z^h)^{-2}$ and extraction at
$D+m-2h=m-S+(e-2)h$ give the asserted formula. For $e=2$ the powers of $1-z^h$ cancel,
which accounts for the prime-independent coefficients in
\eqref{eq:rational-table}.
\end{remark}

\begin{corollary}[Exact common denominator]\label{cor:tower-denominator}
Let $\sigma_2(m)$ denote the sum of the binary digits of $m$ and $\operatorname{ord}_2$ the valuation on $\Q$ normalized by $\operatorname{ord}_2(2)=1$.
For each $m\ge0$, the least common denominator of the reduced fractions
$K_{m;s,r}$, $s,r\ge0$, is $2^{4m-\sigma_2(m)}$.
\end{corollary}
\begin{proof}
Counting the factors of $2$ in a factorial gives
$\operatorname{ord}_2(n!)=\sum_{j\ge1}\lfloor n/2^j\rfloor
=n-\sigma_2(n)$: if $n=\sum_i\varepsilon_i2^i$, the digit
$\varepsilon_i$ contributes $\varepsilon_i(2^i-1)$ to the sum of the floors.
Thus $\operatorname{ord}_2((2k)!)=2k-\sigma_2(k)$ and
$\operatorname{ord}_2\binom{2k}{k}
=(2k-\sigma_2(k))-2(k-\sigma_2(k))=\sigma_2(k)$.
In \eqref{eq:dyadic-newton} this gives
\[
 \operatorname{ord}_2(L_s b_{s,j})
 =-4k+\sigma_2(k)+\operatorname{ord}_2\binom{2k}{j}.
\]
In a term contributing to $K_{m;s,r}$, let
$k_1=s+j_1$, $k_2=r+j_2$ and $e=m-k_1-k_2\ge0$.
Extracting degree $e$ from the inverse products supplies a multiple of
$4^e$, since each factor $4i^2z$ carries $4$. Since $\operatorname{ord}_2\binom{2k}{j}\ge0$, the term has $2$-adic valuation at least
\[
 -4(k_1+k_2)+\sigma_2(k_1)+\sigma_2(k_2)+2e
 =-4m+\sigma_2(k_1)+\sigma_2(k_2)+6e\ge-4m+\sigma_2(m),
\]
since each binary carry replaces two ones by one, so
$\sigma_2(m)\le\sigma_2(k_1)+\sigma_2(k_2)+\sigma_2(e)$ and
$\sigma_2(e)\le e$. No odd denominators occur. Finally
$K_{m;m,0}=[z^0]\mathcal A_m\mathcal A_0=L_m$ and
$\operatorname{ord}_2(L_m)=-4m+\sigma_2(m)$ by
\eqref{eq:dyadic-newton} with $k=m$ and $j=0$. This gives the
opposite bound on the least common denominator.
\end{proof}

\begin{theorem}[Signs of the rational coefficients]\label{thm:tower-sign}
For $m\ge s+r$ one has
\[
 (-1)^{m-s-r}K_{m;s,r}>0.
\]
\end{theorem}

\begin{proof}
It suffices to prove $(-1)^d[z^d]U_s(z)>0$ for every $d,s\ge0$,
since $L_s>0$. Let $\mathrm i$ denote the imaginary unit. For real
$\eta,\phi$ put
\[
 \mathcal G(\eta,\phi)=(\cosh \eta-\sinh \eta\cos\phi)^{-1/2},
 \qquad \Xi_s(\eta)=\frac{1}{2\pi}\int_{0}^{2\pi}
 \mathcal G(\eta,\phi)e^{-\mathrm i s\phi}\,d\phi .
\]

Since $\cosh \eta-\sinh \eta\cos\phi\ge e^{-|\eta|}>0$, the function $\mathcal G$ is real analytic on $\mathbb R^2$.
First we compute the signs of the Taylor coefficients of $\Xi_s$.
Put $\mathcal Y=\tfrac12\cos\phi+\sin\phi\,\partial_\phi$ and
$\Delta=\cosh \eta-\sinh \eta\cos\phi$. To check
$\partial_\eta\mathcal G=\mathcal Y\mathcal G$, compute
\[
 \partial_\eta\mathcal G=\frac{\cosh \eta\cos\phi-\sinh \eta}{2\Delta^{3/2}},
 \quad
 \partial_\phi\mathcal G=-\frac{\sinh \eta\sin\phi}{2\Delta^{3/2}}.
\]
Thus $(\cos\phi/2)\mathcal G+\sin\phi\,\partial_\phi\mathcal G$ has numerator
$\Delta\cos\phi-\sinh \eta\sin^2\phi=\cosh \eta\cos\phi-\sinh \eta$
over $2\Delta^{3/2}$. At $\eta=0$ one has $\mathcal G(0,\phi)=1$.
For $n\in\mathbb Z$ put $\mathbf e_n=e^{\mathrm i n\phi}$. From
$2\cos\phi=\mathbf e_1+\mathbf e_{-1}$ and
$2\mathrm i\sin\phi=\mathbf e_1-\mathbf e_{-1}$ we obtain
\[
 \mathcal Y\mathbf e_n
 =\tfrac14(\mathbf e_{n+1}+\mathbf e_{n-1})
     +\tfrac n2(\mathbf e_{n+1}-\mathbf e_{n-1}),
\]
or equivalently
\[
 \mathcal Y \mathbf e_n=\frac{2n+1}{4}\mathbf e_{n+1}
              -\frac{2n-1}{4}\mathbf e_{n-1}.
\]
Since $\mathcal Y$ does not involve $\eta$, induction on $k$ gives
$\partial_\eta^k\mathcal G=\mathcal Y^k\mathcal G$, hence
$\partial_\eta^k\mathcal G(0,\phi)=\mathcal Y^k1$. As $\mathcal G$ is smooth in
$(\eta,\phi)$, every derivative of fixed order is bounded on
$[-1,1]\times[0,2\pi]$. We may therefore differentiate under the
integral. The Fourier orthogonality calculation is
\[
 \frac1{2\pi}\int_0^{2\pi}\mathbf e_n e^{-\mathrm i s\phi}\,d\phi
 =\begin{cases}
 1,&n=s,\\
 (e^{2\pi\mathrm i(n-s)}-1)/(2\pi\mathrm i(n-s))=0,&n\ne s.
 \end{cases}
\]
Hence $k![\eta^k]\Xi_s(\eta)$ equals the coefficient of $\mathbf e_s$
in the trigonometric polynomial $\mathcal Y^k1$.
The $s$-th Fourier coefficient of $\mathcal Y^k1$ is a sum of products
over nearest-neighbour walks of length $k$ from $0$ to $s$ on $\mathbb Z$.
If a walk has $j$ down steps, it has $s+j$ up steps, so $k=s+2j$.
Conversely $j$ pairs of opposite steps followed by $s$ up steps give
a walk of each such length. By the displayed
formula, the step from $n$ up to $n+1$ has weight $(2n+1)/4$ and the
step from $n+1$ down to $n$ has weight $-(2n+1)/4$. Across each edge
$\{n,n+1\}$, a pair of opposite crossings therefore contributes
$-(2n+1)^2/16$, which is negative for every integer $n$. The difference
between the numbers of upward and downward crossings of this edge
is the total change of the indicator of the half-line $[n+1,\infty)$
along the walk. This change is one for $0\le n<s$ and zero otherwise.
Thus the $j$ pairs leave precisely $s$ upward crossings, all with
positive coefficients. Every walk has the same sign $(-1)^j$, and none
has zero weight. It follows that
$(-1)^j[\eta^{s+2j}]\Xi_s(\eta)>0$, and that coefficients of other
degrees vanish. Therefore, for $d\ge0$,
\[
 [\eta^{2s+2d}]\Xi_s^2
 =\sum_{j=0}^d[\eta^{s+2j}]\Xi_s\,[\eta^{s+2(d-j)}]\Xi_s .
\]
Each of the $d+1$ summands has strict sign $(-1)^d$, giving
\begin{equation}\label{eq:tower-fourier-sign}
 (-1)^d[\eta^{2s+2d}]\Xi_s(\eta)^2>0\qquad(d\ge0).
\end{equation}

We identify these coefficients with those of $U_s$. Write
\({}_uF_v(\boldsymbol a;\boldsymbol b;w)\) for the hypergeometric
series with upper parameters $\boldsymbol a=(a_1,\dots,a_u)$ and
lower parameters $\boldsymbol b=(b_1,\dots,b_v)$, none of the latter
a nonpositive integer. Its $j$-th term is
$\bigl(\prod_{l=1}^u(a_l)_j\bigr)w^j/
 \bigl(j!\prod_{l=1}^v(b_l)_j\bigr)$, starting with $j=0$.
Set $a=(2s+1)/4$, $\kappa_s=(1/2)_s/(2^ss!)$, and $\vartheta=\tanh \eta$.
For $|\vartheta|\le c<1$ the expansion
\[
 \mathcal G=(\cosh \eta)^{-1/2}\sum_{n\ge0}
        \frac{(1/2)_n}{n!}\vartheta^n\cos^n\phi
\]
is uniformly absolutely convergent, since $(1/2)_n/n!
=\prod_{j=1}^n(2j-1)/(2j)\le1$ and $\sum_n c^n<\infty$. Therefore
we can integrate term by term. Since
$\cos^n\phi=2^{-n}\sum_{l=0}^n\binom nl e^{\mathrm i(n-2l)\phi}$, the $s$-th Fourier coefficient
receives contributions only from the powers $n=s+2j$, $j\ge0$, and the coefficient of $e^{\mathrm i s\phi}$ in $\cos^{s+2j}\phi$ is
$2^{-s-2j}\binom{s+2j}{j}$. Hence
\[
 \Xi_s(\eta)=(\cosh \eta)^{-1/2}\sum_{j\ge0}\frac{(1/2)_{s+2j}\,\vartheta^{s+2j}}{2^{s+2j}\,j!\,(s+j)!}.
\]
The even and odd factors in the second rising factorial give
\begin{align*}
 (1/2)_{s+2j}&=(1/2)_s(s+1/2)_{2j},\\
 (s+1/2)_{2j}
 &=\prod_{l=0}^{j-1}(s+1/2+2l)(s+3/2+2l)
 =4^j(a)_j(a+1/2)_j .
\end{align*}
Using $(s+j)!=s!(s+1)_j$ and $4^j=2^{2j}$ gives
\[
 \Xi_s(\eta)=\kappa_s(\cosh \eta)^{-1/2}\vartheta^s
 {}_2F_1(a,a+\tfrac12;s+1;\vartheta^2)
 =\kappa_s(\sinh \eta)^s{}_2F_1(a,a;s+1;-\sinh^2\eta).
\]
The second equality uses Pfaff's transformation
\[
 {}_2F_1(a,b;c;x)=(1-x)^{-a}{}_2F_1(a,c-b;c;x/(x-1)).
\]
With $b=a+\tfrac12$, $c=s+1$ and $x=\vartheta^2$ we have
$c-b=a$, $1-x=(\cosh\eta)^{-2}$ and $x/(x-1)=-\sinh^2\eta$.
The resulting prefactor is
$\kappa_s(\cosh\eta)^{2a-1/2}\vartheta^s=\kappa_s(\sinh\eta)^s$
because $2a=s+\tfrac12$. Clausen's square identity in these parameters is
\[
 {}_2F_1(a,a;2a+\tfrac12;w)^2
 ={}_3F_2(2a,2a,2a;4a,2a+\tfrac12;w).
\]
Substitute $w=-\sinh^2\eta$, $4a=2s+1$ and $2a+1/2=s+1$ to obtain
\begin{equation}\label{eq:tower-clausen}
 \Xi_s(\eta)^2=\kappa_s^2(\sinh \eta)^{2s}
 \sum_{j\ge0}\frac{(s+1/2)_j^3(-\sinh^2\eta)^j}
 {j!(2s+1)_j(s+1)_j}.
\end{equation}
Both transformations hold as convergent identities near the origin
\cite[formulas 15.8.1 and 16.12.2]{DLMF}. Appendix~\ref{sec:special-identities} derives the identities in the parameters used here.

For a formal series define
$\mathcal Z(\sum_{k\ge0}c_k z^k)=\sum_{k\ge0}c_k \eta^{2k}/(2k)!$.
For $k\ge0$ one has
\[
 \mathcal Z\!\left(\frac{z^k}{\prod_{i=1}^k(1-4i^2z)}\right)
 =\frac{(\sinh \eta)^{2k}}{(2k)!}.
\]
Indeed, put $g_k(z)=z^k/\prod_{i=1}^k(1-4i^2z)$ and
$f_k(\eta)=(\sinh \eta)^{2k}/(2k)!$. Then $g_0=f_0=1$. For $k>0$, the identity
$(1-4k^2z)g_k=zg_{k-1}$ says that the coefficients satisfy
$[z^{n+1}]g_k-4k^2[z^n]g_k=[z^n]g_{k-1}$ and $[z^0]g_k=0$; since $(d^2/d\eta^2)\,\eta^{2n+2}/(2n+2)!=\eta^{2n}/(2n)!$, this gives
$(d^2/d\eta^2-4k^2)\mathcal Z(g_k)=\mathcal Z(g_{k-1})$, and $\mathcal Z(g_k)$ is even with value $0$ at $\eta=0$. On the other side,
\begin{align*}
 f_k''&=\frac{2k}{(2k)!}
  \left((2k-1)(\sinh\eta)^{2k-2}\cosh^2\eta+(\sinh\eta)^{2k}\right)\\
 &=\frac{(\sinh\eta)^{2k-2}}{(2k-2)!}+4k^2 f_k
 =f_{k-1}+4k^2 f_k .
\end{align*}
Both functions are even, vanish at zero for $k\ge1$ and satisfy the
same recursion, which determines successive coefficients. Induction on
$k$ proves $\mathcal Z(g_k)=f_k$. Now $z^sU_s(z)=\sum_{j\ge0}b_{s,j}g_{s+j}(z)$,
and at any fixed degree this sum is finite after coefficient extraction.
Since $(2s+2j)!/(2s)!=4^j(s+1/2)_j(s+1)_j$, we obtain
\begin{align*}
 (2s)!\,\mathcal Z(z^sU_s(z))
 &=\sum_{j\ge0}\frac{(2s)!\,b_{s,j}}{(2s+2j)!}(\sinh\eta)^{2s+2j}\\
 &=(\sinh\eta)^{2s}\sum_{j\ge0}
 \frac{(s+1/2)_j^3(-\sinh^2\eta)^j}{j!(2s+1)_j(s+1)_j}.
\end{align*}
Also $\kappa_s=(2s)!/(2^{3s}(s!)^2)$, hence $(2s)!\kappa_s^2=L_s$.
Comparison with \eqref{eq:tower-clausen} gives
\[
 \Xi_s^2=\mathcal Z(z^s\mathcal A_s(z)),\qquad
 [z^d]\mathcal A_s=(2s+2d)!\,[\eta^{2s+2d}]\Xi_s^2 .
\]
By \eqref{eq:tower-fourier-sign} the latter coefficient has sign
$(-1)^d$. Finally, with $D=m-s-r\ge0$,
\[
 (-1)^D K_{m;s,r}
 =\sum_{j=0}^{D}\bigl((-1)^j[z^j]\mathcal A_s\bigr)
                 \bigl((-1)^{D-j}[z^{D-j}]\mathcal A_r\bigr)>0.
\]
\end{proof}

\begin{corollary}[Exact support and exceptional primes]
\label{cor:rational-failure}
Let $m\ge1$, let $p$ be an odd prime, and put $h=(p-1)/2$.
Among the classes with $2x-1$ a nonzero square and
$x\not\equiv-1/2\pmod p$, the moment is nonzero modulo $p^2$ exactly on
the disks $X_s+p\Zp$ with
\[
 1\le s\le\min\{h,\lfloor m/2\rfloor\},\qquad
 p\nmid(2s^2+1)\operatorname{num}(K_{m,s}),
\]
where $\operatorname{num}$ denotes the numerator in lowest terms.
For $p>4m$ these are exactly the failures in Sun's Conjecture~4.1.
For each fixed $m$, all $\lfloor m/2\rfloor$ classes are failures
for every sufficiently large prime.
\end{corollary}

\begin{proof}
Represent a split class by $X_s$, $0\le s\le h$. The relations
\[
 2X_s-1=4s^2,\qquad X_s-1/2=2s^2,\qquad X_s+1/2=2s^2+1
\]
show that the discriminant is nonzero exactly for $s\ge1$, which
also excludes $1/2$. The remaining exclusion is $p\mid2s^2+1$.
If $1\le r<s\le h$, then $0<s-r\le s+r<p$, so
$X_s-X_r=2(s-r)(s+r)$ is a unit and the disks are disjoint.
For $x\equiv X_s\pmod p$, Theorem~\ref{thm:rational-table} gives
\[
 \M_{p,m}(x)\equiv p[z^{m-2s}]\mathcal A_s(z)^2=pK_{m,s}\pmod{p^2}.
\]
If $2s>m$ the requested coefficient has negative index and is zero.
Otherwise write $K_{m,s}=a_s/b_s$ in lowest terms with $b_s>0$.
The series in \eqref{eq:intro-series} is dyadic, so $p\nmid b_s$
and $pK_{m,s}\in p^2\Zp$ is equivalent to $p\mid a_s$.
Combining these exclusions gives the product test in the statement.
By Theorem~\ref{thm:tower-sign}, each $a_s$ with $1\le s\le\lfloor m/2\rfloor$
is a nonzero integer. The product of the $(2s^2+1)a_s$ over this
fixed range is therefore nonzero, including the empty product at
$m=1$. Every prime $p>4m$ outside its finite set of prime divisors
has $h\ge\lfloor m/2\rfloor$ and retains every indicated class.
\end{proof}

At $x\equiv5/2\pmod p$ the full diagonal sequence is given by
$K_{m,1}=\tfrac1{64}[z^{m-2}]U_1(z)^2$ for every odd prime $p$
and every $m\ge0$. For example, expanding \eqref{eq:rational-series}
at $s=1$ uses $b_{1,0}=1$, $b_{1,1}=-27/4$ and
$b_{1,2}=16875/128$. The terms through $j=2$ are consequently
\[
 (1+4z+16z^2)-\frac{27}{4}z(1+20z)+\frac{16875}{128}z^2
 =1-\frac{11}{4}z+\frac{1643}{128}z^2\pmod{z^3}.
\]
At $m=4$ this yields
\[
 K_{4,1}=\frac1{64}\left(2\cdot\frac{1643}{128}+\frac{121}{16}\right)
 =\frac{2127}{4096}=\frac{3\cdot709}{4096},
 \qquad K_{4,2}=L_2^2=\left(\frac{27}{128}\right)^2.
\]
Both admissibility factors $3,9$ are units for $p>16$. The number
$709$ has remainders $1,1,4,2,5,7,12,6,19$ upon division by
$2,3,5,7,11,13,17,19,23$, respectively, the primes up to $\sqrt{709}$.
Thus both classes $5/2$ and $17/2$ are failures for $p>16$ except
at $p=709$, when only $17/2$ remains.

For a rational function $f$ let $\operatorname*{Res}_{X=u}f$
denote the coefficient of $(X-u)^{-1}$ in its Laurent expansion at
$u$, with value zero when $f$ is regular there.
\begin{corollary}[Poles of the rational moment functions]\label{cor:rational-poles}
For every $m\ge0$, the rational function $\rho_m$ from
\eqref{eq:nonsplit-rho} is regular at $X_0=1/2$ with
$\rho_m(X_0)=K_{m,0}$. Its reduced monic denominator over $\Q$ is
\begin{equation}\label{eq:rational-poles}
 \prod_{s=1}^{\lfloor m/2\rfloor}(X-X_s),\qquad
 \operatorname*{Res}_{X=X_s}\rho_m(X)=4s^2 K_{m,s}
  \quad(1\le s\le\lfloor m/2\rfloor).
\end{equation}
At infinity,
\begin{equation}\label{eq:rho-infinity}
 \rho_m(X)=(-1)^m2^{-m}\binom{2m}{m}X^m\bigl(1+o(1)\bigr)
 \qquad(X\to\infty),
\end{equation}
so for $m\ge1$ the pole at infinity has order $m$ and the reduced
numerator of $\rho_m$ has degree $m+\lfloor m/2\rfloor$.
\end{corollary}
\begin{proof}
A contribution to $C_{m,0}(t)$ follows a path of $m$ increments from
$\{-1,0,1\}$ starting and ending at zero. Visiting $k$ requires at
least $|k|$ steps to reach $k$ and $|k|$ to return. Thus every
possible denominator $2t+1+2k$ has $|k|\le\lfloor m/2\rfloor$.
At $2t+1=-2k$ one has $\xi(t)=(4k^2+1)/2=X_{|k|}$. Conversely
every finite pole in $X$ would give a pole at each root of
$\xi(t)=X$ in an algebraic closure, since the numerator and denominator
in reduced form do not vanish at the same point. Thus the only
candidates are $X_s$ for $0\le s\le\lfloor m/2\rfloor$.

For the behavior at infinity the coefficients of a step from position
$k$ satisfy, as $t\to\infty$,
\begin{align*}
 \frac{\alpha(t+k)}{t^2}
 &=\frac{(1+(k+1)/t)^3}{1+(k+1/2)/t}=1+O(t^{-1}),\\
 \frac{\beta(t+k)}{t^2}
 &=\frac{(1+k/t)^3}{1+(k+1/2)/t}=1+O(t^{-1}),\\
 \frac{\gamma(t+k)}{t^2}
 &=-2(1+k/t)(1+(k+1)/t)-t^{-2}=-2+O(t^{-1}).
\end{align*}
Associate powers $w, w^{-1},1$ to increments $+1,-1,0$ respectively.
The constant coefficient then selects closed paths, giving
\[
 [w^0](w+w^{-1}-2)^m=[w^m](w-1)^{2m}
 =(-1)^m\binom{2m}{m}\ne0.
\]
Only finitely many paths occur for fixed $m$. Thus
$C_{m,0}(t)=(-1)^m\binom{2m}{m}t^{2m}(1+O(t^{-1}))$. Since
$\xi(t)=2t^2(1+O(t^{-1}))$, \eqref{eq:nonsplit-rho} gives
\eqref{eq:rho-infinity}. In particular $\rho_m$ is not the zero function.

Write $\rho_m=N_m/D_m$ in lowest terms over $\Q$, with $D_m$ monic.
Choose $A,B\in\Q[X]$ with $A N_m+B D_m=1$ by the Euclidean algorithm.
Discard the finitely many primes dividing denominators of coefficients
in these four polynomials or the numerator of the leading coefficient
of $N_m$. For all remaining odd primes $p>m$ the degrees are preserved
and the same identity prevents a common factor after reduction. The
candidates also stay distinct since $X_s-X_r=2(s-r)(s+r)$ and
$0<s+r\le m$ for distinct indices. By \eqref{eq:nonsplit-global},
multiplying
$\rho_m$ by $1-(2X-1)^h$ gives a polynomial modulo $p$. The factor
has value $1$ at $X_0$ and a simple zero at each $X_s$ for $s\ge1$,
because its derivative at $X_s$ is
$-2h(4s^2)^{h-1}\equiv(4s^2)^{-1}\pmod p$. Indeed,
$-2h=1-p$ and $(4s^2)^h=(2s)^{p-1}\equiv1\pmod p$. For the primes chosen, the
order of the pole of $\rho_m$ at each candidate point over $\Q$ equals
the order of the pole of its reduction there, because the candidate
points stay distinct and the reduced numerator and denominator stay
coprime. Hence $\rho_m$ is regular
at $X_0$ and has at most simple poles at the other candidate points
over $\Q$. At $X_0$ the multiplier is one. At $X_s$ for $s\ge1$,
write $D(X)=1-(2X-1)^h$ and let $R$ be the residue of $\rho_m$ there.
Since $\rho_m=R/(X-X_s)+f(X)$ with $f$ regular at $X_s$, cancellation gives
\[
 (D\rho_m)(X_s)
 =R\left.\frac{D(X)-D(X_s)}{X-X_s}\right|_{X=X_s}+D(X_s)f(X_s)
 =R D'(X_s)\qquad\text{in }\Fp .
\]
Here the calculation is in $\Fp(X)$ after reduction, so $D(X_s)=0$.
Combining this with Theorem~\ref{thm:rational-table} yields
\[
 \rho_m(X_0)\equiv K_{m,0},\qquad
 (4s^2)^{-1}\operatorname*{Res}_{X=X_s}\rho_m(X)
                 \equiv K_{m,s}\pmod p\quad(s\ge1).
\]
The differences of the two sides are fixed rational numbers. A
nonzero difference can vanish modulo only the finitely many primes
dividing its numerator, so both congruences give equalities in $\Q$.
Theorem~\ref{thm:tower-sign} gives $K_{m,s}\ne0$ throughout the stated
range, so every listed pole occurs.
Finally \eqref{eq:rho-infinity} gives $\deg N_m-\deg D_m=m$.
Since $\deg D_m=\lfloor m/2\rfloor$, the numerator has degree
$m+\lfloor m/2\rfloor$.
\end{proof}

The table also answers the inverse question raised by the failures of
Sun's monomial congruence. For a polynomial
$F(Y)=\sum_{j=0}^{d}f_jY^j$ and $s,r\ge0$ put
\[
 \Gamma_{s,r}(F)=\sum_{j=s+r}^{d}f_j K_{j;s,r},
\]
with an empty sum equal to zero. Recall from Section~\ref{sec:nonsplit-moments}
that $\M_p(F;x,y)$ is the moment with weight $(2n+1)F((2n+1)^2)$
and $\M_p(F;x)=\M_p(F;x,x)$.

\begin{corollary}[All polynomial weights giving Sun's vanishing on admissible classes]
\label{cor:inverse-admissible-weights}
Fix $d\ge0$. At an odd prime $p$ put $h=(p-1)/2$ and set
\[
 I_{p,d}=\{1\le s\le\min(h,\lfloor d/2\rfloor):p\nmid 2s^2+1\}.
\]
For $F\in\Zp[Y]$ of degree at most $d$,
the congruence $\M_p(F;x)\equiv0\pmod{p^2}$ for every admissible $x$
imposes exactly $|I_{p,d}|$ independent linear conditions on
$(\overline f_0,\ldots,\overline f_d)\in\Fp^{d+1}$. The conditions are
\[
 \Gamma_{s,s}(F)\equiv0\pmod p\qquad(s\in I_{p,d}).
\]
For $F\in\Q[Y]$ of degree at most $d$, the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item the diagonal congruence holds on every admissible class for
infinitely many odd primes at which $F$ has integral coefficients;
\item it holds at every odd prime at which $F$ has integral coefficients;
\item $\Gamma_{s,s}(F)=0$ in $\Q$ for $1\le s\le\lfloor d/2\rfloor$;
\item $\rho_{[F]}(X):=\sum_{j=0}^d f_j\rho_j(X)$ belongs to $\Q[X]$.
\end{enumerate}
This space has dimension $d+1-\lfloor d/2\rfloor$ over $\Q$. If
one requires the congruence for all pairs of independently chosen
admissible $x,y$ at infinitely many such primes, the solutions are
exactly the polynomials $F(Y)=a+bY$ of degree at most $d$.
\end{corollary}
\begin{proof}
Linearity and Theorem~\ref{thm:rational-table} give
$\M_p(F;x,y)\equiv p\Gamma_{s,r}(F)\pmod{p^2}$ for
$x\equiv X_s$, $y\equiv X_r\pmod p$, with $0\le s,r\le h$.
An admissible diagonal class has $1\le s\le h$ and $p\nmid 2s^2+1$.
For $2s>d$ its functional is identically zero. For the remaining
indices the coefficient of $f_{2s}$ in $\Gamma_{s,s}$ is
$K_{2s,s}=L_s^2$, and every coefficient of $f_j$ for $j<2s$ is zero.
Here $L_s=((2s)!)^3/(2^{6s}(s!)^4)$ is a unit since $2s\le p-1$.
On columns $2s$ with $s\in I_{p,d}$, in increasing order, the matrix
of these equations is therefore upper triangular with nonzero diagonal.
This proves the fixed-prime rank, including the case of an empty index set.

Suppose \textup{(i)} holds, and fix $1\le s\le\lfloor d/2\rfloor$.
All but finitely many of the primes in \textup{(i)} exceed $2s$ and
do not divide $2s^2+1$. For each of them the fixed-prime criterion
makes the rational number $\Gamma_{s,s}(F)$ zero modulo $p$.
A nonzero rational number has only finitely many prime divisors
of its numerator, proving \textup{(iii)}. The fixed-prime criterion
also gives \textup{(iii)}$\Rightarrow$\textup{(ii)}; excluding the
finitely many denominator primes gives \textup{(ii)}$\Rightarrow$\textup{(i)}.
By Corollary~\ref{cor:rational-poles} the only possible finite poles
of $\rho_{[F]}$ are simple, at the distinct $X_s$ for
$1\le s\le\lfloor d/2\rfloor$. The residue at $X_s$ is
$4s^2 \Gamma_{s,s}(F)$, which proves the equivalence with \textup{(iv)}.
Over $\Q$ the same triangular matrix has a nonzero diagonal for
all these $s$. Explicitly, choose the constant and odd coefficients
freely, and compute the even ones in descending order by
\[
 f_{2s}=-L_s^{-2}\sum_{j=2s+1}^d f_j K_{j,s}.
\]
This gives the dimension and all solutions.

For the bilinear assertion, if $F$ is affine then $s+r\ge2$ on
every admissible pair, so $\Gamma_{s,r}(F)=0$. Conversely, let $D\ge2$
be the exact degree and choose $s=1$, $r=D-1$. For every sufficiently
large prime both centers are admissible and at most $h$ in index.
At these indices $\Gamma_{1,D-1}(F)=f_D L_1 L_{D-1}\ne0$.
Outside the finitely many primes dividing its numerator or denominator
this gives a nonzero moment modulo $p^2$, contradicting vanishing
at infinitely many primes.
\end{proof}

For instance take $F(Y)=2Y^3+11Y^2$. The only potentially
nonzero diagonal constraint is
\[
 \Gamma_{1,1}(F)=2 K_{3,1}+11K_{2,1}
 =2(-11/128)+11/64=0.
\]
Hence the diagonal congruence holds at every odd prime. At
$(X_1,X_2)$ the value is
$\Gamma_{1,2}(F)=2 L_1L_2=2(1/8)(27/128)=27/512$,
nonzero modulo every prime $p>3$. Both centers are admissible at these primes.

\subsection{Simultaneous vanishing at a fixed prime}\label{sec:simultaneous}
The exceptional primes in Theorem~\ref{thm:classification} concern one
particular center. We now determine when \emph{every} admissible center
gives zero. The following statement includes arbitrarily large moment
parameters for each fixed prime.

\begin{theorem}[Simultaneous vanishing on the admissible classes]\label{thm:simultaneous}
Let $p\ge5$ be prime, $h=(p-1)/2$, and $m\ge1$. Then
\[
 \M_{p,m}(x)\equiv0\pmod{p^2}\quad\text{for every admissible }x
 \quad\Longleftrightarrow\quad
 \begin{cases}
 m\equiv1\pmod{ph},&p\ne11,\\
 m\equiv1\text{ or }3\pmod{55},&p=11.
 \end{cases}
\]
For $p=3$ the set of admissible classes is empty.
At $m=0$ simultaneous vanishing holds at every odd prime,
since $K_{0,s}=0$ for $s\ge1$.

In Sun's range, for \emph{each} $m\ge2$ and \emph{each} prime $p>4m$
there is an admissible $X_s$ with $\operatorname{ord}_p(\M_{p,m}(X_s))=1$.
Writing $a=\lfloor m/2\rfloor$, at least one of $s=a,a-1$ works
among the positive indices, except for $(m,p)=(42,883)$, when $s=19=a-2$ works.
\end{theorem}

\begin{proof}
For $1\le s\le h$, call $s$ a witness at degree $d$ if
$p\nmid 2s^2+1$ and $K_{d,s}\not\equiv0\pmod p$.
By Corollary~\ref{cor:rational-failure}, these indices give precisely the
admissible disks on which the valuation is one.

\smallskip
\noindent\emph{Step 1. The largest candidate for $2\le d<p$.}
Write $a=\lfloor d/2\rfloor$. Since $K_{d,s}=0$ for $2s>d$,
the largest possible index is $a$. By Theorem~\ref{thm:classification}
and \eqref{eq:rational-table},
\[
 K_{d,a}\equiv L_a^2
 \begin{cases}
  1,&d=2a,\\
  -d(d^2+2)/6,&d=2a+1
 \end{cases}
 \pmod p.
\]
The coefficient $L_a$ is a unit since $2a\le d<p$. Moreover
$2(2a^2+1)=(2a)^2+2$ is twice the admissibility factor. Hence
$a$ fails to be a witness precisely under the following conditions:
\[
 \begin{array}{ll}
 p\mid d^2+2,& d\text{ even},\\
 p\mid d^2+2\quad\text{or}\quad p\mid(d-1)^2+2,& d\text{ odd}.
 \end{array}
\]
At $d=2$ the obstruction would be $p\mid6$, impossible for $p\ge5$.
At $d=3$ the possible divisors are those of $11$ or $6$, so only
$p=11$ remains. Then $a=1$ is the only candidate. For $d\ge4$,
failure of the largest candidate forces $p\ge11$. Indeed,
for $p=5$ the only degree to test is $4$, and for $p=7$ they are $4,5,6$.
The relevant integers are $18,27,38$, none divisible by $5$ or $7$.

\smallskip
\noindent\emph{Step 2. The next candidate.}
Assume $d\ge4$ and $a$ fails. Put $s=a-1\ge1$. This index is admissible.
Indeed, if $p\mid (2a)^2+2$, then
$(2a)^2-(2a-2)^2=4(2a-1)\not\equiv0\pmod p$.
The remaining possibility is odd $d$ with $p\mid d^2+2$.
If also $p\mid(d-3)^2+2$, subtraction gives $p\mid 3(2d-3)$.
As $p\ge11$, this forces $2d\equiv3$ and
$4(d^2+2)\equiv9+8=17\pmod p$. Thus $p=17$ and
$2d=3$ or $2d=3+17$ because $0<d<p$. The first equality is impossible
and the second gives $d=10$, contradicting the parity of $d$.

For $s=a-1$ we have $d-2s=2$ in even degree and $d-2s=3$ in odd
degree. Hence $K_{d,s}/L_s^2=[z^{d-2s}]U_s^2$ needs only terms
through degree three. For $n,j\ge0$ put
\[
 H_{n,j}^*= [z^j]\prod_{i=1}^n(1-4i^2z)^{-1},\qquad
 \mathsf u_j(s)=[z^j]U_s(z)=\sum_{i=0}^j b_{s,i}H_{s+i,j-i}^* .
\]
Here $H_{n,0}^*=1$, $H_{0,j}^*=0$ for $j>0$, and multiplication by
$1-4n^2z$ gives $H_{n,j}^*=H_{n-1,j}^*+4n^2H_{n,j-1}^*$ for $n,j\ge1$.
In particular
\begin{align*}
 H_{n,1}^*&=2n(n+1)(2n+1)/3,\\
 H_{n,2}^*&=2n(n+1)(n+2)(2n+1)(2n+3)(5n-1)/45,\\
 H_{n,3}^*&=4n(n+1)(n+2)(n+3)(2n+1)(2n+3)(2n+5)\\
 &\hspace{16mm}{}\cdot(35n^2-21n+4)/2835 .
\end{align*}
To verify the formulas, let $\mathsf{J}^{\rm sum}_j(n)$ denote the displayed polynomial
for $H_{n,j}^*$ and put $\mathsf{J}^{\rm sum}_0=1$. Subtracting the value at $n-1$
and factoring gives
\begin{align*}
 \mathsf{J}^{\rm sum}_{1}(n)-\mathsf{J}^{\rm sum}_{1}(n-1)&=\tfrac{2n}3((n+1)(2n+1)-(n-1)(2n-1))=4n^2,\\
 \mathsf{J}^{\rm sum}_{2}(n)-\mathsf{J}^{\rm sum}_{2}(n-1)&=\tfrac{2n(n+1)(2n+1)}{45}\cdot60n^2,\\
 \mathsf{J}^{\rm sum}_{3}(n)-\mathsf{J}^{\rm sum}_{3}(n-1)&=\tfrac{4n(n+1)(n+2)(2n+1)(2n+3)}{2835}
                      \cdot126n^2(5n-1).
\end{align*}
The last two factors are obtained from
\begin{align*}
 &(n+2)(2n+3)(5n-1)-(n-1)(2n-1)(5n-6)=60n^2,\\
 &(n+3)(2n+5)(35n^2-21n+4)\\
 &\hspace{10mm}{}-(n-1)(2n-1)(35n^2-91n+60)=126n^2(5n-1).
\end{align*}
Thus $\mathsf{J}^{\rm sum}_j(n)-\mathsf{J}^{\rm sum}_{j}(n-1)=4n^2\mathsf{J}^{\rm sum}_{j-1}(n)$ for $j=1,2,3$ and
$\mathsf{J}^{\rm sum}_{j}(0)=0$ at these three indices. The recurrence determines
$H_{n,j}^*$ uniquely.
From \eqref{eq:rational-inputs}, $b_{s,0}=1$ and
\[
 \frac{b_{s,i}}{b_{s,i-1}}=-\frac{(2s+2i-1)^4}{4i(2s+i)}
 \quad (i\ge1).
\]
With $b_i=b_{s,i}$ and $\mathsf u_i=\mathsf u_i(s)$ locally, this gives
\begin{align*}
 \mathsf u_1&=H_{s,1}^*+b_1, &
 b_1&=-(2s+1)^3/4,\\
 \mathsf u_2&=H_{s,2}^*+b_1H_{s+1,1}^*+b_2, &
 b_2&=-b_1(2s+3)^4/(16(s+1)),\\
 \mathsf u_3&=H_{s,3}^*+b_1H_{s+1,2}^*+b_2H_{s+2,1}^*+b_3, &
 b_3&=-b_2(2s+5)^4/(12(2s+3)).
\end{align*}
For an explicit simplification put $w=2s+1$. Substituting
$s=(w-1)/2$ and clearing denominators in the preceding three sums gives
\begin{align*}
 12\mathsf u_1&=2w(w^2-1)-3w^3=-w(w^2+2),\\
 1440(w+1)\mathsf u_2&=w(w+2)\mathsf{N}_2(w),\\
 362880(w+1)\mathsf u_3&=-w(w+2)(w+4)\mathsf{N}_3(w),
\end{align*}
where the polynomials in these two numerators are
\begin{align*}
 \mathsf{N}_2(w)&=5w^5+22w^4+48w^3+44w^2+52w+84,\\
 \mathsf{N}_3(w)&=35w^7+392w^6+1790w^5+4028w^4\\
 &\qquad{}+5276w^3+5588w^2+3672w+11160 .
\end{align*}
For the even case $w=d-1$, and for the odd case $w=d-2$.
To display the convolution without denominators define
\begin{align*}
 \mathsf{R}_{\rm ev}(D)&=10D^6-23D^5+77D^4-118D^3+132D^2+45D+45,\\
 \mathsf{R}_{\rm odd}(D)&=70D^8-623D^7+3170D^6-10550D^5+23588D^4\\
 &\hspace{10mm}{}-35312D^3+36280D^2-18720D+16272 .
\end{align*}
Indeed, the terms $2\mathsf u_2,\mathsf u_1^2$ at $w=D-1$, after multiplication by
$720D/(D-1)$, and $2\mathsf u_3,2\mathsf u_1\mathsf u_2$ at $w=D-2$, after multiplication by
$-90720(D-1)/(D(D-2))$, give respectively
\begin{align*}
 \mathsf{R}_{\rm ev}(D)&=(D+1)\mathsf{N}_2(D-1)+5D(D-1)((D-1)^2+2)^2,\\
 2\mathsf{R}_{\rm odd}(D)&=(D+2)\mathsf{N}_3(D-2)
       +21(D-2)((D-2)^2+2)\mathsf{N}_2(D-2).
\end{align*}
The additional factor $2$ in the second line clears the denominator
$362880/(2\cdot90720)=2$ of its first term.
Since $\mathsf u_0=1$, convolution now gives
\[
 \frac{K_{d,s}}{L_s^2}=
 \begin{cases}
  2\mathsf u_2+\mathsf u_1^2=\dfrac{(d-1)\mathsf{R}_{\rm ev}(d)}{720d},&d\text{ even},\\[5pt]
  2\mathsf u_3+2\mathsf u_1\mathsf u_2=-\dfrac{d(d-2)\mathsf{R}_{\rm odd}(d)}{90720(d-1)},&d\text{ odd}.
 \end{cases}
\]
The prefactors and $L_s$ are units since $p\ge11$,
$4\le d<p$ and $90720=2^5\cdot3^4\cdot5\cdot7$.
All the simplifications above were in $\Q$. Reduction of the final
formula only requires the denominators in the corresponding parity case.

\smallskip
\noindent\emph{Step 3. Simultaneous failure of the first two choices.}
For a polynomial $\sum_i c_i D^i$ its remainder modulo $D^2+2$
is $\sum_i c_{2i}(-2)^i+D\sum_i c_{2i+1}(-2)^i$.
For $\mathsf{R}_{\rm ev}$ the constant is $45-264+308-80=9$ and the linear
coefficient is $45+236-92=189$. For the shifted polynomial,
binomial expansion gives
\begin{align*}
 \mathsf{R}_{\rm odd}(1+D)&=70D^8-63D^7+769D^6-693D^5+1483D^4\\
 &\quad{}-945D^3+2799D^2+4725D+14175 .
\end{align*}
The respective constant and linear coefficients in the remainders for $\mathsf{R}_{\rm odd}(D)$
and $\mathsf{R}_{\rm odd}(1+D)$ are $(13824,14688)$ and $(9477,4347)$.
Consequently
\begin{align*}
 \mathsf{R}_{\rm ev}(D)&\equiv 9(21D+1),&
 \mathsf{R}_{\rm odd}(D)&\equiv864(17D+16),\\
 \mathsf{R}_{\rm odd}(1+D)&\equiv27(161D+351)&&\pmod{D^2+2}.
\end{align*}
If $D^2\equiv-2$ and $AD+B\equiv0\pmod p$, multiplication by
$B-AD$ shows $p\mid B^2+2A^2$. The three integers here are
\[
 1+2\cdot21^2=883,\qquad 16^2+2\cdot17^2=6\cdot139,\qquad
 351^2+2\cdot161^2=11\cdot15913.
\]
For clarity the last norm is $123201+51842=175043=11\cdot15913$.
To certify primality of $139,883,15913$ we use orders of $2$.
For each $N$ and prime $q$ shown, the columns give
$v=2^{(N-1)/q}\bmod N$, the inverse of $v-1$ modulo $N$,
and the exact power of $q$ dividing $N-1$.
\[
 \begin{array}{r|r|r|r|r}
 N&q&v&(v-1)^{-1}&q^{\operatorname{ord}_q(N-1)}\\ \hline
 139&23&64&64&23\\
 883&7&707&439&49\\
 15913&13&9918&12508&13\\
 15913&17&13149&13680&17
 \end{array}
\]
For the last column use $138=6\cdot23$, $882=18\cdot49$ and
$15912=72\cdot13\cdot17$. To check the powers by successive squaring,
start with $z_0=2$ and $z_{i+1}=z_i^2\bmod N$. For an exponent
$\sum_{i\in I}2^i$, multiply $z_i$ for $i\in I$. Repeat with $z_0=v$
for $v^q$. Here are the two products, reduced modulo the indicated $N$,
and the integer $((v-1)w-1)/N$ where $w$ is the proposed inverse.
\begingroup\small
\[
 \begin{array}{r|r|l|l|r}
 N&(N-1)/q&2^{(N-1)/q}&v^q&((v-1)w-1)/N\\ \hline
 139&6&4\cdot16&64\cdot65\cdot55\cdot116&29\\
 883&126&4\cdot16\cdot256\cdot194\cdot550\cdot514&707\cdot71\cdot626&351\\
 15913&1224&256\cdot2451\cdot8200\cdot11286&9918\cdot6124\cdot12348&7795\\
 15913&936&256\cdot857\cdot8200\cdot7575\cdot14260&13149\cdot9747&11303
 \end{array}
\]
\endgroup
In every row $v^q\equiv1\pmod N$. For any prime divisor $\ell$ of $N$,
let $t$ be the order of $2$ modulo $\ell$. Then $t\mid N-1$ but
$t\nmid(N-1)/q$, since $v-1$ has an inverse modulo $\ell$.
Writing $N-1=q^j M$ with $q\nmid M$, a divisor of $N-1$ whose
$q$-part is at most $q^{j-1}$ divides $(N-1)/q$. Thus $q^j\mid t$.
By Fermat's theorem $t\mid\ell-1$, so $\ell-1$ is divisible by
the product of the last-column entries in the first table at $N$,
which exceeds $\sqrt N$.
Indeed $23^2=529>139$, $49^2=2401>883$ and
$(13\cdot17)^2=48841>15913$. This rules out a prime divisor at most $\sqrt N$.

For the first two linear congruences take $D=d$, and for the last
take $D=d-1$. Since $0<d<p$, the first gives $d=42$ at $p=883$,
the second $d=89$ at $p=139$, and the last gives $d=9$ at $p=11$
and $d=6621$ at $p=15913$. Indeed the corresponding values of $AD+B$
are $883$, $11\cdot139$, $149\cdot11$ and $67\cdot15913$, respectively.
In each case $A$ is invertible modulo the prime in question.
The quadratic conditions also hold, since the respective integers
$D^2+2$ are $2\cdot883$, $57\cdot139$, $6\cdot11$ and $2754\cdot15913$.

\smallskip
\noindent\emph{Step 4. A third witness for the four remaining pairs.}
Take $s=a-2$ and $j=d-2s$. We compute in $\Fp$ for $j=4$ or $5$.
The initial entries $H_{s,0}^*$ and $b_{s,0}$ are one. To compute
the other entries in the table, first put
\[
 \mathsf{T}_i(s)=\sum_{n=1}^s (4n^2)^i,\qquad
 J_s(z)=\prod_{n=1}^s(1-4n^2z)^{-1}.
\]
Logarithmic differentiation and the geometric series give
\[
 \frac{zJ_s'(z)}{J_s(z)}
 =\sum_{n=1}^s\frac{4n^2z}{1-4n^2z}
 =\sum_{i\ge1}\mathsf{T}_i(s)z^i,\qquad
 lH_{s,l}^*=\sum_{i=1}^l H_{s,l-i}^*\mathsf{T}_i(s).
\]
For $p=11$ use $\mathsf{T}_i(2)=4^i+16^i$. In the other three rows use
\[
 \mathsf{T}_i(s)=4^i\frac{B_{2i+1}(s+1)-B_{2i+1}(1)}{2i+1},
\]
by summing $B_k(n+1)-B_k(n)=kn^{k-1}$ from the generating series.
The needed indices satisfy $2i+1\le11<p$ in those rows. The Bernoulli
recursion up to index $11$ divides only by integers at most $12$.
This gives, in row order, the following tuples of power sums:
\[
 \begin{array}{r|l}
 p&(\mathsf{T}_i(s))_{i=1}^j\\ \hline
 883&(167,471,648,715)\\
 11&(9,8,2,1,2)\\
 139&(36,135,20,134,14)\\
 15913&(10566,2524,7012,4199,6246)
 \end{array}
\]
For instance at $p=883$, $H_{19,1}^*\equiv167$ and
$2H_{19,2}^*\equiv167^2+471\equiv104$, so $H_{19,2}^*\equiv52$.
For $b_{s,i}$ use the ratio in Step~2 as a multiplication rule
starting at $i=1$. Its denominator is invertible since
$i\le j<p$ and $2s+i\le d<p$.
\begingroup\small
\[
\begin{array}{r|r|r|l|l}
 d&p&s&(H_{s,i}^*)_{i=1}^j&(b_{s,i})_{i=1}^j\\ \hline
 42&883&19&(167,52,485,183)&(402,609,222,411)\\
 9&11&2&(9,6,6,0,1)&(10,9,3,0,0)\\
 89&139&42&(36,90,112,89,44)&(29,41,76,21,37)\\
 6621&15913&3308&(10566,14549,8825,9761,7456)&(2388,2034,15150,4302,15846)
\end{array}
\]
\endgroup
To perform the convolution, first obtain the shifted entries from
$H_{s+l,i}^*=H_{s+l-1,i}^*+4(s+l)^2H_{s+l,i-1}^*$
in increasing order of $l$ and then of $i$ for each $l$.
For $p=883$ the rows of $b_{s,l}H_{s+l,i-l}^*$ are given below,
with zeros when $i<l$. The column sums give $\mathsf u_i(s)$.
\[
 \begin{array}{r|rrrrr}
 l\backslash i&0&1&2&3&4\\ \hline
 0&1&167&52&485&183\\
 1&0&402&402&88&230\\
 2&0&0&609&274&666\\
 3&0&0&0&222&432\\
 4&0&0&0&0&411\\ \hline
 \mathsf u_i(s)&1&569&180&186&156
 \end{array}
\]
For example the entry $230$ uses $H_{20,3}^*\equiv866$ and
$402\cdot866\equiv230$. The full list of sums and the resulting
square coefficients are
\[
\begin{array}{r|r|r|l|r}
 d&p&2s^2+1&(\mathsf u_i(s))_{i=1}^j&K_{d,s}/L_s^2\\ \hline
 42&883&723&(569,180,186,156)&672\\
 9&11&9&(8,3,2,0,1)&3\\
 89&139&54&(65,70,108,91,131)&107\\
 6621&15913&5354&(12954,3058,3846,10645,4532)&14243
\end{array}
\]
The last column is $2\mathsf u_4+2\mathsf u_1\mathsf u_3+\mathsf u_2^2$ for $j=4$ and
$2\mathsf u_5+2\mathsf u_1\mathsf u_4+2\mathsf u_2\mathsf u_3$ for $j=5$. The four substitutions give
\begin{align*}
 2\cdot156+2\cdot569\cdot186+180^2&\equiv672\pmod{883},\\
 2+2\cdot8\cdot0+2\cdot3\cdot2&\equiv3\pmod{11},\\
 2\cdot131+2\cdot65\cdot91+2\cdot70\cdot108&\equiv107\pmod{139},\\
 2\cdot4532+2\cdot12954\cdot10645+2\cdot3058\cdot3846
 &\equiv14243\pmod{15913}.
\end{align*}
The nonvanishing of both $2s^2+1$ and $K_{d,s}/L_s^2$ proves that
each row supplies a witness. For the pair in Sun's range we can also
restore the normalization. With $19!\equiv701$, $38!\equiv210$ and
$2^{114}\equiv31$ modulo $883$, we get
\[
 L_{19}\equiv\frac{210^3}{31\cdot701^4}\equiv\frac{96}{347}
 \equiv13\pmod{883},\qquad
 K_{42,19}\equiv672\cdot13^2\equiv544\pmod{883}.
\]
We have proved that in $2\le d<p$ the sole degree with simultaneous
vanishing is $d=3$ at $p=11$. Of the four rows only $(42,883)$
satisfies $p>4d$.

\smallskip
\noindent\emph{Step 5. Reduction of arbitrary positive degrees.}
Write $m=b+kh$ with $1\le b\le h$ and $k\ge0$.
Put $T=Y^h-1$. The binomial theorem gives, even for $k=0,1$,
\begin{align*}
 Y^m-(1-k)Y^b-kY^{b+h}
 &=Y^b\big((1+T)^k-1-kT\big)
 =Y^bT^2\sum_{i=2}^k\binom ki T^{i-2}.
\end{align*}
At $Y=(2n+1)^2$ the factor $T$ is divisible by $p$ when $n\ne h$,
by Fermat's theorem. At $n=h$ the factor $Y^b=p^{2b}$ is divisible
by $p^2$. Multiplication by $(2n+1)v_n(X_s)^2$ preserves this precision,
since $n<p$. Summing and applying Theorem~\ref{thm:rational-table} gives
\[
 0\equiv\M_{p,m}(X_s)-(1-k)\M_{p,b}(X_s)-k\M_{p,b+h}(X_s)
 \equiv p(K_{m,s}-(1-k)K_{b,s}-kK_{b+h,s})\pmod{p^2}.
\]
Division by $p$ leaves
\[
 K_{m,s}\equiv(1-k)K_{b,s}+kK_{b+h,s}\pmod p .
\]
The relation is affine in $k$, so two consecutive blocks of
$h$ degrees suffice for all positive degrees.
For $p\ge13$, put $d=b+h$. Then $2\le d<p$, and a witness from
Steps~1--4 has $2s\ge d-5>b$ since $h\ge6$. Hence $K_{b,s}=0$.
At this witness simultaneous vanishing gives
$0\equiv K_{m,s}\equiv k K_{b+h,s}$, forcing $k\equiv0\pmod p$.

For $p=5,7,11$ the following computations use $d=b+h$ in each row.
For $d=2s,2s+1$ the column $K_{d,s}/L_s^2$ uses the
two formulas of Step~1. For $p=11$, $b=3$, $s=3$, $d=8$, use Step~2:
$\mathsf{R}_{\rm ev}(8)\equiv3$ and $720\cdot8\equiv7$, so
$K_{8,3}/L_3^2\equiv 7\cdot3/7\equiv3\pmod{11}$.
\[
 \begin{array}{c|rrr|r|r|r}
 p&b&d&s&L_s&K_{d,s}/L_s^2&K_{d,s}\\ \hline
 5&1&3&1&2&2&3\\
 5&2&4&2&4&1&1\\
 7&1&4&2&3&1&2\\
 7&2&5&2&3&2&4\\
 7&3&6&3&6&1&1\\
 11&1&6&3&3&1&9\\
 11&2&7&3&3&1&9\\
 11&3&8&3&3&3&5\\
 11&5&10&5&10&1&1
 \end{array}
\]
Each listed index is admissible with $2s>b$, forcing $p\mid k$ as
before. For $(p,b)=(11,4)$, the two admissible rows $s=1,2$ give
\[
 \begin{pmatrix}K_{4,1}&K_{9,1}\\K_{4,2}&K_{9,2}\end{pmatrix}
 \equiv\begin{pmatrix}1&9\\5&4\end{pmatrix}\pmod{11}.
\]
From the calculation following Corollary~\ref{cor:rational-failure},
$K_{4,1}=2127/4096\equiv4/4=1$ and
$K_{4,2}=729/16384\equiv3/5\equiv5\pmod{11}$.
Step~4 gives $K_{9,2}\equiv3L_2^2\equiv3\cdot5\equiv4$.
For $K_{9,1}$ we need $\mathsf u_i(1)$ through $i=7$. Step~2 gives
$(b_{1,i})_{i=0}^7\equiv(1,7,8,4,3,0,0,0)\pmod{11}$.
The rows of $b_{1,l}H_{1+l,i-l}^*$ for $l\le4$ and their sums are
\[
 \begin{array}{r|rrrrrrrr}
 l\backslash i&0&1&2&3&4&5&6&7\\ \hline
 0&1&4&5&9&3&1&4&5\\
 1&0&7&8&9&9&0&7&8\\
 2&0&0&8&8&6&0&0&8\\
 3&0&0&0&4&7&0&0&0\\
 4&0&0&0&0&3&0&0&0\\ \hline
 \mathsf u_i(1)&1&0&10&8&6&1&0&10
 \end{array}
\]
Since $L_1^2\equiv5$, we obtain
$K_{9,1}\equiv5\cdot2(10+0+10+8\cdot6)\equiv9\pmod{11}$.
The determinant $4-45\equiv3\pmod{11}$ is nonzero.
Thus the vector $(1-k,k)^{\mathsf T}$ would have to vanish, contrary
to the sum of its entries being one.

It remains to take $k\equiv0\pmod p$. Then the residues reduce to
those at degree $b$. Corollary~\ref{cor:cubic} handles $b=1$,
and Steps~1--4 leave only $b=3$ at $p=11$ for $b\ge2$.
Since $p\mid k$ means exactly $m\equiv b\pmod{ph}$, this proves
the stated classification. At $p=3$ the only possible positive
index is $1$, excluded by $3\mid2\cdot1^2+1$.
\end{proof}

\begin{corollary}[Simultaneous conditions at several primes]\label{cor:common-primes}
Let $\mathcal P$ be a finite set of primes at least five. Put
\[
 L_0=\mathop{\rm lcm}_{p\in\mathcal P\setminus\{11\}}\bigl(p(p-1)/2\bigr),\qquad
 L_*=\mathop{\rm lcm}_{p\in\mathcal P}\bigl(p(p-1)/2\bigr),
\]
where an empty least common multiple is one and the entries in
both least common multiples are $p(p-1)/2$.
The positive parameters $m$ giving vanishing modulo $p^2$ on
every admissible class for each $p\in\mathcal P$ have natural density
\[
 \frac{1+\varepsilon}{L_*},\qquad
 \varepsilon=\begin{cases}
 1&11\in\mathcal P\text{ and }\gcd(L_0,55)=1,\\
 0&\text{otherwise}.
 \end{cases}
\]
For an infinite set of such primes the only positive parameter is one.
\end{corollary}
\begin{proof}
The conditions away from eleven in Theorem~\ref{thm:simultaneous}
say precisely $L_0\mid m-1$. The class $m\equiv1\pmod{L_*}$ always
works. There can only be an additional class when $11\in\mathcal P$,
in which case writing $m=1+L_0 j$ gives $L_0j\equiv2\pmod{55}$.
The greatest common divisor of $L_0$ and $55$ divides two exactly
when it is one. In this case $j\equiv2L_0^{-1}\pmod{55}$,
so we obtain one more class modulo $55L_0=L_*$. It differs from the
first modulo $55$. Each selected representative $1\le b\le L_*$
contributes $\lfloor(X+L_*-b)/L_*\rfloor$ integers up to $X\ge1$.
Dividing the sum by $X$ and taking the limit gives the claimed density.
For infinitely many primes, each $p\ne11$ in the set divides $m-1$.
A nonzero integer has only finitely many prime divisors, so $m=1$,
which satisfies every condition.
\end{proof}

\section{All odd moments on the residue disk of one}\label{sec:disc-lifts}

The coefficientwise divisibility in Lemma~\ref{lem:lift} makes the next
$p$-adic digit of $\M_{p,m}(1+pu)$ affine in $u$. We determine both
coefficients for every $m$ and odd prime $p$. 

For $d\ge0$ put
\[
 \Sigma_d(T)=\frac{2^d}{d+1}\{B_{d+1}(T+1/2)-B_{d+1}(1/2)\}\in\Q[T].
\]
The defining series gives $B_j(x+1)-B_j(x)=jx^{j-1}$ for $j\ge1$,
by subtracting the two generating functions to get $ue^{xu}$.
Thus $\Sigma_d(0)=0$, $\Sigma_d(T+1)-\Sigma_d(T)=(2T+1)^d$
and telescoping yields
\[
 \Sigma_d(N)=\sum_{n=0}^{N-1}(2n+1)^d\qquad(N\ge0).
\]
For even $a\ge2$ write $\ell_a=[T]\Sigma_a(T)$. Equivalently,
\begin{equation}\label{eq:disc-bernoulli}
 \ell_a=2^a B_a(1/2)=(2-2^a)B_a,
\end{equation}
with the Bernoulli polynomials of Section~\ref{sec:setting}.
Indeed, summing $e^{(2n+1)y}$ for $0\le n<N$ gives
\[
 \sum_{d\ge0}\Sigma_d(N)\frac{y^d}{d!}
 =\frac{e^y(e^{2Ny}-1)}{e^{2y}-1}.
\]
For fixed $d$ both coefficients of $y^d$ are polynomials in $N$.
Agreement at every nonnegative integer makes this an identity with
$N$ an indeterminate. Taking the coefficient of $N$ gives
\begin{align*}
 \sum_{d\ge0}[T]\Sigma_d(T)\frac{y^d}{d!}
 &=\frac{2ye^y}{e^{2y}-1}
 =\sum_{d\ge0}B_d(1/2)\frac{(2y)^d}{d!}\\
 &=\frac{2y}{e^y-1}-\frac{2y}{e^{2y}-1}
 =\sum_{d\ge0}(2-2^d)B_d\frac{y^d}{d!}.
\end{align*}
The second line uses $e^{2y}-1=(e^y-1)(e^y+1)$.

\begin{theorem}\label{thm:disc-lifts}
Let $p$ be an odd prime, $h=(p-1)/2$, $u\in\Zp$ and $r=2m+1$ with $m\ge0$.
For $r=1$ one has $\M_{p,0}(1+pu)\equiv p^2(1+u)\pmod{p^3}$.
For $r\ge3$, let $a$ be the least nonnegative residue of $r-1$ modulo
$p-1$.

If $a>0$, then $\ell_a\in\Zloc$ and
\begin{equation}\label{eq:disc-nonresonant}
 \M_{p,m}(1+pu)\equiv
 p^2 \ell_a\left(\frac{r(r-1)}{a}+(2r-a-1)u\right)\pmod{p^3}.
\end{equation}
If $a=0$, set $q=(r-1)/(p-1)$ and
$W_p=((p-1)!+1)/p$, the integer given by Wilson's theorem. Then
\begin{align}
 \M_{p,m}(1+pu)\equiv{}&rp(p-1)
   +p^2rq\left(W_p-\tfrac12 H_h\right)\notag\\
   &\quad+p^2\bigl(2r(1-H_h)-1\bigr)u\pmod{p^3}.
       \label{eq:disc-resonant}
\end{align}
\end{theorem}

\begin{proof}
Put $S_r=\Sigma_r(p)$ and $s_n=2n+1$. The recurrence for $v_n$ gives
$v_n(1)=1$ and $v_n'(1)=H_n$. Indeed
$(n+1)^3+n^3=(2n+1)(n(n+1)+1)$ and $v_0(1)=v_1(1)=1$, so induction
gives the constant sequence. Set $d_n=v_n'(1)$. Differentiating
\eqref{eq:vrec} and using the constant sequence gives, for $n\ge1$,
\begin{align*}
 (n+1)^3 d_{n+1}
 &= (2n+1)+((n+1)^3+n^3)d_n-n^3d_{n-1},\\
 (n+1)^3(d_{n+1}-d_n)-n^3(d_n-d_{n-1})&=2n+1 .
\end{align*}
Substituting $d_n=H_n$ gives $(n+1)^3/(n+1)-n^3/n=2n+1$
on the left, and $d_0=H_0=0$, $d_1=H_1=1$. The recurrence
determines the remaining derivatives.
Let $\delta_r=\M_{p,m}'(1)/p$. It lies in $\Zloc$ because
$\M_{p,m}/p$ has coefficients in $\Zloc$ by Lemma~\ref{lem:lift}.
Writing $\M_{p,m}(1+T)/p=\sum_i a_iT^i$ gives
$a_0=S_r/p$, $a_1=\delta_r$ and $a_i\in\Zloc$ for all $i$.
At $T=pu$ each term $p a_iT^i$ with $i\ge2$ is in $p^3\Zp$.
Thus
\begin{equation}\label{eq:disc-linear}
 \M_{p,m}(1+pu)\equiv S_r+p^2u\delta_r\pmod{p^3},
 \qquad p\delta_r=2\sum_{n=0}^{p-1}s_n^rH_n.
\end{equation}
The sum on the right of the second identity is obtained
termwise from $2v_n(1)v_n'(1)=2H_n$. If $r=1$ then
$\Sigma_1(T)=T^2$ and reversing the order of the finite sums gives
\begin{align*}
 p\delta_1
 &=2\sum_{j=1}^{p-1}\frac1j\sum_{n=j}^{p-1}(2n+1)
 =2\sum_{j=1}^{p-1}\frac{p^2-j^2}{j}\\
 &=2p^2H_{p-1}-p(p-1)\equiv p\pmod{p^2}.
\end{align*}
Thus $\delta_1\equiv1\pmod p$ and $S_1=p^2$ prove the first case.

Suppose $r\ge3$. Summing over $s=s_n$ and its reflection
$2p-s=s_{p-1-n}$ gives
\[
 2S_r=\sum_{n=0}^{p-1}\big(s_n^r+(2p-s_n)^r\big)
 \equiv 2rp\sum_{n=0}^{p-1}s_n^{r-1}
 -4p^2\binom r2\sum_{n=0}^{p-1}s_n^{r-2}\pmod{p^3}.
\]
Terms with three or more factors $2p$ are multiples of $p^3$.
Since $2$ is a unit, $s_n$ covers all residues modulo $p$. The
positive odd powers $s_n^{r-2}$ sum to zero modulo $p$ by pairing
opposite residues, with zero contributing zero. Division by $2$ gives
\begin{equation}\label{eq:disc-odd-sums}
 S_r\equiv rp\sum_{n=0}^{p-1}s_n^{r-1}\pmod{p^3}.
\end{equation}
For the derivative, expand each reciprocal with $1\le j<p$ and
sum the resulting congruences:
\begin{align*}
 \frac{1}{p-j}&=-\frac{1}{j}\frac{1}{1-p/j}
 \equiv-\frac1j-\frac p{j^2}\pmod{p^2},\\
 H_{p-1-n}&=H_{p-1}-\sum_{j=1}^n\frac1{p-j}
 \equiv H_{p-1}+H_n+pH_n^{(2)}\pmod{p^2}.
\end{align*}
Reflect the sum for $p\delta_r$, replacing $n$ by $p-1-n$ and using
$(2p-s_n)^r\equiv-s_n^r+2prs_n^{r-1}\pmod{p^2}$. Modulo $p^2$ this gives
\[
 p\delta_r\equiv-p\delta_r-2H_{p-1}S_r
   +4pr\sum_{n=0}^{p-1}s_n^{r-1}(H_{p-1}+H_n)
   -2p\sum_{n=0}^{p-1}s_n^rH_n^{(2)} .
\]
Here $H_{p-1}\equiv0\pmod p$ by pairing $k$ with $p-k$. Its product
with $S_r$ is zero modulo $p^2$ by \eqref{eq:disc-odd-sums}, and so is
its product with $4pr\sum_ns_n^{r-1}$. Dividing the remaining terms
by $2p$ gives
\begin{equation}\label{eq:disc-deriv-reduction}
 \delta_r\equiv\sum_{n=0}^{p-1}
   \bigl(2r s_n^{r-1}H_n-s_n^rH_n^{(2)}\bigr)\pmod p.
\end{equation}

First let $2\le a\le p-3$. The polynomial $\Sigma_d$ has degree $d+1$ by
finite differences. Indeed, for $a_DT^D$ the leading term of the
first difference is $D a_D T^{D-1}$ when $D>0$. For the symmetry put
$\widetilde\Sigma_d(T)=(-1)^{d+1}\Sigma_d(-T)$. Then $\widetilde\Sigma_d(0)=0$ and
\[
 \widetilde\Sigma_d(T+1)-\widetilde\Sigma_d(T)=(-1)^d(-2T-1)^d=(2T+1)^d.
\]
Thus $\widetilde\Sigma_d-\Sigma_d$ is constant and vanishes at zero.
For $d=a,a+1$ write the interpolation formula
\[
 \Sigma_d(T)=\sum_{i=0}^{d+1}\Sigma_d(i)
    \frac{\prod_{0\le j\le d+1,\ j\ne i}(T-j)}
         {(-1)^{d+1-i}i!(d+1-i)!}.
\]
The values $\Sigma_d(i)$ are integers, and $d+1\le p-1$ makes
each denominator a unit. This proves $\Sigma_d\in\Zloc[T]$ and
$\Sigma_a(p)\equiv p\ell_a\pmod{p^2}$. Coefficientwise differentiation of the
finite difference equation gives $\Sigma_{a+1}'(T)=2(a+1)\Sigma_a(T)$, since
both sides vanish at $T=0$ and have the same first difference. Hence
$[T^2]\Sigma_{a+1}=(a+1)\ell_a$.

With the Fermat quotients $q_p$ of Section~\ref{sec:setting}, write
$r-1=a+k(p-1)$. The classes $s_n^p\bmod p^2$ for $n\ne h$ form a
multiplicative group mapping bijectively to $\Fp^\times$ by reduction.
Indeed $(b+pc)^p\equiv b^p\pmod{p^2}$, since the linear term is
$p^2 b^{p-1}c$ and all higher terms contain $p^2$. Thus
$\bar b\mapsto b^p\bmod p^2$ is well defined, multiplicative and
a section of reduction by Fermat's theorem. Choose $\bar g\in\Fp^\times$
with $\bar g^a\ne1$, possible because $a<p-1$ and $T^a-1$ has at
most $a$ roots. Multiplication by $g^p$ permutes the group, so
\[
 (g^{pa}-1)\sum_{n\ne h}s_n^{pa}\equiv0\pmod{p^2}.
\]
The prefactor reduces to $\bar g^a-1\ne0$. Put
$\mathsf{F}_a=\sum_{n\ne h}s_n^a q_p(s_n)$.
For each noncentral $s=s_n$ we have $s^{pa}=s^a(1+pq_p(s))^a$.
The central term $s_h^a=p^a$ vanishes modulo $p^2$ since $a\ge2$, so
\[
 0\equiv\sum_{n\ne h}s_n^{pa}
 \equiv\Sigma_a(p)-p^a+pa\mathsf{F}_a
 \equiv p(\ell_a+a\mathsf{F}_a)\pmod{p^2}.
\]
Dividing by $p$ and then by the unit $a$ gives
$\mathsf{F}_a\equiv-\ell_a/a\pmod p$. Since $r-1=a+k(p-1)$, it follows that
\begin{align*}
 \sum_{n=0}^{p-1}s_n^{r-1}
 &\equiv\sum_{n\ne h}s_n^a(1+kpq_p(s_n))\\
 &\equiv p\ell_a+kp\mathsf{F}_a
 \equiv p\ell_a(1-k/a)
 \equiv p\ell_a(r-1)/a\pmod{p^2}.
\end{align*}
For the last step $r-1\equiv a-k\pmod p$ suffices because of the
factor $p$. Equation~\eqref{eq:disc-odd-sums} now gives
$S_r\equiv p^2r(r-1)\ell_a/a\pmod{p^3}$.

To evaluate $\delta_r$, first take $r_0=a+1$. Summation by parts yields
\[
 p\delta_{r_0}=2\Sigma_{a+1}(p)H_{p-1}
       -2\sum_{j=1}^{p-1}\frac{\Sigma_{a+1}(j)}{j}.
\]
To see the summation by parts explicitly, interchange $\sum_n s_n^{a+1}\sum_{j=1}^n1/j$ and sum first over $j\le n<p$. Its inner sum is $\Sigma_{a+1}(p)-\Sigma_{a+1}(j)$. The first term on the right lies in $p^3\Zp$: $\Sigma_{a+1}$ is even with $\Sigma_{a+1}(0)=0$ and has coefficients in $\Zloc$, so $\Sigma_{a+1}(p)\in p^2\Zp$, while $H_{p-1}\in p\Zp$ by pairing $j$ with $p-j$. The polynomial $\Sigma_{a+1}(T)/T$ is odd, has degree at most $p-2$ and
has linear coefficient $(a+1)\ell_a$. For odd $3\le e\le p-2$ we have
\[
 2\sum_{j=1}^{p-1}j^e
 =\sum_{j=1}^{p-1}(j^e+(p-j)^e)
 \equiv ep\sum_{j=1}^{p-1}j^{e-1}\equiv0\pmod{p^2},
\]
since $0<e-1<p-1$ and the nonzero residue sum vanishes by the same
multiplication argument modulo $p$. Thus only the linear term survives:
\[
 p\delta_{r_0}\equiv-2(a+1)\ell_a\,\frac{p(p-1)}2
 \equiv p(a+1)\ell_a\pmod{p^2}.
\]
Hence $\delta_{r_0}\equiv(a+1)\ell_a\pmod p$.
In \eqref{eq:disc-deriv-reduction}, passing from $r_0$ to $r$ changes
only the scalar $2r$. Another summation by parts gives
\[
 \sum_{n=0}^{p-1}s_n^aH_n
   =\Sigma_a(p)H_{p-1}-\sum_{j=1}^{p-1}\Sigma_a(j)/j\equiv \ell_a\pmod p,
\]
since $\Sigma_a(T)/T$ has constant term $\ell_a$ and degree $a<p-1$.
In detail, $\Sigma_a(p)H_{p-1}$ vanishes modulo $p$, the nonconstant
terms sum to zero modulo $p$, and $-(p-1)\ell_a\equiv\ell_a$.
Consequently
\[
 \delta_r\equiv\delta_{r_0}+2(r-r_0)\ell_a
 \equiv(a+1+2r-2a-2)\ell_a=(2r-a-1)\ell_a\pmod p .
\]
Together with the formula for $S_r$ this proves
\eqref{eq:disc-nonresonant} by \eqref{eq:disc-linear}.

If $a=0$, then $r-1=q(p-1)$ with $q\ge1$. Each unit $s_n$ gives
$s_n^{r-1}\equiv1+pq\,q_p(s_n)\pmod{p^2}$. The noncentral odd integers
$s_n$ consist of the odd numbers below $p$ and $p+2j$ for
$1\le j\le h$. Hence
\[
 \prod_{n\ne h}s_n=(p-1)!\prod_{j=1}^h(1+p/(2j))
   \equiv (-1+pW_p)(1+pH_h/2)
 \equiv-1+p(W_p-H_h/2)\pmod{p^2}.
\]
Raising this product to $p-1$ and comparing the coefficient of $p$
gives $\sum_{n\ne h}q_p(s_n)\equiv W_p-H_h/2\pmod p$.
Indeed, on the one hand the resulting power is $\prod_{n\ne h}(1+pq_p(s_n))\equiv1+p\sum_{n\ne h}q_p(s_n)\pmod{p^2}$. On the other hand, for $D=W_p-H_h/2$, it is $(1-pD)^{p-1}\equiv1-(p-1)pD\equiv1+pD\pmod{p^2}$. The noncentral sum in \eqref{eq:disc-odd-sums} is therefore $(p-1)+pqD$ modulo $p^2$, and its central term $p^{r-1}$ vanishes to this precision.
This gives $S_r\equiv rp(p-1)+p^2rqD\pmod{p^3}$.
For \eqref{eq:disc-deriv-reduction}, we have $s_n^{r-1}\equiv1$
for $n\ne h$, $s_h^{r-1}\equiv0$ and $s_n^r\equiv s_n$ for all $n$
modulo $p$. Reversing the order of addition gives
\begin{align*}
 \sum_{n\ne h}H_n
 &=\sum_{j=1}^{p-1}\frac{p-j}{j}-H_h
 =pH_{p-1}-(p-1)-H_h\equiv1-H_h\pmod p,\\
 \sum_{n=0}^{p-1}s_n H_n^{(2)}
 &=\sum_{j=1}^{p-1}\frac{\Sigma_1(p)-\Sigma_1(j)}{j^2}
 =p^2H_{p-1}^{(2)}-(p-1)\equiv1\pmod p.
\end{align*}
The denominators in the harmonic sums are prime to $p$, including
when $p=3$. It follows that $\delta_r\equiv2r(1-H_h)-1\pmod p$,
and \eqref{eq:disc-linear} proves \eqref{eq:disc-resonant}.
\end{proof}

\begin{corollary}\label{cor:disc-roots}
Use $r,a$ and $u$ as in Theorem~\ref{thm:disc-lifts}. For
$m\ge1$ and $p>2m+1$, put $c_m=(2m+1)(2-2^{2m})B_{2m}$. Then
\begin{equation}\label{eq:disc-stable}
 \M_{p,m}(1+pu)\equiv c_m(1+u)p^2\pmod{p^3}.
\end{equation}
If $c_m$ is a $p$-adic unit, there is a unique zero
$x_*\in1+p\Zp$, with $x_*\equiv1-p\pmod{p^2}$, and
\begin{equation}\label{eq:disc-valuation}
 \operatorname{ord}_p(\M_{p,m}(x))=1+\operatorname{ord}_p(x-x_*)\qquad(x\in1+p\Zp),
\end{equation}
where $\operatorname{ord}_p$ is normalized as in Section~\ref{sec:setting}. If $c_m\equiv0\pmod p$,
the entire disk vanishes modulo $p^3$.

For any $p,m$ with $r\ge3$ and $a=0$, the valuation is identically
one if $p\nmid r$. If $p\mid r$, there is a unique zero with
$x_*\equiv1-r\pmod{p^2}$ and \eqref{eq:disc-valuation} holds.
For $r=1$ or $a>0$, write the appropriate formula of
Theorem~\ref{thm:disc-lifts} as $p^2(\mu+\nu u)$ modulo $p^3$ with
$\mu,\nu\in\mathbb F_p$. If $\nu\ne0$, \eqref{eq:disc-valuation} holds
around a unique zero with $(x_*-1)/p\equiv-\mu/\nu\pmod p$.
If $\nu=0$ and $\mu\ne0$, the valuation is identically two. If
$\mu=\nu=0$, all values on the disk are divisible by $p^3$.
\end{corollary}
\begin{proof}
In the stated stable range $a=2m=r-1$, so \eqref{eq:disc-nonresonant}
gives $r(r-1)/a=r=2r-a-1$, proving \eqref{eq:disc-stable}.
If $a=0$ with $p\mid r$, write $r=pR$. In
\eqref{eq:disc-resonant} the first term is $p^2R(p-1)\equiv-p^2R$
modulo $p^3$, the term $p^2rq(W_p-H_h/2)$ vanishes modulo $p^3$,
and the coefficient of $u$ is $-p^2$ modulo $p^3$. Thus the residue
is $p^2(-R-u)$. In each case with an
affine expression $p^2(\mu+\nu u)$ and $\nu\ne0$, the polynomial
$G=\M_{p,m}/p\in\Zp[X]$ satisfies $G(1)\equiv0$ and $G'(1)\equiv \nu$
modulo $p$ by \eqref{eq:disc-linear}. For clarity, start with $x_1=1$. Suppose $x_k\equiv1\pmod p$ and
$G(x_k)\in p^k\Zp$. For the digit $j\in\{0,\ldots,p-1\}$,
the binomial theorem gives
\[
 p^{-k}G(x_k+p^k j)\equiv p^{-k}G(x_k)+jG'(x_k)\pmod p .
\]
All terms of order two or higher vanish after division and reduction
since $2k-k\ge1$. As $G'(x_k)\equiv\nu\ne0\pmod p$, choose the
unique digit $j\equiv-(G(x_k)/p^k)\nu^{-1}\pmod p$.
Then $x_{k+1}=x_k+p^k j$ satisfies $G(x_{k+1})\in p^{k+1}\Zp$.
The compatible residues converge in $\Zp$ to $x_*$, and polynomial
continuity gives $G(x_*)=0$. Any root in the disk must have the same
digit at every stage. At $k=1$, $G(1)/p\equiv\mu\pmod p$,
so $x_*\equiv1-p\mu/\nu\pmod{p^2}$. In the stable case
$\mu=\nu=\overline c_m$ gives $1-p$, and in the resonant case
$\mu=-r/p$, $\nu=-1$ gives $1-r$.
Factoring $G(X)=(X-x_*)Q(X)$
in $\Zp[X]$ gives $Q(x)\equiv Q(x_*)=G'(x_*)\not\equiv0\pmod p$
throughout the disk. Thus $\M_{p,m}(x)=p(x-x_*)Q(x)$ gives
\eqref{eq:disc-valuation}. For $a=0$ and $p\nmid r$ the leading
residue $-rp\bmod p^2$ gives valuation one. In the affine cases
with $\nu=0$, the residue is $p^2\mu$ modulo $p^3$, giving
valuation two when $\mu\ne0$ and divisibility by $p^3$ otherwise.
\end{proof}

For $m\ge1$ the constant in \eqref{eq:disc-stable} also recovers the
exact rational value $\rho_m(1)=c_m$. Indeed $1\ne X_s$ for every
integer $s$, so Corollary~\ref{cor:rational-poles} gives regularity
at $1$. For every sufficiently large prime the denominator is a unit
at $1$ and $m<p$. Differentiating \eqref{eq:nonsplit-global} gives
\begin{align*}
 \frac{\M_{p,m}'(1)}p
 &\equiv\left[-2h(2X-1)^{h-1}\rho_m(X)
 +(1-(2X-1)^h)\rho_m'(X)\right]_{X=1}\\
 &=-2h\rho_m(1)\equiv\rho_m(1)\pmod p .
\end{align*}
Equation~\eqref{eq:disc-stable} gives the same residue $c_m$ as the
coefficient of $u$ after division by $p^2$. Equality modulo infinitely many primes implies
equality of these two rational numbers.

For the cubic moment $c_1=-1$, so different digits $u\bmod p$ give
different values modulo $p^3$ for every $p\ge5$. This shows that two lifts of the same admissible class may differ modulo $p^3$.

\begin{corollary}[Two independent lifts and the sharp transverse precision]
\label{cor:independent-midpoint}
Let $p$ be an odd prime and $m\ge0$. For $x,y\in\Zp$ put
$\varsigma=(x+y)/2$ and $\tau=(x-y)/2$. If $x\equiv y\pmod{p^d}$ with $d\ge1$, then
\[
 \M_{p,m}(x,y)\equiv\M_{p,m}(\varsigma)\pmod{p^{2d+1}} .
\]
Put $r=2m+1$ and $\delta_r=\M_{p,m}'(1)/p$, where the derivative is
of the diagonal polynomial. If $\varsigma\equiv1\pmod p$, then
\[
 \M_{p,m}(x,y)\equiv
 \M_{p,m}(\varsigma)-\tfrac12 p\delta_r \tau^2\pmod{p^{2d+2}} .
\]
For $\varsigma=1$ the last congruence holds modulo $p^{4d+1}$.
When $\delta_r$ is a unit and $\operatorname{ord}_p(x-y)=d$ with
$\varsigma\equiv1\pmod p$, the first difference has valuation exactly $2d+1$.
This applies at $m=0$ for every odd $p$, and at $m=1$ for $p\ge5$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:universal-resonance},
$G(X,Y)=\M_{p,m}(X,Y)/p$ belongs to $\Zloc[X,Y]$. Interchanging the two
arguments preserves $G$, so $G(Z+T,Z-T)$ is an even polynomial in $T$.
Consequently there are $g_2\in\Zloc[Z]$ and $g_4\in\Zloc[Z,T]$ with
\[
 G(Z+T,Z-T)=G(Z,Z)+T^2 g_2(Z)+T^4 g_4(Z,T).
\]
At $Z=\varsigma$ and $T=\tau$, the difference of the two moments
is $p\tau^2(g_2(\varsigma)+\tau^2g_4(\varsigma,\tau))$. Since
$\tau\in p^d\Zp$, it is divisible by $p^{2d+1}$.
It remains to determine $g_2(1)$. Define $\widehat d_n=v_n''(1)$.
We already have $v_n(1)=1$
and $v_n'(1)=H_n$. Twice differentiating \eqref{eq:vrec} yields
$\widehat d_0=\widehat d_1=0$ and
\[
 (n+1)^3(\widehat d_{n+1}-\widehat d_n)-n^3(\widehat d_n-\widehat d_{n-1})=2(2n+1)H_n
 \qquad(n\ge1).
\]
Set $\widehat d_n^*=H_n^2-H_n$. Applying $H_{n+1}=H_n+1/(n+1)$ and
$H_{n-1}=H_n-1/n$ gives
\begin{align*}
 \widehat d_{n+1}^*-\widehat d_n^*
 &=\big(H_n+1/(n+1)\big)^2-H_n^2-1/(n+1)\\
 &=(2H_n-1)/(n+1)+(n+1)^{-2},\\
 \widehat d_n^*-\widehat d_{n-1}^*
 &=H_n^2-\big(H_n-1/n\big)^2-1/n=(2H_n-1)/n-n^{-2}.
\end{align*}
Their weighted difference is
\[
 ((n+1)^2-n^2)(2H_n-1)+(n+1)+n=2(2n+1)H_n.
\]
The two initial values agree, so $\widehat d_n=H_n^2-H_n$ for every $n$.
The coefficient of $T^2$ in $v_n(1+T)v_n(1-T)$ is therefore
$v_n(1)\widehat d_n-v_n'(1)^2=-H_n$. Equation~\eqref{eq:disc-linear} gives
\[
 pg_2(1)=-\sum_{n=0}^{p-1}(2n+1)^r H_n=-\tfrac12 p\delta_r .
\]
If $\varsigma\equiv1\pmod p$, then $g_2(\varsigma)-g_2(1)\in p\Zp$.
The error terms $p\tau^2(g_2(\varsigma)-g_2(1))$ and $p\tau^4 g_4(\varsigma,\tau)$ have
valuations at least $2d+2$ and $4d+1$, respectively. At $\varsigma=1$ the
first error is zero. If $\delta_r$ is a unit and $\tau$ has valuation
$d$, then $-p\delta_r \tau^2/2$ has valuation $2d+1$.
Theorem~\ref{thm:disc-lifts} gives $\delta_1\equiv1\pmod p$ and,
by \eqref{eq:disc-stable}, $\delta_3\equiv-1\pmod p$ for $p\ge5$.
\end{proof}

All three midpoint congruences extend by linearity to every weight
$(2n+1)F((2n+1)^2)$ with $F(U)=\sum_{j=0}^k a_jU^j\in\Zp[U]$:
the moment and its normalized derivative become
$\sum_{j=0}^k a_j\M_{p,j}$ and $\sum_{j=0}^k a_j\delta_{2j+1}$,
respectively. The valuation remains exact whenever the latter is a unit.

For instance, throughout $(1+p\Zp)^2$ the formulas of
Theorem~\ref{thm:disc-lifts} hold modulo $p^3$ with $u$ replaced by
$(u+v)/2$ for the two inputs $1+pu,1+pv$. There is also a two-variable
form of the simple-root conclusions. Fix $m\ge0$ and $r=2m+1$.
Suppose $\M_{p,m}(1)/p\equiv0\pmod p$ and $\delta_r$ is a unit.
For the integral polynomial $G(X,Y)=\M_{p,m}(X,Y)/p$,
symmetry gives $\partial_1G(1,1)=\partial_2G(1,1)$. Differentiation
of $G(X,X)$ therefore gives
$\partial_2G(1,1)=\delta_r/2$. For each $x\in1+p\Zp$, the polynomial
$Y\mapsto G(x,Y)$ satisfies
$G(x,1)\equiv G(1,1)=\M_{p,m}(1)/p\equiv0\pmod p$ and
$\partial_2G(x,1)\equiv\partial_2G(1,1)=\delta_r/2\not\equiv0\pmod p$.
Starting with $y_1=1$, choose the digit $j$ at stage $l\ge1$ by
\[
 j\equiv-\frac{G(x,y_l)}{p^l}\frac2{\delta_r}\pmod p,\qquad
 y_{l+1}=y_l+p^l j .
\]
The same binomial expansion as in Corollary~\ref{cor:disc-roots}
gives $G(x,y_{l+1})\equiv0\pmod{p^{l+1}}$ and uniqueness at each
stage. The limit is the unique root $\jmath_{p,m}(x)\in1+p\Zp$. By symmetry
$G(\jmath_{p,m}(x),x)=0$, so uniqueness gives $\jmath_{p,m}(\jmath_{p,m}(x))=x$.
For every $y\in1+p\Zp$, division by the monic factor $Y-\jmath_{p,m}(x)$
gives $G(x,Y)=(Y-\jmath_{p,m}(x))Q_x(Y)$ in $\Zp[Y]$, with
$Q_x(y)\equiv Q_x(\jmath_{p,m}(x))=\partial_2G(x,\jmath_{p,m}(x))
\equiv\delta_r/2\not\equiv0\pmod p$. Thus
\[
 \operatorname{ord}_p\M_{p,m}(x,y)=1+\operatorname{ord}_p(y-\jmath_{p,m}(x)).
\]
Finally, $\jmath_{p,m}(x)=x$ is equivalent to $G(x,x)=0$ by uniqueness
of the root in its second argument. Corollary~\ref{cor:disc-roots}
gives exactly one such diagonal zero.

\subsection{Exact support in the degree and singular residue classes}
\label{sec:disc-support}
For fixed $p$, we now describe the degrees giving each alternative in
Corollary~\ref{cor:disc-roots}. We take $m\ge1$, write $m=b+kh$ with
$1\le b\le h$ and $k\ge0$, and put
\[
 \mathcal T_p=ph,\qquad
 \mathscr E_p=\{b:1\le b<h,\ \ell_{2b}\equiv0\pmod p\}.
\]
Thus $\mathscr E_p$ can be computed from \eqref{eq:disc-bernoulli} by
testing whether $2^{2b-1}\equiv1\pmod p$ or $p$ divides the numerator
of $B_{2b}$. Indeed $2-2^{2b}=2(1-2^{2b-1})$ and the Bernoulli
recursion in Section~\ref{sec:setting} divides only by integers
$\le 2b+1<p$ up to this index.

\begin{theorem}[Degrees on the disk of one]\label{thm:disk-support}
For every odd prime $p$ and every $x\in1+p\Zp$, the degrees $m\ge1$
such that $\M_{p,m}(x)\not\equiv0\pmod{p^2}$ are exactly
\[
 m\equiv jh\pmod{\mathcal T_p},\qquad 0\le j<p,\quad j\ne1 .
\]
The indicator of this set has least period $\mathcal T_p$. Each block of $\mathcal T_p$
consecutive positive degrees splits into the following four groups,
where $s=|\mathscr E_p|$.
\[
\begin{array}{l|r}
\text{behavior on }1+p\Zp &\text{number of degrees}\\ \hline
\text{valuation identically one}&p-1\\
\text{a unique zero with valuation law \eqref{eq:disc-valuation}}
   &1+(p-1)(h-1-s)\\
\text{valuation identically two}&h-1-s\\
\text{all values divisible by }p^3&ps
\end{array}
\]
The second row is characterized by a unique zero of the normalized moment $\M_{p,m}/p$ with unit derivative. The last row consists exactly of degrees with $b\in\mathscr E_p$.
\end{theorem}
\begin{proof}
If $b=h$ then $r=2m+1=1+(k+1)(p-1)\equiv-k\pmod p$.
By \eqref{eq:disc-resonant} the residue is $-pr\equiv pk\pmod{p^2}$.
When $p\mid k$, the coefficient of $u$ after dividing by $p^2$ is
$-1$ modulo $p$, giving a unique simple zero. The other $p-1$ classes
give the first row. For $1\le b<h$, put $a=2b$. Then
$r\equiv a+1-k\pmod p$, and \eqref{eq:disc-nonresonant} reads
\[
 \frac{\M_{p,m}(1+pu)}{p^2}\equiv
 \ell_a\left(\frac{(a+1-k)(a-k)}a+(a+1-2k)u\right)\pmod p.
\]
For $b\notin\mathscr E_p$ the slope vanishes only at
$k\equiv(a+1)/2\pmod p$. There the constant is
$\ell_a(a^2-1)/(4a)$, a unit because $2\le a\le p-3$.
In fact at that residue $a+1-k\equiv(a+1)/2$ and
$a-k\equiv(a-1)/2$, neither zero modulo $p$.
The remaining $p-1$ choices give simple zeros by
Corollary~\ref{cor:disc-roots}. More precisely, their first digits are
\[
 \frac{x_*-1}{p}\equiv
 -\frac{(a+1-k)(a-k)}{a(a+1-2k)}\pmod p .
\]
For $b\in\mathscr E_p$ both coefficients vanish for all $p$ choices
of $k\bmod p$. The representation $m=b+kh$, $1\le b\le h$,
is unique by division of $m-1$ by $h$; increasing $m$ by $ph$
adds $p$ to $k$. Thus the $h-1-s$ nonexceptional indices $b<h$ add
$(p-1)(h-1-s)$ degrees to the second row and $h-1-s$ to the third.
The counts sum to
\[
 (p-1)+\{1+(p-1)(h-1-s)\}+(h-1-s)+ps=ph.
\]
On multiples $m=(k+1)h$ the indicator is one except when
$m/h\equiv1\pmod p$, and off these multiples it is zero. If $L$ is
an eventual period, then for every sufficiently large integer $J$ the
indicator at $Jph$ and at $Jph+L$ is one. Thus $L=hq$ for some
integer $q$. Applying the same period at $(Jp+1)h$ gives
$Jp+1+q\equiv1\pmod p$, so $p\mid q$. Thus $\mathcal T_p$ is already
the least eventual period, and the displayed description holds from $m=1$.
At $m=0$ the separate first-moment formula gives vanishing modulo $p^2$.
\end{proof}

To examine the last row keep $b\in\mathscr E_p$ fixed. Necessarily
$b\ge2$ and $p\ge7$, since $\ell_2=-1/3$ when $2<p-1$.
Define the polynomial
\[
 \mathscr H_k(U)=p^{-3}\M_{p,b+kh}(1+pU).
\]
The constant and linear coefficients are integral by
\eqref{eq:disc-linear} and \eqref{eq:disc-nonresonant}. The coefficient
of $U^i$ in $\M_{p,m}(1+pU)$ belongs to $p^{i+1}\Zp$ by
Lemma~\ref{lem:lift}. Thus $\mathscr H_k\in\Zp[U]$, with reduction of
degree at most two. With $s_n=2n+1$ and $r=2(b+kh)+1$, put
\[
 A_k^*=p^{-3}\sum_{n=0}^{p-1}s_n^r,\quad
 D_k^*=2p^{-2}\sum_{n=0}^{p-1}s_n^rH_n,\quad
 E_k^*=p^{-1}\sum_{n=0}^{p-1}s_n^r(2H_n^2-H_n).
\]
These are the first three coefficients, since $v_n''(1)=H_n^2-H_n$
by Corollary~\ref{cor:independent-midpoint} and
$[T^2]v_n(1+T)^2=v_n'(1)^2+v_n(1)v_n''(1)$. Hence
\begin{equation}\label{eq:disc-quadratic}
 \mathscr H_k(U)\equiv A_k^*+D_k^*U+E_k^*U^2\pmod{p\Zp[U]}.
\end{equation}
If $E_k^*$ is divisible by $p$ and $D_k^*$ is a unit, the affine
reduction has one root, which lifts uniquely. If both are divisible
by $p$, the constant decides between valuation three throughout the
disk and vanishing throughout modulo $p^4$. In the latter case the
finite test of Section~\ref{sec:kernel-five-full} can be applied to
$\mathscr H_k$ itself, as its proof works for any integral polynomial.

\begin{corollary}[The quadratic case at all precisions]\label{cor:disc-critical}
Let $b\in\mathscr E_p$, $k\ge0$ and $m=b+kh$. Suppose $E_k^*$ is
a unit. There is a unique $\eta_k\in\Zp$ with $\mathscr H_k'(\eta_k)=0$. Set
\[
 c_k^*=\tfrac12\mathscr H_k''(\eta_k),\qquad
 \lambda_k^*=-\mathscr H_k(\eta_k)/c_k^*.
\]
There is a bijective isometry $z_k$ of $\Zp$ such that
\[
 \M_{p,m}(1+pu)=p^3 c_k^*\bigl(z_k(u)^2-\lambda_k^*\bigr).
\]
Thus there are two simple roots for a nonzero square $\lambda_k^*$ in
$\Zp$, a double root for $\lambda_k^*=0$, and no root otherwise.
\end{corollary}
\begin{proof}
The derivative reduces to $D_k^*+2E_k^*U$, with unit slope, so the
digit lifting in Corollary~\ref{cor:disc-roots} gives $\eta_k$.
In particular $c_k^*\equiv E_k^*\pmod p$. Expanding the polynomial
at $\eta_k$ gives
\[
 \mathscr H_k(\eta_k+T)=\mathscr H_k(\eta_k)
              +c_k^*T^2(1+pR_k^*(T)),\qquad R_k^*\in\Zp[T],
\]
because every coefficient of degree at least three is divisible by $p$.
For $t\in\Zp$ let $a(t)$ be the unique square root of $1+pR_k^*(t)$
congruent to $1$ modulo $p$, obtained by lifting the simple root $1$.
Then $a(t)-a(t')=p(R_k^*(t)-R_k^*(t'))/(a(t)+a(t'))\in p(t-t')\Zp$.
Put $z_k(\eta_k+t)=t a(t)$. The difference of two such values is
$(t-t')a(t)+t'(a(t)-a(t'))$, of valuation exactly
$\operatorname{ord}_p(t-t')$. The induced injections on the finite
rings $\Zp/p^j\Zp$ are bijections, and their unique preimages are
compatible under reduction. Completeness gives surjectivity.
Substituting $u=\eta_k+t$ now gives
\[
 \mathscr H_k(u)=\mathscr H_k(\eta_k)+c_k^* t^2 a(t)^2
                 =c_k^*(z_k(u)^2-\lambda_k^*).
\]
For $\lambda_k^*\ne0$, write $\lambda_k^*=p^j w$ with $w\in\Zp^\times$.
A square has even valuation $j$ and square unit part modulo $p$.
Conversely, if $j$ is even and $w$ is a nonzero square modulo $p$,
the two roots of $Y^2-w$ modulo $p$ have $2Y\not\equiv0\pmod p$
and lift uniquely. Multiplying them by $p^{j/2}$ gives the two
possible values of $z_k(u)$ and hence two distinct $u$. Neither is
$\eta_k$, the only zero of $\mathscr H_k'$, so both roots are simple.
For $\lambda_k^*=0$ the sole root is $\eta_k$ and the coefficient
of $T^2$ there is the unit $c_k^*$, giving multiplicity two.
\end{proof}

\subsection{Zero counts and their densities at the first singular prime}
\label{sec:seven-density}
Take $p=7$. Then $h=3$, $\ell_2=-1/3$, $\ell_4=7/15$, so
$\mathscr E_7=\{2\}$. For a set of positive degrees its natural
density is the limit, when it exists, of the proportion of
$1\le m\le N$ in the set as $N\to\infty$.

\smallskip
\noindent\textit{Exclusion of double roots.}
In fact $\M_{7,m}(X)$ is square-free over $\Q$ for every $m\ge0$.
We give a finite polynomial certificate. All denominators in the recurrence
\eqref{eq:vrec} up to $v_6$ are units at the auxiliary prime $17$.
In increasing powers of $X$, the coefficient vectors of $v_0,\ldots,v_6$
modulo $17$ are
\[
\begin{array}{c|rrrrrrr}
 n\backslash i&0&1&2&3&4&5&6\\ \hline
 0&1\\
 1&0&1\\
 2&2&5&11\\
 3&6&5&10&14\\
 4&15&16&0&3&1\\
 5&12&10&8&3&9&10\\
 6&8&6&11&9&16&7&12
\end{array}
\]
Indeed, writing $v_{n,i}=[X^i]v_n$ with out-of-range values zero, each
entry for $1\le n\le5$ in the next row is
\[
 v_{n+1,i}=(n+1)^{-3}\bigl((2n+1)(n(n+1)v_{n,i}+v_{n,i-1})
                           -n^3 v_{n-1,i}\bigr).
\]
Write $f_r$ for the reduction of $\M_{7,r}$ modulo $17$.
All seven nodes $2n+1$ are units modulo $17$, so their sixteenth
powers are one. Therefore $f_m=f_r$ whenever $m\equiv r\pmod8$.
Moreover $[X^{12}]f_r=13^{2r+1}12^2=2(-1)^r$ in $\mathbb F_{17}$,
since $13^2\equiv-1$. Thus reduction preserves degree.

The rows of the following table are the coefficients in increasing
order of polynomials $A_r$ satisfying $A_r f_r'\equiv1\pmod{f_r}$
in $\mathbb F_{17}[X]$.
\[
\begin{array}{c|rrrrrrrrrrrr}
 r\backslash i&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
 0&7&2&15&4&5&4&12&3&9&6&8&0\\
 1&11&5&5&3&6&15&16&6&15&7&1&11\\
 2&1&11&6&7&8&3&16&6&4&15&8&3\\
 3&15&10&7&7&2&15&1&0&10&14&12&4\\
 4&14&10&10&9&3&16&12&16&5&16&15&13\\
 5&14&2&13&5&11&3&14&3&16&3&0&8\\
 6&6&15&2&12&3&7&5&6&9&10&8&4\\
 7&12&10&0&6&7&3&1&9&6&2&9&2
\end{array}
\]
Explicitly, compute $f_{r,i}=\sum_{n=0}^6(2n+1)^{2r+1}
\sum_{j=0}^i v_{n,j}v_{n,i-j}$ and start with
$D=A_r\sum_{i=1}^{12}i f_{r,i}X^{i-1}$. For $a=22,21,\ldots,12$
replace $D$ by
\[
 D-\frac{[X^a]D}{2(-1)^r}X^{a-12}f_r.
\]
The remaining coefficients are $(1,0,\ldots,0)$ in each row.
For example the coefficient vectors in the first row are
\begin{align*}
 f_0&\ \longleftrightarrow\ (5,7,13,9,0,16,1,13,13,16,14,8,2),\\
 (A_0f_0'-1)/f_0&\ \longleftrightarrow\ (13,4,6,8,10,3,14,15,6,11).
\end{align*}
Thus each reduction is coprime to its derivative. The Sylvester determinant of $\M_{7,m}$ and its derivative
is consequently nonzero modulo $17$, hence nonzero in $\Q$ and
in $\mathbb Q_7$. In particular the double-root case never occurs.

\begin{proposition}\label{prop:seven-density}
For $p=7$ the natural densities of degrees $m\ge1$ giving no root,
one simple root, two simple roots, or a double root of $\M_{7,m}$ in
$1+7\mathbb Z_7$ are respectively
\[
 \frac{143}{336},\qquad \frac8{21},\qquad \frac{65}{336},\qquad 0 .
\]
The fourth set is empty.
\end{proposition}
\begin{proof}
The certificate above excludes double roots for every degree.
By Theorem~\ref{thm:disk-support} it remains to study $m=2+3k$. Remove the central summand and put
\[
 \mathscr H_k^\circ(U)=\mathscr H_k(U)-7^{2+6k}v_3(1+7U)^2,
 \quad
 W_j^*(U)=7^{j-3}\sum_{\substack{0\le n\le6\\n\ne3}}
        s_n^5 q_7(s_n)^j v_n(1+7U)^2\qquad(j\ge0).
\]
The central exponent is $(2m+1)-3=2+6k$.
Expansion of $s_n^{5+6k}=s_n^5(1+7q_7(s_n))^k$ gives
$\mathscr H_k^\circ=\sum_{j=0}^k\binom kj W_j^*$.
Rearranging the term with $j=k$ gives
\[
 W_0^*=\mathscr H_0^\circ,\qquad
 W_k^*=\mathscr H_k^\circ-\sum_{j=0}^{k-1}\binom kj W_j^*
 \quad(k\ge1).
\]
Each $\mathscr H_k^\circ$ is integral with reduction of degree at most
two, by \eqref{eq:disc-quadratic} and $2+6k\ge2$. The recurrence gives
both properties for $W_k^*$ by induction. For $j\ge4$ the defining
sum gives the stronger $W_j^*\in7^{j-3}\mathbb Z_7[U]$.
Define
\[
 P(K,U)=\sum_{j=0}^3\binom Kj W_j^*(U)\in\mathbb Z_7[K,U].
\]
Then $\mathscr H_k\equiv\mathscr H_k^\circ\equiv P(k,U)\pmod7$.
The entries for computing the coefficients of $W_j^*$ are
\[
\begin{array}{c|rrrrrr}
 n&0&1&2&4&5&6\\ \hline
 s_n^5\bmod 2401&1&243&724&1425&184&1539\\
 q_7(s_n)\bmod343&0&104&174&117&289&114\\
 H_n\bmod343&0&1&173&145&8&294
\end{array}
\]
by successive addition of $1/n$ for $H_n$ and division of $s_n^6-1$
by $7$ for $q_7(s_n)$. To show the precision needed before division,
write
\[
 (z_{n,0},z_{n,1},z_{n,2})=(1,14H_n,49(2H_n^2-H_n)),\qquad
 \mathsf S_{j,i}=\sum_{\substack{0\le n\le6\\n\ne3}}
       s_n^5 q_7(s_n)^j z_{n,i}.
\]
Here $z_{n,i}=[U^i]v_n(1+7U)^2$ by the calculation preceding
\eqref{eq:disc-quadratic}. As $[U^i]W_j^*=\mathsf S_{j,i}/7^{3-j}$,
we first compute $\mathsf S_{j,i}$ modulo $7^{4-j}$ for $0\le j\le3$:
\[
\begin{array}{c|r|rrr|r}
j&7^{4-j}&\mathsf S_{j,0}&\mathsf S_{j,1}&\mathsf S_{j,2}&7^{3-j}\\ \hline
0&2401&1715&1029&1715&343\\
1&343&196&245&49&49\\
2&49&35&42&0&7\\
3&7&3&0&0&1
\end{array}
\]
For $j=0$ the factor $q_7(s_n)^0$ is one, and every term involving
$H_n$ has a factor of $7$, so the precision in the first table suffices.
For instance,
\begin{align*}
 \mathsf S_{0,0}&\equiv1+243+724+1425+184+1539=4116
                    \equiv1715\pmod{2401},\\
 \mathsf S_{1,1}&\equiv0+175+280+273+203+0=931\equiv245\pmod{343}.
\end{align*}
Division by the last column gives the left table below; the right
table records the resulting coefficients of $P(k,U)$ and discriminant
modulo $7$.
\[
\begin{array}{c|rrr}
 j&[U^0]W_j^*&[U]W_j^*&[U^2]W_j^*\\ \hline
0&5&3&5\\
1&4&5&1\\
2&5&6&0\\
3&3&0&0
\end{array}
\qquad
\begin{array}{c|rrrr}
 k\bmod7&A_k^*&D_k^*&E_k^*&(D_k^*)^2-4A_k^*E_k^*\\ \hline
0&5&3&5&0\\
1&2&1&6&2\\
2&4&5&0&4\\
3&0&1&1&1\\
4&0&3&2&2\\
5&0&4&3&2\\
6&3&4&4&3
\end{array}
\]
Indeed, taking the binomial sum of each column on the left gives
\begin{align*}
 A_k^*&\equiv 5+4k+5\binom{k}{2}+3\binom{k}{3},\\
 D_k^*&\equiv 3+5k+6\binom{k}{2},\qquad E_k^*\equiv5+k\pmod7 .
\end{align*}
For $E_k^*\not\equiv0$ the possible residues are
$(-D_k^*\pm\sqrt{(D_k^*)^2-4A_k^*E_k^*})/(2E_k^*)$,
where the squares modulo $7$ are $0,1,2,4$. For $k\equiv2$ the
equation is linear and gives $U\equiv-4/5\equiv2$. Thus the root
sets of \eqref{eq:disc-quadratic} modulo $7$ are
\[
\begin{array}{c|ccccccc}
 k\bmod7&0&1&2&3&4&5&6\\ \hline
 U\bmod7&\{6\}&\{2,6\}&\{2\}&\{0,6\}&\{0,2\}&\{0,1\}&\varnothing
\end{array}
\]
For $k\not\equiv0$ all listed roots are simple: the derivative at
a quadratic root is a nonzero square root of the discriminant up to
sign, and at the linear root it is $5$. Each therefore lifts uniquely.

For $k\equiv0\pmod7$ the reduction is $5(U+1)^2$. Denote by
$\eta_k^\circ$ the critical point of $\mathscr H_k^\circ$ in
$\mathbb Z_7$ and set $c_k^\circ=(\mathscr H_k^\circ)''(\eta_k^\circ)/2$,
$\lambda_k^\circ=-\mathscr H_k^\circ(\eta_k^\circ)/c_k^\circ$.
Indeed $\mathscr H_k^\circ$ and $\mathscr H_k$ have the same
quadratic reduction, since the removed summand is divisible by $7^2$.
The derivative of either reduces to $10(U+1)$, with nonzero slope,
and its half second derivative reduces to $5$. Lifting gives $\eta_k^\circ\equiv-1$, $c_k^\circ\equiv5$, $\lambda_k^\circ\equiv0$
modulo $7$. We claim that for nonnegative $k,k'$ in this class,
$k'=k+7^d t$ with $d\ge1$ and integer $t$ implies
\begin{equation}\label{eq:seven-shift}
 \lambda_{k'}^\circ-\lambda_k^\circ\equiv-7^dt\pmod{7^{d+1}}.
\end{equation}
For $j\ge4$, the difference of the two falling factorials at $k',k$
is divisible by $7^d$. Its contribution after multiplying by
$W_j^*/j!$ is divisible by $7^{d+1}$ because
$j-3-\operatorname{ord}_7(j!)\ge1$. Indeed this holds at $j=4$,
and for $j\ge5$ counting multiples of $7^i$ gives
$\operatorname{ord}_7(j!)\le\sum_{i\ge1}j/7^i=j/6\le j-4$.
More explicitly, $\prod_{i=0}^{j-1}(K-i)$ has integer coefficients,
so its values at $k'$ and $k$ differ by a multiple of $k'-k$.
The terms $j\ge4$ up to $\max(k,k',3)$ therefore contribute zero
modulo $7^{d+1}$, including those with a vanishing binomial coefficient
at one endpoint. For $j\le3$ the denominators $j!$ are units. Hence
\[
 P(k',U)-P(k,U)=7^d t\,\partial_K P(k,U)+7^{2d}t^2 R(U)
 \quad\text{for some }R\in\mathbb Z_7[U].
\]
Since $2d\ge d+1$ and $k\equiv0\pmod7$, this yields
\[
 \mathscr H_{k'}^\circ(U)-\mathscr H_k^\circ(U)
 \equiv7^d t\,\partial_K P(0,U)\pmod{7^{d+1}}.
\]
This congruence is coefficientwise. In particular the first derivatives
agree modulo $7^d$, so their unique critical points agree modulo $7^d$
by uniqueness at each lifting step. Moving from $\eta_k^\circ$ to
$\eta_{k'}^\circ$ in $\mathscr H_{k'}^\circ$ changes its value by a multiple of
$7^{2d}$, by expansion at its critical point. The first derivatives at zero of $\binom Kj$ for $j=1,2,3$
are $1,-1/2,1/3$, respectively. The table thus gives
\[
 \partial_K P(0,-1)\equiv (4-5+1)-\tfrac12(5-6)+\tfrac13\cdot3
 \equiv 5\pmod7 .
\]
Write $V_k^\circ=\mathscr H_k^\circ(\eta_k^\circ)$. Evaluating at
$\eta_k^\circ\equiv-1\pmod7$ and using $2d\ge d+1$ gives
\[
 V_{k'}^\circ-V_k^\circ\equiv 7^d t\,\partial_K P(0,-1)
                   \equiv5\cdot7^d t\pmod{7^{d+1}}.
\]
The second derivatives agree coefficientwise modulo $7^d$, as do the
critical points, so $c_{k'}^\circ-c_k^\circ\in7^d\mathbb Z_7$.
Since $7\mid V_k^\circ$ and $c_{k'}^\circ\equiv c_k^\circ\equiv5\pmod7$,
\begin{align*}
 \lambda_{k'}^\circ-\lambda_k^\circ
 &=-\frac{V_{k'}^\circ-V_k^\circ}{c_{k'}^\circ}
   +\frac{V_k^\circ(c_{k'}^\circ-c_k^\circ)}{c_{k'}^\circ c_k^\circ}\\
 &\equiv-\frac{5\cdot7^d t}5+0=-7^d t\pmod{7^{d+1}}.
\end{align*}
This proves \eqref{eq:seven-shift}.

For each $d\ge1$, the map $k\mapsto\lambda_k^\circ\bmod7^d$
permutes the multiples of $7$ modulo $7^d$. At $d=1$ there is only one
class, and \eqref{eq:seven-shift} sends its seven lifts at each step
to seven distinct lifts, because the digits change by $-t$ for
$t=0,\ldots,6$. For fixed $d$, only finitely many $k$ satisfy
$2+6k<d$. Outside that finite set the removed summand is zero modulo
$7^d$, so $\mathscr H_k\equiv\mathscr H_k^\circ\pmod{7^d}$.
The same holds for their derivatives. Uniqueness of the critical
point at each digit gives $\eta_k\equiv\eta_k^\circ\pmod{7^d}$,
and substitution in the value and the half second derivative gives
$\lambda_k^*\equiv\lambda_k^\circ\pmod{7^d}$ since $c_k^*$ is a unit.

Condition on $7\mid k$. Each residue divisible by $7$ modulo $7^d$
occurs with relative density $1/7^{d-1}$ among such $k$. The
permutation and the finite exception above give the same density for
each residue of $\lambda_k^*$. In particular valuation at least $d$
has relative density $7^{1-d}$. For $j\ge1$ the residues of valuation
exactly $j$ modulo $7^{j+1}$ are $7^j w$ with $w=1,\ldots,6$.
Their combined relative density is $6/7^j$. Of these six unit parts
precisely $1,2,4$ are squares modulo $7$; each lifts to a square unit.
By Corollary~\ref{cor:disc-critical} there are two roots exactly
when $j$ is even and the unit part is a square. Truncating at
$j<d$ leaves upper relative density at most $7^{1-d}$, tending to
zero, so the relative density of two simple roots is
\[
 \sum_{i\ge1}3\cdot7^{-2i}=\frac3{49-1}=\frac1{16}.
\]
Every pair $(b,k\bmod7)$ contributes one class of $m=b+3k$
modulo $21$. For $b=3$, Theorem~\ref{thm:disk-support} gives one
class with one simple root and six without a root; for $b=1$ it
gives six with one simple root and one without a root. For $b=2$
the six nonzero values of $k\bmod7$ add one class with one root,
one without a root, and four with two simple roots. The remaining
class, $b=2$ and $7\mid k$, splits in proportions $1/16$ for two
simple roots and $15/16$ for no root, since the certificate rules
out a double root. Thus the densities for zero, one and two roots are
\[
 \frac{6+1+1+15/16}{21}=\frac{143}{336},\qquad
 \frac{1+6+1}{21}=\frac8{21},\qquad
 \frac{4+1/16}{21}=\frac{65}{336}.
\]
\end{proof}

\section{Comparison with earlier congruences}\label{sec:comparison}
This section places the results of Part~\ref{part:p2} next to the congruences already in the literature and lists the refinements obtained in Part~\ref{part:p4}.

Sun~\cite[Theorems~4.3--4.4]{Sun2026} proved congruences for linear odd moments of $v_n$ and for the quadratic moment of weight $2n+1$, using the representation \eqref{eq:splitexact}. Our residue formula \eqref{eq:allresonances} evaluates the diagonal and mixed quadratic moments for all odd weights at split arguments. For primes $p>3$, $m=1$ and $2x-1$ a nonzero square modulo $p$, the vanishing in Corollary~\ref{cor:cubic} also follows for $x\in\Zloc$ with $x\not\equiv1\pmod{p^3}$ from the modulo-$p^4$ formula of Li and Sun~\cite[Theorem~3.1(i)]{LiSun2026}. Their quintic formula~\cite[Theorem~3.1(ii)]{LiSun2026} assumes $x\not\equiv 1,5/2\pmod p$. Their Theorem~3.3 gives a cubic evaluation at $x=5/2$ modulo $p^7$. A related boundary identity for quadratic sums of three-term recurrence sequences is given by Sun~\cite[Theorem~2.1]{SunSeptember}.

For nonsquare discriminants the universal formula~\eqref{eq:univ-res}
still applies. Take $p=5$ and $x=4$. Then $2x-1\equiv2\pmod5$,
whereas the squares are $0,1,4$. Iteration of \eqref{eq:vrec} gives
\[
 (v_n(4))_{n=0}^4=(1,4,71/8,61/4,11747/512).
\]
The denominators are units at $5$. Squaring and multiplying by the
odd cubes gives
\begin{align*}
 \bigl((2n+1)^3 v_n(4)^2\bigr)_{n=0}^4&\equiv(1,7,0,8,19)\pmod{25},\\
 \M_{5,1}(4)&=\frac{124201623265}{2^{18}}
             \equiv1+7+0+8+19=35\equiv10\pmod{25}.
\end{align*}

In Sun's parameter, the quintic clause at $t=1/2$ of his Conjecture~4.3 predicts $p/64$ modulo $p^4$ for $p>7$. For $x=\xi(1/2)=5/2$ we get
\[
 2x-1=4,\qquad x-\tfrac12=2,\qquad x+\tfrac12=3,
\]
so $x$ is admissible at every prime $p\ge5$, in particular throughout
Sun's range $p>8$ for $m=2$. Reducing the predicted congruence
modulo $p^2$ would give a nonzero residue, since $\operatorname{ord}_p(p/64)=1$.
Thus this prediction and the vanishing in Conjecture~4.1 with $m=2$
are incompatible. A public outline~\cite{OmegaQuintic}, posted as an open problem pending independent review, proposes the residue $p/64$ modulo $p^2$ on this quintic class for $p>7$ as a counterexample family to Conjecture~4.1. Corollary~\ref{cor:halftower} proves this residue for every odd prime, and Theorem~\ref{thm:ten} proves the value $p/64$ modulo $p^4$.

Part~\ref{part:p4} refines the results of this part in three ways. Formula~\eqref{eq:rational-table} holds modulo $p^2$ for every pair of lifts in the two classes and every $m\ge0$. At the exact centers, Corollary~\ref{cor:paired-center-lift} proves $\M_{p,m}(X_s,X_r)\equiv pK_{m;s,r}\pmod{p^4}$ for $p>3$, $0\le m<p$ and $0\le s,r\le h$, and Corollary~\ref{cor:center-cube} proves the same congruence modulo $p^3$ for every $m\ge0$ and every odd prime, including $p=3$. For $m\ge p$ the exponent $3$ cannot be raised in general: at $p=m=5$ and $s=r=0$ one has $\M_{5,5}(1/2)\equiv170$ and $5K_{5,0}\equiv295\pmod{5^4}$ (Remark~\ref{rem:center-cube-optimal}). Theorem~\ref{thm:center-fourth-all} evaluates the discrepancy modulo $p^4$ for every degree and every odd prime. Section~\ref{sec:all-fifth} gives the fifth-digit table, extends it to arbitrary precision and determines the entire least eventual period in the degree. Away from the centers and for $p>3$, Theorem~\ref{thm:singular-all-orders} evaluates the diagonal moments modulo $p^4$ at every argument $\xi(t)$ with $t\in\Zp$, and Section~\ref{sec:unified} writes the result with the functions $\rho_m$ of Section~\ref{sec:nonsplit-moments}. Finally, Proposition~\ref{prop:unified-one} adds one digit to Theorem~\ref{thm:disc-lifts} on the residue disk of $1$ for $m<p-1$, and Theorem~\ref{thm:unified-nonsplit} adds one digit to \eqref{eq:nonsplit-polynomial} on the nonsplit classes.

\part{Moments modulo \texorpdfstring{$p^4$}{p\string^4}}\label{part:p4}

This part works with the Christoffel--Darboux kernel of Section~\ref{sec:kernel}. Its first three sections prove Theorems~\ref{thm:ten} and~\ref{thm:firstmoments}; the last two treat polynomial weights of arbitrary degree, all residue classes and higher precision, and prove Theorem~\ref{thm:introE}.

\section{Translation of the endpoint polynomials modulo \texorpdfstring{$p$}{p}}
\label{sec:endpoints}
This section reduces the endpoint polynomials $V_{p-1}$ and $V_p$ modulo $p$, deduces that the off-diagonal kernel values vanish modulo $p^4$ under unit conditions, and records Sun's diagonal kernel values. These are the inputs for the cubic and quintic moments in Sections~\ref{sec:ordinary} and~\ref{sec:halfIntegral}.

Let $p$ be an odd prime and take $N=p$ in the kernel sum. Recall the polynomials $\mathfrak a_k$ of \eqref{eq:Ak}, so that $\mathfrak a_k(t)=P_k^*(\xi(t))$ and $V_n(t)=\sum_{k=0}^n\mathfrak a_k(n)\mathfrak a_k(t)$ by Proposition~\ref{prop:product}.
For $k\ge0$ and $y\in\Zp$ take $y_i$ to be its representative in
$[0,p^i-1]$ modulo $p^i$. Then $y-y_i\in p^i\Zp$, so $y_i\to y$ in
$\Q_p$. The polynomial $T\mapsto\binom Tk$ is continuous on $\Q_p$
and $\binom{y_i}k\in\Z$, including the value $0$ if $y_i<k$.
Since $\Zp$ is closed, $\binom yk=\lim_i\binom{y_i}k\in\Zp$, even
when $k!$ is divisible by $p$. Apply this with $y=t,t+k$ to obtain
\begin{equation}
 \mathfrak a_k(t)\in\Zp\qquad(t\in\Zp).
 \label{eq:AkIntegral}
\end{equation}

\begin{lemma}[The two endpoint polynomials]
\label{lem:endpoints}
Let $p$ be an odd prime and $t\in\Zp$.  Then
\begin{align}
 V_{p-1}(t)&\equiv1\pmod p,
 \label{eq:Vpminus1}\\
 V_p(t)&\equiv1+2\mathfrak a_p(t)\pmod p.
 \label{eq:Vp}
\end{align}
Moreover,
\begin{equation}
 (t+1-p)\mathfrak a_p(t+1)=(t+p+1)\mathfrak a_p(t).
 \label{eq:Aratio}
\end{equation}
Consequently, if $t+1$ is a $p$-adic unit, then
\begin{equation}
 V_p(t+1)\equiv V_p(t)\pmod p.
 \label{eq:Vtranslation}
\end{equation}
\end{lemma}

\begin{proof}
For $1\le k<p$, the numerator of $\binom{p-1+k}{k}$ contains $p$ and
$k!$ is a unit. Since $\mathfrak a_k(t)$ is integral by \eqref{eq:AkIntegral},
these terms of $V_{p-1}(t)$ vanish modulo $p$, leaving the constant
term. The corresponding terms of $V_p(t)$ vanish because $p$ divides
$\binom{p}{k}$. The coefficient of $\mathfrak a_p(t)$ in $V_p(t)$ is
$\binom{2p}{p}=2\prod_{j=1}^{p-1}(1+p/j)\equiv2\pmod p$.
For the translation formula, write
\[
 \mathfrak a_p(t)=\frac{1}{(p!)^2}\prod_{i=-p+1}^{p}(t+i).
\]
Both $(t+1-p)\mathfrak a_p(t+1)$ and $(t+p+1)\mathfrak a_p(t)$
equal $(p!)^{-2}\prod_{i=-p+1}^{p+1}(t+i)$, including at their
zeros. Rearranging the resulting identity \eqref{eq:Aratio} gives
\[
 (t+1)(\mathfrak a_p(t+1)-\mathfrak a_p(t))
 =p(\mathfrak a_p(t+1)+\mathfrak a_p(t))\in p\Zp.
\]
When $t+1$ is a unit, division by it leaves the difference in $p\Zp$.
Applying \eqref{eq:Vp} at $t$ and $t+1$ proves \eqref{eq:Vtranslation}.
\end{proof}

\begin{lemma}[Ordinary off-diagonal vanishing]
\label{lem:offdiag}
Let $j\in\mathbb Z\setminus\{0\}$ and $t\in\Zp$.  Assume
\begin{enumerate}[label=\textup{(\roman*)}]
\item $2j(2t+j+1)$ is a $p$-adic unit;
\item if $j>0$, then $t+r\in\Zp^\times$ for $1\le r\le j$, while if $j<0$, then $t+r\in\Zp^\times$ for $j+1\le r\le0$.
\end{enumerate}
Then
\begin{equation}
 \Kern_p(t,t+j)\equiv0\pmod{p^4}.
 \label{eq:offdiag}
\end{equation}
\end{lemma}

\begin{proof}
For $j>0$ apply \eqref{eq:Vtranslation} at $t+r-1$ for $1\le r\le j$.
For $j<0$ use $j+1\le r\le0$. In each case (ii) says that $t+r$ is
a unit, so all consecutive differences belong to $p\Zp$. Adding
them gives $V_p(t+j)\equiv V_p(t)\pmod p$. With \eqref{eq:Vpminus1}
this yields
\[
 V_p(t)V_{p-1}(t+j)-V_{p-1}(t)V_p(t+j)
 \equiv V_p(t)-V_p(t+j)\equiv0\pmod p .
\]
In \eqref{eq:CD} the denominator at $s=t+j$ is $-2j(2t+j+1)$,
a unit by (i). Thus the kernel belongs to $p^3(p\Zp)=p^4\Zp$.
\end{proof}

\begin{remark}[The unit-denominator criterion for two independent arguments]
\label{rem:middle-independent-endpoints}
Given $t,s\in\Zp$, write $t=r_t+pq_t$ and $s=r_s+pq_s$ with $0\le r_t,r_s<p$ and $q_t,q_s\in\Zp$. Suppose $(t-s)(t+s+1)$ is a unit. Then
\[
 \Kern_p(t,s)\equiv p^3\,
 \frac{(q_t-q_s)(q_t+q_s+1)}{(t-s)(t+s+1)}\pmod{p^4}.
\]
In particular the mixed kernel vanishes modulo $p^4$ exactly when
$q_s\equiv q_t$ or $q_s\equiv-1-q_t\pmod p$.
For $w\in\{t,s\}$, write $w=r_w+pq_w$ as above. In the numerator
of $\binom{w+ap}{p}$ for $a=0,1$, the unique factor divisible by
$p$ is $w+ap-r_w=p(q_w+a)$. Cancel this factor of $p$ against the
one in $p!$ before reducing. This gives
\[
 \binom{w+ap}{p}
 =\frac{q_w+a}{(p-1)!}
  \prod_{\substack{0\le i<p\\i\ne r_w}}(w+ap-i)
 \equiv\frac{q_w+a}{(p-1)!}\prod_{b=1}^{p-1}b
 =q_w+a\pmod p,
\]
since $r_w-i$ runs over all nonzero residues.
The product for $a=0,1$ gives $\mathfrak a_p(w)\equiv q_w(q_w+1)$.
Now
\eqref{eq:Vpminus1} and \eqref{eq:Vp} give
\[
 V_p(t)V_{p-1}(s)-V_{p-1}(t)V_p(s)
 \equiv 2\{q_t(q_t+1)-q_s(q_s+1)\}\pmod p .
\]
Use $q_t(q_t+1)-q_s(q_s+1)=(q_t-q_s)(q_t+q_s+1)$ and cancel
the unit $2$ in \eqref{eq:CD}. Since its remaining denominator is
a unit, vanishing modulo $p^4$ requires the product of those two
factors to vanish in the field $\Fp$, giving exactly the two stated
alternatives. In Lemma~\ref{lem:offdiag}, the step from $w$ to $w+1$
has $w+1$ a unit, so $r_w\ne p-1$ and
$(w+1)-(r_w+1)=pq_w$. Thus $q_w$ does not change at that step
or its reverse, which gives $q_t=q_{t+j}$.
\end{remark}

\begin{remark}
For $s=-1-t$, reflection gives $V_n(s)=V_n(t)$, so the kernel equals
its diagonal value. Both the determinant and the denominator in
\eqref{eq:CD} then vanish. Section~\ref{sec:halfIntegral} evaluates the
half-integral cases where this occurs.
\end{remark}

Sun obtained the following three diagonal congruences
\cite[Corollaries~4.2 and~4.3]{Sun2026}.
\begin{lemma}[Diagonal kernel values]
\label{lem:diagonal}
For every prime $p>3$,
\begin{align}
 \Kern_p(-1/3,-1/3)&\equiv\chiThree(p)p^2\pmod{p^4},
 \label{eq:Kthird}\\
 \Kern_p(-1/4,-1/4)&\equiv\chiFour(p)p^2\pmod{p^4},
 \label{eq:Kfourth}\\
 \Kern_p(-1/6,-1/6)&\equiv\chiThree(p)p^2\pmod{p^4}.
 \label{eq:Ksixth}
\end{align}
\end{lemma}

\begin{proof}
Fix $d\in\{3,4,6\}$ and $t=-1/d$. Since $p>3$ and $d-2\in\{1,2,4\}$,
both $d$ and $1+2t=(d-2)/d$ are $p$-adic units. Let $r$ be the least
nonnegative residue of $t$ modulo $p$, and write $q=(t-r)/p$.
Proposition~\ref{prop:arithmetic-diagonal} in
Appendix~\ref{sec:arithmetic} gives
$\Kern_p(t,t)\equiv p^2(1+2q)/(1+2t)\pmod{p^4}$ for
$1+2t\in\Zp^\times$. Since $r\equiv-1/d\pmod p$ and $0\le r<p$,
we can write $dr+1=\ell p$, where $1\le\ell<d$ and
$\ell p\equiv1\pmod d$. Thus $q=-\ell/d$ and
$(1+2q)/(1+2t)=(d-2\ell)/(d-2)$. The units modulo each of $3,4,6$
are $1,-1$. If $p\equiv1\pmod d$, then $\ell=1$ and the ratio is $1$.
If $p\equiv-1\pmod d$, then $\ell=d-1$ and the ratio is $-1$.
For $d=3$ this sign is $\chiThree(p)$. For $d=4$ the two cases
give $(p-1)/2$ even and odd, respectively, so the sign is $\chiFour(p)$.
For $d=6$ reducing $p\equiv\pm1\pmod6$ modulo $3$ preserves the sign,
giving $\chiThree(p)$ again.
\end{proof}

\begin{remark}
For $p$-integral rational $t$, Li and Sun state the general diagonal
congruence in \cite[Lemma~3.2]{LiSun2026} and refer to Sun's
Corollary~4.2 \cite{Sun2026}.
The proof in Appendix~\ref{sec:arithmetic} applies to all $t\in\Zp$
with $1+2t$ a unit.
\end{remark}

\section{Expressing cubic and quintic moments as sums of kernel values}
\label{sec:ordinary}
In Sun's original ranges, $p>3$ for the cubic moments and $p>7$ for
the quintic moments, the six ordinary congruences follow from the
bilinear identities of Li and Sun
\cite[Theorem~3.2]{LiSun2026}. We derive the cubic and quintic formulas
by applying $\mathcal D$ once and twice, respectively, to the second
variable of $\Kern_p(t,s)$ and then setting $s=t$. The second application involves the five arguments from $t-2$ to $t+2$.

\begin{lemma}[Moment decompositions]
\label{lem:momdecomp}
Let $t$ belong to a field of characteristic zero. For $t\ne-1/2$,
\begin{equation}
 \Mom_{3,p}(t)=\alpha(t)\Kern_p(t,t+1)+\gamma(t)\Kern_p(t,t)+\beta(t)\Kern_p(t,t-1).
 \label{eq:M3decomp}
\end{equation}
In this section abbreviate $C_{2,j}(t)$ from \eqref{eq:Crec} by
$C_j(t)$ for $-2\le j\le2$.
For $t\notin\{-3/2,-1/2,1/2\}$ one also has
\begin{equation}
 \Mom_{5,p}(t)=\sum_{j=-2}^{2}C_j(t)\Kern_p(t,t+j),
 \label{eq:M5decomp}
\end{equation}
The five coefficients are
\begin{align}
 C_2(t)&=\alpha(t)\alpha(t+1),
 &C_1(t)&=\alpha(t)(\gamma(t+1)+\gamma(t)),\notag\\
 C_0(t)&=\alpha(t)\beta(t+1)+\beta(t)\alpha(t-1)+\gamma(t)^2,
 \label{eq:Ccoeff}\\
 C_{-1}(t)&=\beta(t)(\gamma(t-1)+\gamma(t)),
 &C_{-2}(t)&=\beta(t)\beta(t-1).\notag
\end{align}
\end{lemma}

\begin{proof}
For $t\ne-1/2$ multiply \eqref{eq:eigen} by $(2n+1)V_n(t)$.
The factor $(2n+1)^2$ on the left changes the weight to $(2n+1)^3$,
and summing each product on the right over $0\le n<p$ gives
\eqref{eq:M3decomp} by \eqref{eq:kernel}. For the second application
start with
\[
 \mathcal D^2f(t)=\alpha(t)(\mathcal Df)(t+1)
                +\gamma(t)(\mathcal Df)(t)+\beta(t)(\mathcal Df)(t-1).
\]
For instance the paths from $t$ back to $t$ are an up step followed
by a down step, two stationary steps, or a down step followed by an
up step. Grouping the nine paths by their final position gives
\begin{align*}
 \mathcal D^2f(t)
 &=\alpha(t)\alpha(t+1)f(t+2)+\alpha(t)\bigl(\gamma(t+1)+\gamma(t)\bigr)f(t+1)\\
 &\quad+\bigl(\alpha(t)\beta(t+1)+\beta(t)\alpha(t-1)+\gamma(t)^2\bigr)f(t)\\
 &\quad+\beta(t)\bigl(\gamma(t-1)+\gamma(t)\bigr)f(t-1)+\beta(t)\beta(t-1)f(t-2).
\end{align*}
Here $\alpha,\beta,\gamma$ are evaluated at $t-1,t,t+1$, so we require that each
argument differ from $-1/2$. Setting $f=V_n$, using
$\mathcal D^2V_n=(2n+1)^4V_n$, and summing with the same factor
$(2n+1)V_n(t)$ gives \eqref{eq:M5decomp}, with the coefficients in
\eqref{eq:Ccoeff}.
\end{proof}

We compute the cubic and quintic coefficients at the three ordinary
parameters. Put $t=-1/d$ with $d=3,4,6$ and, for $j=-1,0,1$,
set $z_j=jd-1$. Then $t+j=z_j/d$ and $2(t+j)+1=(2z_j+d)/d$. The shifted
coefficients in the order up, stay and down are
\[
 \alpha(t+j)=\frac{2(z_j+d)^3}{d^2(2z_j+d)},\qquad
 \gamma(t+j)=-\frac{d^2+2z_j(z_j+d)}{d^2},\qquad
 \beta(t+j)=\frac{2z_j^3}{d^2(2z_j+d)} .
\]
For instance $d=3$ gives $z_0=-1,z_1=2,z_{-1}=-4$.
The values at $j=0$ are the cubic coefficients. To evaluate the
products in \eqref{eq:Ccoeff} we record the shifts on either side as well.
\begin{center}
\small
\begin{tabular}{cc|rrr}
\toprule
$d$&$j$&$\alpha(t+j)$&$\gamma(t+j)$&$\beta(t+j)$\\
\midrule
$3$&$-1$&$2/45$&$-17/9$&$128/45$\\
$3$&$0$&$16/9$&$-5/9$&$-2/9$\\
$3$&$1$&$250/63$&$-29/9$&$16/63$\\
\midrule
$4$&$-1$&$1/48$&$-13/8$&$125/48$\\
$4$&$0$&$27/16$&$-5/8$&$-1/16$\\
$4$&$1$&$343/80$&$-29/8$&$27/80$\\
\midrule
$6$&$-1$&$1/144$&$-25/18$&$343/144$\\
$6$&$0$&$125/72$&$-13/18$&$-1/72$\\
$6$&$1$&$1331/288$&$-73/18$&$125/288$\\
\bottomrule
\end{tabular}
\end{center}
For $d=3$ this gives $C_2=(16/9)(250/63)=4000/567$,
$C_1=(16/9)(-29/9-5/9)=-544/81$,
$C_{-1}=(-2/9)(-17/9-5/9)=44/81$ and
$C_{-2}=(-2/9)(128/45)=-256/405$. The three diagonal entries are
\begin{align*}
 C_0(-1/3)&=(16/9)(16/63)+(-2/9)(2/45)+25/81=709/945,\\
 C_0(-1/4)&=(27/16)(27/80)+(-1/16)(1/48)+25/64=1841/1920,\\
 C_0(-1/6)&=(125/72)(125/288)+(-1/72)(1/144)+169/324=8813/6912.
\end{align*}
The complete set of quintic coefficients is as follows.
\begin{center}
\small
\begin{tabular}{c|rrrrr}
\toprule
$t$&$C_2$&$C_1$&$C_0$&$C_{-1}$&$C_{-2}$\\
\midrule
$-1/3$&$4000/567$&$-544/81$&$709/945$&$44/81$&$-256/405$\\
$-1/4$&$9261/1280$&$-459/64$&$1841/1920$&$9/64$&$-125/768$\\
$-1/6$&$166375/20736$&$-5375/648$&$8813/6912$&$19/648$&$-343/10368$\\
\bottomrule
\end{tabular}
\end{center}
The coefficients of $\Kern_p(t,t)$ are the rational factors that occur
in the congruences of Li and Sun \cite[Theorems~3.1 and 3.2]{LiSun2026}.
To compare the formulas, write $X=\xi(t)$.
The cubic coefficient is $\gamma(t)=-X$. For $t\ne -3/2,-1/2,1/2$,
substituting $\alpha,\beta,\gamma$ from \eqref{eq:abc} into the coefficient of $f(t)$ in
$\mathcal D^2f(t)$ gives
\[
 C_0(t)=X^2+\frac{4(t+1)^6}{(2t+1)(2t+3)}
             +\frac{4t^6}{(2t+1)(2t-1)}
       =\frac{3X^3-5X^2-7X+2}{2X-5}=\rho_2(X).
\]
Indeed $2X-5=(2t-1)(2t+3)$. After multiplication by $2X-5$, the
two fractions combine to
\[
 \frac{4\{(2t-1)(t+1)^6+(2t+3)t^6\}}{2t+1}
 =8t^6+24t^5+36t^4+32t^3+4t^2-8t-4
 =X^3-7X+2 .
\]
Adding $(2X-5)X^2$ gives the numerator stated above.

\begin{proof}[Proof of the six ordinary clauses of Theorem~\ref{thm:ten}]
The tables show that the cubic coefficients are $p$-integral for $p>3$
and the quintic coefficients for $p>7$. To apply
Lemma~\ref{lem:offdiag} at $t=-1/d$ in these ranges, we must check the
two unit conditions. The denominator in the Christoffel--Darboux formula
is a unit precisely when
$p$ does not divide $(j+1)d-2$, since $2jd$ is a unit for the shifts
under consideration. For each step in condition~(ii), $t+r$ is a unit
precisely when $p$ does not divide $rd-1$. For a prime
$p\nmid 2d$ and $j=1,-1,2,-2$, respectively, failure of either unit
condition requires $p$ to divide the corresponding entry below.
\[
 d-1,\qquad 1,\qquad(3d-2)(d-1)(2d-1),\qquad(d+2)(d+1).
\]
The cubic formula uses $j=\pm1$ and the quintic formula uses all four
shifts. For $d=3,4,6$ the four entries are, in that order,
$(2,1,70,20)$, $(3,1,210,30)$ and $(5,1,880,56)$. In the cubic range
$p>3$ only $5\mid5$ in the first column occurs. In the quintic range
$p>7$ only $11\mid880$ in the third column occurs. These are the two
exceptions in the table.
Its last column gives a lower bound for the valuation of the coefficient
times the kernel.
\begin{center}
\begin{tabular}{@{}ccrrr@{}}\toprule
moment & $(p,t,j)$ & $\operatorname{ord}_p(\text{coefficient})$ &
$\operatorname{ord}_p(\text{CD denominator})$ &
$\operatorname{ord}_p(\text{product})$\\\midrule
cubic   & $(5,-1/6,1)$  & $3$ & $1$ & $\ge5$\\
quintic & $(11,-1/6,2)$ & $3$ & $0$ & $\ge6$\\\bottomrule
\end{tabular}
\end{center}
For $(p,t,j)=(5,-1/6,1)$ the denominator is $-10/3$, of valuation
one, and the coefficient is $125/72$, of valuation three.
For $(11,-1/6,2)$, condition~(ii) fails at the second step because
$t+2=11/6$. The denominator is $-32/3$, a unit at $11$, and
$C_2=166375/20736=5^3\cdot11^3/20736$ has valuation three.
Both determinants in \eqref{eq:CD} have integral entries by
\eqref{eq:AkIntegral}. Hence the two lower bounds on the valuations
of the products are $3+(3-1)=5$ and $3+(3-0)=6$.
For all other off-diagonal terms, the kernel contributes at least four
powers of $p$ by Lemma~\ref{lem:offdiag}, and multiplying by the
corresponding integral coefficient preserves them. Put
$\chi=\chiThree(p)$ for $d=3,6$ and $\chi=\chiFour(p)$ for $d=4$.
The only remaining terms in \eqref{eq:M3decomp} and \eqref{eq:M5decomp}
therefore satisfy
\begin{align*}
 \Mom_{3,p}(t)&\equiv\gamma(t)\Kern_p(t,t)
              \equiv\gamma(t)\chi p^2\pmod{p^4} &&(p>3),\\
 \Mom_{5,p}(t)&\equiv C_0(t)\Kern_p(t,t)
              \equiv C_0(t)\chi p^2\pmod{p^4} &&(p>7).
\end{align*}
Here the second step in each line uses Lemma~\ref{lem:diagonal}.
Reading the $j=0$ entries of $\gamma$ and the $C_0$ column gives
the six stated coefficients.

The cubic congruence of Li and Sun \cite[Theorem~3.2(i)]{LiSun2026}
assumes $2t+1\not\equiv0\pmod p$ and $t(t+1)\not\equiv0\pmod{p^3}$.
Here $t(t+1)=-(d-1)/d^2$, whose valuation is at most one for $p>3$.
Their quintic theorem excludes $t\equiv0,-1,\pm1/2,-3/2\pmod p$.
For $t=-1/d$ and $p>3$, these conditions require that $p$ divide
none of $d-1,d-2,d+2,3d-2$. All three parameters satisfy the conditions
when $p>7$, and $d=4,6$ satisfy them when $p=7$.

For the three parameters there are six quintic evaluations at $p=5,7$, where
some of the individual coefficients $C_j(t)$ have denominators divisible
by $p$. We evaluate both sides directly.
The right-hand side $p^2 C_0(t)\chi$ is $p$-integral in every case,
where $\chi$ is the corresponding character of Lemma~\ref{lem:diagonal}.
The third column lists $V_n(t)$ modulo $p^4$ in order of increasing
$n$, for $0\le n<p$. The last two columns give the least nonnegative
residues of the moment and its stated value. For example, at $p=5$,
$t=-1/3$, $X=5/9\equiv70\pmod{625}$ and
$v_2(X)=(3(2+X)X-1)/8\equiv93$. The five reduced weighted summands are
$1,75,0,325,569$, with sum $970\equiv345$. On the right
$25(709/945)\chiThree(5)=-3545/189\equiv345\pmod{625}$,
as $189\cdot345+3545=68750=110\cdot625$.
\begin{center}
\small
\begin{tabular}{@{}rrlrr@{}}\toprule
$p$ & $t$ & $(V_0(t),\ldots,V_{p-1}(t))\bmod p^4$
 & $\Mom_{5,p}(t)$ & $p^2 C_0(t)\chi$\\\midrule
5 & $-1/3$ & $(1,70,93,15,66)$               &345&345\\
5 & $-1/4$ & $(1,235,573,480,216)$            &120&120\\
5 & $-1/6$ & $(1,591,486,291,501)$            &25&25\\
7 & $-1/3$ & $(1,1868,1690,1429,2229,1434,960)$ &1673&1673\\
7 & $-1/4$ & $(1,901,174,858,1721,222,1604)$    &1715&1715\\
7 & $-1/6$ & $(1,1468,398,515,2239,1377,1898)$  &686&686\\\bottomrule
\end{tabular}
\end{center}
For all six computations put $X=2t(t+1)+1$ and start with
$V_0(t)=1$, $V_1(t)=X$. With $1\le n\le p-2$, set
\[
 d_n^*=(2n+1)(n(n+1)+X)V_n(t)-n^3V_{n-1}(t),\qquad
 i_n^*=((n+1)^3)^{-1}\bmod p^4.
\]
The inverses exist because $n+1<p$. In increasing order of $n$ they
are $(547,463,459)$ at $5$ and $(2101,1245,1163,461,1056)$ at $7$.
The following successive numerators together with
$V_{n+1}(t)\equiv i_n^*d_n^*\pmod{p^4}$ reproduce the preceding table.
\[
\begin{array}{c|r|r}
 d&(d_n^*\bmod 625)_{n=1}^3&(d_n^*\bmod 2401)_{n=1}^5\\ \hline
 3&(119,405,474)&(1515,167,997,1576,874)\\
 4&(209,460,74)&(1392,1557,2099,1339,720)\\
 6&(138,357,189)&(783,1900,1637,1654,1798)
\end{array}
\]
For instance $119\cdot547=65093=104\cdot625+93$ gives the first
$v_2$ value. Let $y_n^*$ be the least nonnegative residue of
$(2n+1)^5V_n(t)^2$ modulo $p^4$. The last column below is the
exact rational number before reduction.
\[
\begin{array}{cc|l|r|r}
 p&d&(y_0^*,\ldots,y_{p-1}^*)&\sum y_n^*&p^2C_0(-1/d)\chi\\ \hline
 5&3&(1,75,0,325,569)&970&-3545/189\\
 5&4&(1,300,0,300,144)&745&9205/384\\
 5&6&(1,283,0,442,549)&1275&-220325/6912\\
 7&3&(1,75,769,0,442,716,2071)&4074&4963/135\\
 7&4&(1,1483,1095,0,1565,2080,293)&6517&-90209/1920\\
 7&6&(1,727,731,0,2125,827,1077)&5488&431837/6912
\end{array}
\]
Write the last column as $a/b$ and the fourth as $S$. All six
denominators $b$ are units at the corresponding prime. The six
integers $(bS-a)/p^4$ in order are
\[
 299,\quad443,\quad14453,\quad227,\quad5249,\quad15619.
\]
For example the first is $(189\cdot970+3545)/625=299$.
Thus $S-a/b=p^4((bS-a)/p^4)/b\in p^4\Zp$. This proves the
quintic congruences at both additional primes and completes all
six ordinary congruences for every prime $p>3$.
\end{proof}

The case $p=5$, $t=-1/6$ also follows from the exact identity of
Li and Sun \cite[Theorem~2.4]{LiSun2026}. It lies outside the hypotheses
of their Theorem~3.2(ii). Here $X=13/18$, so
$1-X=5/18$ and $2X-5=-32/9$. Write $p=5$,
$U=v_p(X)$, $W=v_{p-1}(X)$ and
$D=(1-X)(2X-5)$. In their identity the left side is
$D(\Mom_{5,p}(t)-C_0(t)\Mom_{1,p}(t))$.
The two coefficients of $U^2,W^2$ on the right are
\[
 p^6\{4p(p\mp1)(X-1)-3X^2+8X+1\},
\]
respectively. Both lie in $p^6\Zp$. The multiplier of $UW$ is
\[
 2p^4\{4p^4(1-X)+p^2(-X^2+8X-13)+3X^3-7X^2-5X+9\}.
\]
Thus the endpoint side of their identity is congruent modulo $p^6$ to
\[
 2p^4(3X^3-7X^2-5X+9)v_p(X)v_{p-1}(X)
 =2p^4(X-1)(3X^2-4X-9)v_p(X)v_{p-1}(X).
\]
Both endpoint values are integral by \eqref{eq:AkIntegral}.
The displayed term belongs to $5^5\mathbb Z_5$ because $5$ divides
$X-1$. Since $\operatorname{ord}_5(D)=1$, dividing the whole identity
by $D$ costs exactly one power of $5$ in the precision. In particular
\[
 \Mom_{5,5}(t)-C_0(t)\Mom_{1,5}(t)\in
 5^{-1}(5^5\mathbb Z_5+5^6\mathbb Z_5)=5^4\mathbb Z_5.
\]
Here $C_0(t)=8813/6912$ is a unit at $5$, so Lemma~\ref{lem:diagonal}
again gives the required quintic value.

\section{Moments at the two half-integral parameters}
\label{sec:halfIntegral}
This section treats the two half-integral parameters $t=1/2$ and $t=-1/2$. At $t=-1/2$ the coefficient $2t+1$ in \eqref{eq:dualraw} vanishes, and the two shifts are related by $V_n(-1-t)=V_n(t)$. We differentiate the undivided shift relation in $t$ before setting $t=-1/2$. For the first moment at $-1/2$, we instead differentiate $v_n(x)$ in $x=2t(t+1)+1$ at $x=1/2$. For parameters $t,s$ of $V_n$, write
\begin{equation}
 \Kern_p^{[1]}(t,s)=\frac{\partial}{\partial s}\Kern_p(t,s)
 =\sum_{n=0}^{p-1}(2n+1)V_n(t)V_n'(s),
 \label{eq:Kder}
\end{equation}
where the prime denotes differentiation in the parameter.

\begin{lemma}[Shift identities at the half-integral parameters]
\label{lem:confluent}
Fix $n\ge0$ and write $f(t)=V_n(t)$, $\lambda_n=(2n+1)^2$. Primes on $f$ denote differentiation with respect to $t$. Then
\begin{align}
 \lambda_n f(1/2)&=\frac{27}{8}f(3/2)+\frac18f(-1/2)-\frac52f(1/2),
 \label{eq:Lh}\\
 \lambda_n f(-1/2)&=\frac32f(1/2)+\frac14f'(1/2)-\frac12f(-1/2),
 \label{eq:Lm}\\
 \lambda_n^2f(1/2)&=\frac{3375}{128}f(5/2)-\frac{297}{8}f(3/2)
 +\frac{1553}{128}f(1/2)-\frac38f(-1/2)+\frac1{32}f'(1/2),
 \label{eq:L2h}\\
 \lambda_n^2f(-1/2)&=\frac{189}{32}f(3/2)+\frac{27}{32}f'(3/2)
 +\frac{19}{32}f(-1/2)-\frac{11}{2}f(1/2)-\frac34f'(1/2).
 \label{eq:L2m}
\end{align}
\end{lemma}

\begin{proof}
Substituting $t=1/2$ in \eqref{eq:eigen} gives \eqref{eq:Lh}. To obtain the identity at $-1/2$, differentiate \eqref{eq:dualraw} before dividing by $2t+1$. Write $J_n(t)=t(t+1)+(\lambda_n+1)/2$. The differentiated equation is
\[
\begin{aligned}
 &3(t+1)^2f(t+1)+(t+1)^3f'(t+1)+3t^2f(t-1)+t^3f'(t-1)\\
 &\qquad=\{2J_n(t)+(2t+1)^2\}f(t)+(2t+1)J_n(t)f'(t).
\end{aligned}
\]
Upon setting $t=-1/2$, the scalar on $f(t)$ is $2J_n(-1/2)=\lambda_n+1/2$. The reflection $f(-1-t)=f(t)$ gives
$f(-3/2)=f(1/2)$, $f'(-3/2)=-f'(1/2)$, and $f'(-1/2)=0$.  The remaining terms are
\[
 \frac32f(1/2)+\frac14f'(1/2)=\left(\lambda_n+\frac12\right)f(-1/2),
\]
which proves \eqref{eq:Lm}. We also need \eqref{eq:eigen} at $t=3/2$ and its $t$-derivative at $t=1/2$. The quotient and product rules give
\[
 \alpha'(t)=\frac{2(t+1)^2(4t+1)}{(2t+1)^2},\quad
 \beta'(t)=\frac{2t^2(4t+3)}{(2t+1)^2},\quad \gamma'(t)=-4t-2 .
\]
Their values at $1/2$ are $27/8,5/8,-4$. Using $f'(-1/2)=0$
in the differentiated shift relation gives the second of the two identities
\begin{align*}
 \lambda_n f(3/2)&=\tfrac{125}{16}f(5/2)+\tfrac{27}{16}f(1/2)-\tfrac{17}{2}f(3/2),\\
 \lambda_n f'(1/2)&=\tfrac{27}{8}f(3/2)+\tfrac{27}{8}f'(3/2)
                 +\tfrac58 f(-1/2)-4f(1/2)-\tfrac52 f'(1/2).
\end{align*}
For \eqref{eq:L2h}, insert these identities in
$\lambda_n^2f(1/2)=\tfrac{27}{8}\lambda_n f(3/2)
+\tfrac18\lambda_n f(-1/2)-\tfrac52\lambda_n f(1/2)$.
The coefficients of $f(5/2), f(3/2), f(1/2), f(-1/2),f'(1/2)$ are
\[
 \tfrac{27}{8}\tfrac{125}{16},\quad
 -\tfrac{27}{8}(\tfrac{17}{2}+\tfrac52),\quad
 \tfrac{27}{8}\tfrac{27}{16}+\tfrac{3}{16}+\tfrac{25}{4},\quad
 -\tfrac{1}{16}-\tfrac{5}{16},\quad\tfrac1{32},
\]
respectively. For \eqref{eq:L2m} use
$\lambda_n^2f(-1/2)=\tfrac32\lambda_n f(1/2)+\tfrac14\lambda_n f'(1/2)
-\tfrac12\lambda_n f(-1/2)$. In the order
$f(3/2),f'(3/2),f(-1/2),f(1/2),f'(1/2)$ the coefficients are
\[
 \tfrac{81}{16}+\tfrac{27}{32},\quad\tfrac{27}{32},\quad
 \tfrac{3}{16}+\tfrac{5}{32}+\tfrac14,\quad
 -\tfrac{15}{4}-1-\tfrac34,\quad-\tfrac58-\tfrac18 .
\]
\end{proof}

\begin{corollary}[Cubic and quintic moments in terms of the kernel]
\label{cor:terminal}
The cubic and quintic moments at $1/2$ and $-1/2$ satisfy
\begin{align}
 \Mom_{3,p}(1/2)&=\frac{27}{8}\Kern_p(1/2,3/2)+\frac18\Kern_p(1/2,-1/2)-\frac52\Kern_p(1/2,1/2),
 \label{eq:M3h}\\
 \Mom_{3,p}(-1/2)&=\frac32\Kern_p(-1/2,1/2)+\frac14\Kern_p^{[1]}(-1/2,1/2)-\frac12\Kern_p(-1/2,-1/2),
 \label{eq:M3m}\\
 \Mom_{5,p}(1/2)&=\frac{3375}{128}\Kern_p(1/2,5/2)-\frac{297}{8}\Kern_p(1/2,3/2)
 +\frac{1553}{128}\Kern_p(1/2,1/2)\notag\\
 &\qquad-\frac38\Kern_p(1/2,-1/2)+\frac1{32}\Kern_p^{[1]}(1/2,1/2),
 \label{eq:M5h}\\
 \Mom_{5,p}(-1/2)&=\frac{189}{32}\Kern_p(-1/2,3/2)+\frac{27}{32}\Kern_p^{[1]}(-1/2,3/2)
 +\frac{19}{32}\Kern_p(-1/2,-1/2)\notag\\
 &\qquad-\frac{11}{2}\Kern_p(-1/2,1/2)-\frac34\Kern_p^{[1]}(-1/2,1/2).
 \label{eq:M5m}
\end{align}
\end{corollary}

\begin{proof}
Fix $t=1/2$ or $-1/2$ and put $\lambda_n=(2n+1)^2$.
For $d=1,2$, multiplying a left side of Lemma~\ref{lem:confluent}
by $(2n+1)V_n(t)$ and summing gives
\[
 \sum_{n=0}^{p-1}(2n+1)\lambda_n^dV_n(t)^2
 =\sum_{n=0}^{p-1}(2n+1)^{2d+1}V_n(t)^2=\Mom_{2d+1,p}(t).
\]
On the right, each term $aV_n(s)+bV_n'(s)$ with $a,b$ independent of
$n$ gives, by \eqref{eq:kernel} and \eqref{eq:Kder},
\begin{align*}
 &\sum_{n=0}^{p-1}(2n+1)V_n(t)\bigl(aV_n(s)+bV_n'(s)\bigr)\\
 &\quad=a\Kern_p(t,s)+b\,\partial_s
       \sum_{n=0}^{p-1}(2n+1)V_n(t)V_n(s)
 =a\Kern_p(t,s)+b\Kern_p^{[1]}(t,s).
\end{align*}
Differentiation takes place before setting $s$ to any of the indicated
values, even when $s=t$. Thus \eqref{eq:Lh} gives
\eqref{eq:M3h} with $b=0$ throughout. In \eqref{eq:Lm} the term
with $s=1/2$ contributes the pair $(a,b)=(3/2,1/4)$, and the term
with $s=-1/2$ contributes $(-1/2,0)$, giving \eqref{eq:M3m}.
For \eqref{eq:L2h} the only nonzero derivative coefficient is $1/32$
at $s=1/2$. For \eqref{eq:L2m} the two pairs at $3/2$ and $1/2$ are
$(189/32,27/32)$ and $(-11/2,-3/4)$, respectively. Keeping the
undifferentiated terms with their stated coefficients gives
\eqref{eq:M5h} and \eqref{eq:M5m}.
\end{proof}

\begin{remark}
We shall evaluate the fifth moment at $1/2$ in two ways. Squaring \eqref{eq:Lh} before summing expresses it in terms of kernel values alone. Using \eqref{eq:M5h} instead requires the value of $\Kern_p^{[1]}(1/2,1/2)$, obtained by differentiating in the second argument before setting both arguments equal to $1/2$.
\end{remark}

To express the half-integral values in terms of a single sequence, put
\begin{equation}
u_n=V_n(-1/2)=v_n(1/2),\qquad
 w_n=V_n(1/2)=v_n(5/2)\qquad(n\ge0).
 \label{eq:uw}
\end{equation}
Take $u_{-1}=w_{-1}=0$ in boundary terms.
Write $\dot w_n=\partial_tV_n(t)|_{t=1/2}$ for $n\ge0$ and
$g(n)=(2n+1)(4n^2+2n+1)$ for every integer $n$.

\begin{lemma}[Expressing the value and derivative at $1/2$ through values at $-1/2$]
\label{lem:contiguous}
For every $n\ge0$,
\begin{align}
 w_n&=(2n+1)(4n^2+2n+1)u_n-8n^3u_{n-1},
 \label{eq:contig}\\
 \dot w_n&=\bigl(4(2n+1)^2+2\bigr)u_n-6w_n.
 \label{eq:derivativeIdentity}
\end{align}
\end{lemma}

\begin{proof}
Define the transfer and change-of-basis matrices by
\[
 T_x(n)=\begin{pmatrix}
 (2n+1)(n(n+1)+x)/(n+1)^3&-n^3/(n+1)^3\\ 1&0
 \end{pmatrix},\qquad
 C(n)=\begin{pmatrix}g(n)&-8n^3\\8n^3&g(-n)\end{pmatrix}.
\]
Equation~\eqref{eq:vrec} identifies multiplication by $T_x(n)$ with advancing
the column $(v_n(x),v_{n-1}(x))^{\mathsf T}$ by one index, also for $n=0$
by the initial values. To prove that $C(n)$ sends $(u_n,u_{n-1})^{\mathsf T}$ to $(w_n,w_{n-1})^{\mathsf T}$ for every $n$, it suffices to verify that advancing the index before or after this change of variables gives the same column. The required matrix identity is $C(n+1)T_{1/2}(n)=T_{5/2}(n)C(n)$. Put
$D_x=(2n+1)(n(n+1)+x)$ and $l=(n+1)^3$. The two products are
\begin{align*}
 C(n+1)T_{1/2}(n)
 &=\begin{pmatrix}
  g(n+1)D_{1/2}/l-8l&-n^3g(n+1)/l\\
  8D_{1/2}+g(-n-1)&-8n^3
 \end{pmatrix},\\
 T_{5/2}(n)C(n)
 &=\begin{pmatrix}
 (g(n)D_{5/2}-8n^6)/l&-n^3(8D_{5/2}+g(-n))/l\\
 g(n)&-8n^3
 \end{pmatrix}.
\end{align*}
The polynomial $g(n)=8n^3+8n^2+4n+1$ satisfies
\[
 g(n)-g(-n-1)=8D_{1/2},\qquad
 g(n+1)-g(-n)=8D_{5/2},\qquad
 g(n)g(-n)+64n^6=1 .
\]
Indeed the first two differences expand to
$16n^3+24n^2+16n+4$ and $16n^3+24n^2+48n+20$,
respectively. Also
$g(n)g(-n)=(8n^2+1)^2-(8n^3+4n)^2=1-64n^6$.
The first identity matches the lower-left entries of the two products,
and the second matches their upper-right entries. Both lower-right
entries equal $-8n^3$. The last identity gives $\det C(n)=1$,
so the products have the same determinant, $n^3/(n+1)^3$.
For $n\ge1$, subtracting these determinants gives $-8n^3$ times
the difference of their upper-left entries. Hence that difference
is zero. At $n=0$, $g(1)=21$, $g(-1)=-3$ and $T_{1/2}(0)$ has first
column $(1/2,1)^{\mathsf T}$ and zero second column. Thus both products
have first column $(21/2-8,4-3)^{\mathsf T}$, that is $(5/2,1)^{\mathsf T}$,
and zero second column. Since $C(0)$ is the identity matrix and both
sequences start with the column $(1,0)^{\mathsf T}$, induction gives
$(w_n,w_{n-1})^{\mathsf T}=C(n)(u_n,u_{n-1})^{\mathsf T}$.
The first row gives \eqref{eq:contig}. Equation~\eqref{eq:Lm} gives
$\dot w_n/4=(\lambda_n+1/2)u_n-(3/2)w_n$, which proves
\eqref{eq:derivativeIdentity} after multiplication by $4$.
\end{proof}

Let $\widehat u_n=16^nu_n$.

\begin{lemma}[Values of the normalized sequence at $p$ and $p-1$]
\label{lem:endpointValues}
For every prime $p>3$,
\begin{equation}
 \widehat u_p\equiv8,\qquad
 \widehat u_{p-1}\equiv256^{p-1}\pmod{p^3}.
 \label{eq:Vnormp}
\end{equation}
Consequently,
\begin{equation}
 u_p\equiv\frac12\pmod p,\qquad
 u_{p-1}\equiv1\pmod p,\qquad
 u_pu_{p-1}\equiv\frac12\pmod{p^3}.
 \label{eq:uendpoints}
\end{equation}
\end{lemma}

\begin{proof}
Put $A=16^{p-1}$, a unit since $p>3$.
By Proposition~\ref{prop:arithmetic-endpoints} in
Appendix~\ref{sec:arithmetic} we can write
$u_{p-1}=A+p^3a$ and $u_p=(2A)^{-1}+p^3b$ with $a,b\in\Zp$.
Since $16^p=16A$ we obtain
\begin{align*}
 \widehat u_{p-1}&=A(A+p^3a)=256^{p-1}+p^3Aa,\\
 \widehat u_p&=16A((2A)^{-1}+p^3b)=8+16p^3Ab .
\end{align*}
The last terms belong to $p^3\Zp$, proving \eqref{eq:Vnormp}.
Fermat's theorem gives $A\equiv1\pmod p$, and
$A^{-1}-1=(1-A)/A\equiv0\pmod p$. This proves the two individual
reductions in \eqref{eq:uendpoints}. For the product, keep $A$ exact
until cancellation to retain all three powers of $p$:
\[
 u_pu_{p-1}=\tfrac12+p^3\bigl(a/(2A)+Ab\bigr)+p^6ab
 \equiv\tfrac12\pmod{p^3}.
\]
\end{proof}

\begin{remark}
To match Mao's normalization, multiply \eqref{eq:vrec} at $x=1/2$ by
$16^{n+1}$. Then $\widehat u_0=1$, $\widehat u_1=8$ and
\[
 (n+1)^3\widehat u_{n+1}
 =(2n+1)\bigl(16n(n+1)+8\bigr)\widehat u_n-256n^3\widehat u_{n-1}.
\]
These initial values and this recurrence characterize the sequence called
$V_n$ in Mao \cite[\S1]{Mao2021}. Consequently Mao's
Theorems~1.1 and~1.3 give
\[
 \widehat u_p\equiv8+40p^3B_{p-3},\qquad
 \widehat u_{p-1}\equiv256^{p-1}-\tfrac32p^3B_{p-3}\pmod{p^4},
\]
recorded by Sun in \cite[Lemma~4.2]{Sun2026}. The normalization
$16^nV_n(-1/2)$ also appears in \cite[\S4]{SunTwoTypes}.
Proposition~\ref{prop:mao-independent} supplies a proof of the two
refinements used in Corollaries~\ref{cor:eighth-half}
and~\ref{cor:negative-half-bernoulli}.
\end{remark}

\begin{lemma}[The first moment at $-1/2$]
\label{lem:singularFirstMoment}
For every prime $p>3$,
\begin{equation}
 \Mom_{1,p}(-1/2)\equiv p\pmod{p^4}.
 \label{eq:singularMoment}
\end{equation}
\end{lemma}

\begin{proof}
For the recurrence \eqref{eq:vrec}, the two-point Christoffel--Darboux
identity is
\[
 \sum_{n=0}^{p-1}(2n+1)v_n(x)v_n(y)
 =p^3\frac{v_p(x)v_{p-1}(y)-v_{p-1}(x)v_p(y)}{x-y}.
\]
To take the diagonal, write $y=x+T$. The numerator without the
factor $p^3$ has zero constant term, and the coefficient of $T$ is
$v_p(x)v_{p-1}'(x)-v_{p-1}(x)v_p'(x)$. Dividing by $-T$ and
setting $T=0$ gives $p^3(v_{p-1}v_p'-v_pv_{p-1}')$ for the kernel.
Write $u'_n=v_n'(1/2)$, where the prime denotes differentiation in $x$.
Since $\xi(-1/2)=1/2$, this yields
\begin{equation}
 \Mom_{1,p}(-1/2)=p^3\bigl(u_{p-1}u'_p-u_pu'_{p-1}\bigr).
 \label{eq:singularCD}
\end{equation}

To compute $u'_n$, recall from \eqref{eq:Newtonv} that $v_n(x)=\sum_k\mathfrak a_k(n)P_k^*(x)$, where
\[
 P_k^*(x)=\frac1{(k!)^2}\prod_{r=1}^k\Bigl(\frac{x-1}2-r(r-1)\Bigr)
\]
and $P_k^*(\xi(t))=\binom tk\binom{t+k}{k}$. At $x=1/2$ each factor equals $-1/4-r(r-1)=-(2r-1)^2/4$, so put $\Omega_k=\sum_{r=1}^k(2r-1)^{-2}$, with $\Omega_0=0$.
The logarithmic derivative of the product then gives
\[
 (P_k^*)'(1/2)
 =\frac12P_k^*(1/2)\sum_{r=1}^k\frac1{-1/4-r(r-1)}
 =-2\Omega_kP_k^*(1/2),
\]
with the empty sum convention covering $k=0$. Writing the $k$th summand of $u_n$ as
\[
 \theta_{n,k}=\binom nk\binom{n+k}{k}\binom{-1/2}{k}\binom{k-1/2}{k},
\]
we obtain
\begin{equation}
 u_n=\sum_{k=0}^n\theta_{n,k},\qquad
 u'_n=-2\sum_{k=1}^n\theta_{n,k}\Omega_k.
 \label{eq:deltaProduct}
\end{equation}

For $1\le k<p$, the product of the first two binomial coefficients in $\theta_{n,k}$ has valuation one at both $n=p$ and $n=p-1$. Indeed,
\[
 \operatorname{ord}_p\!\left(\binom pk\binom{p+k}{k}\right)
 =\operatorname{ord}_p\!\left(\binom{p-1}{k}\binom{p-1+k}{k}\right)=1 .
\]
In the first product the factor $p$ comes from $\binom pk$, and in the second it comes from the numerator $p(p+1)\cdots(p+k-1)$ of $\binom{p-1+k}{k}$. The denominators $k!$ are units. For the other two factors, the odd product
$1\cdot3\cdots(2k-1)=(2k)!/(2^k k!)$ gives
\[
 \binom{-1/2}k=(-1)^k4^{-k}\binom{2k}k,\qquad
 \binom{k-1/2}k=4^{-k}\binom{2k}k.
\]
For $k\le h=(p-1)/2$ one has $2k<p$, so $\binom{2k}k$ is a unit and
$\Omega_k\in\Zp$. For $h<k<p$ one has $p<2k<2p$.
There is exactly one factor $p$ in $(2k)!$, none in $k!$, and the
only denominator in $\Omega_k$ divisible by $p$ is $p^2$. Hence
for both $n=p-1,p$,
\[
 \operatorname{ord}_p(\theta_{n,k}\Omega_k)
 \ \ge\ 
 \begin{cases}
 1+0+0=1,&1\le k\le h,\\
 1+2-2=1,&h<k<p.
 \end{cases}
\]
This gives $u'_{p-1}\in p\Zp$ and
$u'_p+2\theta_{p,p}\Omega_p\in p\Zp$.

For $k=p$,
\[
 \theta_{p,p}=-\frac{\binom{2p}{p}^3}{16^p}.
\]
The term $r=(p+1)/2$ in $\Omega_p$ is $1/p^2$, and the remaining odd
integers in $1,3,\ldots,2p-1$ represent the nonzero residues modulo $p$ once each. Inversion permutes these residues, so
\[
 \sum_{a=1}^{p-1}a^{-2}\equiv\sum_{a=1}^{p-1}a^{2}
 =\frac{(p-1)p(2p-1)}6\equiv0\pmod p
\]
because $p>3$. Therefore
\[
 p^2\Omega_p
 =1+p^2\!\sum_{\substack{1\le r\le p\\2r-1\ne p}}
       \frac1{(2r-1)^2}
 \equiv1\pmod{p^3}.
\]
Multiplying $u'_p+2\theta_{p,p}\Omega_p\in p\Zp$ by $p^2$
and substituting the two values just obtained gives
\begin{equation}
 p^2u'_p\equiv2\frac{\binom{2p}{p}^3}{16^p}\pmod{p^3}.
 \label{eq:deltap}
\end{equation}
In \eqref{eq:singularCD} the term containing $u'_p$ is $p$ times $p^2u_{p-1}u'_p$, so we need this last product modulo $p^3$. Use Wolstenholme's congruence $\binom{2p}{p}\equiv2\pmod{p^3}$ \cite{Wolstenholme} and $\widehat u_{p-1}\equiv 256^{p-1}\pmod{p^3}$, both proved in Appendix~\ref{sec:arithmetic}. Then
\begin{equation}
 p^2u_{p-1}u'_p
 \equiv \frac{16\widehat u_{p-1}}{16^{2p-1}}
 =\frac{\widehat u_{p-1}}{256^{p-1}}
 \equiv1\pmod{p^3}.
 \label{eq:keyEndpoint}
\end{equation}
Substitution in \eqref{eq:singularCD} proves \eqref{eq:singularMoment},
because $p^3u_pu'_{p-1}$ is divisible by $p^4$.
\end{proof}

\begin{lemma}[Five telescoping identities for quadratic forms]
\label{lem:telescopers}
For each integer $n\ge0$ define
\begin{align}
 F_n^{3,-}&=2n^6u_n^2-2n^4(2n^2-1)u_nu_{n-1}+2n^6u_{n-1}^2,
 \label{eq:F3minus}\\
 F_n^{5,-}&=\frac{n^6(8n^2-8n-17)}8u_n^2
 -\frac{n^4(16n^4-74n^2+41)}8u_nu_{n-1}\notag\\
 &\qquad+\frac{n^6(8n^2+8n-17)}8u_{n-1}^2,
 \label{eq:F5minus}\\
 F_n^{1,+}&=4n^6(8n^2+8n+3)u_n^2
 -4n^4(16n^4-2n^2+1)u_nu_{n-1}\notag\\
 &\qquad+4n^6(8n^2-8n+3)u_{n-1}^2,
 \label{eq:F1plus}\\
 F_n^{3,+}&=\frac{16n^6}{3}(16n^4+16n^3+11n^2+5n+1)u_n^2\notag\\
 &\qquad-\frac{16n^6}{3}(32n^4+6n^2-1)u_nu_{n-1}\notag\\
 &\qquad+\frac{16n^6}{3}(16n^4-16n^3+11n^2-5n+1)u_{n-1}^2,
 \label{eq:F3plus}\\
 F_n^D&=-2n^6(104n^2+88n+27)u_n^2
 +2n^4(208n^4-18n^2+5)u_nu_{n-1}\notag\\
 &\qquad-2n^6(104n^2-88n+27)u_{n-1}^2.
 \label{eq:FD}
\end{align}
Then, for every $n\ge0$,
\begin{align}
 F_{n+1}^{3,-}-F_n^{3,-}&=\left((2n+1)^3+\frac12(2n+1)\right)u_n^2,
 \label{eq:tel3minus}\\
 F_{n+1}^{5,-}-F_n^{5,-}&=\left((2n+1)^5-\frac{19}{32}(2n+1)\right)u_n^2,
 \label{eq:tel5minus}\\
 F_{n+1}^{1,+}-F_n^{1,+}&=(2n+1)w_n^2,
 \label{eq:tel1plus}\\
 F_{n+1}^{3,+}-F_n^{3,+}&=\bigl((2n+1)^3+3(2n+1)\bigr)w_n^2,
 \label{eq:tel3plus}\\
 F_{n+1}^{D}-F_n^{D}&=(2n+1)w_n\dot w_n-\frac12(2n+1)u_n^2.
 \label{eq:telD}
\end{align}
\end{lemma}

\begin{proof}
Temporarily regard $X,Y$ as independent variables, to be specialized to
$u_n,u_{n-1}$ after coefficient comparison. With $q=2n+1$, put
$g_n=g(n)=q(q^2-q+1)$ and $L=q(q^2+1)/4$.
Indeed $q^2+1=4n(n+1)+2$ and $q^2-q+1=4n^2+2n+1$.
In these variables \eqref{eq:vrec} and \eqref{eq:contig} read
\[
(n+1)^3 u_{n+1}=LX-n^3Y,\qquad w_n=g_nX-8n^3Y .
\]
Each of the five forms has the shape $F_n=n^6P(n)X^2+n^4R(n)XY+n^6P(-n)Y^2$,
with $R$ even. Put $S_n=F_{n+1}-F_n$ and write $[X^iY^j]S_n$
for the coefficient of $X^iY^j$. With $P_+=P(n+1)$ and $R_+=R(n+1)$,
the substitution $(u_{n+1},u_n)=((LX-n^3Y)/(n+1)^3,X)$ gives
\[
 F_{n+1}=P_+(LX-n^3Y)^2+(n+1)R_+X(LX-n^3Y)
            +(n+1)^6P(-n-1)X^2.
\]
After subtracting $F_n$ the three coefficients are
\begin{align*}
 [X^2]S_n&=P_+L^2+(n+1)R_+L+(n+1)^6P(-n-1)-n^6P(n),\\
 [XY]S_n&=-n^3\{2P_+L+(n+1)R_++nR(n)\},\\
 [Y^2]S_n&=n^6\{P_+-P(-n)\}.
\end{align*}
Here is the polynomial arithmetic for all five rows. Set $v=(q+1)/2=n+1$
and, only in this calculation, define
\[
 A(q)=P(v),\qquad B(q)=vR(v),\qquad
 D(q)=v^6P(-v)-n^6P(n).
\]
Replacing $q$ by $-q$ sends $v$ to $-n$ and $n$ to $-v$.
Thus $A(-q)=P(-n)$, $B(-q)=-nR(n)$ and $D(-q)=-D(q)$.
Write $\widehat A_i=[q^i]A$, $\widehat B_i=[q^i]B$ and $\widehat D_i=[q^i]D$, giving
out-of-range indices value zero. If $P(n)=\sum_j p_j^*n^j$ and
$R(n)=\sum_j r_j^*n^j$, the binomial theorem gives
\begin{align*}
 \widehat A_i&=\sum_j 2^{-j}\binom ji p_j^*,&
 \widehat B_i&=\sum_j 2^{-j-1}\binom{j+1}i r_j^*,\\
 \widehat D_i&=(1-(-1)^i)\sum_j(-1)^j2^{-j-6}\binom{j+6}i p_j^* .
\end{align*}
For the third formula take the odd part of $v^6P(-v)$ and multiply
by $2$. In the table the entries of each tuple are in increasing
index order, omitting trailing zeros. A denominator divides the
entire tuple. Only odd indices are listed for $D$.
\begingroup\small\setlength{\arraycolsep}{3pt}
\[
\begin{array}{c|l|l|l}
 & (\widehat A_i)_{i\ge0}&(\widehat B_i)_{i\ge0}&(\widehat D_{2i+1})_{i\ge0}\\ \hline
 3,-&(2)&(1,-1,-3,-1)/2&(3,10,3)/8\\
 5,-&(-19,0,2)/8&(-47,19,91,17,-10,-2)/32&(-29,-44,47,10)/128\\
 1,+&(36,32,8)&(-3,-9,-17,-19,-10,-2)&(3,16,23,6)/4\\
 3,+&(148,288,236,96,16)/3&(-5,-37,-108,-168,-155,-87,-28,-4)/3&(5,77,215,135,16)/12\\
 D&(-194,-192,-52)&(27,113,233,251,130,26)/2&(-31,-228,-347,-82)/8
\end{array}
\]
\endgroup
For $i\ge0$ let $\widehat a_i,\widehat b_i,\widehat c_i$ be the coefficients of $q^i$
in the three normalized columns of the next table. The preceding
coefficient identities and $L=(q^3+q)/4$ give
\begin{align*}
 \widehat a_i&=\frac{\widehat A_{i-1}+2\widehat A_{i-3}+\widehat A_{i-5}}{16}
        +\frac{\widehat B_i+\widehat B_{i-2}}4+\widehat D_{i+1},\\
 \widehat b_i&=\frac{\widehat A_i+\widehat A_{i-2}}{16}
        +\frac{1-(-1)^{i+1}}8 \widehat B_{i+1},&
 \widehat c_i&=\frac{1-(-1)^{i+1}}{64}\widehat A_{i+1}.
\end{align*}
For example, in row $(5,-)$ the degree-four entry of the first
column is $0+(-10+91)/128+47/128=1$.
The constant entry of the second is $-19/128+19/128=0$.
All normalizations here are polynomial divisions before evaluation,
so multiplying back also gives the identities at $n=0$.
With $e=4q^2+2$ the resulting table is
\[
\begin{array}{c|ccc}
 & [X^2]S_n/q & [XY]S_n/(-8n^3q) & [Y^2]S_n/(64n^6q)\\ \hline
 3,- & q^2+1/2 &0&0\\
 5,- & q^4-19/32 &0&0\\
1,+ &g_n^2&2g_n&1\\
 3,+ &(q^2+3)g_n^2&2(q^2+3)g_n&q^2+3\\
 D &g_n(e-6g_n)-1/2&e-12g_n&-6
\end{array}
\]
In the negative rows the second and third columns vanish, giving
\eqref{eq:tel3minus} and \eqref{eq:tel5minus} directly. For the
two positive rows the respective first columns are
\begin{align*}
 q^6-2q^5+3q^4-2q^3+q^2&=g_n^2,\\
 q^8-2q^7+6q^6-8q^5+10q^4-6q^3+3q^2&=(q^2+3)g_n^2 .
\end{align*}
Multiplying back the column factors gives $q(g_nX-8n^3Y)^2$
and $q(q^2+3)(g_nX-8n^3Y)^2$, respectively. For the last row
$e-12g_n=-12q^3+16q^2-12q+2$ and
\[
 g_n(e-6g_n)-1/2=-6q^6+16q^5-22q^4+18q^3-8q^2+2q-1/2.
\]
Thus that row gives
$q\{(g_nX-8n^3Y)(eX-6(g_nX-8n^3Y))-X^2/2\}$.
Now $g_nX-8n^3Y=w_n$ and $eX-6w_n=\dot w_n$ by
\eqref{eq:contig} and \eqref{eq:derivativeIdentity}. This proves
\eqref{eq:tel1plus}--\eqref{eq:telD}. Each $F_0$ is zero since
all its coefficients contain $n^4$.
\end{proof}

\begin{remark}[Comparison with the endpoint identities of Li and Sun]
Four of the five forms in Lemma~\ref{lem:telescopers} also follow from Theorems~2.2 and~2.4 of Li and Sun~\cite{LiSun2026}. For each positive integer $N$, put
$U=v_N(x)$, $V=v_{N-1}(x)$ and
$S_r=S_r(N,x)=\sum_{n=0}^{N-1}(2n+1)^r v_n(x)^2$.
Denote the two right-hand sides by $H_3^{\mathrm{LS}}(N,x)$ and $H_5^{\mathrm{LS}}(N,x)$, respectively.
They are given by
\begin{align*}
 r_N(x)&=4N(N-1)(x-1)-3x^2+8x+1,\\
 s_N(x)&=4N^4(1-x)+N^2(-x^2+8x-13)+3x^3-7x^2-5x+9,\\
 H_3^{\mathrm{LS}}(N,x)&=-\tfrac{N^6}{x-1}(U-V)^2+2N^4UV\qquad(x\ne1),\\
 H_5^{\mathrm{LS}}(N,x)&=N^6\bigl(r_N(x)U^2+r_{-N}(x)V^2\bigr)+2N^4s_N(x)UV .
\end{align*}
In this notation the left-hand sides are
\[
 S_3+xS_1,\qquad (1-x)(2x-5)S_5-(1-x)(3x^3-5x^2-7x+2)S_1 .
\]
At $x=1/2$ the expressions reduce to $S_3+S_1/2$ and $-2S_5+19S_1/16$. At $x=5/2$ they reduce to $S_3+5S_1/2$ and $3S_1/16$. Comparing with the sums of the first four differences in Lemma~\ref{lem:telescopers} gives
\[
 \begin{aligned}
 F_N^{3,-}&=H_3^{\mathrm{LS}}(N,1/2),&
 F_N^{5,-}&=-\tfrac12 H_5^{\mathrm{LS}}(N,1/2),\\
 F_N^{1,+}&=\tfrac{16}{3}H_5^{\mathrm{LS}}(N,5/2),&
 F_N^{3,+}&=H_3^{\mathrm{LS}}(N,5/2)+\tfrac12 F_N^{1,+}.
 \end{aligned}
\]
These four equalities also hold coefficient by coefficient as identities of quadratic forms. Write $X=u_N$ and $Y=u_{N-1}$, and put $g_\pm=g(\pm N)$. At $x=5/2$ the matrix $C(N)$ of the proof of Lemma~\ref{lem:contiguous} gives $(U,V)=(w_N,w_{N-1})=(g_+X-8N^3Y,\,8N^3X+g_-Y)$. Substituting these expressions in a quadratic form $f_{20}U^2+f_{11}UV+f_{02}V^2$ gives the coefficient triple, in the order $X^2,XY,Y^2$,
\[
\begin{aligned}
 &\bigl(f_{20}g_+^2+8N^3f_{11}g_++64N^6f_{02},\\
 &\qquad -16N^3f_{20}g_++f_{11}(g_+g_--64N^6)+16N^3f_{02}g_-,\\
 &\qquad 64N^6f_{20}-8N^3f_{11}g_-+f_{02}g_-^2\bigr).
\end{aligned}
\]
At $x=5/2$ the coefficients are $r_{\pm N}=6N(N\mp1)+9/4$ and
$s_N=-6N^4+3N^2/4-3/8$. For $H_3^{\mathrm{LS}}$ the substitution gives
\begin{align*}
 U-V&=(8N^2+4N+1)X-(8N^2-4N+1)Y,\\
 UV&=8N^3g_+ X^2+(1-128N^6)XY-8N^3g_-Y^2
\end{align*}
since $g_+g_-=1-64N^6$. In $-(2/3)N^6(U-V)^2+2N^4UV$
the coefficient of $X^2$, divided by $N^6$, is
\[
 -\tfrac23(8N^2+4N+1)^2+16Ng_+
 =\tfrac23(128N^4+128N^3+64N^2+16N-1).
\]
Replacing $N$ by $-N$ gives the corresponding $Y^2$ coefficient.
For $XY$ divide by $N^4$ to obtain
\[
 \tfrac43N^2((8N^2+1)^2-16N^2)+2(1-128N^6)
 =-\tfrac23(256N^6-2N^2-3).
\]
These are exactly the three normalized coefficients in
$F_N^{3,+}-F_N^{1,+}/2$. In $H_5^{\mathrm{LS}}(N,5/2)$ take
$f_{20}=N^6(6N(N-1)+9/4)$,
$f_{02}=N^6(6N(N+1)+9/4)$, and
$f_{11}=2N^4(-6N^4+3N^2/4-3/8)$. The three entries of the
displayed change-of-variables formula simplify to
\[
 \tfrac34N^6(8N^2+8N+3),\quad
 -\tfrac34N^4(16N^4-2N^2+1),\quad
 \tfrac34N^6(8N^2-8N+3),
\]
respectively. Multiplication by $16/3$ gives \eqref{eq:F1plus}.
At $x=1/2$ one has $(U,V)=(X,Y)$,
$r_{\pm N}=-2N(N\mp1)+17/4$ and
$s_N=2N^4-37N^2/4+41/8$.
Thus $H_3^{\mathrm{LS}}=2N^6(X-Y)^2+2N^4XY$, while $-H_5^{\mathrm{LS}}/2$ has pure-square
coefficients $N^6(8N^2\mp8N-17)/8$ and mixed coefficient
$-N^4(16N^4-74N^2+41)/8$. These are \eqref{eq:F3minus} and
\eqref{eq:F5minus}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:firstmoments}]
Lemma~\ref{lem:singularFirstMoment} gives the first moment at $-1/2$.
For the first moment at $1/2$, summing \eqref{eq:tel1plus} gives
\[
 \Mom_{1,p}(1/2)=\sum_{n=0}^{p-1}(F_{n+1}^{1,+}-F_n^{1,+})
                  =F_p^{1,+}-F_0^{1,+}=F_p^{1,+}.
\]
In \eqref{eq:F1plus}, the two pure coefficients at $n=p$ are
$12p^6\pm32p^7+32p^8$, while the mixed coefficient is
$-4p^4+8p^6-64p^8$. All three products $u_p^2,u_{p-1}^2,u_pu_{p-1}$
are integral. Discarding multiples of $p^7$ gives
\[
 F_p^{1,+}\equiv-4p^4u_pu_{p-1}+p^6\bigl(8u_pu_{p-1}+12u_p^2+12u_{p-1}^2\bigr).
\]
The first term contributes $-2p^4$ modulo $p^7$ because
$u_pu_{p-1}\equiv1/2\pmod{p^3}$. In the second term the bracket
has residue $8\cdot(1/2)+12\cdot(1/4)+12\cdot1=19$ modulo $p$
by \eqref{eq:uendpoints}. Thus $\Mom_{1,p}(1/2)\equiv-2p^4+19p^6\pmod{p^7}$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ten}]
The six ordinary cases were proved in Section~\ref{sec:ordinary}.
At the negative half-integral parameter, summing
\eqref{eq:tel3minus} and \eqref{eq:tel5minus} gives
\begin{align*}
 \Mom_{3,p}(-1/2)+\tfrac12\Mom_{1,p}(-1/2)&=F_p^{3,-}-F_0^{3,-}=F_p^{3,-},\\
 \Mom_{5,p}(-1/2)-\tfrac{19}{32}\Mom_{1,p}(-1/2)&=F_p^{5,-}-F_0^{5,-}=F_p^{5,-}.
\end{align*}
In both forms the pure terms have a factor $p^6$, and the mixed
term has a factor $p^4$. Since $u_p,u_{p-1}\in\Zp$ and the only
denominators are powers of $2$, the right sides lie in $p^4\Zp$.
This gives
\[
 \Mom_{3,p}(-1/2)\equiv-\frac12\Mom_{1,p}(-1/2),\qquad
 \Mom_{5,p}(-1/2)\equiv\frac{19}{32}\Mom_{1,p}(-1/2)\pmod{p^4}.
\]
Equation~\eqref{eq:M1minusHalf} proves \eqref{eq:M3minusHalf} and \eqref{eq:M5minusHalf} for every $p>3$.

For the cubic moment at $1/2$, summing \eqref{eq:tel3plus} gives
\[
 \Mom_{3,p}(1/2)+3\Mom_{1,p}(1/2)=F_p^{3,+}.
\]
In \eqref{eq:F3plus} keep the constant term in each polynomial
multiplying $16p^6/3$. By \eqref{eq:uendpoints} their total is
$u_p^2+u_pu_{p-1}+u_{p-1}^2\equiv1/4+1/2+1=7/4\pmod p$.
Consequently $F_p^{3,+}\equiv(28/3)p^6\pmod{p^7}$ and
\[
 \Mom_{3,p}(1/2)\equiv(28/3)p^6-3(-2p^4+19p^6)
 =6p^4-(143/3)p^6\pmod{p^7}.
\]

For the fifth moment at $1/2$, squaring \eqref{eq:Lh} and summing with weight $2n+1$ over $0\le n<p$ gives
\begin{align*}
 \Mom_{5,p}(1/2)={}&\tfrac{729}{64}\Kern_p(3/2,3/2)+\tfrac1{64}\Kern_p(-1/2,-1/2)
       +\tfrac{25}{4}\Kern_p(1/2,1/2)\\
 &+\tfrac{27}{32}\Kern_p(3/2,-1/2)-\tfrac{135}{8}\Kern_p(3/2,1/2)
       -\tfrac58\Kern_p(-1/2,1/2).
\end{align*}
For the pairs $(-1/2,1/2),(-1/2,3/2),(1/2,3/2)$, the denominators $2(t-s)(t+s+1)$ in \eqref{eq:CD} have absolute values $2,8,6$, respectively. Shifting from $-1/2$ to $1/2$ and from $1/2$ to $3/2$ introduces the factors $1/2$ and $3/2$. All these numbers are units for $p>3$, so each mixed term vanishes modulo $p^4$ by Lemma~\ref{lem:offdiag}. The least nonnegative residues of $1/2$ and $3/2$ are $(p+1)/2$ and $(p+3)/2$, respectively. Thus, at both points $t\in\{1/2,3/2\}$, the quotient $(t-r)/p$ by the least nonnegative residue $r$ of $t$ equals $-1/2$, and $2t+1$ is a unit. Proposition~\ref{prop:arithmetic-diagonal} (Sun~\cite[Corollary~4.2]{Sun2026}) gives $\Kern_p(1/2,1/2)\equiv\Kern_p(3/2,3/2)\equiv0\pmod{p^4}$. Thus \eqref{eq:singularMoment} yields
\[
 \Mom_{5,p}(1/2)\equiv \tfrac1{64}\Kern_p(-1/2,-1/2)\equiv \tfrac p{64}\pmod{p^4}.
\]
This proves \eqref{eq:M5plusHalf} for every prime $p>3$.
\end{proof}

\begin{remark}[Scope at the odd prime three]
The common odd-prime range $p>3$ in Theorem~\ref{thm:ten} is sharp.
To see exactly which formulas remain valid at the integral parameters
when $p=3$, let $\mathrm{rhs}_r(t)$ denote the right-hand side of the corresponding
congruence of Theorem~\ref{thm:ten} evaluated at $3$ (with
$\chiFour(3)=-1$). Put $X=\xi(t)$ and $v_2(X)=(3(2+X)X-1)/8$.
The defining sum becomes
$\Mom_{r,3}(t)=1+3^rX^2+5^rv_2(X)^2$. Evaluating it gives
\[
\begin{array}{c|cc|rr}
 t & X & v_2(X) &
 \operatorname{ord}_3(\Mom_{3,3}(t)-\mathrm{rhs}_3(t)) &
 \operatorname{ord}_3(\Mom_{5,3}(t)-\mathrm{rhs}_5(t))\\ \hline
 1/2 & 5/2 &131/32 &8&3\\
 -1/2 &1/2 &11/32 &3&3\\
 -1/4 &5/8 &251/512 &4&3
\end{array}
\]
In the order of the three rows, the exact differences
$(\Mom_{3,3}-\mathrm{rhs}_3,\Mom_{5,3}-\mathrm{rhs}_5)$ are
\[
 \left(\frac{37404261}{1024},\frac{55184301}{1024}\right),\quad
 \left(\frac{24597}{1024},\frac{439533}{1024}\right),\quad
 \left(\frac{9427509}{262144},\frac{1121428449}{1310720}\right).
\]
The denominators are prime to $3$. Dividing each numerator by the
power of $3$ in its column gives the pairs
$(5701,2043863)$, $(911,16279)$ and $(116389,41534387)$.
None of these integers is divisible by $3$, proving the exact
valuations. Thus the cubic formulas at $1/2$
and $-1/4$ retain their stated precision, whereas none of the three
quintic formulas does. The other two parameters $-1/3,-1/6$ lie outside
$\mathbb Z_3$.
\end{remark}

\begin{remark}[The kernel derivative at $(1/2,1/2)$]
The fifth difference identity \eqref{eq:telD} evaluates the derivative in \eqref{eq:M5h}. Since $F_0^D=0$ and $F_p^D\in p^4\Zp$, summation gives
\[
 \Kern_p^{[1]}(1/2,1/2)=\tfrac12\Mom_{1,p}(-1/2)+F_p^D\equiv \tfrac p2\pmod{p^4}
 \qquad(p>3).
\]
To compare with the identity of Li and Sun, write $S_r(x)=S_r(p,x)$
and put $x_0=5/2$, $a(x)=(1-x)(2x-5)$,
$b(x)=(x-1)(3x^3-5x^2-7x+2)$. In
$a(x)S_5(x)+b(x)S_1(x)=H_5^{\mathrm{LS}}(p,x)$ we have
\begin{align*}
 a(x_0)&=0,& a'(x_0)&=2(1-x_0)-(2x_0-5)=-3,\\
 b(x_0)&=(3/2)(1/8)=3/16,&
 b'(x_0)&=1/8+(3/2)(9x_0^2-10x_0-7)=73/2 .
\end{align*}
Differentiate in $x$ before evaluating at $x_0$. The term
$a(x_0)S_5'(x_0)$ vanishes and the remaining terms give
\[
 -3S_5(x_0)+\tfrac{73}{2}S_1(x_0)+\tfrac{3}{16}S_1'(x_0)=\partial_x H_5^{\mathrm{LS}}(p,x_0).
\]
In $H_5^{\mathrm{LS}}(p,x)$ each coefficient of $U^2,UV,V^2$ is $p^4$ times a
polynomial in $\Z[x]$, and differentiation preserves this factor.
For $j=p,p-1$ the values $w_j=v_j(x_0)$ and $u_j=v_j(1/2)$ are
integral by \eqref{eq:AkIntegral}. Since $\xi'(1/2)=4$,
$4v_j'(x_0)=\dot w_j=(4(2j+1)^2+2)u_j-6w_j$ is also integral.
For any one of the coefficients $c(x)$ the derivative of
$c(x)v_i(x)v_j(x)$ is $c'v_iv_j+c(v_i'v_j+v_iv_j')$,
so $\partial_xH_5^{\mathrm{LS}}(p,x_0)\in p^4\Zp$. Moreover,
$S_1(x_0)\equiv0\pmod{p^4}$ by \eqref{eq:M1plusHalf}. Thus
\[
 S_1'(x_0)=2\sum_{j=0}^{p-1}(2j+1)w_j\frac{\dot w_j}4
          =\tfrac12\Kern_p^{[1]}(1/2,1/2),\qquad
 3S_5(x_0)\equiv\tfrac3{16}S_1'(x_0)\pmod{p^4}.
\]
Division by the unit $3$ gives
$\Mom_{5,p}(1/2)\equiv\Kern_p^{[1]}(1/2,1/2)/32
\equiv (p/2)/32=p/64\pmod{p^4}$.

For a direct reduction of \eqref{eq:M5h}, the terms with second
arguments $3/2$, $1/2$ and $-1/2$ in the undifferentiated kernels
were treated in the proof of \eqref{eq:M5plusHalf}. For
$\Kern_p(1/2,5/2)$ the denominator is $-16$, and the two shift factors
are $3/2,5/2$. Thus Lemma~\ref{lem:offdiag} applies for $p>5$.
For $p=5$ the determinant in \eqref{eq:CD} is integral and the
denominator remains a unit. The kernel belongs to $5^3\mathbb Z_5$,
and its coefficient $3375/128=5^3\cdot27/128$ contributes three
further powers of $5$. Only the derivative term remains, again giving
$p/64$ modulo $p^4$.
\end{remark}

\begin{remark}[Two exceptional residue classes]\label{rem:half-residue-disks}
Fix a prime $p>3$ and put $\widetilde\rho_2(X)=3X^3-5X^2-7X+2$.
This polynomial agrees with $(2X-5)\rho_2(X)$ for $X\ne5/2$ and is defined also at $X=5/2$. The first moment at $-1/2$ and the fifth moment at $1/2$ extend to the full residue classes of those parameters as follows.
\[
 \begin{aligned}
 \Mom_{1,p}(t)&\equiv p
       &&\bigl(t\in -\tfrac12+p\Zp\bigr),\\
 \Mom_{5,p}(t)&\equiv p\,\frac{\widetilde\rho_2(\xi(t))}{(2t+1)(2t+3)}
       &&\bigl(t\in \tfrac12+p\Zp\bigr)
 \end{aligned}
 \qquad\pmod{p^4}.
\]
The right-hand sides can be anticipated from the expressions of Li and Sun \cite[Lemma~3.2 and Theorem~3.2(ii)]{LiSun2026}. Write $t=r+pq$ with $r$ the least nonnegative residue of $t$ modulo $p$ and $q\in\Zp$. The first class has $r=(p-1)/2$, so $p(1+2q)=2t+1$. The second has $r=(p+1)/2$, so $p(1+2q)=2t-1$. These equalities suggest how the factors in the two expressions cancel. We prove the congruences below because Li and Sun's hypotheses exclude the respective classes.

\emph{First moment in the class of $-1/2$.}
Recall that $X_0=1/2$ and consider the polynomial $\M_{p,0}(X)=\sum_{n=0}^{p-1}(2n+1)v_n(X)^2$. For $k<p$ the Newton polynomial $P_k^*$ has coefficients in $\Zp$, since $2$ and $k!$ are units. The Newton expansion \eqref{eq:Newtonv} therefore gives $v_n\in\Zp[X]$ for $n<p$, and hence $\M_{p,0}\in\Zp[X]$. Differentiating the diagonal Christoffel--Darboux identity in $X$ cancels the two products of first derivatives and yields
\[
 \M_{p,0}'(X_0)=p^3\bigl(u_{p-1}v_p''(X_0)-u_p v_{p-1}''(X_0)\bigr).
\]
In the Newton expansion of $v_p''(X_0)$, all terms with $k<p$ are integral by the same coefficient argument. For $k=p$ the corresponding summand is $\binom{2p}{p}(P_p^*)''(X_0)$. The product $P_p^*(X)=\prod_{r=1}^p\bigl(2X-1-(2r-1)^2\bigr)/(4^p(p!)^2)$ gives
\[
 P_p^*(X_0)=-\binom{2p}{p}^{\!2}/16^p\in\Zp^\times,\qquad
 \frac{(P_p^*)''(X_0)}{P_p^*(X_0)}=8\sum_{1\le r<r'\le p}\bigl((2r-1)(2r'-1)\bigr)^{-2}.
\]
Indeed, the derivative of each linear factor divided by that factor at $X_0$ is $-2/(2r-1)^2$, and each unordered pair occurs twice. In the sum over $r<r'$, the pairs in which $2r-1=p$ or $2r'-1=p$ contribute $p^{-2}\sum_{1\le j\le p,\ 2j-1\ne p}(2j-1)^{-2}$. The inner sum belongs to $p\Zp$ by the nonzero-residue calculation preceding \eqref{eq:deltap}, and the contribution from every remaining pair belongs to $\Zp$. Thus $v_p''(X_0)\in p^{-1}\Zp$, while $v_{p-1}''(X_0)\in\Zp$, and $\M_{p,0}'(X_0)\in p^2\Zp$. For $t\in -1/2+p\Zp$ we have $\Delta=\xi(t)-X_0=2(t+1/2)^2\in p^2\Zp$. As $\M_{p,0}\in\Zp[X]$, its value at $X_0+\Delta$ has the form $\M_{p,0}(X_0)+\Delta\M_{p,0}'(X_0)+\Delta^2c_0$ with $c_0\in\Zp$. Both correction terms lie in $p^4\Zp$. Since $\M_{p,0}(\xi(t))=\Mom_{1,p}(t)$ and $\M_{p,0}(X_0)\equiv p\pmod{p^4}$ by \eqref{eq:singularMoment}, the first congruence follows.

\emph{Fifth moment in the class of $1/2$.}
Square \eqref{eq:eigen} and sum with weight $2n+1$. The three pairs of distinct parameters are $(t-1,t),(t-1,t+1),(t,t+1)$. Their respective denominators in \eqref{eq:CD} are $-4t,-4(2t+1),-4(t+1)$, congruent to $-2,-8,-6$ modulo $p$. The factors $t$ and $t+1$ used to shift the kernel arguments by one are also units. Thus all three mixed terms vanish modulo $p^4$ by Lemma~\ref{lem:offdiag}. Since $t-1$ belongs to the class of $-1/2$, the first congruence gives $\Kern_p(t-1,t-1)\equiv p$. At $t$ and $t+1$ the least nonnegative residues are $(p+1)/2$ and $(p+3)/2$, respectively. Since $t+1-(p+3)/2=t-(p+1)/2$, both arguments have the same quotient $q$. Proposition~\ref{prop:arithmetic-diagonal} then gives the diagonal kernel values at $t$ and $t+1$ modulo $p^4$ as $p(2t-1)/(2t+1)$ and $p(2t-1)/(2t+3)$. Together with the coefficients $\alpha(t),\beta(t),\gamma(t)$ of \eqref{eq:abc}, these three evaluations give
\[
 \Mom_{5,p}(t)\equiv p\left[\beta(t)^2+(2t-1)
 \left(\frac{\alpha(t)^2}{2t+3}+\frac{\gamma(t)^2}{2t+1}\right)\right]\pmod{p^4}.
\]
To simplify, multiply the bracket by $(2t+1)(2t+3)$ and put $X=\xi(t)$. Since $\gamma(t)=-X$ and $(2t-1)(2t+3)=2X-5$, its $\gamma$-term becomes $(2X-5)X^2$. Since $\alpha(t)=2(t+1)^3/(2t+1)$ and
$\beta(t)=2t^3/(2t+1)$, the two other terms give
\begin{align*}
 &\frac4{2t+1}\bigl((2t+3)t^6+(2t-1)(t+1)^6\bigr)\\
 &\qquad=\frac4{2t+1}(4t^7+14t^6+24t^5+25t^4+10t^3-3t^2-4t-1)\\
 &\qquad=8t^6+24t^5+36t^4+32t^3+4t^2-8t-4\\
 &\qquad=8(t^2+t)^3+12(t^2+t)^2-8(t^2+t)-4
         =X^3-7X+2 .
\end{align*}
The sum of the two expressions is $\widetilde\rho_2(X)$, which gives the second congruence. In particular, at $t=1/2$ one has $\widetilde\rho_2(5/2)=1/8$ and $(2t+1)(2t+3)=8$, recovering \eqref{eq:M5plusHalf}.
\end{remark}

The telescoping forms also give one more digit at $t=1/2$ when the
endpoint values are known modulo $p^4$. For $p>3$ use the Fermat
quotient $q_p(16)$ from Section~\ref{sec:setting}. The recurrence
\[
 B_j=-\frac1{j+1}\sum_{i=0}^{j-1}\binom{j+1}iB_i\qquad (1\le j\le p-3)
\]
starts at $B_0=1$ and divides only by integers $\le p-2$.
Induction therefore gives $B_{p-3}\in\Zloc$.

\begin{corollary}[First and cubic moments at $1/2$ modulo $p^8$]\label{cor:eighth-half}
For every prime $p>3$, with $q=q_p(16)$ and $B=B_{p-3}$,
\begin{align*}
 \Mom_{1,p}(1/2)&\equiv-2p^4+19p^6+p^7(18q-24-7B),\\
 \Mom_{3,p}(1/2)&\equiv6p^4-\frac{143}{3}p^6+p^7(21B-46q+52)
 \pmod{p^8}.
\end{align*}
\end{corollary}

\begin{proof}
Put $\ell=16^{p-1}=1+pq$, $U=u_p$ and $W=u_{p-1}$. By
Proposition~\ref{prop:mao-independent}, Mao's normalized values satisfy
$16\ell U\equiv 8+40p^3B$ and $\ell W\equiv\ell^2-3p^3B/2$
modulo $p^4$. Both $16\ell$ and $\ell$ are units, so
\[
 U\equiv\frac{1+5p^3B}{2\ell},\qquad
 W\equiv\ell-\frac{3p^3B}{2\ell}\pmod{p^4}.
\]
Multiplying gives
\begin{align*}
 UW&\equiv\tfrac12(1+5p^3B)(1-3p^3B/(2\ell^2))\\
 &\equiv\tfrac12+\left(\tfrac52-\tfrac{3}{4\ell^2}\right)p^3B
   \equiv\tfrac12+\tfrac74p^3B\pmod{p^4}.
\end{align*}
The discarded product is $-15p^6B^2/(4\ell^2)\in p^6\Zp$,
and $\ell^{-2}-1=-pq(2+pq)/\ell^2\in p\Zp$.
For the squared endpoints modulo $p^2$ use
$U^2\equiv\ell^{-2}/4\equiv(1-2pq)/4$ and
$W^2\equiv\ell^2\equiv1+2pq$. Hence
\[
 UW\equiv\frac12+\frac74p^3B\pmod{p^4},\qquad
 U^2+W^2\equiv\frac54+\frac32pq\pmod{p^2},\qquad
 U^2-W^2\equiv-\frac34\pmod p .
\]
As in the proof of Theorem~\ref{thm:firstmoments},
$\Mom_{1,p}(1/2)=F_p^{1,+}$. In \eqref{eq:F1plus} with $n=p$, the
coefficients of $U^2$ and $W^2$ are $12p^6\pm32p^7$ and the coefficient
of $UW$ is $-4p^4+8p^6$, each modulo $p^8$. Hence
\[
 \Mom_{1,p}(1/2)\equiv-4p^4UW+p^6\bigl(8UW+12(U^2+W^2)\bigr)
 +32p^7(U^2-W^2)\pmod{p^8}.
\]
The three products above require $UW$ modulo $p^4$, the bracket
modulo $p^2$ and the last difference modulo $p$. The respective contributions are
\[
 -2p^4-7p^7B,\qquad
 p^6\{4+15+18pq\},\qquad -24p^7\pmod{p^8}.
\]
Their sum gives the first congruence. Summing \eqref{eq:tel3plus} gives
$\Mom_{3,p}(1/2)+3\Mom_{1,p}(1/2)=F_p^{3,+}$. In \eqref{eq:F3plus}
with $n=p$ the bracket multiplying $16p^6/3$ is congruent modulo $p^2$
to $U^2+UW+W^2+5p(U^2-W^2)$. Therefore
\[
 \Mom_{3,p}(1/2)+3\Mom_{1,p}(1/2)
 \equiv\frac{16p^6}{3}\left(\frac74+\frac32pq-\frac{15}{4}p\right)
 =\frac{28}{3}p^6+p^7(8q-20)\pmod{p^8}.
\]
Subtracting three times the first congruence gives
\begin{align*}
 \Mom_{3,p}(1/2)
 &\equiv6p^4+\left(\tfrac{28}3-57\right)p^6
      +p^7(8q-20-54q+72+21B)\\
 &=6p^4-\tfrac{143}3p^6+p^7(21B-46q+52)\pmod{p^8}.
\end{align*}
\end{proof}

Li and Sun~\cite[Theorem~3.3]{LiSun2026} give both moments modulo
$p^7$. Corollary~\ref{cor:eighth-half} adds the coefficient of $p^7$.
For an example with nonzero coefficients, take $p=67$.
Successive squaring gives
\[
 (16^{2^i}\bmod4489)_{i=0}^6=(16,256,2690,4321,1290,3170,2518).
\]
Thus $16^{66}\equiv2518\cdot256\equiv2681=1+67\cdot40\pmod{67^2}$,
giving $q_{67}(16)\equiv40\pmod{67}$. The Bernoulli recurrence above
at $j=64$ gives
\[
 B_{64}=-106783830147866529886385444979142647942017/510
 \equiv65/41\equiv31\pmod{67}
\]
since $41\cdot31-65=18\cdot67$. Hence the coefficients reduce to
$18\cdot40-24-7\cdot31=479\equiv10$ and
$21\cdot31-46\cdot40+52=-1137\equiv2$ modulo $67$.

\smallskip
\phantomsection\label{par:extra-ten}
\noindent\textit{Two more digits in the combination of the first and cubic moments.}
For $p>3$, keep $q=q_p(16)$ and $B=B_{p-3}$. Set
\[
 a_2=\frac74 q^2-\frac{25}2 q+\frac{43}4,\qquad
 a_3=-q^3-\frac54 q^2+\frac{33}2q-12+\frac54 B.
\]
The exact cancellation in \eqref{eq:tel3plus} gives
\begin{equation*}
 \Mom_{3,p}(1/2)+3\Mom_{1,p}(1/2)
 \equiv \frac{16p^6}{3}
 \left(\frac74+p\left(\frac32q-\frac{15}4\right)+p^2 a_2+p^3 a_3\right)
 \pmod{p^{10}}.
\end{equation*}
To verify this, substitute $n=p$ in \eqref{eq:F3plus} and use $U,W,\ell$
from the preceding proof. Group the symmetric and antisymmetric terms
to obtain the exact identity
\begin{align*}
 \frac{3F_p^{3,+}}{16p^6}
 &=(1+11p^2)(U^2+W^2)+(5p+16p^3)(U^2-W^2)\\
 &\quad +(1-6p^2)UW+16p^4(U-W)^2 .
\end{align*}
All terms are integral for $p>3$. Multiplication by $16p^6/3$
raises precision $p^4$ to $p^{10}$, so the last term may be
discarded. For $z=pq$ one has
$(1+z)^2(1-2z+3z^2-4z^3)=1-5z^4-4z^5$.
Dividing by the unit $\ell^2$ gives
$\ell^{-2}\equiv1-2pq+3p^2q^2-4p^3q^3\pmod{p^4}$.
Squaring the two endpoint congruences in
the proof of Corollary~\ref{cor:eighth-half} gives
\[
 U^2\equiv\frac{1+10p^3B+25p^6B^2}{4\ell^2},\qquad
 W^2\equiv\ell^2-3p^3B+\frac{9p^6B^2}{4\ell^2}\pmod{p^4}.
\]
The terms in $p^6$ vanish and $p^3B/\ell^2\equiv p^3B$ modulo $p^4$.
This yields
\begin{align*}
 U^2&\equiv\tfrac14(1-2pq+3p^2q^2-4p^3q^3+10p^3B),\\
 W^2&\equiv 1+2pq+p^2q^2-3p^3B,\qquad
 UW\equiv\tfrac12+\tfrac74 p^3 B\pmod{p^4}.
\end{align*}
Add these squares modulo $p^4$ and subtract them modulo $p^3$.
The difference will be multiplied by a multiple of $p$, so its third
digit suffices. We obtain
\begin{align*}
 U^2+W^2&\equiv \tfrac54+\tfrac32pq+\tfrac74p^2q^2
                      -p^3(q^3+B/2) \pmod{p^4},\\
 U^2-W^2&\equiv-\tfrac34-\tfrac52pq-\tfrac14p^2q^2\pmod{p^3}.
\end{align*}
Multiplying each term of the normalized form gives, modulo $p^4$,
\begin{align*}
 (1+11p^2)(U^2+W^2)
 &\equiv\tfrac54+\tfrac32 pq+p^2(7q^2+55)/4
 +p^3(-q^3+33q/2-B/2),\\
 (5p+16p^3)(U^2-W^2)
 &\equiv-\tfrac{15}4 p-\tfrac{25}2p^2q+p^3(-5q^2/4-12),\\
 (1-6p^2)UW&\equiv\tfrac12-3p^2+\tfrac74p^3B .
\end{align*}
The coefficients in degrees zero and one are $5/4+1/2=7/4$ and
$3q/2-15/4$. In degree two the constant is $55/4-3=43/4$.
In degree three the coefficient of $B$ is $-1/2+7/4=5/4$.
Together these give $a_2,a_3$ above, and multiplication by $16p^6/3$
proves the formula. Appendix~\ref{sec:appendix} exhibits a common
prime witnessing the sharpness of the two individual formulas modulo
$p^8$ and this combined formula modulo $p^{10}$.

The two eighth-power refinements and their tenth-power combination also
hold at $p=3$. Indeed, with $B_0=1$, $q_3(16)=85$ and $v_2(5/2)=131/32$,
write $A_r=1+3^r(5/2)^2+5^r(131/32)^2$ for $r=1,3$.
Let $D_1,D_3$ denote the right sides of Corollary~\ref{cor:eighth-half}
at $p=3$, and $D_*$ the right side of the combined formula above
at that prime. The factor $16p^6/3$ has valuation five here, so we
evaluate the rational expressions before making any reduction. We get
\begin{align*}
 A_1&=106029/1024,& A_3&=2318949/1024,\\
 D_1&=3292002,&D_3&=-8425782,\\
 a_2&=11592,&a_3&=-1243529/2.
\end{align*}
The combined right side is
\[
 D_*=16\cdot3^5\bigl(7/4+3(255/2-15/4)+9\cdot11592
                 -27\cdot1243529/2\bigr)=-64863272664.
\]
Taking the three differences gives
\[
 \frac{A_1-D_1}{3^8}=-\frac{513779}{1024},\quad
 \frac{A_3-D_3}{3^8}=\frac{1315397}{1024},\quad
 \frac{A_3+3A_1-D_*}{3^{10}}=\frac{281207107}{256}.
\]
Each quotient is a $3$-adic unit. This computation also witnesses
sharpness at the additional prime.

\section{Polynomial weights and odd moments of arbitrary order}
\label{sec:allweights}

The kernel in \eqref{eq:kernel} gives a single polynomial congruence for
every weight of the form $(2n+1)F((2n+1)^2)$. We first give the congruence
in the independent variables $x,y$. We then evaluate it more explicitly
for $x=y=\xi(t)$ by distributing the powers of $\mathcal D$ between the two
kernel factors.

Taking $y=1$ in the bilinear sums below gives the linear moments
$\sum_{n<p}(2n+1)F((2n+1)^2)v_n(x)$, because $v_n(1)=1$.
Indeed, $v_0(1)=v_1(1)=1$, and putting $v_{n-1}(1)=v_n(1)=1$ in
\eqref{eq:vrec} gives
\[
 (n+1)^3v_{n+1}(1)=(2n+1)(n^2+n+1)-n^3
                   =n^3+3n^2+3n+1=(n+1)^3 .
\]
For $F(Z)=Z^m$, Sun proved divisibility of this linear moment by
$p^3$ when $p>2m$, $2x-1$ is a nonzero square modulo $p$ and
$x\not\equiv 2j(j+1)+1\pmod p$ for $0\le j\le m$
\cite[Theorem~4.3]{Sun2026}.

\subsection{A polynomial kernel modulo the fourth power of a prime}
For $k\ge0$ write
\[
 \Phi_0(x)=1,\qquad
 \Phi_k(x)=\prod_{r=0}^{k-1}\bigl(x-1-2r(r+1)\bigr),
\]
so that the Newton polynomials of Section~\ref{sec:product} are $P_k^*(x)=\Phi_k(x)/(2^k(k!)^2)$. Thus
$v_n(x)=\sum_{k=0}^{n}\mathfrak a_k(n)P_k^*(x)$ by \eqref{eq:Newtonv}, where $\mathfrak a_k$ is given by
\eqref{eq:Ak}. For each $d\ge0$ the transition matrix from
$\Phi_0,\ldots,\Phi_d$ to $1,x,\ldots,x^d$ is triangular over $\Z$
with diagonal entries $1$, since $\Phi_k$ is monic of degree $k$.
Its determinant is $1$, so the inverse matrix is integral by the
cofactor formula. Thus the $\Phi_k$ form a basis over $\Z$ and remain
a basis over $\Zp$ after extension of scalars.
Define the linear operator $\mathcal L$ on this basis by
\[
 \mathcal L\Phi_0=\Phi_0,\qquad
 \mathcal L\Phi_k=(2k+1)^2\Phi_k+8k^4\Phi_{k-1}\quad(k\ge1).
\]
We use $\mathcal L_y$ when the operator acts on the variable $y$ of a
bivariate polynomial. For $F(Z)=\sum_{j=0}^d f_j Z^j\in\Zp[Z]$,
$F(\mathcal L_y)$ denotes $\sum_{j=0}^d f_j\mathcal L_y^j$, where
$\mathcal L_y^0$ is the identity. All coefficients independent of $y$
are held fixed.

For an odd prime $p$ set $b_p=\binom{2p}{p}$ and define two polynomials
over $\Zp$ by
\begin{align*}
 G_p(x)&=\frac{\Phi_p(x)}{2^p((p-1)!)^2},\\
 \mathfrak H_p(x)&=1+\sum_{k=1}^{p-1}(-1)^k
           \left(\frac pk-\frac{p^2}{k^2}\right)P_k^*(x).
\end{align*}
Set
\[
 \mathfrak B_p(x,y)=\frac{G_p(x)\mathfrak H_p(y)-\mathfrak H_p(x)G_p(y)}{x-y}.
\]
The numerator vanishes at $x=y$. Division by the monic polynomial
$x-y$ therefore defines $\mathfrak B_p$ in $\Zp[x,y]$, including on the diagonal.
Indeed, for $i\ge1$ we have
$(x^i-y^i)/(x-y)=\sum_{j=0}^{i-1}x^{i-1-j}y^j$, which gives
$i x^{i-1}$ at $y=x$. Writing the numerator as
$(G_p(x)-G_p(y))\mathfrak H_p(y)-(\mathfrak H_p(x)-\mathfrak H_p(y))G_p(y)$
therefore gives
\[
 \mathfrak B_p(x,x)=G_p'(x)\mathfrak H_p(x)-\mathfrak H_p'(x)G_p(x).
\]
This diagonal evaluation is for the unweighted kernel. For a general
weight one first applies the operator in $y$.

\begin{theorem}[Polynomial weights]\label{thm:allweights}
For every odd prime $p$ and every polynomial $F\in\Zp[Z]$,
\begin{equation}
 \sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)v_n(x)v_n(y)
 \equiv p\,b_p\,F(\mathcal L_y)\mathfrak B_p(x,y)\pmod{p^4\Zp[x,y]} .
 \label{eq:allweightspolynomial}
\end{equation}
In particular, for every $x\in\Zp$ and every $m\ge0$, the right-hand
side for $F(Z)=Z^m$, evaluated at $y=x$ after applying $\mathcal L_y^m$,
gives the odd moment $\sum_{n<p}(2n+1)^{2m+1}v_n(x)^2$ modulo $p^4$.
\end{theorem}

\begin{proof}
For $0\le k\le n$ the two binomial products give, after clearing
$(k+1)^2$,
\[
 (k+1)^2\mathfrak a_{k+1}(n)=(n-k)(n+k+1)\mathfrak a_k(n).
\]
At $k=n$ both sides vanish. Since
$(2n+1)^2-(2k+1)^2=4(n-k)(n+k+1)$, we obtain
\[
 (2n+1)^2\mathfrak a_k(n)=(2k+1)^2\mathfrak a_k(n)+4(k+1)^2\mathfrak a_{k+1}(n).
\]
On dividing the defining relation for $\mathcal L\Phi_k$ by
$2^k(k!)^2$, we obtain
$\mathcal L P_k^*=(2k+1)^2P_k^*+4k^2P_{k-1}^*$ for $k\ge1$.
The coefficient of $P_k^*$ in $\mathcal L v_n$ therefore equals
$(2k+1)^2\mathfrak a_k(n)+4(k+1)^2 \mathfrak a_{k+1}(n)$, also for $k=n$ since
$\mathfrak a_{n+1}(n)=0$. The product identity above gives
$(2n+1)^2\mathfrak a_k(n)$, proving $\mathcal L v_n=(2n+1)^2v_n$.
The coefficient of $x^n$ in $v_n$ is
$\mathfrak a_n(n)/(2^n(n!)^2)\ne0$, so the $v_n$ form a basis of $\mathbb Q[x]$
by triangular elimination. Equality of the two operators on this basis
by \eqref{eq:eigen} gives $(\mathcal L P)(\xi(T))=\mathcal D(P\circ\xi)(T)$ for every
$P\in\mathbb Q[x]$. Since the $\Phi_k$ are monic with integral coefficients,
$\mathcal L$ preserves $\Zp[y]$ and each of its submodules
$p^e\Zp[y]$.

In the variables $x,y$, Lemma~\ref{lem:CD} gives the unweighted
kernel as
\[
 \sum_{n=0}^{p-1}(2n+1)v_n(x)v_n(y)
   =p\,\frac{p^2v_p(x)v_{p-1}(y)-v_{p-1}(x)p^2v_p(y)}{x-y}.
\]
For $1\le k<p$ the product for $\mathfrak a_k(p-1)$ is
\[
 \mathfrak a_k(p-1)=(-1)^k\frac pk\left(1-\frac pk\right)
                \prod_{j=1}^{k-1}\left(1-\frac{p^2}{j^2}\right).
\]
Every $P_k^*$ with $k<p$ is $p$-integral coefficientwise.
To see the precision, the two binomials in this product are
\[
 \binom{p-1}k=(-1)^k\prod_{j=1}^k(1-p/j),\qquad
 \binom{p-1+k}k=\frac pk\prod_{j=1}^{k-1}(1+p/j).
\]
The paired factors differ from $1$ by multiples of $p^2$, and the
exterior factor $p/k$ has valuation one. Hence
\[
 \mathfrak a_k(p-1)\equiv (-1)^k(p/k-p^2/k^2)\pmod{p^3}
 \qquad(1\le k<p).
\]
Together with the constant term in the Newton basis, this proves
$v_{p-1}\equiv \mathfrak H_p\bmod p^3\Zp[x]$ and
$v_{p-1}\equiv1\bmod p\Zp[x]$.
In $p^2v_p$ the terms $1\le k<p$ have all coefficients divisible
by $p^3$ because $\binom pk=(p/k)\binom{p-1}{k-1}$. At the last
index the denominator must be retained until after multiplication:
\[
 p^2\mathfrak a_p(p)P_p^*(x)
 =p^2\binom{2p}p\,\frac{\Phi_p(x)}{2^p(p!)^2}
 =b_p\,\frac{\Phi_p(x)}{2^p((p-1)!)^2}=b_p G_p(x).
\]
It follows that $p^2v_p\equiv p^2+b_pG_p\bmod p^3\Zp[x]$.
The two constant $p^2$ contributions to the determinant combine to
$p^2(v_{p-1}(y)-v_{p-1}(x))$, which lies in $p^3\Zp[x,y]$.
The error numerator is $p^3 Q(x,y)$ for some $Q\in\Zp[x,y]$.
Both numerators vanish at $x=y$, hence $Q(y,y)=0$.
Division in $\Zp[y][x]$ by the monic $x-y$ gives remainder $Q(y,y)$,
so the divided difference of the error still lies in $p^3\Zp[x,y]$. The exterior factor
$p$ gives \eqref{eq:allweightspolynomial} for $F=1$.
Applying $F(\mathcal L_y)$ preserves this coefficientwise precision
and inserts $F((2n+1)^2)$ in each summand.
\end{proof}

\subsection{Iterated shifts and their coefficients}\label{sec:iterated-shifts}
Recall the shift coefficients $C_{r,j}(T)$ of \eqref{eq:Crec} and \eqref{eq:Dpower}. They are characterized by
the expansion
\[
 \mathcal D^r f(T)=\sum_{j=-r}^{r}C_{r,j}(T)f(T+j),
\]
and equivalently by $C_{0,0}=1$, $C_{r,j}=0$ for $|j|>r$, and the recursion
\begin{equation}
 C_{r+1,j}(T)=\alpha(T)C_{r,j-1}(T+1)+\gamma(T)C_{r,j}(T)
                    +\beta(T)C_{r,j+1}(T-1).
 \label{eq:allweightsrec}
\end{equation}
Here $\alpha,\beta,\gamma$ are given by \eqref{eq:abc}. In the expansion,
$C_{r,j}(T)$ is the sum of the products along paths of $r$ steps
from $0$ to $j$. From a position $s$ the steps $+1,0,-1$ have weights
$\alpha(T+s),\gamma(T+s),\beta(T+s)$, respectively. Indeed, expanding the first step in $\mathcal D(\mathcal D^r f)$
gives exactly the three summands of \eqref{eq:allweightsrec}.
In a return path of length $m$, reaching $s$ costs at least $|s|$ steps
and returning costs at least $|s|$ more, so $2|s|\le m$.
For independent $T,W$, the eigenvalue equation \eqref{eq:eigen}
applied to the second factor gives
\begin{align*}
 \mathcal D_W^m\Kern_p(T,W)
 &=\sum_{n=0}^{p-1}(2n+1)^{2m+1}V_n(T)V_n(W)\\
 &=\sum_{j=-m}^m C_{m,j}(W)\Kern_p(T,W+j).
\end{align*}
The first line is polynomial in both parameters. Setting $W=T$
after applying the operator gives the exact rational identity
\begin{equation}
 \Mom_{2m+1,p}(T)=\sum_{j=-m}^{m}C_{m,j}(T)\Kern_p(T,T+j).
 \label{eq:allweightsexact}
\end{equation}
The left side supplies the polynomial extension of the total sum at
any pole of its individual terms.

\section{Odd moments on every residue class}
\label{sec:all-residues}

We first evaluate the diagonal moment at every parameter $t\in\Zp$ modulo
$p^4$. Its argument is $x=\xi(t)$; in particular this parameterization
requires $2x-1$ to be a square in $\Zp$. The two-variable formula of
Theorem~\ref{thm:all-fifth} below evaluates the moment at arbitrary
$x,y\in\Zp$ to any prescribed precision. The formulas at centers and
on individual disks give simpler expressions on their stated domains. Throughout, $p$ is an odd prime and $h=(p-1)/2$; each statement specifies whether $p=3$ is allowed. For $t\in\Zp$, exactly one
of the residues of $t+1/2$ and $-t-1/2$ has a representative
$k\in\{0,\ldots,h\}$, except that both are zero when $k=0$:
if the first least residue is $b\ne0$, its negative has least
residue $p-b$, and exactly one of $b,p-b$ is at most $h$.
Choose $s=t$ or $s=-1-t$ accordingly and write
$s=k-1/2+pu$, $u\in\Zp$. Since $\xi(s)=\xi(t)$, either choice when
$k=0$ gives the same moment. For a polynomial
$R(Z)=\sum_{q\ge0}r_q Z^q\in\Zp[Z]$ and $j\in\Z$ define
\[
 C_{[R],j}(T)=\sum_{q\ge0}r_q C_{q,j}(T)
\]
using \eqref{eq:allweightsrec}. The brackets distinguish a polynomial
weight from an exponent. In particular $C_{[1],j}=C_{0,j}$, whereas
$C_{[Z],j}=C_{1,j}$.
Below we also evaluate mixed sums when the two arguments have the same
displacement from their respective half-integral centers.

\begin{theorem}[All residue classes and paired arguments]
\label{thm:singular-all-orders}
Let $p>3$ be prime, $h=(p-1)/2$, and $F\in\Zp[Z]$. Let $R$ be the
remainder of $F$ upon division by
\[
 P_p^{\mathrm{sp}}(Z)=\prod_{n=0}^{p-1}\bigl(Z-(2n+1)^2\bigr).
\]
Fix integers $0\le k\le l\le h$ and $u\in\Zp$. Write
$t_i(u)=i-1/2+pu$. Then
\begin{equation}
 \sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)V_n(t_k(u))V_n(t_l(u))
 \equiv p\,\frac{pu}{k+pu}\,C_{[R],k-l}(t_l(u))\pmod{p^4}.
 \label{eq:everydisk}
\end{equation}
For $k=0$ the quotient $pu/(k+pu)$ means $1$. For $k>0$ any pole of
the shift coefficient at $u=0$ is canceled by the numerator.
The choice $l=k$ gives the diagonal moment at every $t\in\Zp$ by
the reflection described above. For $F(Z)=Z^r$ with $0\le r<p$,
the coefficient is $C_{r,k-l}$.
\end{theorem}

By \eqref{eq:integral-weight-tables}, the displayed formula applies to any
table of weights agreeing modulo $p$ on reflected pairs; its unique integral
interpolant of degree $<p$ is exactly the remainder required here.

The proof uses two extra powers of precision in the endpoint
polynomials at two arguments in the same residue class. A single
application of $\mathcal D$ at a parameter congruent to $-1/2$
can divide a difference by $p$. We keep track of this difference
at reflected arguments.

\begin{lemma}[Reciprocity at an endpoint]\label{lem:localreciprocal}
Let $p>3$ be prime. For $0\le a<p$ set
\[
 \psi_a(T)=\frac{1}{(p-1)!}
          \prod_{\substack{0\le j<p\\j\ne a}}(T-j),
 \qquad \Psi_a(T)=\psi_a(T)\psi_a(T+p).
\]
If $T=a+pQ$ with $Q$ an indeterminate, then
\[
 \mathfrak a_p(T)=Q(Q+1)\Psi_a(T),\qquad
 V_{p-1}(T)\Psi_a(T)\equiv1\pmod{p^3\Zp[Q]} .
\]
\end{lemma}

\begin{proof}
We work first in $\Zp[Q]$ and take all reductions coefficientwise.
The first equality follows by extracting the factors $T-a$ and
$T-a+p$ from $\mathfrak a_p(T)=P(T)P(T+p)/(p!)^2$, where
$P(T)=\prod_{j=0}^{p-1}(T-j)$. Modulo $p$, each of $\psi_a(a+pQ)$ and
$\psi_a(a+p+pQ)$ reduces to the constant
$\prod_{j\ne a}(a-j)/(p-1)!\equiv1$, because the differences $a-j$
run through the nonzero residues. Thus $\Psi_a(a+pQ)\equiv1\pmod p$, and
we can invert it in
$(\Zp/p^3\Zp)[Q]$. Denote the inverse by $\mathsf I_a$; it is a polynomial
in $Q$. In fact $A=\Psi_a(a+pQ)-1$ belongs to $p\Zp[Q]$, so
\[
 (1+A)(1-A+A^2)=1+A^3\equiv1\pmod{p^3},\qquad
 \mathsf I_a\equiv1-A+A^2\pmod{p^3}.
\]
The notation $\mathsf I_{a\pm1}$ refers to the argument $T\pm1=(a\pm1)+pQ$
with the same $Q$.
For $a=0$, $\psi_0(T)=\prod_{j=1}^{p-1}(1-T/j)$. The sum
$\sum j^{-2}$ vanishes modulo $p$, since inversion permutes the
nonzero residues and the sum of their squares is zero for $p>3$.
For each $1\le j<p$ the identity
$j^{-1}+(p-j)^{-1}=p/(j(p-j))\equiv-pj^{-2}\pmod{p^2}$ holds.
Summing over $j$ counts every inverse twice. Thus
$2\sum_{j=1}^{p-1}j^{-1}\equiv-p\sum_{j=1}^{p-1}j^{-2}
\equiv0\pmod{p^2}$, and $2$ is a unit.
In the expansion of $\psi_0(T)$ the linear term is $-T\sum j^{-1}$ and
the quadratic term is $\tfrac12T^2\bigl((\sum j^{-1})^2-\sum j^{-2}\bigr)$.
For $T\in p\Zp[Q]$ both vanish modulo $p^3$, as do all terms of higher
degree. Expansion at $T=pQ$ and $T=p(Q+1)$ therefore shows
$\Psi_0(pQ)\equiv1\pmod{p^3}$.

For $1\le j<p$,
$\mathfrak a_j(p-1)\equiv(-1)^j p/j\pmod{p^2}$ and
$\mathfrak a_j'(0)=(-1)^{j-1}/j$. For the derivative, the only
vanishing factor at $0$ occurs in $\binom Tj$. The coefficient of
$T$ there is $(-1)^{j-1}(j-1)!/j!$ and $\binom{T+j}j$ has constant
term $1$. Thus
\begin{align*}
 V_{p-1}'(0)&=\sum_{j=1}^{p-1}\mathfrak a_j(p-1)\mathfrak a_j'(0)
 \equiv\sum_{j=1}^{p-1}\frac{(-1)^jp}{j}\frac{(-1)^{j-1}}{j}\\
 &=-p\sum_{j=1}^{p-1}j^{-2}\equiv0\pmod{p^2}.
\end{align*}
Since $V_{p-1}-1\in p\Zp[T]$ and $V_{p-1}(0)=1$, this proves
$V_{p-1}(pQ)\equiv1\pmod{p^3}$. Indeed, write $V_{p-1}=1+pW$ with
$W\in\Zp[T]$ and $W(0)=0$. Then
$V_{p-1}(pQ)=1+p^2QW'(0)+p^3(\cdots)$, and
$pW'(0)=V_{p-1}'(0)\in p^2\Zp$.

Take $T=a+pQ$ with $a\le p-2$. By the first assertion,
$\mathfrak a_p(T)=Q(Q+1)\Psi_a(T)$ and $\mathfrak a_p(T+1)=Q(Q+1)\Psi_{a+1}(T+1)$, so
\eqref{eq:Aratio} gives $(T+1-p)\Psi_{a+1}(T+1)=(T+1+p)\Psi_a(T)$, and
for $a\ge1$ the backward shift is obtained by replacing $T$ by $T-1$
and $a$ by $a-1$. Indeed $T-1=(a-1)+pQ$, and \eqref{eq:Aratio}
then reads $(T-p)\mathfrak a_p(T)=(T+p)\mathfrak a_p(T-1)$.
Substitution gives $(T-p)\Psi_a(T)=(T+p)\Psi_{a-1}(T-1)$.
The common factor $Q(Q+1)$ in each calculation is canceled in
$\Zp[Q]$ before any specialization or modular reduction. The factors
$T+1\pm p$ and, for $a\ge1$, $T\pm p$ are units. Hence
\[
 \frac{\mathsf I_{a+1}}{\mathsf I_a}=\frac{T+1-p}{T+1+p},\qquad
 \frac{\mathsf I_{a-1}}{\mathsf I_a}=\frac{T+p}{T-p}\quad(a\ge1).
\]
Here all inversions are in $(\Zp/p^3\Zp)[Q]$. For a unit $v$,
multiplying $(1-p/v+p^2/v^2)$ by $1+p/v$ leaves $1+p^3/v^3$.
It follows that
\[
 \frac{v-p}{v+p}\equiv1-\frac{2p}v+\frac{2p^2}{v^2},\qquad
 \frac{v+p}{v-p}\equiv1+\frac{2p}v+\frac{2p^2}{v^2}\pmod{p^3}.
\]
The first ratio times $(T+1)^3$ is congruent to
$(T+1)^3-2p(T+1)^2+2p^2(T+1)$ modulo $p^3$.
For $a\ge1$ the second ratio times $T^3$ gives
$T^3+2pT^2+2p^2T$. For $a=0$ the latter polynomial and
$T^3V_{p-1}(T-1)$ vanish modulo $p^3$.
To add the two expansions, group their coefficients in $p$:
\begin{align*}
 (T+1)^3+T^3 &=(2T+1)(T^2+T+1),\\
 -2p(T+1)^2+2pT^2 &=-2p(2T+1),\\
 2p^2(T+1)+2p^2T &=2p^2(2T+1).
\end{align*}
The sum is $(2T+1)(T(T+1)+((2p-1)^2+1)/2)$, since
$(1-2p+2p^2)=((2p-1)^2+1)/2$.
Thus the $\mathsf I_a$ satisfy \eqref{eq:dualraw} for $n=p-1$ modulo $p^3$,
that is,
\[
 (T+1)^3\mathsf I_{a+1}+T^3\mathsf I_{a-1}\equiv
 (2T+1)\left(T(T+1)+\frac{(2p-1)^2+1}{2}\right)\mathsf I_a\pmod{p^3}
 \qquad(0\le a\le p-2),
\]
where the term $T^3\mathsf I_{a-1}$ is omitted for $a=0$. By
\eqref{eq:dualraw} the polynomials $V_{p-1}(a+pQ)$ satisfy the same
relation, again without the term in $T^3$ when $a=0$. The coefficient
$(T+1)^3$ is a unit for $0\le a\le p-2$, so the relation determines
the member of index $a+1$ from those of indices $a$ and $a-1$. Both
families start from $\mathsf I_0\equiv1\equiv V_{p-1}(pQ)$. Induction up to
$a=p-1$ gives $\mathsf I_a\equiv V_{p-1}(a+pQ)\pmod{p^3}$, which is the
second assertion.
\end{proof}

For the proof of Theorem~\ref{thm:singular-all-orders} let $U$ be an
indeterminate. Write $\mathcal O=\Zp[U]_{(p)}$, the ring of rational
functions with nonnegative Gauss valuation. The valuation of a
polynomial is the minimum of the valuations of its coefficients,
with value $+\infty$ for the zero polynomial, and on a nonzero
quotient the valuations are subtracted. To justify the quotient rule,
factor out the highest common power of $p$ from each polynomial.
The remaining polynomials have nonzero reductions in the integral
domain $\Fp[U]$. Their product still has nonzero reduction, so the
valuation is additive under multiplication. Thus a nonzero rational
function belongs to $\mathcal O$ exactly when it can be written with
integral numerator and integral denominator of valuation zero.
In particular
$U$ is a unit of $\mathcal O$. We specialize $U$ to an arbitrary
$u\in\Zp$ only after checking the denominators in the final formula.
For an integer $i$ write $t_i(U)=i-1/2+pU$. Fix $0\le k\le l\le h$,
and let $\mathbf K=(\mathbf K_i)_{-h\le i\le h}$ with $\mathbf K_i=\Kern_p(t_k(U),t_i(U))$.
Define a vector $\mathbf w$ indexed by these $p$ integers by
\[
 \mathbf w_i=0\ (i\ne k),\qquad
 \mathbf w_k=\frac{p^2U}{k+pU}
 \quad\text{with }\mathbf w_0=p\text{ when }k=0 .
\]
We use the $\mathcal O$-submodule
\[
 \mathfrak M=\{(z_i)_{-h\le i\le h}\in\mathcal O^p:
                 z_i-z_{-i}\in p\mathcal O\ (1\le i\le h)\}.
\]
Thus $\mathbf b\in p^4\mathfrak M$ requires both $b_i\in p^4\mathcal O$
and $b_i-b_{-i}\in p^5\mathcal O$.

\begin{lemma}[Cardinal polynomial for the kernel]\label{lem:localvector}
Let $p>3$ be prime. For $Q$ indeterminate write $\tilde x_j=\xi(j+pQ)$, $0\le j<p$, and set
\[
 \Delta_a=\prod_{\substack{0\le j<p\\j\ne a}}(a-j)(a-j+p(1+2Q)).
\]
For $0\le a<p$ the kernel as a polynomial in $y$ satisfies
\begin{equation}
 \sum_{n=0}^{p-1}(2n+1)v_n(\tilde x_a)v_n(y)
 \equiv\frac{p}{2^{p-1}\Delta_a}\prod_{j\ne a}(y-\tilde x_j)\pmod{p^4}.
 \label{eq:cardinalkernel}
\end{equation}
After multiplication by $\Delta_a$ the congruence is coefficientwise in
$(Q,y)$ over $\Zp$. Every factor $a-j$ is a unit, and
$a-j+p(1+2Q)$ reduces to that same nonzero constant. Thus division
by $\Delta_a$ is defined modulo $p^4$ and the congruence specializes at every
$Q\in\Zp$. For any weight $F\in\Zp[Z]$ the corresponding kernel is
obtained by applying $F(\mathcal L_y)$ to the product in
\eqref{eq:cardinalkernel}, with the same prefactor and coefficientwise
precision. In particular $y$ may be any $p$-adic integer. In the notation above, $\mathbf K-\mathbf w\in p^4\mathfrak M$.
\end{lemma}

\begin{proof}
Put $P(T)=\prod_{j=0}^{p-1}(T-j)$,
$L(y)=\prod_{j=0}^{p-1}(y-\tilde x_j)$ and
$c=1/(2^p((p-1)!)^2)$. Using
$\xi(T)-\xi(v)=2(T-v)(T+v+1)$ gives
\begin{align*}
 ((p-1)!)^2 cL(\xi(T))&=P(T-pQ)P(T+p(1+Q)),\\
 ((p-1)!)^2 G_p(\xi(T))&=P(T)P(T+p).
\end{align*}
Subtract the second product from the first and expand in $p$.
With $P^{[2]}=P''/2\in\Z[T]$, Taylor's formula gives, modulo $p^3$,
\begin{align*}
 P(T-pQ)&\equiv P-pQP'+p^2Q^2P^{[2]},\\
 P(T+p(1+Q))&\equiv P+p(1+Q)P'+p^2(1+Q)^2P^{[2]},\\
 P(T+p)&\equiv P+pP'+p^2P^{[2]} .
\end{align*}
In the difference of the two products the terms $P^2$ and $pPP'$
cancel, and the terms of order $p^2$ combine to
$p^2Q(Q+1)\bigl(2PP^{[2]}-(P')^2\bigr)$.
Modulo $p^3$ the difference is therefore
$p^2Q(Q+1)(PP''-(P')^2)\equiv-p^2Q(Q+1)$, since
$P(T)\equiv T^p-T\bmod p$ gives $P'\equiv-1$ and $P''\equiv0$.
As $((p-1)!)^2\equiv1\bmod p$, the polynomial
$N(y)=cL(y)-G_p(y)+p^2Q(Q+1)$ over $\Zp[Q]$ satisfies
$N(\xi(T))\equiv0\bmod p^3$. Since $\xi$ has unit leading coefficient,
substitution of $\xi(T)$ for $y$ maps a polynomial that is nonzero
modulo $p$ to a polynomial that is nonzero modulo $p$. Applying this
to $N$ divided by the largest power of $p$ dividing all its
coefficients proves
$cL(y)\equiv G_p(y)-p^2Q(Q+1)\bmod p^3$ coefficientwise.
Use this identity at $\tilde x_a$ and $y$ in \eqref{eq:allweightspolynomial}
with $F=1$. As $L(\tilde x_a)=0$, the numerator of $\mathfrak B_p(\tilde x_a,y)$ is congruent
modulo $p^3$ to
\[
 p^2Q(Q+1)\bigl(\mathfrak H_p(y)-\mathfrak H_p(\tilde x_a)\bigr)-\mathfrak H_p(\tilde x_a)\,cL(y),
\]
and the first term lies in $p^3\Zp[Q][y]$ because $\mathfrak H_p\equiv1\bmod p$.
Let $E(y)$ be the difference between the exact numerator and
$-\mathfrak H_p(\tilde x_a)cL(y)$. We have proved $E\in p^3\Zp[Q,y]$.
Also $E(\tilde x_a)=0$ identically. Monic division gives
$E(y)/p^3=(y-\tilde x_a)E_1(y)$ with $E_1\in\Zp[Q,y]$.
The denominator of $\mathfrak B_p(\tilde x_a,y)$ is
$-(y-\tilde x_a)$. Thus the polynomial kernel from
\eqref{eq:allweightspolynomial} is congruent to
$p b_p\mathfrak H_p(\tilde x_a)c\prod_{j\ne a}(y-\tilde x_j)$
modulo $p^4$, including when $y=\tilde x_a$.

For $v=a-j\ne0$ we have
$(v+pQ)(v+p(Q+1))=v(v+p(1+2Q))+p^2Q(Q+1)$.
Dividing each factor by the unit $v(v+p(1+2Q))$ gives
\[
 \frac{((p-1)!)^2 \Psi_a(a+pQ)}{\Delta_a}
 \equiv 1+p^2Q(Q+1)\sum_{j\ne a}(a-j)^{-2}\pmod{p^3}.
\]
All cross products of two corrections have a factor $p^4$, and reducing
the denominators in the single corrections modulo $p$ gives the displayed sum.
The nonzero differences run through $\Fp^\times$, so this sum vanishes
modulo $p$ and $((p-1)!)^2\Psi_a(a+pQ)\equiv \Delta_a\pmod{p^3}$.
Lemma~\ref{lem:localreciprocal}, $\mathfrak H_p(\tilde x_a)\equiv V_{p-1}(a+pQ)\bmod
p^3$, and $b_p\equiv2\bmod p^3$ give the prefactor in
\eqref{eq:cardinalkernel}. Indeed $b_p=2\prod_{j=1}^{p-1}(1+p/j)$, and if
$A=\sum_{j=1}^{p-1}j^{-1}$ and $B=\sum_{j=1}^{p-1}j^{-2}$, this
product is $2+2pA+p^2(A^2-B)$ modulo $p^3$. Here
$A\in p^2\Zp$ and $B\in p\Zp$ by the preceding proof.
Explicitly, the three steps for the normalization are
\[
 b_p\mathfrak H_p(\tilde x_a)c
 \equiv\frac{2}{2^p((p-1)!)^2\Psi_a(a+pQ)}
 \equiv\frac{1}{2^{p-1}\Delta_a}\pmod{p^3}.
\] Each factor of $\Delta_a$ is a unit for every
$Q\in\Zp$.

The weighted assertion follows from $\mathcal L v_n=(2n+1)^2v_n$ and
the integrality of $\mathcal L$ in Theorem~\ref{thm:allweights}.
Before applying any weight, the product on the right vanishes at all $\tilde x_j$ with $j\ne a$.
At $\tilde x_a$, factor
$\tilde x_a-\tilde x_j=2(a-j)(a+j+1+2pQ)$. Put
$\mu_j=a-j+p(1+2Q)$. Reindexing $a+j+1+2pQ=\mu_{p-1-j}$ gives the value
\[
 p\frac{\prod_{j\ne p-1-a}\mu_j}{\prod_{j\ne a}\mu_j}
 =p\frac{\mu_a}{\mu_{p-1-a}}
 =\frac{p^2(2Q+1)}{2a+1+2pQ}.
\]
At $a=h$ the omitted indices coincide and the product ratio is $1$,
including the specialization $Q=-1/2$.
For the unweighted kernel take $a=h+k$ and $Q=U-1/2$.
The node with index $j=h+i$ is
$\tilde x_{h+i}=\xi(h+i+p(U-1/2))=\xi(t_i(U))$.
For $i=k$ the two factors in the ratio become
$2Q+1=2U$ and $2a+1+2pQ=2(k+pU)$. This gives
$p^2U/(k+pU)$ if $k>0$, and $p$ after cancellation if $k=0$.
For $i\ne k$ the product contains the factor $y-\tilde x_{h+i}$.
These nodal values therefore coincide with the entries of $\mathbf w$. The error in \eqref{eq:cardinalkernel} is $p^4$
times a polynomial in $y$. Its values at $\xi(t_i(U))$ and
$\xi(t_{-i}(U))$ differ by a multiple of $p^5$ because these two
arguments differ by $8ipU$. This gives the asserted vector congruence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:singular-all-orders}]
First take $F(Z)=Z^r$ with $0\le r<p$ and abbreviate $t_i=t_i(U)$.
On vectors indexed by
$-h,\ldots,h$ define the tridiagonal operator $D_0$ by
\[
 (D_0\mathbf z)_i=\alpha(t_i(U))z_{i+1}+\beta(t_i(U))z_{i-1}+\gamma(t_i(U))z_i,
\]
omitting terms whose indices lie outside this interval.
Here $\mathbf z=(z_i)_{-h\le i\le h}$. We extend $z_i$ by zero at $i=\pm(h+1)$ for this truncated
operation. The module $\mathfrak M$ is stable under $D_0$. Indeed at $i\ne0$ all coefficients are
integral, because their denominators $2t_i+1=2(i+pU)$ are units, and
their reductions at $i,-i$ are interchanged by
reflection, with $\gamma$ fixed: one has $\alpha(-1-T)=\beta(T)$, $\gamma(-1-T)=\gamma(T)$ and
$t_{-i}(U)\equiv-1-t_i(U)\pmod p$. Hence for $\mathbf z\in\mathfrak M$ and
$1\le i\le h$,
\[
 (D_0\mathbf z)_i-(D_0\mathbf z)_{-i}\equiv \alpha(t_i)(z_{i+1}-z_{-i-1})
   +\beta(t_i)(z_{i-1}-z_{1-i})+\gamma(t_i)(z_i-z_{-i})\equiv0\pmod{p\mathcal O}.
\]
For $i=h$, the omitted values $z_{h+1}$ and $z_{-h-1}$ both equal zero.
At $i=0$ the two off-diagonal coefficients have valuation $-1$, but
$\alpha(t_0)+\beta(t_0)=1-\gamma(t_0)$ is integral; the last equality is
\eqref{eq:eigen} for $V_0=1$. Writing their contribution as
$\alpha(t_0)(z_1-z_{-1})+(\alpha(t_0)+\beta(t_0))z_{-1}$ gives integrality there.
By Lemma~\ref{lem:localvector}, $\mathbf K-\mathbf w\in p^4\mathfrak M$. Thus $D_0^r(\mathbf K-\mathbf w)\in p^4\mathfrak M\subset
p^4\mathcal O^p$, and $\mathbf w$ is supported at the index $k$. It follows that
\[
 (D_0^r \mathbf K)_l\equiv (D_0^r)_{l,k}\mathbf w_k\pmod{p^4\mathcal O}.
\]

We next justify truncation at $\pm h$. Put
$f_j(T)=\mathcal D_T^j\Kern_p(t_k(U),T)$, interpreted as the
polynomial sum with weight $(2n+1)^{2j+1}$. Theorem~\ref{thm:allweights}
with $F(Z)=Z^j$ gives
$\M_{p,j}(x,y)\in p\Zp[x,y]$. Substituting
$x=\xi(t_k(U))$, $y=\xi(T)$, both integral polynomials, gives
\[
 f_j(T)=\M_{p,j}(\xi(t_k(U)),\xi(T))\in p\Zp[U,T]
 \qquad(j\ge0).
\] In one application of the
untruncated operator, only rows $h$ and $-h$ have an additional term.
Precisely, by \eqref{eq:eigen}, for $-h\le i\le h$,
\[
 f_{j+1}(t_i)=\bigl(D_0\,(f_j(t_{i'}))_{|i'|\le h}\bigr)_i
   +\delta_{i,h}\,\alpha(t_h)f_j(t_{h+1})
   +\delta_{i,-h}\,\beta(t_{-h})f_j(t_{-h-1}),
\]
where $\delta$ is the Kronecker symbol and $(f_0(t_i))_{|i|\le h}=\mathbf K$.
The respective coefficients $\alpha(t_h(U))$ and $\beta(t_{-h}(U))$ have
valuation at least three, since $t_h+1=p(U+1/2)$ and
$t_{-h}=p(U-1/2)$, with unit denominators.
Write $\mathbf f_j=(f_j(t_i))_{|i|\le h}$ and
$\mathbf b_j=\mathbf f_{j+1}-D_0\mathbf f_j$. Multiplying that equality
by $D_0^{r-1-j}$ for $0\le j<r$ and summing cancels all interior
terms exactly:
\[
 \mathbf f_r-D_0^r\mathbf K=\sum_{j=0}^{r-1}D_0^{r-1-j}\mathbf b_j .
\]
For $r=0$ both sides are zero. In row $l$, for $r\ge1$, the right
side consists of the terms
\[
   (D_0^\ell)_{l,\sigma h}\,
   \varpi_\sigma\, f_j(t_{\sigma(h+1)}(U)),
 \qquad \ell+j=r-1,\quad \sigma=\pm1 ,
\]
where $\varpi_+=\alpha(t_h)$ and $\varpi_-=\beta(t_{-h})$.
Every entry of $D_0^\ell$ has valuation at least $-1$ because
$p$ times each coordinate vector belongs to $\mathfrak M$. In detail,
let $\mathbf d^{(a)}$ have coordinate $1$ at $a$ and $0$ elsewhere.
Then $p\mathbf d^{(a)}\in\mathfrak M$ and
$p(D_0^\ell)_{i,a}=(D_0^\ell(p\mathbf d^{(a)}))_i\in\mathcal O$ for
all $i,a$. This bound is independent of the number of visits to $0$.
If $(D_0^\ell)_{l,\sigma h}$ is integral, the displayed term belongs to
$p^4\mathcal O$, because $\varpi_\sigma\in p^3\mathcal O$ and
$f_j(t_{\sigma(h+1)})\in p\mathcal O$. Otherwise a path of length $\ell$ from $l$ to
$\sigma h$ must depart from $0$, the only row with a nonintegral
coefficient. This requires $\ell\ge l+h$, namely at least $l$ steps to
reach $0$ and then at least $h$ steps to reach $\sigma h$, and hence
$j\le h-1-l\le h-1-k$ since $r\le2h$. In expanding $f_j$ from
$\sigma(h+1)$, every reached index $i$ satisfies
\[
 h+1-j\le |i|\le h+1+j\le p-1-k .
\]
Indeed $j\le h-1-k$ implies $|i|\ge k+2$ and
$|i|\le2h-k=p-1-k$. The residues $0,k,p-k$ are therefore all
excluded for $i$ and $-i$. All shift coefficients
are integral, since they have denominators $2(i'+pU)$ with
$i'\not\equiv0\pmod p$, and
$\xi(t_i)-\xi(t_k)=2(i-k)(i+k+2pU)$ is a unit. Formula~\eqref{eq:CD}
gives $\Kern_p(t_k,t_i)\in p^3\mathcal O$. Here the endpoint values
$V_{p-1}(t_i(U))$ and $V_p(t_i(U))$ lie in $\Zp[U]$. For $V_{p-1}$ every
term $\mathfrak a_j(p-1)\mathfrak a_j(T)$ with $j<p$ has coefficients in $\Zp$. The only
remaining term of $V_p$ is $\binom{2p}{p}\mathfrak a_p(t_i(U))$, which is
integral by the factorization $\mathfrak a_p=Q(Q+1)\Psi_a$ of
Lemma~\ref{lem:localreciprocal}, applied with $a$ the least residue of
$i+h$ modulo $p$ and the corresponding $Q\in U-\tfrac12+\Z$.
It follows that $f_j(t_{\sigma(h+1)})\in p^3\mathcal O$.
In the nonintegral-entry case the product has valuation at least
$-1+3+3=5$, and in the integral-entry case it has valuation at least
$0+3+1=4$. Thus all omitted terms belong to $p^4\mathcal O$, and
$f_r(t_l)\equiv(D_0^r\mathbf K)_l\pmod{p^4\mathcal O}$.

We compare the truncated entry with $C_{r,k-l}(t_l(U))$. Both
are zero when $l-k>r$. Otherwise every path of length $r$ from $l$
to $k$ has coordinates between $(l+k-r)/2$ and $(l+k+r)/2$.
Indeed every visited index $i$ satisfies
$r\ge |i-l|+|i-k|\ge |2i-l-k|$. Since $r\le2h$ and
$0\le k+l\le 2h$, this gives $-h\le i\le2h$.
In particular the paths lie in $J=\{-(p-1),\ldots,p-1\}$.
Let $D_J$ denote the same tridiagonal matrix truncated on $J$.
Delete the two edges between $[-h,h]$ and its complement in $J$ in
both directions, writing $D_J=\mathsf B+\mathsf E$, where $\mathsf E$ contains exactly the
deleted entries. Each entry of $\mathsf E$ is in $p^3\mathcal O$, since the
two edge numerators in both directions contain
$(p(U+1/2))^3$ or $(p(U-1/2))^3$ and all four denominators are units.
More explicitly, for $t_i=i-1/2+pU$ the four coefficients are
\begin{align*}
 \alpha(t_h)&=\frac{p^3(U+1/2)^3}{h+pU},&
 \beta(t_{h+1})&=\frac{p^3(U+1/2)^3}{h+1+pU},\\
 \beta(t_{-h})&=\frac{p^3(U-1/2)^3}{-h+pU},&
 \alpha(t_{-h-1})&=\frac{p^3(U-1/2)^3}{-h-1+pU}.
\end{align*}
Each constant denominator term is nonzero modulo $p$.
On $J$ use the module of vectors with entries in $\mathcal O$ and
$z_i-z_{-i}\in p\mathcal O$ for $1\le i\le p-1$. For a nonzero
row of $\mathsf B$, each retained neighbor at $i$ has its reflected
neighbor at $-i$, and omitted neighbors have zero coefficient in
both rows. The preceding congruence for the reflected difference
applies term by term. Row zero is unchanged, so the same decomposition
using $z_1-z_{-1}$ proves integrality there. Thus all entries of every power $\mathsf B^\ell$ have
valuation at least $-1$: $p$ times any coordinate vector lies in
the corresponding reflection module.
The matrix $\mathsf B$ preserves each of the three blocks $[-(p-1),-h-1]$,
$[-h,h]$ and $[h+1,p-1]$ of $J$, while $\mathsf E$ only connects the middle
block with the two outer ones.
A word in the expansion of $(\mathsf B+\mathsf E)^r$ joining $l$ to $k$ and using
$\mathsf E$ must therefore contain an even number of factors $\mathsf E$, that is, it must cross the deleted edges at least twice. With $b\ge2$ copies
of $\mathsf E$ it has the form $\mathsf B^{q_0}\mathsf E\mathsf B^{q_1}
 \cdots\mathsf E\mathsf B^{q_b}$ with $q_0+\cdots+q_b=r-b$.
In each product contributing to one matrix entry the $b$ edge factors
have total valuation at least $3b$ and the $b+1$ intervening entries
have total valuation at least $-(b+1)$. Sums preserve this lower
bound $2b-1\ge3$. The word containing only $\mathsf B$
has $(l,k)$ entry $(D_0^r)_{l,k}$. Hence
\[
 (D_J^r)_{l,k}=C_{r,k-l}(t_l(U))
      \equiv(D_0^r)_{l,k}\pmod{p^3\mathcal O}.
\]
The difference in the desired congruence is now the sum
\begin{align*}
 f_r(t_l)-\mathbf w_k C_{r,k-l}(t_l)
 &=f_r(t_l)-(D_0^r\mathbf K)_l
   +(D_0^r(\mathbf K-\mathbf w))_l\\
 &\quad+\mathbf w_k\bigl((D_0^r)_{l,k}-(D_J^r)_{l,k}\bigr).
\end{align*}
The first two terms lie in $p^4\mathcal O$ by the two estimates
above. The last is in $p\mathcal O\cdot p^3\mathcal O$ since
$\mathbf w_k\in p\mathcal O$. This proves \eqref{eq:everydisk}
in $\mathcal O$ for monomials.

It remains to specialize to $u\in\Zp$. All denominators of the path
weights are products of factors $i+pU$ with $i\in J$, so the only
one whose reduction modulo $p$ can vanish is $pU$ at $i=0$.
For $j=k-l$ with $|j|\le r$, define over $\mathbb Q(T)$
\[
 \mathrm L_{T,j}(y)=\prod_{\substack{-r\le a\le r\\a\ne j}}
           \frac{y-\xi(T+a)}{\xi(T+j)-\xi(T+a)} .
\]
For fixed indeterminate $T$, the $2r+1$ elements $\xi(T+i)$
are distinct in $\mathbb Q(T)$, since their pairwise differences are
$2(i-a)(2T+i+a+1)$. At $y=\xi(T+i)$ the polynomial therefore
equals the Kronecker symbol $\delta_{ij}$. Introduce a second variable
$w$ and apply $\mathcal D_w^r$ to $\mathrm L_{T,j}(\xi(w))$, holding
$T$ fixed. The polynomial operator identity of
Theorem~\ref{thm:allweights} extends by linearity to coefficients
in $\mathbb Q(T)$. Evaluating only after applying it gives
\[
 (\mathcal L_y^r\mathrm L_{T,j})(\xi(T))
 =\sum_{i=-r}^r C_{r,i}(T)\mathrm L_{T,j}(\xi(T+i))
 =C_{r,j}(T).
\]
At $T=l-1/2$ a denominator
$\xi(T+j)-\xi(T+a)=2(j-a)(2T+j+a+1)$ can vanish only when
$a=-k-l$. This gives at most a simple pole and gives none when
$k=0$, since then $a=j$. The operator $\mathcal L_y$ acts on the powers of $y$ while fixing
their rational coefficients in $T$. Evaluation at the polynomial
$y=\xi(T)$ introduces no new denominator, so the same bound holds
for the order of the pole of $C_{r,j}(T)$ at $T=l-1/2$.
Thus $\mathbf w_k C_{r,k-l}(t_l(U))$ extends
to $U=0$ in all cases. After cancellation, its remaining
denominators from the path weights have constant nonzero reduction
modulo $p$, apart from scalar powers of $p$. Explicitly, write
\[
 C_{r,k-l}(t_l(U))=\frac{N(U)}{(pU)^{g}\,\Pi(U)},
\]
where $N\in\Zp[U]$, $g\ge0$, and $\Pi$ is a product of factors
$2(i+pU)$ with $i\in J\setminus\{0\}$, so that $\Pi$ is congruent
modulo $p$ to a nonzero constant. By the bound on the pole, $N$ is
divisible by $U^{g-1}$ if $k\ge1$ and $g\ge1$, and by $U^{g}$ if $k=0$.
The quotients lie in $\Zp[U]$ because the divisors are monic.
Consequently
$\mathbf w_kC_{r,k-l}(t_l(U))=p^{\nu}N_1(U)/\Pi^*(U)$ for an integer
$\nu$ and a polynomial $N_1\in\Zp[U]$, where
$\Pi^*=(k+pU)\Pi$ if $k\ge1$ and $\Pi^*=\Pi$ if $k=0$.
In the case $k=0$ use $\nu=1-g$ and $N_1=N/U^g$.
If $k>0$ and $g\ge1$ use $\nu=2-g$ and $N_1=N/U^{g-1}$.
For $k>0$ and $g=0$ use $\nu=2$ and $N_1=UN$.
Let $\mathcal S(U)\in\Zp[U]$ denote the left side of
\eqref{eq:everydisk} at the arguments $t_k(U),t_l(U)$. Since $\Pi^*$
is a unit of $\mathcal O$, the congruence proved in $\mathcal O$ states
that the polynomial $\Pi^*\mathcal S-p^{\nu}N_1$ has Gauss
valuation at least four. In particular
\[
 p^\nu N_1\in\Zp[U],\quad
 \Pi^*\mathcal S-p^\nu N_1=p^4 B_*(U),\qquad B_*\in\Zp[U],
\]
even when $\nu<0$. At every $u\in\Zp$ the denominator
$\Pi^*(u)$ is a unit. The specialized difference is therefore
$p^4B_*(u)/\Pi^*(u)\in p^4\Zp$, including at $u=0$.
Finally $P_p^{\mathrm{sp}}$ is monic and $F,R$
have identical values at every $(2n+1)^2$ in the sum. Linearity and
$\deg R<p$ prove the assertion.
\end{proof}

At the centers $t=k-1/2$ with $1\le k\le h$, $0\le r<p$ and $2k>r$, the factor
with $a=-2k$ is absent from the selector $\mathrm L_{T,0}$, so
$C_{r,0}$ is regular at $t$ and the quotient $pu/(k+pu)$ vanishes at
$u=0$. Thus \eqref{eq:everydisk} gives zero modulo
$p^4$ for the moment of order $2r+1$.

Reduction of the weight polynomial is needed in general. For $p=5$
and $t=-1/2$, recurrence~\eqref{eq:vrec} gives the five values
$1,1/2,11/32,17/64,1787/8192$ at $x=1/2$. For this argument
the recurrence has the form
$2(n+1)^3 v_{n+1}=(2n+1)(2n^2+2n+1)v_n-2n^3v_{n-1}$.
The three substitutions are
\begin{align*}
 16v_2&=15/2-2=11/2,\\
 54v_3&=65\cdot11/32-16/2=459/32,\\
 128v_4&=175\cdot17/64-54\cdot11/32=1787/64 .
\end{align*}
Reducing the denominators, all powers of two, gives
\[
 \begin{array}{c|rrrrr}
 n&0&1&2&3&4\\ \hline
 v_n(1/2)\bmod625&1&313&98&303&36\\
 (2n+1)^{11}\bmod625&1&272&0&493&234\\
 (2n+1)^{11}v_n(1/2)^2\bmod625&1&68&0&587&139
 \end{array}
\]
Their sum is $795\equiv170\pmod{625}$.

For comparison, compute the unreduced return coefficient at length five.
Write $w=2T+1$ and put
\[
 D(w)=-\frac{w^2+1}{2},\qquad G(w)=D(w+2),\qquad
 A(w)=\frac{(w+1)^6}{16w(w+2)}.
\]
These are respectively the stationary weight at the starting point,
the stationary weight one step to the right and the edge product
$\alpha(T)\beta(T+1)$. The reflected weights are obtained by replacing
$w$ by $-w$. For any rational $f$ regular at zero define
\[
 \mathcal R_f(w)=A(w)f(w)+A(-w)f(-w).
\]
The identity $(w+2)^{-1}=1/2-w/4+O(w^2)$ gives
$A(w)=1/(32w)+11/64+O(w)$, so the two polar parts cancel and
\[
 \mathcal R_f(0)=\frac{11}{32}f(0)+\frac1{16}f'(0).
\]
For a single excursion from the starting point and back, three
stationary steps remain. If $j$ of them occur at the neighboring
vertex, the other $3-j$ can be split before and after the excursion
in $4-j$ ways. For a path reaching the second neighbor, the one
stationary step can occur at either of two visits to the origin, at
either of two visits to the first neighbor, or at the second neighbor.
The corresponding functions are
\begin{align*}
 P_*(w)&=4D^3+3D^2G+2DG^2+G^3,\\
 J_*(w)&=A(w+2)\bigl(2D+2G+D(w+4)\bigr),
\end{align*}
where $D,G$ are evaluated at $w$. The other paths with four moving
steps make two successive excursions to first neighbors. Their one
stationary step can occur at three visits to the origin or during
either excursion. Together with the path of five stationary steps
this accounts for every return path and gives
\[
 C_{5,0}(T)=D^5+\mathcal R_{P_*}+3D\mathcal R_1^2
                  +2\mathcal R_1\mathcal R_G+\mathcal R_{J_*},
\]
with all functions evaluated at $w$. Differentiating the preceding
expressions using $D'(w)=-w$ and
$A'(2)=A(2)(6/3-1/2-1/4)$ gives
\[
 \begin{array}{c|rrr}
 f&f(0)&f'(0)&\mathcal R_f(0)\\ \hline
 1&1&0&11/32\\
 G&-5/2&-2&-63/64\\
 P_*&-97/4&-49&-1459/128\\
 J_*&-21141/256&-152361/1024&-617463/16384
 \end{array}
\]
Consequently
\[
 C_{5,0}(-1/2)
 =-\frac1{32}-\frac{1459}{128}-\frac{1749}{2048}
   -\frac{617463}{16384}=-\frac{818719}{16384}.
\]
Since $14\cdot16384=367\cdot625+1$, the unreduced prediction is
$5C_{5,0}(-1/2)\equiv-5\cdot818719\cdot14\equiv295\pmod{625}$.

\smallskip
\phantomsection\label{par:third-center}
\noindent\textit{The correction at the remaining odd prime.}
At $p=3$, put $t_i(u)=i-1/2+3u$ for $i=0,1$ and $u\in\mathbb Z_3$.
For $F\in\mathbb Z_3[Z]$ let $R=r_0+r_1Z+r_2Z^2$ be its remainder
modulo $(Z-1)(Z-9)(Z-25)$. For $0\le k\le l\le1$, write
\begin{align*}
 A_{kl}(F)&=\sum_{n=0}^{2}(2n+1)F((2n+1)^2)V_n(t_k(u))V_n(t_l(u)),\\
 B_{kl}(R)&=3\,\frac{3u}{k+3u}\,C_{[R],k-l}(t_l(u)).
\end{align*}
Use the conventions of Theorem~\ref{thm:singular-all-orders} for $k=0$
and for removable poles, and extend both arrays by symmetry.
Then, coefficientwise after clearing unit denominators,
\[
 \bigl(A_{kl}(F)-B_{kl}(R)\bigr)_{0\le k,l\le1}
 \equiv27(1+u^2)
 \begin{pmatrix}2r_0+2r_1+r_2&r_1\\ r_1&2r_2\end{pmatrix}
 \pmod {81}.
\]
In particular, for any fixed displacement the uncorrected congruence
holds for every pair if and only if
$F(0)\equiv F(1)\equiv F'(1)\equiv0\pmod3$.

\begin{proof}
The values of $R$ and $F$ at $1,9,25$ agree. Both sides are linear
in $r_0,r_1,r_2$, so we compute their three columns for $R=1,Z,Z^2$.
Put $s=3u$, $x_i=\xi(t_i(u))$ and $y_i=v_2(x_i)$.
Using $x_i=1/2+2(i+s)^2$ and $8y_i=3x_i^2+6x_i-1$ gives
\begin{align*}
 x_0&\equiv41+18u^2,&x_1&\equiv43+12u+18u^2,\\
 y_0&\equiv13,&y_1&\equiv37+72u\pmod {81}.
\end{align*}
For $y_0$, the term linear in $18u^2$ has coefficient $6(1/2+1)=9$
in $8y_0$. For $y_1$ the terms of positive degree in $8y_1$ are
$21(12u+18u^2)+3(12u+18u^2)^2$. The coefficient of $u^2$ is
$378+432=810$, and both higher coefficients are divisible by $81$.
For $0\le j\le2$ we now have
$A_{kl}(Z^j)=1+3^{2j+1}x_kx_l+5^{2j+1}y_ky_l$. The multipliers
of the two products, modulo $81$, are $(3,27,0)$ and $(5,44,47)$,
respectively. For the first product precision $27$ suffices because
its multiplier contains $3$. For the second product we retain
precision $81$. Multiplying the preceding expressions for $x_i,y_i$
and reducing gives
\[
 \begin{array}{c|ll}
 (k,l)&x_kx_l\bmod27&y_ky_l\bmod81\\\hline
 (0,0)&7+18u^2&7\\
 (0,1)&8+6u&76+45u\\
 (1,1)&13+6u+18u^2&73+63u
 \end{array}
\]
For example $A_{01}(Z)\equiv1+27(8+6u)+44(76+45u)
\equiv78+36u\pmod{81}$. Taking all three multipliers in each row gives
\[
 \bigl(A_{kl}(Z^j)\bigr)_{kl,j}\equiv
 \begin{pmatrix}
 57+54u^2 &12&6\\
 0&78+36u&9+9u\\
 9u+54u^2&18u&30+45u
 \end{pmatrix}\pmod {81}.
\]

For the right side recall $\widetilde\rho_2(X)=3X^3-5X^2-7X+2$ and
$b=\beta(t_1(u))=(1+2s)^3/(8(1+s))$.
The shift $-1$ in two steps must be a down step and a stationary
step in one of the two possible orders. Thus its coefficient is
$b\gamma(t_0(u))+\gamma(t_1(u))b=-b(x_0+x_1)$.
On the diagonal the evaluations of $\rho_1,\rho_2$ in
Section~\ref{sec:nonsplit-moments} and \eqref{eq:nonsplit-rho} give
$C_{1,0}=-\xi$ and $C_{2,0}=\widetilde\rho_2(\xi)/(2\xi-5)$. As $2x_0-5=4(s^2-1)$ and
$2x_1-5=4s(s+2)$, cancellation of $s$ gives the exact array
\[
 \bigl(B_{kl}(Z^j)\bigr)_{kl,j}=
 \begin{pmatrix}
 3&-3x_0&3\widetilde\rho_2(x_0)/(4(s^2-1))\\
 0&3b&-3b(x_0+x_1)\\
 3s/(1+s)&-3sx_1/(1+s)&3\widetilde\rho_2(x_1)/(4(1+s)(2+s))
 \end{pmatrix}.
\]
All resulting denominators are units. In the third column use
\[
 \widetilde\rho_2(a+d)=\widetilde\rho_2(a)+(9a^2-10a-7)d+(9a-5)d^2+3d^3.
\]
At $a=1/2$, $d=18u^2$, the linear coefficient is $-39/4$ and
$27$ divides all terms containing $d$. At $a=5/2$, $d=12u+18u^2$,
the terms of degree at least three in $u$ vanish modulo $27$.
The two reductions are therefore
\begin{align*}
 \widetilde\rho_2(x_0)&\equiv-19/8,\\
 \widetilde\rho_2(x_1)&\equiv1/8+(97/4)(12u+18u^2)+(35/2)144u^2\\
       &=1/8+291u+(5913/2)u^2\equiv1/8+21u\pmod{27}.
\end{align*} Substituting
$(1+s)^{-1}\equiv1-s+s^2$,
$(2+s)^{-1}\equiv(1-s/2+s^2/4)/2$ and
$(s^2-1)^{-1}\equiv-1-s^2\pmod {27}$ suffices because each entry
has a factor of $3$. For instance
\begin{align*}
 B_{11}(Z^2)&\equiv\frac38(1/8+21u)
   (1-3s/2+7s^2/4)\\
 &\equiv\frac3{64}+\frac{981}{128}u-\frac{8883}{256}u^2
 \equiv57+45u+27u^2\pmod{81}.
\end{align*}
Using the same inverses in each entry gives
\[
 \bigl(B_{kl}(Z^j)\bigr)_{kl,j}\equiv
 \begin{pmatrix}
 3&39+27u^2&60+54u^2\\
 0&51+36u+54u^2&9+9u\\
 9u+54u^2&18u&57+45u+27u^2
 \end{pmatrix}\pmod {81}.
\]
Subtracting the arrays and multiplying by $(r_0,r_1,r_2)^{\mathsf T}$
proves the formula. Since $1+u^2$ is $1$ or $2$ modulo $3$, all
three errors vanish modulo $81$ exactly when $r_1$, then $r_2$,
then $r_0$ vanish modulo $3$. The spectral polynomial reduces to
$Z(Z-1)^2$ modulo $3$. Hence the condition is equivalent to the
divisibility of $F\bmod3$ by $Z(Z-1)^2$, which is precisely the
three stated conditions on the values and derivative of $F$. Indeed,
in $\mathbb F_3[Z]$ the remainder of $F$ modulo $(Z-1)^2$ is
$F(1)+(Z-1)F'(1)$ by expansion in $Z-1$. The remainder modulo $Z$
is $F(0)$, and the two divisors are coprime.
\end{proof}

\subsection{Rational arguments and seventh moments}
For $p>3$ and $t=r+pq$ with $0\le r<p$ and $q\in\Zp$, the diagonal formula in
Theorem~\ref{thm:singular-all-orders} can be written as
\begin{equation}\label{eq:allweightsregular}
 \Mom_{2m+1,p}(t)\equiv p^2\frac{2q+1}{2t+1}\,C_{m,0}(t)
 \pmod{p^4}\qquad(0\le m<p),
\end{equation}
where the right side is interpreted by continuation on its residue
class. Indeed, for $t=k-1/2+pu$ the least residue is $h+k$ and
$q=u-1/2$. Reflection $t\mapsto-1-t$ sends $(r,q)$ to
$(p-1-r,-1-q)$. It preserves the quotient and $C_{m,0}$, since
$\alpha(-1-T)=\beta(T)$ for the shift coefficients of \eqref{eq:abc}, and
reflection pairs the returning paths.

In particular, take $t=-b/d$ with $0<b<d$, $\gcd(b,d)=1$,
$d\ne2$ and $p\nmid d$. There is a unique $1\le e<d$ such that
$ep\equiv b\bmod d$. Indeed $dr+b$ is a positive multiple
of $p$ strictly less than $dp$, since $0\le r<p$ and $0<b<d$.
Its quotient by $p$ is the desired $e$, uniquely determined since
$p$ is invertible modulo $d$. We obtain
\[
 q=\frac{-b-dr}{dp}=-\frac ed,\qquad
 \frac{2q+1}{2t+1}=\frac{1-2e/d}{1-2b/d}=\frac{d-2e}{d-2b}.
\]
A pole of a step at $t+j$ would force $2b=d(2j+1)$. Coprimality
would give $d\mid 2$, contrary to $d>1$, $d\ne2$. Thus all the
rational shifts are defined, even when an individual denominator
has positive $p$-adic valuation. The specialization to $b=1$, $d=3,4,6$ gives the
quadratic characters of Lemma~\ref{lem:diagonal}.

\begin{corollary}[Seventh moments]\label{cor:seventh}
For every prime $p>3$,
\begin{align*}
 \Mom_{7,p}(-1/3)&\equiv-\frac{53539}{25515}\chiThree(p)p^2,\\
 \Mom_{7,p}(-1/4)&\equiv-\frac{46339}{15360}\chiFour(p)p^2,\\
 \Mom_{7,p}(-1/6)&\equiv-\frac{1687381}{373248}\chiThree(p)p^2
 \qquad\pmod{p^4}.
\end{align*}
The modulus in each of these three congruences is $p^4$.
The two half-integral values are
\[
 \Mom_{7,p}(-1/2)\equiv-\frac{93p}{64},\qquad
 \Mom_{7,p}(1/2)\equiv-\frac{11p}{128}\pmod{p^4}.
\]
\end{corollary}

\begin{proof}
With $X=\xi(T)$, the return paths of length three give
\begin{align*}
 C_{3,0}(T)
 &=\gamma(T)^3+\alpha(T)\beta(T+1)\bigl(2\gamma(T)+\gamma(T+1)\bigr)\\
 &\quad+\beta(T)\alpha(T-1)\bigl(2\gamma(T)+\gamma(T-1)\bigr)\\
 &=-\frac{5X^4+5X^3-43X^2-4X+6}{2X-5}.
\end{align*}
For the algebra in the last line put $w=2T+1$, so $X=(w^2+1)/2$.
The term using $\alpha(T)\beta(T+1)$ is
$-(w+1)^6(3w^2+4w+7)/(32w(w+2))$; reflection $w\mapsto-w$ gives the
term using $\beta(T)\alpha(T-1)$. In the common denominator
$32w(w^2-4)$, their combined numerator is
\begin{align*}
 &-(w-2)(w+1)^6(3w^2+4w+7)-(w+2)(w-1)^6(3w^2-4w+7)\\
 &\qquad=-6w^9-64w^7+188w^5+608w^3+170w.
\end{align*}
Adding the numerator $-4w(w^2-4)(w^2+1)^3$ from $-X^3$ and
canceling $2w$ gives
\[
 -\frac{5w^8+30w^6-112w^4-326w^2-93}{16(w^2-4)}.
\]
Replacing $w^2$ by $2X-1$ gives the stated rational function.
Put $H(X)=5X^4+5X^3-43X^2-4X+6$. The three substitutions are
\[
 \begin{array}{c|c|r|r|r}
 d & X=\xi(-1/d)&H(X)&2X-5&-H(X)/(2X-5)\\ \hline
 3&5/9&-53539/6561&-35/9&-53539/25515\\
 4&5/8&-46339/4096&-15/4&-46339/15360\\
 6&13/18&-1687381/104976&-32/9&-1687381/373248
 \end{array}
\]
The possible nonunit factors of $2X-5$ at $p>3$ are $5,7$ in the
first row and $5$ in the second, each with multiplicity one.
Equation~\eqref{eq:allweightsregular} multiplies the last column by
$p^2$ and the corresponding character. The factor of $p$ in a
denominator is canceled against $p^2$ before modular reduction.
At $T=-1/2$ the factor
$pu/(k+pu)$ in \eqref{eq:everydisk} equals $1$, and $\xi(T)=1/2$
gives $C_{3,0}=-93/64$. Near $T=1/2$ write $T=1/2+\eta$. Since $2\xi(T)-5=4\eta(2+\eta)$
and $k=1$, cancellation before specialization gives
\[
 \frac{\eta}{1+\eta} C_{3,0}(1/2+\eta)
 =-\frac{H(\xi(1/2+\eta))}{4(1+\eta)(2+\eta)}.
\]
At $\eta=0$ this is $-H(5/2)/8=-(11/16)/8=-11/128$. This proves both
half-integral formulas.
\end{proof}

The range $p>3$ cannot be extended to $p=3$ at the quarter parameter, which is $3$-integral. At $x=\xi(-1/4)=5/8$,
\eqref{eq:vrec} gives $v_1=5/8$, $v_2=(3x^2+6x-1)/8=251/512$.
Their residues modulo $81$ are $31$ and $19$. Hence
\[
 \Mom_{7,3}(-1/4)\equiv1+3^7\cdot31^2+5^7\cdot19^2
 \equiv1+0+59=60\pmod{81}.
\]
Extending $\chiFour(p)=(-1)^{(p-1)/2}$ to $p=3$ gives $-1$,
so the proposed right side reduces to
$46339\cdot9/15360=139017/5120\equiv6\pmod{81}$.

\subsection{Central values and the split-moment coefficients}
This subsection evaluates the moments of order $4s+1$ on the outer classes of the centers and identifies the central values of Theorem~\ref{thm:singular-all-orders} with the prime-independent table of Section~\ref{sec:rational-towers}: modulo $p^4$ for degrees below $p$, and modulo $p^3$ for all degrees and all odd primes.

\begin{corollary}\label{cor:outer-resonance}
Let $s\ge1$, $p>\max(3,2s)$ be prime, and $i_0\in\{-s,s\}$.
For every $t\in-1/2-i_0+p\Zp$ put $w=2t+2i_0+1$. Then
\begin{equation}
 \Mom_{4s+1,p}(t)\equiv
 p\left(C_{s,i_0}(t)^2+
 w\!\!\sum_{\substack{-s\le j\le s\\ j\ne i_0}}
       \frac{C_{s,j}(t)^2}{2t+2j+1}\right)\pmod{p^4}.
 \label{eq:allweightsouter}
\end{equation}
At the centers of the two residue classes this gives
\[
 \Mom_{4s+1,p}(s-1/2)=\Mom_{4s+1,p}(-s-1/2)
 \equiv p\left(\frac{((2s)!)^3}{2^{6s}(s!)^4}\right)^2
 \pmod{p^4}.
\]
\end{corollary}

\begin{proof}
The identity $(2T+1)\alpha(T)=(2T+3)\beta(T+1)$ compares the two
directions of an edge, since both sides equal $2(T+1)^3$.
For each moving step from $i$ to $i'$ the reversed weight divided
by the forward one is $(2T+2i+1)/(2T+2i'+1)$, and for a stationary
step this ratio equals $1$. These ratios telescope along the path.
Summing over all reversed paths from $j$ to $0$ gives
\[
 C_{s,-j}(T+j)=\frac{2T+1}{2T+2j+1}\,C_{s,j}(T).
\]
Cutting a closed path of length $2s$ after $s$ steps gives
$C_{2s,0}(T)=\sum_{j=-s}^s C_{s,j}(T) C_{s,-j}(T+j)$.
Dividing by $2T+1$ and substituting yields
\[
 \frac{C_{2s,0}(T)}{2T+1}
   =\sum_{j=-s}^{s}\frac{C_{s,j}(T)^2}{2T+2j+1}.
\]
On the stated disk the least residue of $t$ is $h-i_0$, so that
$p(2q+1)=w$ in \eqref{eq:allweightsregular}. Only the denominator at
$j=i_0$ needs cancellation. The paths defining the $C_{s,j}$ depart
from indices of absolute value $<s$ and have unit denominators
throughout the disk. In fact $2t+2j+1=w+2(j-i_0)$, and for
$j\ne i_0$ one has $0<|j-i_0|\le 2s<p$. In
\eqref{eq:allweightsregular}, multiplying the path sum by
$p^2(2q+1)=pw$ cancels the denominator $w$ at $j=i_0$ and leaves
the factor $w$ in all other terms. This gives \eqref{eq:allweightsouter}, including
at its center. At $t=s-1/2$ the unique path from $0$ to $-s$ in
$s$ steps has weight
\[
 \prod_{a=1}^{s}\frac{(2a-1)^3}{8a}
 =\frac{1}{8^s s!}\left(\frac{(2s)!}{2^s s!}\right)^3
 =\frac{((2s)!)^3}{2^{6s}(s!)^4}.
\]
The reflection $t\mapsto-1-t$ gives the other center.
\end{proof}

Recall the series $\mathcal A_s$ of \eqref{eq:rational-series} and the numbers
$K_{m;k,l}=[z^{m-k-l}]\,\mathcal A_k(z)\mathcal A_l(z)$ of Section~\ref{sec:rational-towers}. By
Theorem~\ref{thm:rational-table} the split bilinear moment at the classes of $X_k$ and $X_l$ is
$pK_{m;k,l}$ modulo $p^2$.

\begin{corollary}[Fourth-power lift at paired centers]\label{cor:paired-center-lift}
For $p>3$ prime, $0\le k,l\le(p-1)/2$ and $0\le m<p$,
\[
 \sum_{n=0}^{p-1}(2n+1)^{2m+1}
     V_n(k-1/2)V_n(l-1/2)
 \equiv p K_{m;k,l}\pmod{p^4}.
\]
For a polynomial weight $F\in\Zp[Z]$ let
$R(Z)=\sum_{m=0}^{p-1}r_m Z^m$ be the remainder from
Theorem~\ref{thm:singular-all-orders}. Then replacing $(2n+1)^{2m+1}$
by $(2n+1)F((2n+1)^2)$ replaces the right-hand side by
$p\sum_{m=0}^{p-1}r_m K_{m;k,l}$.
\end{corollary}
\begin{proof}
Interchange $k,l$ if necessary so that $k\le l$. For fixed $m,k,l$
the rational function $\eta C_{m,k-l}(l-1/2+\eta)/(k+\eta)$ has a finite
value $\widetilde K_{m;k,l}$ at $\eta=0$ by the selector argument above.
More explicitly, take $j=k-l$ with $|j|\le m$. In the selector
$\mathrm L_{T,j}$ at $T=l-1/2+\eta$ the denominator indexed by
$a\ne j$ is $2(j-a)(k+l+a+2\eta)$. The only possible zero at
$\eta=0$ comes from $a=-k-l$ and it is simple. For $k>0$ the factor
$\eta/(k+\eta)$ cancels that pole. For $k=0$ the index $-k-l=-l=j$
is excluded, the quotient is identically $1$, and
$\widetilde K_{m;0,l}=C_{m,-l}(l-1/2)$ is finite.
If $l-k>m$, the shift cannot occur and $m-k-l<0$.
Thus $C_{m,k-l}=0$ by the path length bound and $K_{m;k,l}=0$
by the coefficient convention.
In every case the value is independent of
the prime. Let $p>3$ be a prime with $l\le h$ and $m<p$. Then
\eqref{eq:everydisk} at $u=0$ makes the moment $p\widetilde K_{m;k,l}$
modulo $p^4$. On the other hand $\xi(s-1/2)=(4s^2+1)/2$ for $s=k,l$, so
Theorem~\ref{thm:rational-table} makes the same moment $pK_{m;k,l}$
modulo $p^2$. Both numbers are $p$-integral for all large $p$, so
$p(\widetilde K_{m;k,l}-K_{m;k,l})\equiv0\pmod{p^2}$ gives
$\widetilde K_{m;k,l}\equiv K_{m;k,l}\pmod p$ for infinitely many primes.
A nonzero rational number has only finitely many prime divisors in its
numerator, so $\widetilde K_{m;k,l}=K_{m;k,l}$. Substitution into
\eqref{eq:everydisk} at $u=0$ proves the claim throughout the
indicated range.
The polynomial form follows by linearity after spectral reduction.
\end{proof}

For weights of degree $m\ge p$ the same table remains valid at the
centers modulo $p^3$, and this also holds for $p=3$.

\begin{corollary}[Third-power lift at paired centers for all odd moments]\label{cor:center-cube}
Let $p$ be an odd prime and $0\le k,l\le(p-1)/2$. For every $m\ge0$,
\[
 \sum_{n=0}^{p-1}(2n+1)^{2m+1}
     V_n(k-1/2)V_n(l-1/2)
 \equiv p K_{m;k,l}\pmod{p^3}.
\]
\end{corollary}
\begin{proof}
Write $S_m$ for the sum on the left and
$K_m=K_{m;k,l}$. Since $V_n(s-1/2)=v_n((4s^2+1)/2)$ and
$(4s^2+1)/2\in\Zp$, Theorem~\ref{thm:allweights} with $F(Z)=Z^m$ shows
that $S_m\in p\Zp$. Put $\sigma_m=S_m/p\in\Zp$.

\emph{A recurrence for $\sigma_m$.} Write
$P_p^{\mathrm{sp}}(Z)=\prod_{n=0}^{p-1}(Z-(2n+1)^2)=\sum_{i=0}^{p}\epsilon_iZ^i$,
so that $\epsilon_p=1$. This polynomial vanishes at every eigenvalue
$(2n+1)^2$ with $0\le n<p$, so
\[
 \sum_{i=0}^{p}\epsilon_iS_{m+i}
 =\sum_{n=0}^{p-1}(2n+1)^{2m+1}P_p^{\mathrm{sp}}\bigl((2n+1)^2\bigr)
  V_n(k-1/2)V_n(l-1/2)=0\qquad(m\ge0).
\]
The odd numbers $1,3,\ldots,2p-1$ are $p$ and $p\pm2i$ for
$1\le i\le h$. Since
$(Z-(p-2i)^2)(Z-(p+2i)^2)=(Z-4i^2-p^2)^2-16i^2p^2$,
\[
 P_p^{\mathrm{sp}}(Z)\equiv Q(Z)=Z\prod_{i=1}^{h}(Z-4i^2)^2
 \pmod{p^2\Zp[Z]}.
\]
Write $Q(Z)=\sum_{i=0}^{p}g_iZ^i$, so that $g_p=1$. Because every
$\sigma_m$ lies in $\Zp$,
\begin{equation}\label{eq:center-cube-rec}
 \sum_{i=0}^{p}g_i\sigma_{m+i}\equiv0\pmod{p^2}\qquad(m\ge0).
\end{equation}

\emph{The same recurrence for $K_m$.} Put
$\Theta(z)=\prod_{i=1}^{h}(1-4i^2z)$, so that
$z^pQ(1/z)=\Theta(z)^2$. For a sequence $(f_m)_{m\ge0}$ in $\Zp$ the
coefficient of $z^{m+p}$ in $\Theta(z)^2\sum_{e\ge0}f_ez^e$ is
$\sum_{i=0}^{p}g_if_{m+i}$. Hence $(f_m)$ satisfies
\eqref{eq:center-cube-rec} if and only if
$\Theta(z)^2\sum_ef_ez^e$ is congruent modulo $p^2\Zp[[z]]$ to a
polynomial of degree less than $p$. Since
$\sum_mK_mz^m=z^k\mathcal A_k(z)\cdot z^l\mathcal A_l(z)$ and $2h=p-1$,
it suffices to show that $\Theta(z)z^s\mathcal A_s(z)$ is congruent
modulo $p^2$ to a polynomial of degree at most $h$ for $0\le s\le h$.
Put $\nu=s+j$. From
$(s+1/2)_j=(2\nu)!\,s!/(4^j(2s)!\,\nu!)$ and
$(2s+1)_j=(2\nu-j)!/(2s)!$,
\[
 z^s\mathcal A_s(z)=\sum_{\nu\ge s}(-1)^{\nu-s}
 \frac{(2\nu)!}{2^{6\nu}}\binom{2\nu}{\nu}^{2}\binom{2\nu}{\nu-s}
 \frac{z^{\nu}}{\prod_{i=1}^{\nu}(1-4i^2z)}.
\]
If $\nu>h$, then $p^2$ divides $(2\nu)!\binom{2\nu}{\nu}^2$: for
$\nu\ge p$ already $p^2\mid(2\nu)!$, and for $h<\nu<p$ both $(2\nu)!$
and $\binom{2\nu}{\nu}$ are divisible by $p$, because
$\nu<p\le2\nu<2p$. Each factor $1-4i^2z$ is a unit of $\Zp[[z]]$, so
these terms vanish modulo $p^2$. For $s\le\nu\le h$, multiplication
by $\Theta$ turns the term into a $p$-integral multiple of the
polynomial $z^{\nu}\prod_{i=\nu+1}^{h}(1-4i^2z)$ of degree $h$. This
proves \eqref{eq:center-cube-rec} for $K_m$ in place of $\sigma_m$.

\emph{Initial values.} Since $g_p=1$, \eqref{eq:center-cube-rec}
determines $\sigma_{m+p}$ modulo $p^2$ from $\sigma_m,\ldots,\sigma_{m+p-1}$, and
the same holds for $K_m$. It is therefore enough to prove
$\sigma_m\equiv K_m\pmod{p^2}$ for $0\le m<p$. For $p>3$ this follows from
Corollary~\ref{cor:paired-center-lift}. For $p=3$ we have $h=1$, and
the sum is symmetric in $k,l$. Recurrence \eqref{eq:vrec} gives
$V_n(-1/2)=v_n(1/2)=1,1/2,11/32$ and
$V_n(1/2)=v_n(5/2)=1,5/2,131/32$ for $n=0,1,2$.
To compute the first three coefficients use $\nu=0,1,2$ in the
preceding series. The tails beginning at $\nu=3$ lie in $z^3\Q[[z]]$.
Thus
\begin{align*}
 \mathcal A_0
 &=1-\frac{z}{4(1-4z)}
       +\frac{81z^2}{64(1-4z)(1-16z)}+O(z^3),\\
 z\mathcal A_1
 &=\frac{z}{8(1-4z)}
       -\frac{27z^2}{32(1-4z)(1-16z)}+O(z^3).
\end{align*}
Since $(1-4z)^{-1}=1+4z+O(z^2)$, these give
\[
 \mathcal A_0=1-z/4+17z^2/64+O(z^3),\qquad
 z\mathcal A_1=z/8-11z^2/32+O(z^3).
\]
Taking the three pairwise products gives the left half of the following
table. To obtain the right half multiply the corresponding coordinates
of $(1,1/2,11/32)$ or $(1,5/2,131/32)$ and sum with multipliers
$1,3^{2m+1},5^{2m+1}$:
\[
\begin{array}{c|ccc|ccc}
 (k,l) & K_0 & K_1 & K_2 & S_0 & S_1 & S_2\ (\mathrm{mod}\ 27)\\
 \hline
 (0,0) & 1 & -1/2 & 19/32 & 3 & 12 & 6\\
 (0,1) & 0 & 1/8 & -3/8 & 0 & 24 & 9\\
 (1,1) & 0 & 0 & 1/64 & 0 & 0 & 3
\end{array}
\]
For instance $K_{2;0,1}=-11/32-1/32=-3/8$. At the same
pair and degree,
\[
 S_2=1+3^5(1/2)(5/2)+5^5(11/32)(131/32)
 \equiv1+0+20\cdot13\cdot10\equiv9\pmod{27}.
\]
Here $5^5\equiv20$, $11/32\equiv13$ and $131/32\equiv10$
modulo $27$. Since $8^{-1}\equiv17\pmod{27}$,
$3K_2=-9/8\equiv9\pmod{27}$. Reducing the three columns of
$3K_m$ in order gives the triples $(3,12,6)$, $(0,24,9)$ and
$(0,0,3)$. Hence in each case $S_m\equiv3K_m\pmod{27}$.
Dividing this difference by $3$ leaves precisely the congruence
modulo $9$ needed to initiate \eqref{eq:center-cube-rec}.
\end{proof}

\begin{remark}\label{rem:center-cube-optimal}
The exponent $3$ in Corollary~\ref{cor:center-cube} cannot be raised
in general when $m\ge p$. In the example following the proof of
Theorem~\ref{thm:singular-all-orders} we have $p=5$, $k=l=0$ and
$m=5$. For an independent calculation of the coefficient, the series
in \eqref{eq:intro-series} can be evaluated through degree five as
follows. Let $a_{r,m}$ denote the contribution to $[z^m]\mathcal A_0$
from summation index $r$. Its initial value is
$a_{r,r}=(-1)^r(2r)!\binom{2r}{r}^{3}/64^r$.
The coefficients of $\prod_{i=1}^r(1-4i^2z)^{-1}$ start with $1$.
For degree $b\ge1$ they satisfy
$H_{r,b}^*=H_{r-1,b}^*+4r^2H_{r,b-1}^*$ with $H_{0,b}^*=0$,
as in the proof of Theorem~\ref{thm:simultaneous}.
Using $a_{r,m}=a_{r,r}H_{r,m-r}^*$ for $m\ge r$ gives
\begingroup\small
\[
 \begin{array}{c|rrrrr}
 r\backslash m&1&2&3&4&5\\\hline
 1&-1/4&-1&-4&-16&-64\\
 2&0&81/64&405/16&1701/4&6885\\
 3&0&0&-5625/256&-39375/32&-826875/16\\
 4&0&0&0&13505625/16384&202584375/2048\\
 5&0&0&0&0&-3544416225/65536
 \end{array}
\]
\endgroup
The index zero gives the constant $1$. Adding the columns gives
\[
 \mathcal A_0(z)=1-\tfrac14z+\tfrac{17}{64}z^2
 -\tfrac{169}{256}z^3+\tfrac{50777}{16384}z^4
 -\tfrac{1575169}{65536}z^5+O(z^6).
\]
Consequently $K_{5;0,0}=[z^5]\mathcal A_0(z)^2$ equals
$2(-1575169/65536-(50777/65536)-(2873/16384))=-818719/16384$. The moment is $170$ and
$5K_{5;0,0}$ is $295$ modulo $625$, so they differ by $-5^3$ modulo
$5^4$. Modulo $p^4$ the value is given by
Theorem~\ref{thm:singular-all-orders} with the reduced weight. The next theorem expresses the discrepancy with the unreduced $K_m$ at every degree.
\end{remark}

\subsection{The fourth digit at every pair of centers and every degree}
\label{sec:center-fourth-all}
Take $0\le k,l\le h$ and abbreviate
$K_m=K_{m;k,l}$ and
$S_m=\sum_{n=0}^{p-1}(2n+1)^{2m+1}V_n(k-1/2)V_n(l-1/2)$.
Set $K_m=0$ for $m<0$. Thus the coefficients $K_m$ are the same rational numbers
as in Section~\ref{sec:rational-towers}, independent of truncation at the prime.

\begin{theorem}[Central fourth digit]\label{thm:center-fourth-all}
For every prime $p\ge5$ and every $m\ge0$,
\begin{equation}\label{eq:center-fourth-all}
 S_m\equiv pK_m+\frac{3p^3}{2}
     \sum_{j\ge0}(j+1)K_{m-p-jh}\pmod{p^4}.
\end{equation}
The sum is finite by the negative-index convention. The first $m$ at which
$S_m\not\equiv pK_m\pmod{p^4}$ is exactly $p+k+l$. At later degrees the
same uncorrected congruence holds precisely when the finite sum in
\eqref{eq:center-fourth-all} vanishes modulo $p$.

For $p=3$ define polynomials in $\mathbb F_3[z]$ by
\[
 \mathcal J_{00}=2+z+2z^2,\qquad \mathcal J_{01}=\mathcal J_{10}=z+z^2,\qquad \mathcal J_{11}=2z^2 .
\]
At every $m\ge0$ the formula is
\[
 S_m\equiv 3K_m+27[z^m]\frac{\mathcal J_{kl}(z)}{(1-z)^2}\pmod {81}.
\]
The residue multiplied by $27$ may be lifted to any integer representative.
\end{theorem}
\begin{proof}
All the series below are coefficientwise in $\Zp[[z]]$, and all denominators
in $z$ have constant term one. Write
\[
 \mathscr S(z)=\sum_{m\ge0}\frac{S_m}{p}z^m,\quad
 K(z)=\sum_{m\ge0}K_mz^m,\quad
 \Theta(z)=\prod_{i=1}^h(1-4i^2z),\quad
 P(z)=\prod_{n=0}^{p-1}(1-(2n+1)^2z).
\]
Corollary~\ref{cor:center-cube} gives the integrality of $\mathscr S$ as well as
$\mathscr S\equiv K\pmod{p^2}$. Summing the geometric series at each node gives, in $\Q_p[[z]]$,
\[
 P(z)\mathscr S(z)=\frac1p\sum_{n=0}^{p-1}
 (2n+1)V_n(k-1/2)V_n(l-1/2)
 \prod_{\substack{0\le j<p\\j\ne n}}\bigl(1-(2j+1)^2z\bigr).
\]
The right side is a polynomial of degree at most $p-1$. Since the
left side has integral coefficients, this polynomial lies in $\Zp[z]$. We compute the part of $P K$ in degrees at least $p$.

\emph{The reflected eigenvalues.} The central node contributes $1-p^2z$.
Writing $a_i=4i^2$, the two nodes $(p-2i)^2,(p+2i)^2$ contribute
\[
 (1-a_i z-p^2 z)^2-4p^2a_i z^2
 \equiv (1-a_i z)^2-2p^2z(1+a_i z)\pmod {p^3}.
\]
In $\Fp$, the $a_i$ are distinct since $i^2=j^2$ implies
$p\mid(i-j)(i+j)$ and $2\le i+j\le p-1$. Each satisfies
$a_i^h=(2i)^{p-1}=1$, so $\prod_{i=1}^h(Y-a_i)=Y^h-1$ in $\Fp[Y]$.
Substituting $Y=1/z$ and multiplying by $z^h$ gives
$\Theta(z)\equiv1-z^h\pmod p$. For a generator $\omega$ of the
subgroup of nonzero squares the sum $\sum_i a_i^d$ equals
$\sum_{j=0}^{h-1}(\omega^d)^j$, which is $h$ if $h\mid d$ and
$(1-\omega^{dh})/(1-\omega^d)=0$ otherwise.
Put $\zeta=z^h$. Since $(1-v)^{-2}=\sum_{d\ge0}(d+1)v^d$,
multiplication by $1+v$ gives the coefficient $2d+1$. Thus
\[
 \sum_i\frac{1+a_i z}{(1-a_i z)^2}
 =\sum_{d\ge0}(2d+1)z^d\sum_i a_i^d
 \equiv h\sum_{b\ge0}(2hb+1)\zeta^b
 \equiv-\frac{1-2\zeta}{2(1-\zeta)^2}\pmod p .
\]
The last step uses $2h\equiv-1\pmod p$ and
$\sum_{b\ge0}(1-b)\zeta^b=1/(1-\zeta)-\zeta/(1-\zeta)^2$.
In the product, choosing two corrections introduces $p^4$,
so only one correction at a time contributes modulo $p^3$.
Multiplying the reflected factors and then substituting this sum gives
\begin{align*}
 P&\equiv \Theta^2-p^2 z\Theta^2
     \left(1+2\sum_i\frac{1+a_i z}{(1-a_i z)^2}\right)\\
  &\equiv \Theta^2-p^2z\big((1-\zeta)^2-(1-2\zeta)\big)
   =\Theta^2-p^2z^p\pmod{p^3}.
\end{align*}

\emph{The rational coefficient series.} Write $\widetilde{\mathcal A}_s=z^s\mathcal A_s(z)$ and
$\Theta_r=\prod_{i=1}^r(1-4i^2z)$. The explicit expansion in
Corollary~\ref{cor:center-cube} reads
\[
 \widetilde{\mathcal A}_s=\sum_{r\ge s} c_{r,s}\frac{z^r}{\Theta_r},\qquad
 c_{r,s}=(-1)^{r-s}\frac{(2r)!}{64^r}
           \binom{2r}{r}^{\!2}\binom{2r}{r-s} .
\]
Let $\widetilde{\mathcal A}_s^{(0)}$ denote the sum for $s\le r\le h$. For $h<r<p$, $(2r)!$
and $\binom{2r}{r}$ are both divisible by $p$, so $p^3\mid c_{r,s}$
in $\Zp$. For $r\ge p+h+1$, $(2r)!$ contains at least three factors of $p$.
It remains to examine $r=p+a$, $0\le a\le h$. Dividing the product
$(2p+2a)!$ by $p(2p)$ and reducing its unit factors gives
\[
 \frac{(2p+2a)!}{p^2}\equiv 2((p-1)!)^2(2a)!\equiv2(2a)!\pmod p.
\]
For the binomial factors, comparison of coefficients in
$(1+X)^{2p+2a}\equiv(1+X^p)^2(1+X)^{2a}\pmod p$ gives
\[
 \binom{2p+2a}{p+a}\equiv2\binom{2a}{a},\qquad
 \binom{2p+2a}{p+a-s}\equiv
 \begin{cases}2\binom{2a}{a-s},&a\ge s,\\0,&a<s.\end{cases}
\]
For the second zero, $2a<p+a-s<p$ since $a+s\le p-1$.
The sign changes by $(-1)^p=-1$, while $64^p\equiv64\pmod p$.
For $a\ge s$ the congruences multiply to
\[
 \frac{c_{p+a,s}}{p^2}\equiv
 -\frac{2\cdot2^2\cdot2}{64}
 \frac{(-1)^{a-s}(2a)!}{64^a}\binom{2a}a^2\binom{2a}{a-s}
 =-\frac14c_{a,s}\pmod p,
\]
and for $a<s$ the left side vanishes modulo $p$.
The factors $1-4i^2z$ for $i=1,\ldots,p-1$ are paired modulo $p$
under $i\mapsto p-i$. The factor at $i=p$ reduces to $1$, and
the last $a$ factors repeat the first $a$. Thus
$\Theta_{p+a}\equiv\Theta^2\Theta_a\pmod p$. Inverting this
congruence in the series ring costs no precision because the
constant terms are one. Its reduction modulo $p$ suffices for
the terms already multiplied by $p^2$.
Thus
\[
 \widetilde{\mathcal A}_s\equiv \widetilde{\mathcal A}_s^{(0)}\left(1-\frac{p^2z^p}{4\Theta^2}\right)\pmod{p^3}.
\]
Set $N=(\Theta \widetilde{\mathcal A}_k^{(0)})(\Theta \widetilde{\mathcal A}_l^{(0)})$. Each factor in parentheses
is a polynomial of degree at most $h$, so $\deg N<p$. Since $K=\widetilde{\mathcal A}_k\widetilde{\mathcal A}_l$,
\[
 K\equiv\frac N{\Theta^2}\left(1-\frac{p^2z^p}{2\Theta^2}\right),
 \qquad PK\equiv N-\frac{3p^2 z^p N}{2\Theta^2}\pmod{p^3}.
\]

\emph{The first $p$ moments.} For $p\ge5$, Corollary~\ref{cor:paired-center-lift}
gives $[z^m](\mathscr S-K)\in p^3\Zp$ for $m<p$. As $P\mathscr S$ and $N$ have degree
less than $p$, the first $p$ coefficients determine both polynomials.
For $m<p$,
\[
 [z^m](P\mathscr S-N)
 =\sum_{i=0}^m([z^i]P)([z^{m-i}](\mathscr S-K))
    +[z^m](PK-N)\equiv0\pmod{p^3},
\]
since $PK-N$ starts with $z^p$ after reduction. Hence
$P(\mathscr S-K)\equiv3p^2z^pN/(2\Theta^2)\pmod{p^3}$.
Dividing by $p^2$ leaves a congruence modulo $p$. Substitute
$N/\Theta^2\equiv K$ and $P\equiv\Theta^2\equiv(1-z^h)^2$
in that order and invert the latter unit to obtain
\[
 \frac{\mathscr S-K}{p^2}\equiv\frac32\frac{z^pK(z)}{(1-z^h)^2}\pmod p .
\]
Expanding $(1-z^h)^{-2}=\sum_{j\ge0}(j+1)z^{jh}$ yields
\[
 \frac{S_m-pK_m}{p^3}
 \equiv\frac32\sum_{j\ge0}(j+1)K_{m-p-jh}\pmod p.
\]
Multiplication by $p^3$ proves \eqref{eq:center-fourth-all}. The support of
$\widetilde{\mathcal A}_k\widetilde{\mathcal A}_l$ begins at degree $k+l$, with coefficient $c_{k,k}c_{l,l}$.
This is a $p$-adic unit because $2k,2l<p$. At degree $p+k+l$ precisely
this coefficient occurs in the correction, with unit multiplier $3/2$.

For $p=3$ the term $3p^2/2$ vanishes modulo $p^3$. Thus
$PK\equiv N\pmod{27}$. Since $\mathscr S-K\in9\mathbb Z_3[[z]]$,
the polynomial $P\mathscr S-N=P(\mathscr S-K)+(PK-N)$
is divisible by $9$. Its degree is at most two. Denoting the reduction
of $(P\mathscr S-N)/9$ by $\mathcal J_{kl}$, we obtain
\[
 (1-z)^2\,\frac{\mathscr S-K}{9}
 \equiv P\,\frac{\mathscr S-K}{9}
 \equiv\mathcal J_{kl}\pmod3,
\]
where $h=1$ and $(PK-N)/9\equiv0\pmod3$. At $u=0$, the earlier matrix
of $A_{kl}(Z^j)$ gives the first three columns. For the next three,
multiply the values of $K_m$ in Corollary~\ref{cor:center-cube} by $3$
and use $2^{-1}\equiv41$, $8^{-1}\equiv71$, $32^{-1}\equiv38$ and
$64^{-1}\equiv19\pmod{81}$. The last three columns record $\epsilon^{(3)}_m=(S_m-3K_m)/27$
\[
\begin{array}{c|ccc|ccc|ccc}
 (k,l)&\multicolumn{3}{c|}{S_0,S_1,S_2\pmod{81}}&
 \multicolumn{3}{c|}{3K_0,3K_1,3K_2\pmod{81}}&
 \multicolumn{3}{c}{\epsilon^{(3)}_0,\epsilon^{(3)}_1,\epsilon^{(3)}_2\pmod3}\\ \hline
 (0,0)&57&12&6&3&39&60&2&2&1\\
 (0,1)&0&78&9&0&51&9&0&1&0\\
 (1,1)&0&0&30&0&0&57&0&0&2
\end{array}
\]
For example,
the $(0,0)$ row gives $(57-3,12-39,6-60)/27=(2,-1,-2)$.
Multiplication by $1-2z+z^2$ sends the final triples to
\[
 (\epsilon^{(3)}_0,\epsilon^{(3)}_1-2\epsilon^{(3)}_0,\epsilon^{(3)}_2-2\epsilon^{(3)}_1+\epsilon^{(3)}_0)
 \equiv(2,1,2),\quad(0,1,1),\quad(0,0,2)\pmod3
\]
in the order shown. Since $\deg\mathcal J_{kl}\le2$, these determine
all three polynomials. Finally
$[z^m](\mathscr S-K)/9=(S_m-3K_m)/27$, giving the stated modulus $81$.
\end{proof}

Even at degree zero a fifth power cannot replace the modulus in
\eqref{eq:center-fourth-all}. For $p=5$, $k=l=m=0$, recurrence~\eqref{eq:vrec}
gives the five values of $v_n(1/2)$ as $1,1/2,11/32,17/64,1787/8192$.
With denominator $8192^2$ the numerator of $S_0-5$ is
\[
 -4\cdot8192^2+3\cdot4096^2+5\cdot2816^2
   +7\cdot2176^2+9\cdot1787^2=-116569375=-5^4\cdot186511.
\]
Consequently $(S_0-5)/5^4=-186511/67108864$ is a $5$-adic unit.

\subsection{Arbitrary precision, finite tables and exact periodicity in the degree}
\label{sec:all-fifth}
Fix an odd prime $p$. The fourth-digit formula above singles out the
prime-independent central coefficients $K_{m;k,l}$. To obtain the next
digit, even when the two arguments are independent and nonsplit, we
use two explicit Bernoulli terms (three when $p=3$).

Recall the monic Newton polynomials $\pi_j(Y)=\prod_{a=1}^{j}\bigl(Y-(2a-1)^2\bigr)$ of \eqref{eq:RaNewton}, with $\pi_0=1$. In this notation the polynomial \eqref{eq:universal} reads
\[
 \mathcal V_p(Y,x)=\sum_{j=0}^{p-1}
  \frac{\pi_j(Y)\pi_j(2x-1)}{16^j(j!)^4}.
\]
For $x,y\in\Zp$ put
\[
 \mathfrak c_d=\mathfrak c_d(x,y)=[Y^d]\mathcal V_p(Y,x)\mathcal V_p(Y,y)\qquad(0\le d\le 2p-2).
\]
All denominators in these definitions are units at $p$. For $x=\xi(a)$ and $y=\xi(b)$ with $0\le a,b\le h$, comparison of \eqref{eq:universal} with \eqref{eq:Ra} gives $\mathcal V_p(Y,\xi(a))=R_a(Y)$, since $2\xi(a)-1=(2a+1)^2$; thus $\mathfrak c_d$ is then the coefficient $c_j$, $j=d$, of Theorem~\ref{thm:resonance}. The Bernoulli polynomials $B_a(y)$ are those of Section~\ref{sec:setting}.
For $s\ge0$ and $1\le j\le s+1$ put
\[
 T_{s,j}=\frac{2^{2s+1}}{2j}\binom{2s+1}{2j-1}B_{2s+2-2j}(1/2).
\]
Set $T_{s,j}=0$ if $j>s+1$. Let $j_p=2$ for $p\ge5$ and $j_3=3$.

\begin{theorem}[Arbitrary precision in two independent arguments]\label{thm:all-fifth}
For every $m\ge0$ and every $x,y\in\Zp$ one has
\begin{equation}\label{eq:all-fifth}
 \M_{p,m}(x,y)\equiv\sum_{d=0}^{2p-2} \mathfrak c_d
        \sum_{j=1}^{j_p}p^{2j}T_{m+d,j}\pmod{p^5}.
\end{equation}
In particular, substituting $x=X_k=(4k^2+1)/2$ and $y=X_l$
gives the complete central table, simultaneously for
$0\le k,l\le(p-1)/2$ and all degrees. More generally, at any requested
precision $p^e$, $e\ge1$, the same formula holds if the inner sum ranges
over $1\le j\le m+d+1$ satisfying
$2j-1-\operatorname{ord}_p(2j)<e$ and the modulus is replaced by $p^e$.
\end{theorem}

\begin{proof}
Write $\lambda_n=(2n+1)^2$.
Each factor $\lambda_n-(2a-1)^2$ of $\pi_j(\lambda_n)$ is
$(2n-2a+2)(2n+2a)=4(n-a+1)(n+a)$. For $0\le j\le n<p$ this gives
\[
 \pi_j(\lambda_n)=4^j\frac{n!}{(n-j)!}\frac{(n+j)!}{n!}
                 =4^j(j!)^2\binom nj\binom{n+j}{j}.
\]
When $n<j$, the factor with $a=n+1$ vanishes. Replacing $n$ by an indeterminate $t$
in the product identity gives
$\pi_j((2t+1)^2)=4^j(j!)^2\binom tj\binom{t+j}{j}$.
Since $2\xi(t)-1=(2t+1)^2$, equation~\eqref{eq:Vdef} now gives
\begin{align*}
 \mathcal V_p(\lambda_n,\xi(t))
 &=\sum_{j=0}^n\frac{4^j(j!)^2\mathfrak a_j(n)\,4^j(j!)^2\mathfrak a_j(t)}
                     {16^j(j!)^4}\\
 &=\sum_{j=0}^n\mathfrak a_j(n)\mathfrak a_j(t)=V_n(t)=v_n(\xi(t))
    \quad\text{in }\Q[t].
\end{align*}
The substitution $x\mapsto\xi(t)$ embeds $\Q[x]$ into $\Q[t]$:
a polynomial of positive degree $d$ has degree $2d$ after composition.
Thus $\mathcal V_p(\lambda_n,x)=v_n(x)$ identically, including the nonsplit arguments.
Expanding the product in $\lambda_n$ yields the exact equality
\[
 \M_{p,m}(x,y)=\sum_{d=0}^{2p-2}\mathfrak c_d
   \sum_{n=0}^{p-1}(2n+1)^{2(m+d)+1}.
\]

For the inner sum put $s=m+d$. The generating series of Section~\ref{sec:setting} gives
$B_a(y+1)-B_a(y)=ay^{a-1}$ for $a\ge1$ by cancellation of the factor $e^u-1$,
and $B_a(y+z)=\sum_i\binom ai B_{a-i}(y)z^i$ by multiplying by
$e^{zu}$. Summing the first identity with $a=2s+2$ over the arguments
$n+1/2$, and then applying the second, gives
\begin{align*}
 \sum_{n=0}^{p-1}(2n+1)^{2s+1}
 &=\frac{2^{2s+1}}{2s+2}
   \left(B_{2s+2}(1/2+p)-B_{2s+2}(1/2)\right)\\
 &=\frac{2^{2s+1}}{2s+2}
   \sum_{i=1}^{2s+2}\binom{2s+2}i B_{2s+2-i}(1/2)p^i\\
 &=\sum_{j=1}^{s+1}p^{2j}T_{s,j}.
\end{align*}
Indeed $B_a(1/2)=0$ for odd $a$, as the generating series
$u/(e^{u/2}-e^{-u/2})$ is even. The identity
$\binom{2s+2}{2j}/(2s+2)=\binom{2s+1}{2j-1}/(2j)$
gives the displayed coefficients.

Adding the generating series at $0$ and at $1/2$ gives
\[
 \sum_{a\ge0}(B_a+B_a(1/2))\frac{u^a}{a!}
 =\frac{u(1+e^{u/2})}{e^u-1}
 =2\,\frac{u/2}{e^{u/2}-1}
 =\sum_{a\ge0} 2^{1-a}B_a\frac{u^a}{a!}.
\]
Thus $B_a(1/2)=(2^{1-a}-1)B_a$. Since $p$ is odd, $2^{1-a}-1$
is $p$-integral. For even $a\ge2$, the von Staudt--Clausen theorem
\cite[\S24.10(i)]{DLMF} therefore gives
$\operatorname{ord}_p(B_a(1/2))\ge-1$. This bound also holds at
$a=0$, where $B_0(1/2)=1$.

For completeness, the needed denominator bound has a short direct proof.
For $n\ge1$ the formal geometric sum gives
\[
 \sum_{b=0}^{p-1}\frac{pu e^{bu}}{e^{pu}-1}
 =\frac{pu}{e^{pu}-1}\frac{e^{pu}-1}{e^u-1}
 =p\,\frac{u}{e^u-1}.
\]
Expanding the coefficient of $u^n/n!$ using $B_n(b/p)$ gives
\[
 pB_n=\sum_{b=0}^{p-1}p^nB_n(b/p)
 =\sum_{i=0}^n\binom ni p^iB_i\sum_{b=0}^{p-1}b^{n-i},
\]
where the zeroth power is $1$ also at $b=0$. Moving the term $i=n$
to the left leaves $p(1-p^n)B_n$. Inductively $p^iB_i$ is integral
for $1\le i<n$ because it equals $p^{i-1}(pB_i)$, and the term
$i=0$ is integral since $B_0=1$. As $1-p^n$ is a unit, this proves
$pB_n\in\Zp$ for all $n\ge1$. The midpoint identity transfers the bound
to $B_n(1/2)$. Consequently
\[
 \operatorname{ord}_p\bigl(p^{2j}T_{s,j}\bigr)
       \ge 2j-1-\operatorname{ord}_p(2j).
\]
For $j=3$ the bound is $5$ if $p\ge5$ and $4$ if $p=3$.
For $j=4$ it equals $7$. For $j\ge5$ we have
$p^{\operatorname{ord}_p(j)}\le j<p^j$, so
$\operatorname{ord}_p(2j)=\operatorname{ord}_p(j)\le j-1$.
The bound is then at least $2j-1-(j-1)=j\ge5$. In particular, writing
$a=2s+2$, the surviving terms modulo $p^5$ arise from
\[
 p^{2j}T_{s,j}
 =\frac{2^{2s+1}p^{2j}}{2j}\binom{a-1}{2j-1} B_{a-2j}(1/2),
 \qquad 1\le j\le\min(j_p,s+1).
\]
Here the denominator $2j$ is included before reduction, in particular
when $p=j=3$. Since $\mathfrak c_d\in\Zp$, multiplication by it cannot
lower the valuation of any discarded term.
For general $e\ge1$ let $I_e(s)$ consist of the indices
$1\le j\le s+1$ for which $2j-1-\operatorname{ord}_p(2j)<e$.
The difference between the exact moment and the proposed truncation is
\[
 \sum_{d=0}^{2p-2}\mathfrak c_d
 \sum_{\substack{1\le j\le m+d+1\\j\notin I_e(m+d)}}
 p^{2j}T_{m+d,j}.
\]
Each summand has valuation at least $0+2j-1-\operatorname{ord}_p(2j)
\ge e$. The finite sum therefore belongs to $p^e\Zp$, which proves
the assertion without a restriction on $m$.
\end{proof}

For example the preceding counterexample has $p=5$, $k=l=m=0$.
Here $K_{0;0,0}=1$ and the fourth-digit correction vanishes. The
quotient $-186511/67108864$ computed above reduces to
$4/4=1$ in $\mathbb F_5$.
Hence the fifth-power residue is $5+5^4=630\pmod{3125}$.

\begin{corollary}[A bounded table for unbounded degrees]\label{cor:fifth-compact}
Fix $x,y\in\Zp$ and a precision $e\ge1$. Put
$s_e=\lfloor e/2\rfloor$. For $s_e\le r<s_e+h$ and
$0\le j<e$, let $\mu_{r,j}$ be the residue of $\M_{p,r+jh}(x,y)$
given by Theorem~\ref{thm:all-fifth} at precision $p^e$. For every
integer $i\ge0$,
\[
 \M_{p,r+hi}(x,y)\equiv
 \sum_{a=0}^{e-1}\binom ia\sum_{j=0}^{a}(-1)^{a-j}\binom aj \mu_{r,j}
 \pmod{p^e}.
\]
Thus $eh$ entries and the $s_e$ values with $m<s_e$ determine the
entire table. In particular $5h+2$ values suffice modulo $p^5$.
\end{corollary}
\begin{proof}
The node $2n+1=p$ contributes zero modulo $p^e$ when $m\ge s_e$,
since $2s_e+1\ge e$ and $v_h(x)v_h(y)\in\Zp$.
At each unit node $s=2n+1$ one has $s^{2h}=1+p\,q_p(s)$ with the Fermat quotient $q_p(s)$.
Hence $s^{2(r+hi)+1}=s^{2r+1}(1+p\,q_p(s))^i$.
The coefficient of $\binom ia$ after expanding the last factor is
$s^{2r+1}(p\,q_p(s))^a$. It vanishes modulo $p^e$ for $a\ge e$.
For the remaining coefficients use $p\,q_p(s)=s^{2h}-1$. With
$s_n=2n+1$ the binomial expansion gives
\begin{align*}
 &\sum_{\substack{0\le n<p\\n\ne h}}
 s_n^{2r+1}(p\,q_p(s_n))^a v_n(x)v_n(y)\\
 &\quad=\sum_{j=0}^a(-1)^{a-j}\binom aj
 \sum_{\substack{0\le n<p\\n\ne h}}s_n^{2(r+jh)+1}v_n(x)v_n(y)
 \equiv\sum_{j=0}^a(-1)^{a-j}\binom aj\mu_{r,j}\pmod{p^e}.
\end{align*}
The omitted node contributes zero since $r+jh\ge s_e$. Multiplying
by $\binom ia$ and summing over $0\le a<e$ proves the formula, with
$\binom ia=0$ for $a>i$. Finally, division of $m-s_e$ by $h$ gives
$m-s_e=ih+b$ with $i\ge0$, $0\le b<h$. Taking $r=s_e+b$ covers each
$m\ge s_e$ exactly once.
\end{proof}

For fixed $x,y\in\Zp$ and precision $p^e$, a period from $m_0$ is a positive integer $T$ with
$\M_{p,m+T}(x,y)\equiv\M_{p,m}(x,y)\pmod{p^e}$ for every $m\ge m_0$.
An eventual period is one for some $m_0$.

\begin{theorem}[Digit change and exact prime-power part of the degree period]
\label{thm:degree-period}
Fix $e\ge2$ and $x,y\in\Zp$. For all $m\ge0$ with $2m+1\ge e$,
\begin{equation}\label{eq:degree-jump}
 \M_{p,m+h p^{e-2}}(x,y)-\M_{p,m}(x,y)
 \equiv p^{e-1}
  \sum_{\substack{0\le d\le2p-2\\ h\mid m+d}} \mathfrak c_d\pmod{p^e}.
\end{equation}
In particular the sequence of residues modulo $p^e$ has an eventual
period, and the largest power of $p$ dividing its least eventual period
is exactly $p^{e-1}$. At precision $p^5$ this power is $p^4$, for
every pair of centers and, more generally, for every pair of arguments.
\end{theorem}
\begin{proof}
The node $p$ vanishes at the indicated degrees. At a unit node $s$ the
binomial expansion, applied successively to the $p$th power, gives
\[
 (s^{p-1})^{p^{e-2}}\equiv1+p^{e-1}q_p(s)\pmod{p^e}.
\]
In fact $(1+p^fz)^p\equiv1+p^{f+1}z\pmod{p^{f+2}}$ for $f\ge1$ and $z\in\Zp$:
the terms of degrees $2,\dots,p-1$ have valuation at least $1+2f$,
and the last has valuation at least $pf\ge f+2$ since $p$ is odd.
Starting with $s^{p-1}=1+p q_p(s)$, each step replaces $f$ by $f+1$
and preserves $z\bmod p$. After $e-2$ steps the exponent of $p$ in
the correction is $e-1$, including the case of zero steps for $e=2$.
Let $\Delta^{\mathrm{deg}}_m$ denote the left side of \eqref{eq:degree-jump}.
The shift of the odd exponent is $2hp^{e-2}=(p-1)p^{e-2}$. Writing
$s_n=2n+1$, we get
\begin{align*}
 \Delta^{\mathrm{deg}}_m&\equiv\sum_{\substack{0\le n<p\\n\ne h}}
 s_n^{2m+1}(s_n^{(p-1)p^{e-2}}-1)v_n(x)v_n(y)\pmod{p^e},\\
 \frac{\Delta^{\mathrm{deg}}_m}{p^{e-1}}&\equiv\sum_{\substack{0\le n<p\\n\ne h}}
 s_n^{2m+1}q_p(s_n)\mathcal V_p(s_n^2,x)\mathcal V_p(s_n^2,y)
 \pmod p.
\end{align*}
Here the central difference is divisible by $p^e$, and every other
term is divisible by $p^{e-1}$. Pair the nodes $p+t,p-t$ where
$t=2i$, $1\le i\le h$.
Their polynomial weight products both reduce to
$\mathcal V_p(t^2,x)\mathcal V_p(t^2,y)\pmod p$, and their odd powers have opposite signs.
Since $p-1$ is even, the binomial theorem gives
\[
 (p\pm t)^{p-1}\equiv t^{p-1}\pm p(p-1)t^{p-2}\pmod{p^2}.
\]
Subtracting and dividing by $p$ yields
$q_p(p+t)-q_p(p-t)\equiv 2(p-1)t^{p-2}\equiv-2/t\pmod p$.
After division by $p^{e-1}$, the paired contribution to the jump therefore equals
\[
 t^{2m+1}(-2/t)\mathcal V_p(t^2,x)\mathcal V_p(t^2,y)
 =-2(t^2)^m\mathcal V_p(t^2,x)\mathcal V_p(t^2,y)\quad\text{in }\Fp.
\]
If $4i^2\equiv4j^2\pmod p$, then $p\mid(i-j)(i+j)$.
Since $2\le i+j\le p-1$ and $|i-j|<p$, we get $i=j$. Thus the $h$
values $t^2$ exhaust the nonzero squares in $\Fp^\times$. Their
subgroup is cyclic of order $h$. For a generator $\omega$ we have
\[
 \sum_{i=1}^{h}(4i^2)^a=\sum_{j=0}^{h-1}(\omega^a)^j
 =\begin{cases}h&\text{if }h\mid a,\\
  ((\omega^a)^h-1)/(\omega^a-1)=0&\text{otherwise}
 \end{cases}
 \quad\text{in }\Fp .
\]
Expanding the product at $Y=4i^2$ and summing the paired terms gives
\[
 \frac{\Delta^{\mathrm{deg}}_m}{p^{e-1}}
 \equiv -2\sum_{d=0}^{2p-2}\mathfrak c_d\sum_{i=1}^h(4i^2)^{m+d}
 \equiv-2h\sum_{\substack{0\le d\le2p-2\\h\mid m+d}}\mathfrak c_d
 \pmod p.
\]
Now $-2h=1-p$, and multiplying back by $p^{e-1}$ proves
\eqref{eq:degree-jump}.

The shift $h p^{e-1}$ is a period at these degrees, since each unit node
satisfies $s^{(p-1)p^{e-1}}\equiv1\pmod{p^e}$.
On the other hand, summing the right-hand coefficient in
\eqref{eq:degree-jump} over all $m\bmod h$ gives
\[
 \sum_{m=0}^{h-1}\sum_{\substack{0\le d\le2p-2\\h\mid m+d}}\mathfrak c_d
 =\sum_{d=0}^{2p-2}\mathfrak c_d
 =\mathcal V_p(1,x)\mathcal V_p(1,y)=1 .
\]
Indeed, for each $d$ exactly one $m$ satisfies $m\equiv-d\pmod h$,
and $\pi_j(1)=0$ for $j\ge1$ by its first factor. There is at least one residue class of
$m\bmod h$ with a nonzero jump, at arbitrarily large degrees. Hence
$h p^{e-2}$ is not an eventual period. Indeed, let $D$ be the least eventual period, $T$ any eventual period
and $T=qD+b$, $0\le b<D$. For all sufficiently large $m$, shifting
$m+b$ by $qD$ preserves the residue. Shifting $m$ by $T$ also
preserves it, so the residues at $m+b$ and $m$ agree. If $b>0$ it
would be a smaller eventual period. Therefore $D\mid T$. As it divides $h p^{e-1}$ but does not divide $h p^{e-2}$, and
$p\nmid h$, its $p$-part is exactly $p^{e-1}$.
\end{proof}

For the complete period we work in $\Z/p^e\Z=\Zp/p^e\Zp$. For $1\le i\le h$ let
$s_{i,\pm}=p\pm2i$, $\lambda_{i,\pm}=s_{i,\pm}^2$ and
\[
 \varpi_{i,\pm}=s_{i,\pm}\mathcal V_p(\lambda_{i,\pm},x)
                            \mathcal V_p(\lambda_{i,\pm},y)\ \in \Z/p^e\Z .
\]
Let $\mathcal I_e(x,y)$ consist of those $i$ for which
$\varpi_{i,+}+\varpi_{i,-}\ne0$ or $p\varpi_{i,+}\ne0$ in $\Z/p^e\Z$.
For $a\in\Fp^\times$ denote by $o_p(a)$ the least $d\ge1$ with
$a^d=1$.

\begin{corollary}[The least eventual period]\label{cor:degree-period-full}
For $p$ odd, $e\ge2$ and $x,y\in\Zp$, the least eventual period of
$m\mapsto\M_{p,m}(x,y)\pmod{p^e}$ is exactly
\[
 p^{e-1}\operatorname*{lcm}_{i\in\mathcal I_e(x,y)}
              o_p\bigl(4i^2\bmod p\bigr).
\]
The set $\mathcal I_e(x,y)$ is nonempty: otherwise the sequence would vanish eventually, which is excluded by Theorem~\ref{thm:degree-period}. The formula
depends only on polynomial evaluations at unit nodes and element orders
in $\Fp^\times$.
The smallest index from which the sequence is periodic is
\[
 m_0=\min\{m\ge0:2m+1+\operatorname{ord}_p(v_h(x)v_h(y))\ge e\}.
\]
In particular it is zero if $v_h(x)v_h(y)=0$.
At the remaining precision $e=1$, the sequence is identically zero
modulo $p$, its least period is one, and periodicity starts at $m=0$.
\end{corollary}
\begin{proof}
First consider $e=1$. The central node contributes
$p^{2m+1}v_h(x)v_h(y)\equiv0\pmod p$ even at $m=0$. Each pair
$p+2i,p-2i$ has opposite odd powers modulo $p$, and the values of $\mathcal V_p(\cdot,x)$ and $\mathcal V_p(\cdot,y)$ at the two squares agree modulo $p$.
Its two contributions cancel. This proves the assertion for $e=1$.

Now let $e\ge2$. Beyond the vanishing of the node $p$, the sequence is the sum, over
$1\le i\le h$, of the sequences
$\mathcal C_i(m)=\varpi_{i,+}\lambda_{i,+}^m+\varpi_{i,-}\lambda_{i,-}^m$ in $\Z/p^e\Z$.
Each satisfies the recurrence with characteristic polynomial
$(X-\lambda_{i,+})(X-\lambda_{i,-})$. To see why its first two values suffice even over $\Z/p^e\Z$, write
$L_i=\lambda_{i,+}+\lambda_{i,-}$ and $D_i^{\rm pair}=\lambda_{i,+}\lambda_{i,-}$.
Both roots satisfy $\lambda_{i,\pm}^2=L_i\lambda_{i,\pm}-D_i^{\rm pair}$.
Multiplying by $\varpi_{i,\pm}\lambda_{i,\pm}^m$ and adding gives the
first identity below. Since $D_i^{\rm pair}\equiv16i^4\not\equiv0\pmod p$,
we may also solve for the initial term:
\begin{align*}
 \mathcal C_i(m+2)&=L_i\mathcal C_i(m+1)-D_i^{\rm pair}\mathcal C_i(m),\\
 \mathcal C_i(m)&=(D_i^{\rm pair})^{-1}
        \bigl(L_i\mathcal C_i(m+1)-\mathcal C_i(m+2)\bigr).
\end{align*}
Thus two consecutive zeros propagate both forward and back to zero.
Thus $\mathcal C_i$ vanishes eventually if and only if
$\mathcal C_i(0)=\mathcal C_i(1)=0$. The first equality says $\varpi_{i,-}=-\varpi_{i,+}$ and
the second then says $(\lambda_{i,+}-\lambda_{i,-})\varpi_{i,+}=0$.
The difference $\lambda_{i,+}-\lambda_{i,-}$ is $8ip$, with $8i$ a unit, which gives exactly the
complement of $\mathcal I_e(x,y)$.

Set $N_e=p^{e-1}$. The quotients $\lambda_{i,+}/\lambda_{i,-}$
are $1$ modulo $p$, so the powering calculation in the proof of
Theorem~\ref{thm:degree-period} gives a common value
$\zeta_i=\lambda_{i,+}^{N_e}=\lambda_{i,-}^{N_e}$ in $\Z/p^e\Z$. This value reduces
to $4i^2$ modulo $p$. Its order is precisely $o_p(4i^2)$:
a power which is the identity in $\Z/p^e\Z$ reduces to the identity in
$\Fp$, and conversely, if $\lambda_{i,+}^d\equiv1\pmod p$,
its $N_e$th power is $1$ in $\Z/p^e\Z$.

Shifting $\mathcal C_i(m)$ by $N_e$ multiplies it by $\zeta_i$. Suppose a shift by
$dN_e$ preserves the sum for all large $m$. Apply the same equality at
$m,m+N_e,\ldots,m+(h-1)N_e$. For $0\le j<h$ this gives the system
\begin{align*}
 0&=\sum_{i=1}^h\bigl(\mathcal C_i(m+(j+d)N_e)-\mathcal C_i(m+jN_e)\bigr)\\
  &=\sum_{i=1}^h\zeta_i^j(\zeta_i^d-1)\mathcal C_i(m)
       \qquad\text{in }\Z/p^e\Z .
\end{align*}
The Vandermonde determinant of $(\zeta_i^j)_{0\le j<h,\,1\le i\le h}$ is
$\prod_{1\le a<b\le h}(\zeta_b-\zeta_a)$. Every factor reduces to the
nonzero residue $4b^2-4a^2$, by the distinctness proved above.
The determinant is a unit, so the cofactor formula gives an inverse
and each unknown $(\zeta_i^d-1)\mathcal C_i(m)$ is zero. When $o_p(4i^2)$ does not
divide $d$, the factor $\zeta_i^d-1$ is a unit, so $\mathcal C_i$ vanishes
eventually. Conversely, if $o_p(4i^2)$ divides $d$ for every
$i\in\mathcal I_e(x,y)$, each nonzero summand is preserved by $dN_e$.
The least such $d$ is the displayed least common multiple. By
Theorem~\ref{thm:degree-period} the least eventual period is itself
a multiple of $N_e$, so this also determines the unrestricted minimum.

For the onset of periodicity, each unit-node pair satisfies an invertible
recurrence, so the period just found preserves the unit-node sum from
$m=0$. Indeed the inactive pairs are identically zero, and the active
pairs are multiplied by $1$ under this shift. Any eventual period $\tau>0$
is a multiple of the least one, hence also preserves this sum from zero.
The difference at shift $\tau$ for the entire sequence is therefore
\[
 p^{2m+1}v_h(x)v_h(y)(p^{2\tau}-1)\pmod{p^e}.
\]
The last factor is a unit. Thus this difference vanishes exactly when
$2m+1+\operatorname{ord}_p(v_h(x)v_h(y))\ge e$, which proves the claimed minimum.
\end{proof}

For example, let $p=5$, $e=2$ and $x=y=X_1=5/2$.
Since $2^{-1}\equiv13\pmod{25}$, the initial residues are
$v_0(x)=1$ and $v_1(x)\equiv5\cdot13\equiv15\pmod{25}$. Denote the
right side of \eqref{eq:vrec} by $R_n^{\rm rec}$ at this $x$. Successive
substitutions modulo $25$ give
\[
 \begin{array}{c|l|r|r}
 n&R_n^{\rm rec}&(n+1)^{-3}&v_{n+1}(x)\\ \hline
 1&3(2+15)\cdot15-1\equiv14&22&14\cdot22\equiv8\\
 2&5(6+15)\cdot8-8\cdot15\equiv20&13&20\cdot13\equiv10\\
 3&7(12+15)\cdot10-27\cdot8\equiv24&9&24\cdot9\equiv16
 \end{array}
\]
The inverses follow from $8\cdot22=176$, $27\cdot13=351$ and
$64\cdot9=576$, all congruent to $1\pmod{25}$. The pair $i=1$ consists of the nodes $3$ and $7$, that is $n=1,3$,
whose squared values $v_n(x)^2$ vanish modulo $25$. The remaining pair $i=2$
has $4i^2=16\equiv1\pmod5$. Its two unit-node weights
are $1$ and $9\cdot16^2\equiv4\pmod{25}$. Thus
$\varpi_{2,+}+\varpi_{2,-}\equiv5\not\equiv0\pmod{25}$.
The node $5$ contributes $5^{2m+1}\cdot 8^2$, which vanishes
exactly for $m\ge1$. On this tail the sum reduces to
$1+4(9^2)^m\equiv1+4(1+5)^m\equiv5+20m\pmod{25}$,
since $81\equiv6\pmod{25}$ and the terms of degree at least two
in $5$ vanish. A period $T$ must satisfy $25\mid20T$, equivalently
$5\mid T$. Its least period is $5$, and its residues at $m=1,2,3,4,5$ are
$0,20,15,10,5$.

\smallskip
\phantomsection\label{par:table-period}
\noindent\textit{The period for an arbitrary table of weights.}
The period calculation also gives an exact formula when each summand
has an independent fixed multiplier. Let $p$ be odd, $e\ge1$ and
$f_0,\ldots,f_{p-1}\in\Zp$. For $x,y\in\Zp$ put
\[
 W_m=\sum_{n=0}^{p-1}(2n+1)^{2m+1}f_n v_n(x)v_n(y).
\]
No interpolation condition on the $f_n$ is needed. Use the integers
$s_{i,\pm}=p\pm2i$ and $\lambda_{i,\pm}=s_{i,\pm}^2$ as above.
For $1\le i\le h$ define in $\Zp$, before reduction,
\begin{align*}
 a_{i,\pm}&=s_{i,\pm}f_{h\pm i}v_{h\pm i}(x)v_{h\pm i}(y),&
 d_i&=o_p(4i^2\bmod p),\\
 b_{i,\pm}&=a_{i,\pm}(\lambda_{i,\pm}^{d_i}-1).
\end{align*}
For $A,B\in\Zp$ put
$\nu(A,B)=\min\{\operatorname{ord}_p(A+B),1+\operatorname{ord}_p A\}$,
and let
\[
 \mathcal I_e(f;x,y)=\{i:\nu(a_{i,+},a_{i,-})<e\},\qquad
 \delta_i^{\mathrm{per}}=\nu(b_{i,+},b_{i,-}).
\]
Call a pair active if $i\in\mathcal I_e(f;x,y)$. With the empty least common multiple taken to be $1$ and
$\max(0,e-\infty)=0$, the least eventual period and its first index
modulo $p^e$ are respectively
\begin{align*}
 &\operatorname*{lcm}_{i\in\mathcal I_e(f;x,y)}
       \left(d_i\,p^{\max(0,e-\delta_i^{\mathrm{per}})}\right),\\
 &\min\{m\ge0:2m+1+\operatorname{ord}_p(f_h v_h(x)v_h(y))\ge e\}.
\end{align*}

\begin{proof}
For any candidate shift $\tau\ge1$, the difference on the unit nodes
is the sum over $1\le i\le h$ of the pair differences
\[
 \Delta_{i,\tau}(m)
 =a_{i,+}(\lambda_{i,+}^\tau-1)\lambda_{i,+}^m
 +a_{i,-}(\lambda_{i,-}^\tau-1)\lambda_{i,-}^m.
\]
The central node vanishes at all sufficiently large $m$. Put
$N_e=p^{e-1}$ and
$\zeta_i=\lambda_{i,+}^{N_e}\equiv\lambda_{i,-}^{N_e}\pmod{p^e}$
as in the preceding proof. Each pair difference is multiplied by
$\zeta_i$ on shifting $m$ by $N_e$, also when $N_1=1$. If $\tau$
is an eventual period, then for all sufficiently large $m$ and
$0\le j<h$,
\[
 0\equiv W_{m+jN_e+\tau}-W_{m+jN_e}
 \equiv\sum_{i=1}^h \zeta_i^j\Delta_{i,\tau}(m)\pmod{p^e}.
\]
The same Vandermonde determinant as in
Corollary~\ref{cor:degree-period-full} is a unit, so each
$\Delta_{i,\tau}(m)$ is zero modulo $p^e$ for all sufficiently large $m$.
The recurrence of each pair propagates this equality back to $m=0$.
Conversely, if each pair difference vanishes at every $m$, only
the central node can contribute to the difference, and $\tau$ is
an eventual period.

Fix $i$ and suppress this index in $a_\pm,b_\pm,\lambda_\pm,d_i$,
writing $d=d_i$. A sequence $A\lambda_+^m+B\lambda_-^m$ is zero
modulo $p^e$ at all indices precisely when its values at $0,1$ vanish.
Subtracting $\lambda_-$ times the first value from the second gives
\[
 A\lambda_++B\lambda_- -\lambda_-(A+B)
 = A\bigl((p+2i)^2-(p-2i)^2\bigr)=8ipA.
\]
Since $8i$ is a unit, the two conditions are $A+B\equiv pA\equiv0
\pmod{p^e}$, equivalently $\nu(A,B)\ge e$. This applies in particular
to the unshifted coefficients $a_+,a_-$, so inactive pairs vanish
at all indices. For $e=1$ only the condition on $A+B$ is restrictive.
If $u_+,u_-$ are units with the same reduction modulo $p$, the matrix
in the identity
\[
 \begin{pmatrix} u_+A+u_-B\\ p u_+A\end{pmatrix}
 =
 \begin{pmatrix}
 u_-&(u_+-u_-)/p\\
 0&u_+
 \end{pmatrix}
 \begin{pmatrix}A+B\\pA\end{pmatrix}
\]
and its inverse are integral. Indeed $(u_+-u_-)/p$ is integral and
the determinant $u_-u_+$ is a unit. Hence
$\nu(u_+A,u_-B)=\nu(A,B)$, since for every $a\ge0$ one vector lies in $p^a\Zp^2$ exactly when the other does.

If $d\nmid\tau$, then $\lambda_\pm^\tau-1$ are units with the same
reduction. Applying the matrix identity with these two factors
shows that the shift difference for the pair vanishes only when the
pair is inactive. Now let $\tau=dL$ with $L\ge1$ and put
$z_\pm=\lambda_\pm^d-1\in p\Zp$. The binomial expansion gives
\[
 \lambda_\pm^\tau-1=L z_\pm u_\pm,\qquad
 u_\pm=1+\sum_{j=1}^{L-1}\binom{L-1}{j}\frac{z_\pm^j}{j+1}.
\]
Indeed $\binom L{j+1}=L\binom{L-1}j/(j+1)$. For $j\ge1$,
$p^j\ge3^j>j+1$, so $j-\operatorname{ord}_p(j+1)\ge1$.
Thus $u_\pm\in1+p\Zp$. The coefficients of this pair difference
are $L u_+ b_+$ and $L u_- b_-$. The common scalar contributes
$\operatorname{ord}_p L$ to both valuations in the minimum, so
\begin{align*}
 \nu(Lu_+b_+,Lu_-b_-)
 &=\operatorname{ord}_p L+\nu(u_+b_+,u_-b_-)\\
 &=\operatorname{ord}_p L+\nu(b_+,b_-)
 =\operatorname{ord}_p L+\delta_i^{\mathrm{per}} .
\end{align*}
The second line uses the matrix identity, also when $b_+=b_-=0$.
The shift preserves an active pair exactly when $d\mid\tau$ and
$\operatorname{ord}_p L+\delta_i^{\mathrm{per}}\ge e$. Equivalently,
$p^{\max(0,e-\delta_i^{\mathrm{per}})}$ must divide $L=\tau/d_i$,
so $d_i p^{\max(0,e-\delta_i^{\mathrm{per}})}$ must divide $\tau$.
Taking the least common multiple gives the period. If all pairs are
inactive the unit-node sum vanishes, and its least period is $1$. Every such
period preserves the unit-node contribution from index zero. The
central term changes by
$p^{2m+1}f_h v_h(x)v_h(y)(p^{2\tau}-1)$, whose last factor is a unit.
This proves the assertion on the first index.
\end{proof}

For example, if $f_0=1$ and $f_n=0$ for all $n>0$, then $W_m=1$,
and the only active pair has $d_h=1$, $b_{h,+}=b_{h,-}=0$. For the
unweighted moments $f_n=1$, one instead has $a_{h,-}=1$ and
$a_{h,+}\equiv-1\pmod p$ since $v_{p-1}\equiv1\pmod p$.
Here $b_{h,-}=0$, while
$b_{h,+}=a_{h,+}((2p-1)^2-1)=4p(p-1)a_{h,+}$ has valuation one.
For $e\ge2$, $1+\operatorname{ord}_p a_{h,+}=1<e$, so this
pair is active. Since $b_{h,-}=0$, we obtain
$\delta_h^{\mathrm{per}}=\min(1,2)=1$. Thus the pair $h$ forces the
factor $p^{e-1}$ for every $e\ge2$.

\subsection{One rational function on every residue class}\label{sec:unified}
The shift coefficients $C_{r,j}$ of \eqref{eq:allweightsrec} are those of Section~\ref{sec:nonsplit-moments}. In particular \eqref{eq:nonsplit-rho} reads
\begin{equation}\label{eq:unified-rho}
 C_{m,0}(T)=\rho_m(\xi(T))\qquad(m\ge0).
\end{equation}
This subsection restates the diagonal case of Theorem~\ref{thm:singular-all-orders} in the variable $x$ and compares it with the results of Part~\ref{part:p2}. Recall that $\rho_m$ has simple poles at the centers $X_s$ with $1\le s\le\lfloor m/2\rfloor$ and no other finite pole, and that $\rho_m(X_0)=K_{m,0}$ and $\operatorname{Res}_{X=X_s}\rho_m=4s^2K_{m,s}$ (Corollary~\ref{cor:rational-poles}). Put
\[
 \Pi^\circ_m(X)=\prod_{s=1}^{\lfloor m/2\rfloor}(2X-1-4s^2).
\]
The discussion preceding Theorem~\ref{thm:nonsplit-classification} gives $\rho_m\Pi_m^{e_m}\in\Z[1/2][X]$ with $e_m=\lceil m/2\rceil$, and $\rho_m\Pi^\circ_m$ is a polynomial. For $m=0$ we have $\rho_0=\Pi^\circ_0=1$. For $m\ge1$, divide $(\rho_m\Pi_m^{e_m})\Pi^\circ_m$ by $\Pi_m^{e_m}$ in $\Z[1/2][X]$. Long division is possible there because the leading coefficient of the divisor is a power of $2$, hence a unit. In $\Q[X]$ the quotient is $\rho_m\Pi^\circ_m$ and the remainder is zero. By uniqueness of division, the quotient already has coefficients in $\Z[1/2]$. Thus
\begin{equation}\label{eq:unified-integral}
 \rho_m\Pi^\circ_m\in\Z[1/2][X].
\end{equation}
Consequently, for an odd prime $p$ and $x\in\Zp$, the value $\rho_m(x)$ is $p$-integral whenever $2x-1\not\equiv4s^2\pmod p$ for all $1\le s\le\lfloor m/2\rfloor$.

\begin{proposition}[Split classes in the variable $x$]\label{prop:unified-split}
Let $p>3$ be prime, $0\le m<p$ and $t\in\Zp$. Put $x=\xi(t)$, and let $w\in\{2t+1,-2t-1\}$ be a square root of $2x-1$ that is congruent modulo $p$ to $2k$ with $0\le k\le h$. Then
\begin{equation}\label{eq:unified-split}
 \M_{p,m}(x)\equiv p\Bigl(1-\frac{2k}{w}\Bigr)\rho_m(x)\pmod{p^4}.
\end{equation}
Here the factor $1-2k/w$ means $1$ when $k=0$. When $w=2k$ with $k\ge1$, that is, $x=X_k$, the right-hand side means $pK_{m,k}$, which is the value at $W=2k$ of the rational function $p(1-2k/W)\rho_m((W^2+1)/2)$. In particular, for all such $x$,
\begin{align*}
 \M_{p,1}(x)&\equiv-p\Bigl(1-\frac{2k}{w}\Bigr)x,\\
 \M_{p,2}(x)&\equiv p\Bigl(1-\frac{2k}{w}\Bigr)\frac{3x^3-5x^2-7x+2}{2x-5}
 \pmod{p^4}.
\end{align*}
\end{proposition}
\begin{proof}
Choose $s=t$ if $2t+1=w$ and $s=-1-t$ otherwise. Then $\xi(s)=x$,
and $u=(w-2k)/(2p)$ lies in $\Zp$ because $2$ is a unit and
$w\equiv2k\pmod p$. We have
\[
 s=k-1/2+pu,\qquad w=2(k+pu),\qquad
 \frac{pu}{k+pu}=\frac{w-2k}{w}.
\]
For $k=0$ this last quotient is identically one after cancellation,
including at $u=0$. For $k>0$ its denominator $k+pu$ is a unit.
Theorem~\ref{thm:singular-all-orders} with $l=k$ and $F(Z)=Z^m$
uses the same monomial for its remainder since $m<p$. It gives
\[
 \M_{p,m}(x)\equiv p\,\frac{pu}{k+pu}\,C_{m,0}(s)
   =p\Bigl(1-\frac{2k}{w}\Bigr)\rho_m(x)\pmod{p^4},
\]
with the cancellation convention of that theorem. We detail the
specialization when $k\ge1$ and $u=0$. Write
$\rho_m(X)=4k^2K_{m,k}/(X-X_k)+R(X)$ near $X_k$, with $R$ regular
there. When $2k>m$, the polar coefficient is zero since $K_{m,k}=0$.
Because $(W^2+1)/2-X_k=(W-2k)(W+2k)/2$, we have
\[
 \Bigl(1-\frac{2k}{W}\Bigr)\rho_m((W^2+1)/2)
 =\frac{8k^2K_{m,k}}{W(W+2k)}
   +\frac{W-2k}{W}R((W^2+1)/2).
\]
At $W=2k$ the first denominator is $8k^2$ and the second term
vanishes. This gives $pK_{m,k}$ after multiplication by $p$,
in agreement with Corollary~\ref{cor:paired-center-lift}.
The two displayed cases use $\rho_1$ and $\rho_2$ from
Section~\ref{sec:nonsplit-moments}.
\end{proof}

\begin{remark}[Sun's ordinary parameters]\label{rem:unified-ordinary}
Let $p>3$ be prime. For $t=-1/d$ with $d\in\{3,4,6\}$ the factor $1-2k/w$ equals $\chi(p)p$ with $\chi=\chiThree,\chiFour,\chiThree$, respectively, by the following calculation.
Write $t=r+pq$ with $0\le r<p$. The identity $dr+1=-dpq$
shows that $e=(dr+1)/p$ is an integer and $q=-e/d$.
The inequalities $1\le dr+1\le d(p-1)+1<dp$ give $1\le e<d$.
Since $2t+1=(d-2)/d$ is a unit, $k>0$. If $r=h+k$, then
$2t+1=2k+p(2q+1)$ and $w=2t+1$. If $r=h-k$, then
$2t+1=-2k+p(2q+1)$ and $w=-(2t+1)$. In either case
\[
 1-\frac{2k}{w}=p\,\frac{2q+1}{2t+1}
 =p\,\frac{d-2e}{d-2}.
\]
We have $ep=dr+1\equiv1\pmod d$. For each of these $d$ the
unit residues modulo $d$ are $1,-1$.
Thus $e=1$ for $p\equiv1\pmod d$ and $e=d-1$ for
$p\equiv-1\pmod d$. The last ratio is $1$ and $-1$, respectively,
giving the stated characters. Since $\xi(-1/3)=5/9$, $\xi(-1/4)=5/8$ and $\xi(-1/6)=13/18$, Proposition~\ref{prop:unified-split} gives, for every prime $p>3$ and $0\le m<p$,
\begin{align*}
 \Mom_{2m+1,p}(-1/3)&\equiv\chiThree(p)\,p^2\rho_m(5/9),\\
 \Mom_{2m+1,p}(-1/4)&\equiv\chiFour(p)\,p^2\rho_m(5/8),\\
 \Mom_{2m+1,p}(-1/6)&\equiv\chiThree(p)\,p^2\rho_m(13/18)
 \pmod{p^4}.
\end{align*} For $m=1,2$ these are the six ordinary clauses of Theorem~\ref{thm:ten}; for instance, at $x=5/9$ we have
\[
 3x^3-5x^2-7x+2=\frac{375-1125-2835+1458}{729}
 =-\frac{2127}{729},\qquad 2x-5=-\frac{35}{9},
\]
so $\rho_2(5/9)=2127/(81\cdot35)=709/945$. For $m=3$ they are the first three congruences of Corollary~\ref{cor:seventh}.
\end{remark}

\begin{remark}[Two further digits in Sun's Conjecture 4.1]\label{rem:unified-conj41}
Let $p>3$, $1\le m<p$, and let $x$ lie in the class of $X_k$ with $\lfloor m/2\rfloor<k\le h$. The polynomial $W^2-(2x-1)$ has the root $2k$ modulo $p$ and derivative $4k\not\equiv0\pmod p$ there. Hensel's lemma gives a unique root $w\equiv2k\pmod p$ in $\Zp$. With $t=(w-1)/2$ we get $x=\xi(t)$. For $1\le s\le\lfloor m/2\rfloor$, the factor $2x-1-4s^2$ reduces to $4(k-s)(k+s)$, a unit since $0<k-s\le k+s<p$. Hence $\rho_m(x)$ is $p$-integral by \eqref{eq:unified-integral}, and $w(w+2k)\equiv8k^2$ is a unit. Since $x-X_k=(w-2k)(w+2k)/2$, Proposition~\ref{prop:unified-split} gives
\[
 \M_{p,m}(x)\equiv\frac{2p\,(x-X_k)}{w(w+2k)}\,\rho_m(x)\pmod{p^4}.
\]
Writing $x=X_k+pz$, the right side is
$p^2z\rho_m(x)\cdot2/(w(w+2k))$. The last factor reduces
to $(4k^2)^{-1}$ modulo $p$, so division by $p^2$ leaves a
zero modulo $p$ exactly when $z\rho_m(x)\equiv0\pmod p$.
Thus on these classes \eqref{eq:ConjB} holds, and the moment is divisible by $p^3$ exactly when $x\equiv X_k\pmod{p^2}$ or $\rho_m(x)\equiv0\pmod p$. On the classes with $1\le k\le\lfloor m/2\rfloor$ the same proposition gives the moment modulo $p^4$ in terms of the regular function $(1-2k/W)\rho_m((W^2+1)/2)$, whose value at the center is $K_{m,k}$.
\end{remark}

The next statement compares Proposition~\ref{prop:unified-split} with Section~\ref{sec:disc-lifts}. The class of $1$ is the split class with $k=h$, because $X_h=((p-1)^2+1)/2\equiv1\pmod p$.

\begin{proposition}[The value at $1$ and the disk of $1$]\label{prop:unified-one}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For every $m\ge0$,
\begin{equation}\label{eq:unified-bernoulli}
 \rho_m(1)=(2m+1)(2-2^{2m})B_{2m}.
\end{equation}
\item Let $p>3$ be prime and $0\le m<p-1$. Let $x\in1+p\Zp$ and let $w\in1+p\Zp$ be the square root of $2x-1$. Then $\rho_m(x)$ is $p$-integral and
\begin{equation}\label{eq:unified-one}
 \M_{p,m}(x)\equiv p\,\frac{w-1+p}{w}\,\rho_m(x)\pmod{p^4}.
\end{equation}
\item In the situation of Corollary~\ref{cor:disc-roots}, with $m\ge1$, $p>\max(3,2m+1)$ and $c_m$ a $p$-adic unit, the zero $x_*$ satisfies $x_*\equiv X_h=1-p+p^2/2\pmod{p^3}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(b) The square root of $2x-1$ congruent to $2h=p-1$ is $-w$, and $1-2h/(-w)=(w-1+p)/w$. The poles of $\rho_m$ are at $X_s$ with $2s\le m\le p-2$, and $2X-1-4s^2$ takes the value $(1-2s)(1+2s)$ at $X=1$, a unit. So $\rho_m(x)$ is $p$-integral by \eqref{eq:unified-integral}, and \eqref{eq:unified-one} is \eqref{eq:unified-split}.

(a) Both sides equal $1$ for $m=0$. Let $m\ge1$ and let $p>\max(3,2m+1)$ be prime. For $x=1+pu$ the equality $w^2=1+2pu$ gives
$(w-1)(w+1)=2pu$. Since $w+1\equiv2\pmod p$ is a unit,
\[
 w-1\equiv pu\pmod{p^2},\qquad
 (w-1+p)/w\equiv p(1+u)\pmod{p^2}.
\]
By (b), $\rho_m$ has a denominator that is a unit at $1$ and $1+pu$.
Its numerator and denominator have the same respective residues at these
two points. Consequently \eqref{eq:unified-one} gives
\[
 \M_{p,m}(1+pu)\equiv p^2(1+u)\rho_m(1+pu)
 \equiv p^2(1+u)\rho_m(1)\pmod{p^3}.
\] Comparison with \eqref{eq:disc-stable} at $u=0$ gives $\rho_m(1)\equiv c_m\pmod p$. This holds for infinitely many primes, and both sides are rational numbers independent of $p$, so they are equal. Indeed the numerator of their difference in lowest
terms is divisible by every one of those primes.

(c) The residue $\rho_m(x)\equiv\rho_m(1)=c_m\pmod p$ is a unit
throughout the disk. Take $w^2=2x_*-1$ with $w\equiv1\pmod p$.
Substitution in \eqref{eq:unified-one} gives
\[
 0\equiv p(w-1+p)\frac{\rho_m(x_*)}{w}\pmod{p^4}.
\]
Removing the unit quotient and dividing by $p$ gives
$w\equiv1-p\pmod{p^3}$. Hence
$x_*=(1+w^2)/2\equiv(1+(1-p)^2)/2=X_h\pmod{p^3}$.
\end{proof}

For example $\rho_1(1)=-1$, $\rho_2(1)=7/3$ and $\rho_3(1)=-31/3$, in agreement with the formulas for $\rho_1$, $\rho_2$ and $C_{3,0}$ given above. Keep the hypotheses of part (b) and put $x=1+pu$.
For $a=pu$ we have
\[
 (1+a-a^2/2)^2=1+2a-a^3+a^4/4,\qquad
 (1+a-a^2/2)(1-a+3a^2/2)=1+2a^3-3a^4/4 .
\]
The sum of $w$ and the first approximation is a unit, so
$w\equiv1+pu-p^2u^2/2\pmod{p^3}$ and
$w^{-1}\equiv1-pu+3p^2u^2/2\pmod{p^3}$. Therefore
$(w-1+p)/w=1-(1-p)w^{-1}\equiv p(1+u)-p^2(u+3u^2/2)\pmod{p^3}$.
The Taylor expansion of $\rho_m$ has integral coefficients on this disk
by \eqref{eq:unified-integral}. In detail, its denominator
$\Pi_m^\circ(1+Y)$ has unit constant term, so division by this series
determines each coefficient in $\Zp$ from the previous ones.
As the factor $p(w-1+p)/w$ is divisible by $p^2$, we need only
$\rho_m(1+pu)\equiv\rho_m(1)+pu\rho_m'(1)\pmod{p^2}$.
Multiplying these terms by the
preceding factor in \eqref{eq:unified-one} gives
\begin{align*}
 \M_{p,m}(1+pu)\equiv{}&p^2(1+u)\rho_m(1)\\
 &+p^3\bigl(u(1+u)\rho_m'(1)-(u+3u^2/2)\rho_m(1)\bigr)\pmod{p^4}.
\end{align*}

On nonsplit classes Theorem~\ref{thm:nonsplit-classification} gives the moment modulo $p^2$. The expansions used for Theorem~\ref{thm:allweights} give one more digit in terms of the first moment $\M_{p,0}(x)$. Recall the signed sums from the introduction. For $j\ne0$, $b\in\{1,3\}$ and an indeterminate $\theta$ they are
\[
 \sigma^{(b)}_j(\theta)=\sum_{i=1}^{j}\frac1{(\theta+i)^b}\quad(j>0),\qquad
 \sigma^{(b)}_j(\theta)=-\sum_{i=0}^{-j-1}\frac1{(\theta-i)^b}\quad(j<0),
\]
and the corresponding correction for $m\ge0$ is
\begin{equation}\label{eq:omega-def}
 \omega_m(\xi(\theta))=\sum_{0<|j|\le m}C_{m,j}(\theta)\,
 \frac{2(2\theta+1)^2}{j(2\theta+1+j)}\Bigl(2\sigma^{(1)}_j(\theta)-(2\theta+1)^2\sigma^{(3)}_j(\theta)\Bigr).
\end{equation}
The reflection $\theta\mapsto-1-\theta$ sends $C_{m,j}$ to $C_{m,-j}$ (Section~\ref{sec:nonsplit-moments}), $\sigma^{(b)}_j$ to $\sigma^{(b)}_{-j}$ and $2\theta+1$ to $-(2\theta+1)$, so it permutes the summands. As for $\rho_m$, the right-hand side is therefore a rational function of $\xi(\theta)$, and \eqref{eq:omega-def} defines $\omega_m\in\Q(X)$. All denominators on the right are products of linear forms $\theta+c$ and $2\theta+c$ with $c\in\Z$, and of integers $j$ with $0<|j|\le m$. The empty sum gives $\omega_0=0$. For $m=1$ write $w=2\theta+1$. Inserting
$C_{1,1}=2(\theta+1)^3/w$, $C_{1,-1}=2\theta^3/w$ from \eqref{eq:abc} and $\sigma_{-1}^{(b)}=-\theta^{-b}$ yields
\begin{align*}
 \omega_1(\xi(\theta))
 &=\frac{4w(2(\theta+1)^2-w^2)}{w+1}
    +\frac{4w(w^2-2\theta^2)}{1-w}\\
 &=2w\left(\frac{-w^2+2w+1}{1+w}+\frac{w^2+2w-1}{1-w}\right)
 =-\frac{4w^2(w^2+1)}{w^2-1}.
\end{align*}
Thus $\omega_1(X)=-4X(2X-1)/(X-1)$ since $X=(w^2+1)/2$.

\begin{theorem}[Nonsplit classes modulo $p^3$]\label{thm:unified-nonsplit}
Let $p$ be an odd prime, $0\le m<p$, and let $x\in\Zp$ be nonsplit. Let $\mathfrak o=\Zp[w]$ with $w^2=2x-1$ and put $\theta=(w-1)/2$. Then the right-hand side of \eqref{eq:omega-def} at this $\theta$ is an element $\omega_m(x)$ of $\Zp$, and
\begin{equation}\label{eq:unified-nonsplit}
 \M_{p,m}(x)\equiv\rho_m(x)\,\M_{p,0}(x)+p^2\,\omega_m(x)\pmod{p^3}.
\end{equation}
\end{theorem}
\begin{proof}
Since $2x-1$ is a nonsquare unit modulo $p$, the polynomial
$Z^2-(2x-1)$ is irreducible over $\Fp$ after reduction. It has
no root in $\Q_p$ either, because any such root would be a unit
and would reduce to a root modulo $p$. Thus
\[
 \mathfrak o=\Zp\oplus\Zp w,\qquad
 \mathfrak o/p\mathfrak o=\Fp[\bar w]\simeq\mathbb F_{p^2},
\]
where a bar denotes reduction. If $a,b\in\Zp$ are not both in
$p\Zp$, then $a^2-(2x-1)b^2$ is a unit, so
$(a+bw)^{-1}=(a-bw)/(a^2-(2x-1)b^2)\in\mathfrak o$.
Moreover $\mathfrak o\cap\Q_p=\Zp$ by the direct sum above.
The automorphism $w\mapsto-w$ sends $\theta$ to $-1-\theta$ and induces the Frobenius map on $\mathfrak o/p\mathfrak o$. Explicitly, $\bar w^{\,p}=\bar w(2\bar x-1)^{(p-1)/2}=-\bar w$ by Euler's criterion. Hence $\bar\theta^{\,p}=(-\bar w-1)/2$ and
\begin{equation}\label{eq:unified-frob}
 \theta^p\equiv-1-\theta\pmod{p\mathfrak o}.
\end{equation}
The residue of $\theta$ does not lie in $\Fp$. Therefore $\theta+c$ and $2\theta+c$ are units of $\mathfrak o$ for every $c\in\Z$, and every term of \eqref{eq:omega-def} is defined at $\theta$ and lies in $\mathfrak o$. The sum is fixed by the automorphism, so it lies in $\mathfrak o\cap\mathbb Q_p=\Zp$.

Put $\mathcal U_+(X)=p^2v_p(X)$ and $\mathcal U_-(X)=v_{p-1}(X)$, and for an indeterminate $t$ put
\[
 G(t)=G_p(\xi(t))=\frac{1}{((p-1)!)^2}\prod_{i=0}^{p-1}(t-i)(t+1+i),\qquad
 \Upsilon(t)=\sum_{k=1}^{p-1}\frac{(-1)^k}{k}\mathfrak a_k(t),
\]
with $\mathfrak a_k$ as in \eqref{eq:Ak}; recall that $P_k^*(\xi(t))=\mathfrak a_k(t)$. The proof of Theorem~\ref{thm:allweights} gives $v_{p-1}\equiv \mathfrak H_p$ and $p^2v_p\equiv p^2+b_pG_p$ modulo $p^3\Zp[x]$. For $b_p$ every product containing two nonconstant factors
is divisible by $p^2$, and the linear coefficient pairs as
\[
 \sum_{i=1}^{p-1}\frac1i=\sum_{i=1}^h\frac{p}{i(p-i)}
 \in p\Zp,\qquad
 b_p=2\prod_{i=1}^{p-1}(1+p/i)\equiv 2+2p\sum_{i=1}^{p-1}\frac1i
 \equiv2\pmod{p^2}.
\]
This computation includes $p=3$. Hence, coefficientwise,
\begin{equation}\label{eq:unified-AH}
 \mathcal U_+(\xi(t))\equiv2G(t),\qquad \mathcal U_-(\xi(t))\equiv1+p\Upsilon(t)\pmod{p^2\Zp[t]}.
\end{equation}

\emph{Two shift identities.} In $\Q(t)$, cancellation of the factors common to the two products gives
\[
 \frac{G(t+1)}{G(t)}
 =\frac{t+1}{t+1-p}\cdot\frac{t+p+1}{t+1}
 =\frac{t+1+p}{t+1-p}.
\] For $k\ge1$ one has $\mathfrak a_k(t+1)/\mathfrak a_k(t)=(t+1+k)/(t+1-k)$ and $\mathfrak a_{k-1}(t)=k^2\mathfrak a_k(t)/((t-k+1)(t+k))$. Put $\varphi_k=(-1)^k\mathfrak a_k(t)(t+k+1)/(t+1)^2$ for $k\ge0$. The second relation gives
\[
 \varphi_k-\varphi_{k-1}=\frac{(-1)^k\mathfrak a_k(t)}{(t+1)^2}\cdot
 \frac{(t+k+1)(t-k+1)+k^2}{t-k+1}=\frac{(-1)^k\mathfrak a_k(t)}{t+1-k},
\]
and the first gives $\mathfrak a_k(t+1)-\mathfrak a_k(t)=2k\mathfrak a_k(t)/(t+1-k)$. Summing over $1\le k\le p-1$, with $\varphi_0=1/(t+1)$ and $(t+1-p)(t+p)\mathfrak a_{p-1}(t)=G(t)$, we obtain the identity of rational functions
\begin{equation}\label{eq:unified-upsilon}
 \Upsilon(t+1)-\Upsilon(t)=-\frac{2}{t+1}+\frac{2G(t)}{(t+1)^2(t+1-p)}.
\end{equation}

\emph{Values at the nonsplit point.} Since $\prod_{i=0}^{p-1}(t-i)\equiv t^p-t$ and $((p-1)!)^2\equiv1$ modulo $p$, we have $G(t)\equiv(t^p-t)^2\pmod{p\Zp[t]}$. By \eqref{eq:unified-frob}, for every integer $i$,
\[
 G(\theta+i)\equiv(\theta^p-\theta)^2\equiv(2\theta+1)^2=w^2\pmod{p\mathfrak o}.
\]
Let $0<|j|<p$. Iterating the first shift identity gives $G(\theta+j)=G(\theta)\prod(\theta+i+p)/(\theta+i-p)$, the product over $1\le i\le j$ if $j>0$, and $G(\theta+j)=G(\theta)\prod(\theta-i-p)/(\theta-i+p)$ over $0\le i<-j$ if $j<0$. For a unit $z$ and $\varepsilon\in\{1,-1\}$ each factor satisfies
\[
 \frac{z+\varepsilon p}{z-\varepsilon p}
 =1+\frac{2\varepsilon p}{z-\varepsilon p}
 =1+\frac{2\varepsilon p}z+\frac{2p^2}{z(z-\varepsilon p)}.
\]
The denominators here are units by \eqref{eq:unified-frob}.
Products of two increments vanish modulo $p^2$. In both cases
\[
 G(\theta+j)\equiv G(\theta)\bigl(1+2p\sigma^{(1)}_j(\theta)\bigr)\pmod{p^2\mathfrak o}.
\]
Modulo $p$ the second fraction in \eqref{eq:unified-upsilon}
at $t=\theta+i-1$ is $2w^2/(\theta+i)^3$ since
$\theta+i-p\equiv\theta+i$ is a unit. Summing \eqref{eq:unified-upsilon} at $t=\theta+i-1$ for $1\le i\le j$ when $j>0$, and subtracting its sum at $t=\theta-i-1$ for $0\le i<-j$ when $j<0$, gives
\[
 \Upsilon(\theta+j)-\Upsilon(\theta)\equiv-2\sigma^{(1)}_j(\theta)+2w^2\sigma^{(3)}_j(\theta)\pmod{p\mathfrak o}.
\]

\emph{The off-diagonal kernels.} Let $0<|j|\le m$. Then $x-\xi(\theta+j)=-2j(w+j)$ is a unit of $\mathfrak o$, and \eqref{eq:CDxy} with $N=p$ gives
\[
 \M_{p,0}(x,\xi(\theta+j))=p\,\frac{\mathcal U_+(x)\,\mathcal U_-(\xi(\theta+j))-\mathcal U_-(x)\,\mathcal U_+(\xi(\theta+j))}{-2j(w+j)}.
\]
Abbreviate $\sigma_b=\sigma_j^{(b)}(\theta)$ in this calculation.
Substitute \eqref{eq:unified-AH} and the two shift congruences in
the numerator. Modulo $p^2\mathfrak o$ it becomes
\begin{align*}
 &2G(\theta)\bigl(1+p\Upsilon(\theta+j)
     -(1+p\Upsilon(\theta))(1+2p\sigma_1)\bigr)\\
 &\quad\equiv 2pG(\theta)\bigl(\Upsilon(\theta+j)-\Upsilon(\theta)-2\sigma_1\bigr)\\
 &\quad\equiv 2pw^2\bigl((-2\sigma_1+2w^2\sigma_3)-2\sigma_1\bigr)
 =4pw^2(w^2\sigma_3-2\sigma_1).
\end{align*}
The removed cross term was $-4p^2G(\theta)\Upsilon(\theta)\sigma_1$.
The unit denominator preserves precision, and the exterior $p$
raises it by one. Therefore
\begin{equation}\label{eq:unified-offdiag}
 \M_{p,0}(x,\xi(\theta+j))\equiv p^2\,\frac{2w^2}{j(w+j)}
 \Bigl(2\sigma^{(1)}_j(\theta)-w^2\sigma^{(3)}_j(\theta)\Bigr)\pmod{p^3\mathfrak o}.
\end{equation}

\emph{Conclusion.} The identity $\M_{p,m}(\xi(\theta))=\sum_{j=-m}^{m}C_{m,j}(\theta)\M_{p,0}(\xi(\theta),\xi(\theta+j))$ from the proof of Theorem~\ref{thm:nonsplit-classification} holds in $\Q(\theta)$, and for $m<p$ every $C_{m,j}$ is defined at our $\theta$ with value in $\mathfrak o$, since its denominators are products of the forms $2\theta+1+2k$. The term $j=0$ is $\rho_m(x)\M_{p,0}(x)$ by \eqref{eq:nonsplit-rho}. Substituting \eqref{eq:unified-offdiag} in the other terms gives \eqref{eq:unified-nonsplit} modulo $p^3\mathfrak o$. Their difference lies in $\Zp$, and $p^3\mathfrak o\cap\Zp=p^3\Zp$ since $\mathfrak o\cap\mathbb Q_p=\Zp$. This gives the stated modulus in the ground field.
\end{proof}

At nonsplit arguments $\M_{p,0}(x)\equiv2p\pmod{p^2}$, so \eqref{eq:unified-nonsplit} contains \eqref{eq:nonsplit-polynomial} for $m<p$. For $m=1$ it reads
\[
 \M_{p,1}(x)\equiv-x\,\M_{p,0}(x)-\frac{4p^2x(2x-1)}{x-1}\pmod{p^3}.
\]
For $m=1,2$ the difference $\M_{p,m}(x)-\rho_m(x)\M_{p,0}(x)$ is expressed through the values of $v_p$ and $v_{p-1}$ by exact identities of Li and Sun~\cite[Theorems~2.2 and~2.4]{LiSun2026}; Theorem~\ref{thm:unified-nonsplit} evaluates it modulo $p^3$ at nonsplit arguments for every $m<p$. At split arguments we have the following consequence. If $x=\xi(t)$ with $t\in\Zp$ and $\rho_m(x)$ is $p$-integral, then multiplying the $m=0$ formula of
Proposition~\ref{prop:unified-split} by $\rho_m(x)$ sends the
error ideal $p^4\Zp$ into itself. The leading term becomes
$p(1-2k/w)\rho_m(x)$, with the same convention at $k=0$.
Comparison with the formula for $m$ gives
\[
 \M_{p,m}(x)\equiv\rho_m(x)\,\M_{p,0}(x)\pmod{p^4}\qquad(p>3,\ 0\le m<p).
\]
For a polynomial weight $F(Z)=\sum_m f_mZ^m\in\Zp[Z]$ of degree less than $p$, the identities and congruences for weighted sums extend by addition, with $\rho_m$ and $\omega_m$ replaced by $\sum_mf_m\rho_m$ and $\sum_mf_m\omega_m$. At a pole, first add the rational expressions with the
common factor $1-2k/W$ attached. Each product is regular at the
center by the cancellation proved above. The factorization by
$\M_{p,0}$ requires the combined rational value to be defined
and integral there. A zero or valuation criterion involving a unit value must be applied to the resulting combination, since addition can cancel unit values. For arbitrary $F\in\Zp[Z]$, write $R=\sum_{i=0}^{p-1}r_iZ^i$ for the remainder on division by the monic polynomial $P_p^{\mathrm{sp}}(Z)$ of Theorem~\ref{thm:singular-all-orders}. At every one of the $p$ nodes $(2n+1)^2$ one has $F((2n+1)^2)=R((2n+1)^2)$ exactly. Hence the nonsplit congruence holds without any degree restriction in the form
\[
 \sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)v_n(x)^2
 \equiv \left(\sum_{i=0}^{p-1}r_i\rho_i(x)\right)\M_{p,0}(x)
      +p^2\sum_{i=0}^{p-1}r_i\omega_i(x)\pmod {p^3}
\]
under the same prime and nonsplit-argument hypotheses as Theorem~\ref{thm:unified-nonsplit}.

\subsection{The fourth digit throughout the class of one half}
\label{sec:ramified-fourth}
The class of $X_0=1/2$ requires a distinction between a square modulo
$p$ and a square in $\Zp$. In fact $2x-1$ has odd valuation when
$x=X_0+pv$ and $v$ is a unit. Such an $x$ cannot equal $\xi(t)$ with
$t\in\Zp$. We give the additional term needed on this disk. The proof
uses the central evaluation of Corollary~\ref{cor:paired-center-lift}
and the polynomial identities \eqref{eq:unified-AH} and
\eqref{eq:unified-upsilon} proved above.

Let $w$ be an indeterminate and put $\theta=(w-1)/2$. For $j\ne0$ define
$\mathcal F_j(\theta)=\prod_{i=1}^j(\theta+i)$ if $j>0$ and
$\mathcal F_j(\theta)=\prod_{i=0}^{-j-1}(\theta-i)$ if $j<0$. We use the signed sums $\sigma_j^{(b)}$ from \eqref{eq:omega-def} for $b=1,3$.
With $C_{m,j}$ as in Section~\ref{sec:nonsplit-moments}, define the
rational number
\begin{equation}\label{eq:ramified-d}
 d_m=2[w^0]\sum_{0<|j|\le m}
     \frac{C_{m,j}(\theta)\sigma_j^{(1)}(\theta)}{j(w+j)} ,
\end{equation}
where $[w^0]$ denotes the constant coefficient of the Laurent expansion
at zero. The empty sum gives $d_0=0$. For $p>3$ put
\[
 a_p=-\frac4p\sum_{\substack{0\le n<p\\ n\ne h}}(2n+1)^{-2},
 \qquad \delta_{p,5}=\begin{cases}1,&p=5,\\0,&p>5.\end{cases}
\]
The terms $2n+1$ with $n\ne h$ represent $\Fp^\times$ once. If $g$
generates this group, their inverse squares sum to
$\sum_{j=0}^{p-2}g^{-2j}=(1-g^{-2(p-1)})/(1-g^{-2})=0$ in $\Fp$
because $p>3$. Thus $a_p\in\Zp$.

\begin{theorem}[The ramified disk]\label{thm:ramified-fourth}
For every prime $p>3$ and $0\le m<p$ one has $d_m\in\Zp$. For every
$v\in\Zp$ and $x=1/2+pv$,
\begin{align}
 \M_{p,0}(x)&\equiv p+p^3(a_pv-4\delta_{p,5} v^2)\pmod{p^4},
       \label{eq:ramified-base}\\
 \M_{p,m}(x)&\equiv\rho_m(x)\M_{p,0}(x)+p^3v d_m\pmod{p^4}.
       \label{eq:ramified-relative}
\end{align}
In particular $d_1=2$. At $p=5$ and $x=11/2$ the difference
$\M_{5,1}(x)+x\M_{5,0}(x)$ is $250$ modulo $625$.
\end{theorem}

\begin{proof}
Write $N_m(X)=\M_{p,m}(X)/p$ and $Y=X-1/2$. By
Lemma~\ref{lem:lift}, $N_m\in\Zloc[X]$. The central evaluation in
Corollary~\ref{cor:paired-center-lift} and the value of $\rho_m$ in
Corollary~\ref{cor:rational-poles} yield
\begin{equation}\label{eq:ramified-at-zero}
 N_m(1/2)\equiv K_{m,0}=\rho_m(1/2)\pmod{p^3}.
\end{equation}
In particular $N_0(1/2)\equiv1\pmod{p^3}$.

\emph{The first moment.}
With $\mathcal U_\pm$ as in the proof of Theorem~\ref{thm:unified-nonsplit}, dividing
\eqref{eq:CDxy} by $p$ and taking the diagonal gives
the first line below, with primes denoting $X$-derivatives.
Differentiating both products gives the second line.
\begin{align*}
 N_0&=\mathcal U_+'\mathcal U_--\mathcal U_+\mathcal U_-',\\
 N_0'&=\mathcal U_+''\mathcal U_-+\mathcal U_+'\mathcal U_-'
       -\mathcal U_+'\mathcal U_-'-\mathcal U_+\mathcal U_-''
       =\mathcal U_+''\mathcal U_--\mathcal U_+\mathcal U_-''.
\end{align*} For $s_n=2n+1$ set
\[
 L(Y)=\prod_{\substack{0\le n<p\\n\ne h}}(2Y-s_n^2),
 \qquad c=\frac{\binom{2p}{p}}{4^p((p-1)!)^2}.
\]
All terms of $\mathcal U_+$ in \eqref{eq:Newtonv} with $k<p$ vanish
coefficientwise modulo $p^2$. The term $k=p$ gives
the product with factors $(X-1)/2-n(n+1)=(2Y-s_n^2)/4$.
Separating $s_h=p$ and differentiating coefficientwise yields
\begin{align*}
 \mathcal U_+(X_0+Y)&\equiv c(2Y-p^2)L(Y),\\
 \mathcal U_+'(X_0+Y)&\equiv c(2L(Y)+(2Y-p^2)L'(Y)),\\
 \mathcal U_+''(X_0+Y)&\equiv c(4L'(Y)+(2Y-p^2)L''(Y))
                          \pmod{p^2\Zp[Y]}.
\end{align*}
Thus $\mathcal U_+(1/2)\equiv0\pmod{p^2}$. Since
$\mathcal U_-\equiv1\pmod p$, the diagonal formula gives
\[
 2cL(0)\equiv \mathcal U_+'(1/2)\equiv N_0(1/2)
 \equiv1\pmod p
\]
by \eqref{eq:ramified-at-zero}.
Now $L'(0)/L(0)=-2\sum_{n\ne h}s_n^{-2}$ is divisible by $p$.
In $4cL'(0)=2(2cL(0))L'(0)/L(0)$ we may therefore replace
$2cL(0)$ by $1$ modulo $p$ to get the second derivative modulo $p^2$.
It follows that
\[
 \mathcal U_+''(1/2)\equiv4cL'(0)
  \equiv -4\sum_{n\ne h}s_n^{-2}=p a_p\pmod{p^2}.
\]
As $\mathcal U_-\equiv1\pmod p$ and $\mathcal U_+(1/2)\in p^2\Zp$, it follows that $N_0'(1/2)\equiv p a_p\pmod{p^2}$.
By \eqref{eq:nonsplit-global}, $N_0(1/2+Y)\equiv1-(2Y)^h\pmod p$.
Its quadratic coefficient is $-4$ modulo $p$ when $h=2$ and zero
modulo $p$ otherwise. Terms of degree at least three at $Y=pv$
lie in $p^3\Zp$. Thus
\[
 N_0(X_0+pv)\equiv 1+pv\cdot pa_p+(pv)^2(-4\delta_{p,5})
 \pmod{p^3}.
\]
Multiplication by $p$
proves \eqref{eq:ramified-base}.

\emph{Control of the possible poles.}
Every path contributing to $C_{m,j}(\theta)$ for $j\ne0$ crosses the
edges from $0$ to $j$ in the direction of $j$ at least once.
The product of the corresponding numerators in \eqref{eq:abc}
is divisible by $\mathcal F_j(\theta)^3$. All denominators are products of
$w+2i$ with $|i|<m$. Only $w$ has nonunit constant term, since $m<p$.
We claim that
\begin{equation}\label{eq:ramified-path}
 C_{m,0}(\theta)\in\Zp[[w^2]],\qquad
 \frac{C_{m,j}(\theta)}{\mathcal F_j(\theta)^3}\in w^{-1}\Zp[[w]]\quad(0<|j|\le m).
\end{equation}
To bound the pole over $\Q$, use the polynomial
\[
 \mathrm L_{\theta,j}(y)=\prod_{\substack{-m\le i\le m\\i\ne j}}
 \frac{y-\xi(\theta+i)}{\xi(\theta+j)-\xi(\theta+i)}.
\]
In $\mathcal D_T^m(\mathrm L_{\theta,j}(\xi(T)))$ hold $\theta$ fixed, then put $T=\theta$.
For $-m\le i\le m$ one has
$\mathrm L_{\theta,j}(\xi(\theta+i))=1$ for $i=j$ and $0$
otherwise, since distinct nodes have nonzero difference in
$\Q(\theta)$. Thus \eqref{eq:Dpower} gives
\[
 \left.\mathcal D_T^m(\mathrm L_{\theta,j}(\xi(T)))\right|_{T=\theta}
 =\sum_{i=-m}^m C_{m,i}(\theta)\mathrm L_{\theta,j}(\xi(\theta+i))
 =C_{m,j}(\theta).
\] The operator
$\mathcal D_T$ preserves the polynomials in $\xi(T)$ by
\eqref{eq:eigen}, since the $v_n$ have successive degrees $n$.
Thus the only possible pole at $w=0$ comes from the factors
$2(j-i)(w+j+i)$ in the displayed denominator. It is at most simple
for $j\ne0$ and absent for $j=0$. For $j\ne0$ each factor of $\mathcal F_j(-1/2)$ is a nonzero
half-integer, so $\mathcal F_j(-1/2)\ne0$ over $\Q$.
For these nonzero $j$, after factoring out $\mathcal F_j^3$ in the path expansion, put its terms over a denominator $w^a V(w)$ with $a\ge0$, $V\in\Zp[w]$, and $V(0)\in\Zp^\times$. The numerator $A(w)$ lies in $\Zp[w]$. For $a\ge1$, the pole bound over $\Q$ implies $[w^i]A(w)=0$ for $i<a-1$, so the cancellation of $w^{a-1}$ takes place over $\Zp$ as well. When $a=0$ there is no power to cancel. Inverting $V(w)$ now gives the asserted integral Laurent series.
For $j=0$ take the original path sum without extracting any factor.
There is no pole, so $[w^i]A(w)=0$ for $0\le i<a$, and the full
power $w^a$ cancels. Since $\theta=(-1+w)/2$, the reflection
$\theta\mapsto-1-\theta$ replaces $w$ by $-w$ and fixes $C_{m,0}$.
Each odd coefficient is its own negative and hence zero, proving
\eqref{eq:ramified-path}.
For $0<|j|\le m$ the product $j(w+j)$ has constant coefficient
$j^2\in\Zp^\times$. In particular $C_{m,j}\sigma_j^{(b)}/(j(w+j))\in w^{-1}\Zp[[w]]$
for $b=1,3$, since each denominator in $\sigma_j^{(b)}$ divides $\mathcal F_j^3$.
This proves $d_m\in\Zp$ even when an individual $\theta+i$ has constant
term divisible by $p$.

\emph{The linear coefficient of the relative correction.}
Put $X=(1+w^2)/2$ and $F_m(X)=N_m(X)-\rho_m(X)N_0(X)$.
By \eqref{eq:ramified-path}, $\rho_m(1/2+Y)\in\Zp[[Y]]$.
Equation~\eqref{eq:nonsplit-global} for $m$ and for $0$ shows that
$F_m(1/2+Y)\in p\Zp[[Y]]$. Indeed, the remainder of $Z^m$
in that theorem is $Z^m$ as $m<p$. Reducing the product is legitimate
because the denominator $\Pi_m^\circ(X_0+Y)$ has constant term
$\prod_{s=1}^{\lfloor m/2\rfloor}(-4s^2)$, a unit. Hence in $\Fp[[Y]]$
\[
 \overline{F_m(X_0+Y)}
 =\bigl(1-(2Y)^h\bigr)\overline{\rho_m(X_0+Y)}
  -\overline{\rho_m(X_0+Y)}\,\bigl(1-(2Y)^h\bigr)=0.
\] We compute the reduction of $F_m/p$
first in $\Fp(w)$, then expand at $w=0$.

Let $G$ and $\Upsilon$ be the polynomials of the proof of Theorem~\ref{thm:unified-nonsplit}, written in an indeterminate $T$. The polynomial expansions \eqref{eq:unified-AH} state
$\mathcal U_+(\xi(T))\equiv2G(T)$ and $\mathcal U_-(\xi(T))\equiv1+p\Upsilon(T)\pmod{p^2}$.
Here $G(T+1)/G(T)=(T+1+p)/(T+1-p)$ and
\eqref{eq:unified-upsilon} gives
\[
 \Upsilon(T+1)-\Upsilon(T)=-\frac2{T+1}+\frac{2G(T)}{(T+1)^2(T+1-p)} .
\]
These are rational identities before specialization. We work with
rational functions of $w$ whose denominators reduce to nonzero
polynomials modulo $p$. More precisely let
$\mathscr R=\{A/B:A,B\in\Zp[w],\ \bar B\ne0\text{ in }\Fp[w]\}$.
Its reduction map to $\Fp(w)$ sends $A/B$ to $\bar A/\bar B$ and
has kernel $p\mathscr R$. In particular, inverting $\theta+i$
and $w+j$ is allowed at this stage even if their constant terms
vanish modulo $p$. No evaluation at $w=0$ is made in this ring. Put $D=(\theta^p-\theta)^2\in\Fp[w]$.
For every integer $i$ we have $G(\theta+i)\equiv D\pmod p$.
Multiplying the successive ratios and summing the successive
differences from $\theta$ to $\theta+j$ gives
\begin{align*}
 G(\theta+j)&\equiv G(\theta)\bigl(1+2p\sigma_j^{(1)}(\theta)\bigr)\pmod{p^2},\\
 \Upsilon(\theta+j)-\Upsilon(\theta)&\equiv -2\sigma_j^{(1)}(\theta)+2D \sigma_j^{(3)}(\theta)\pmod p.
\end{align*}
For negative $j$ the ratios are inverted and the differences negated,
which accounts for the signs in $\sigma_j^{(b)}$. Since
$X-\xi(\theta+j)=-2j(w+j)$, the determinant in \eqref{eq:CDxy} gives
\begin{align*}
 \frac{\M_{p,0}(X,\xi(\theta+j))}{p}
 &\equiv\frac{2G(\theta)\,p\bigl(\Upsilon(\theta+j)-\Upsilon(\theta)-2\sigma_j^{(1)}(\theta)\bigr)}{-2j(w+j)}\\
 &\equiv p\,\frac{2D}{j(w+j)}
       \bigl(2\sigma_j^{(1)}(\theta)-D \sigma_j^{(3)}(\theta)\bigr)\pmod{p^2}
 \qquad(0<|j|\le m).
\end{align*}
Here a factor multiplied by $p$ may be lifted arbitrarily from
$\Fp(w)$. For the division by $p$ below note that the preceding
congruence for $\M_{p,0}/p$ has the form $pA+p^2B$ in $\mathscr R$.
Its quotient by $p$ is therefore $A+pB$, with reduction $\bar A$.
Expand the moment by \eqref{eq:eigen} in the second
argument. The $j=0$ term cancels $\rho_m N_0$, so division by $p$
and reduction give
\[
 \overline{F_m(X)/p}=\sum_{0<|j|\le m}
 \frac{2D\,C_{m,j}(\theta)}{j(w+j)}
 \bigl(2\sigma_j^{(1)}(\theta)-D \sigma_j^{(3)}(\theta)\bigr).
\]
All terms on the right are interpreted in $\Fp(w)$. By
\eqref{eq:ramified-path} their Laurent expansions after canceling the
factors of $\mathcal F_j^3$ agree with the reductions of the corresponding
integral Laurent series. In detail, put
\[
 S_b(w)=\sum_{0<|j|\le m}\frac{C_{m,j}(\theta)\sigma_j^{(b)}(\theta)}{j(w+j)}
 \in w^{-1}\Zp[[w]],\qquad b=1,3 .
\]
The reduction just obtained is $4D\overline S_1-2D^2\overline S_3$. Here
$4D=(w^p-w)^2=w^2-2w^{p+1}+w^{2p}$, so $(4D-w^2)\overline S_1$ has order at least $p$ and $D^2\overline S_3$ has order at least three. Thus $[w^2]\overline{F_m(X)/p}=[w^0]\overline S_1=\overline{d_m}/2$ by \eqref{eq:ramified-d}.
In fact writing $F_m(1/2+Y)=\sum_{i\ge0}f_iY^i$ gives
$[w^2](F_m((1+w^2)/2)/p)=f_1/(2p)$ since $Y=w^2/2$.
Thus $f_1/(2p)\equiv d_m/2\pmod p$, or $f_1\equiv p d_m\pmod{p^2}$.
By \eqref{eq:ramified-at-zero}, $f_0\in p^3\Zp$.
For $i\ge2$, $f_i(pv)^i\in p^{i+1}\Zp\subseteq p^3\Zp$, whence
\[
 pF_m(X_0+pv)\equiv p\cdot p d_m\cdot pv=p^3v d_m\pmod{p^4}.
\]
This proves \eqref{eq:ramified-relative}. For $m=1$ the two summands
in \eqref{eq:ramified-d} before the outer factor $2$ are
\[
 \frac{2(\theta+1)^3}{w}\frac{1}{(\theta+1)(w+1)}
 =\frac{w+1}{2w},\qquad
 \frac{2\theta^3}w\frac{-1}{-\theta(w-1)}
 =\frac{w-1}{2w}.
\]
They sum to $1$, so $d_1=2$. At $p=5$ and $x=11/2$ we have $v=1$ and
$\rho_1(X)=-X$, giving $5^3\cdot 2=250$. To check the failure of
the uncorrected formula directly, the first five recurrence values are
\[
 1,\quad \frac{11}{2},\quad\frac{491}{32},\quad
 \frac{1987}{64},\quad\frac{433787}{8192}.
\]
Squaring and summing with weights $2n+1$ and $(2n+1)^3$ gives,
respectively, $2231502718945/2^{26}$ and $161394163170865/2^{26}$.
Modulo $625$ the entries and their two weighted squares are
\[
\begin{array}{c|rrrrr}
 n&0&1&2&3&4\\ \hline
 v_n&1&318&113&158&411\\
 (2n+1)v_n^2&1&247&95&373&289\\
 (2n+1)^3v_n^2&1&348&500&152&284
\end{array}
\]
Their sums reduce to $1005\equiv380$ and $1285\equiv35$, whence
$35+(11/2)\cdot380=2125\equiv250\pmod{625}$.
\end{proof}

\begin{corollary}[The fourth-digit criterion at $1/2$]\label{cor:unified-half}
Let $p>3$ and $0\le m<p$. Put
$\kappa_{p,m}=a_p\rho_m(X_0)+d_m\bmod p$ with the constants of
Theorem~\ref{thm:ramified-fourth}. For $x=X_0+pv$ with $v\in\Zp$,
\[
 \M_{p,m}(x)\equiv p\,\rho_m(x)+p^3
 \bigl(\kappa_{p,m}v-4\delta_{p,5}\rho_m(X_0)v^2\bigr)
 \pmod{p^4}.
\]
The coefficient in $\Fp$ can be lifted arbitrarily. For $p\ge7$
the congruence $\M_{p,m}(x)\equiv p\rho_m(x)\pmod{p^4}$ holds on the entire disk if
$\kappa_{p,m}=0$, and otherwise exactly on $X_0+p^2\Zp$.
For $p=5$ its precise locus is the union of the subdisks indexed by
the roots of $v(\kappa_{5,m}-4\rho_m(X_0)v)=0$ in $\mathbb F_5$.
\end{corollary}
\begin{proof}
As $\rho_m(X_0+Y)\in\Zp[[Y]]$ by \eqref{eq:ramified-path},
$\rho_m(X_0+pv)\equiv\rho_m(X_0)\pmod p$. Thus, modulo $p^4$,
\begin{align*}
 \M_{p,m}(x)-p\rho_m(x)
 &\equiv p^3\bigl(vd_m+\rho_m(x)(a_pv-4\delta_{p,5}v^2)\bigr)\\
 &\equiv p^3 v\bigl(\kappa_{p,m}-4\delta_{p,5}\rho_m(X_0)v\bigr).
\end{align*}
Division of the correction by $p^3$ leaves a test modulo $p$.
For $p\ge7$ it is $v\kappa_{p,m}=0$, which holds for all $v$ if
$\kappa_{p,m}=0$ and otherwise precisely when $p\mid v$.
For $p=5$ it holds at $v=0$ modulo $5$, and at nonzero residues
precisely when $4\rho_m(X_0)v=\kappa_{5,m}$ in $\mathbb F_5$.
This includes the case where both coefficients vanish.
The calculation of the linear terms in the proof of Theorem~\ref{thm:ramified-fourth}
also gives a derivative expression for the coefficient. Indeed,
$N_m=F_m+\rho_m N_0$ there gives
\[
 N_m'(X_0)-\rho_m'(X_0)=F_m'(X_0)+
 \rho_m'(X_0)(N_0(X_0)-1)+\rho_m(X_0)N_0'(X_0).
\]
The three terms are congruent to $p d_m$, $0$ and $p a_p\rho_m(X_0)$
modulo $p^2$, respectively. Thus
$\kappa_{p,m}\equiv(N_m'(X_0)-\rho_m'(X_0))/p\pmod p$.
\end{proof}

\emph{Relation to the nonsplit correction.}
The same rational function $\omega_m$ appearing in
\eqref{eq:unified-nonsplit} is regular at $X_0=1/2$ and satisfies
\[
 \omega_m(X_0)=0,\qquad \omega_m'(X_0)=4d_m\qquad(m\ge0).
\]
Indeed for any fixed $m$ we may take a prime $p>\max(3,m)$ in the
pole calculation \eqref{eq:ramified-path}. Over $\Q$ this bounds the
order of each pole of $C_{m,j}(\theta)\sigma_j^{(b)}(\theta)/(j(w+j))$ at $w=0$
by one, for $b=1,3$. In \eqref{eq:omega-def} the terms with $\sigma_j^{(3)}$
are multiplied by $-2w^4$, hence have order at least three.
The terms with $\sigma_j^{(1)}$ have order at least one and their coefficient
of $w^2$ sums to $2d_m$ by \eqref{eq:ramified-d}. Reflection makes the
entire sum even. Therefore
$\omega_m((1+w^2)/2)=2d_m w^2+O(w^4)$.
Since $w^2=2(X-X_0)$, this is
$\omega_m(X)=4d_m(X-X_0)+O((X-X_0)^2)$, giving both assertions.

\subsection{An ordinary fifth digit and the zeros on a residue disk}
\label{sec:ordinary-fifth}
The Bernoulli formula of Theorem~\ref{thm:all-fifth} applies without
restrictions on the arguments. On ordinary disks one can instead
isolate the correction to the leading rational function and use it
to locate a zero. Fix a prime $p>3$, a representative $0\le r<p$ and
write
\[
 t=r+pq,\qquad w=2t+1,\qquad q\in\Zp.
\]
We use the harmonic numbers $H_j^{(b)}$ of Section~\ref{sec:setting} for $0\le j<p$.
Throughout this subsection an ordinary disk has
$2r+1\not\equiv0\pmod p$, equivalently $w\in\Zp^\times$.
For $m\ge0$, let $D_m^{\rm ord}(t)$ be the rational function
\[
 D_m^{\rm ord}(t)=
 \sum_{0<|j|\le m}\frac{C_{m,j}(t)\sigma_j^{(1)}(t)}{j(w+j)} .
\]
Here $\sigma_j^{(1)}$ is the signed sum used in \eqref{eq:omega-def}, and
$D_0^{\rm ord}=0$.

\begin{theorem}[Ordinary fifth digit]\label{thm:ordinary-fifth}
If $w$ is a unit, then
\begin{equation}\label{eq:ordinary-first-five}
 \Mom_{1,p}(t)\equiv
 \frac{p^2(2q+1)}{w}-\frac{2p^4(1+2q(q+1))}w H_r^{(2)}
 \pmod{p^5}.
\end{equation}
For $1\le m<p$, suppose that $w+i$ is a unit for every integer
$|i|\le2m-1$. Then
\begin{equation}\label{eq:ordinary-m-five}
 \Mom_{2m+1,p}(t)\equiv \rho_m(\xi(t))\Mom_{1,p}(t)
          +2p^4(1+2q(q+1)) D_m^{\rm ord}(t)\pmod{p^5}.
\end{equation}
Both congruences hold coefficientwise in $q$ after clearing the
denominators whose reductions modulo $p$ are nonzero constants.
\end{theorem}
\begin{proof}
We first regard $q$ as an indeterminate. Put $A=V_{p-1}(t)$,
$B=V_p(t)$ and $\Psi=\Psi_r(t)$ with $\Psi_r$ as in Lemma~\ref{lem:localreciprocal},
so that $\mathfrak a_p(t)=q(q+1)\Psi$, $A\Psi\equiv1\pmod{p^3}$ and $\Psi\equiv1\pmod p$.
All three polynomials $A,B,\Psi$ belong to $\Zp[q]$. A dot denotes the
derivative in $q$ at fixed $r$. With $x=\xi(t)$ we have
$\dot x=2(2t+1)p=2pw$. The chain rule and the diagonal limit of
\eqref{eq:CDxy} give
\[
 \dot B=2pw\,v_p'(x),\qquad \dot A=2pw\,v_{p-1}'(x),\qquad
 \Mom_{1,p}(t)=p^3(v_p'(x)v_{p-1}(x)-v_p(x)v_{p-1}'(x))
\]
and hence
\[
 \Mom_{1,p}(t)=\frac{p^2}{2w}(A\dot B-B\dot A).
\]
For $1\le k<p$, the product formulas for $\mathfrak a_k$ give
\[
 \mathfrak a_k(p-1)\equiv(-1)^k p/k,\qquad
 \mathfrak a_k(p)\equiv(-1)^{k-1} p/k\pmod{p^2}.
\]
Indeed $\binom{p-1}{k}\equiv(-1)^k$ and
$\binom{p-1+k}k=(p/k)\prod_{i=1}^{k-1}(1+p/i)\equiv p/k\pmod{p^2}$.
For the second product, $\binom pk=(p/k)\binom{p-1}{k-1}$ and $\binom{p+k}k=\prod_{i=1}^k(1+p/i)\equiv1\pmod p$.
Each coefficient $\mathfrak a_k(p-1)+\mathfrak a_k(p)$ is therefore in $p^2\Zp$. Define
\[
 J_0(T)=\sum_{k=1}^{p-1}\frac{\mathfrak a_k(p-1)+\mathfrak a_k(p)}{p^2}\,\mathfrak a_k(T)\in\Zp[T],
\]
where $(k!)^2$ is a unit. In \eqref{eq:Vdef} the two constant terms add to $2$, and the $k=p$ term of $B$ contributes $\mathfrak a_p(p)\mathfrak a_p(t)=b_pq(q+1)\Psi$. Thus $A+B=2+b_pq(q+1)\Psi+p^2J_0(t)$, with
$b_p=\binom{2p}{p}\equiv2\pmod{p^3}$, as in the proof of
Lemma~\ref{lem:localvector}. Differentiating $J_0(r+pq)$ contributes
a factor $p$. Moreover differentiation preserves coefficientwise divisibility, so $\dot A\Psi+A\dot\Psi\equiv0\pmod{p^3}$ follows from $A\Psi\equiv1\pmod{p^3}$. Thus
\[
 \dot A+\dot B\equiv2\bigl((2q+1)\Psi+q(q+1)\dot \Psi\bigr),\qquad
 \dot A\equiv-A L\pmod{p^3},\qquad L=\dot \Psi/\Psi .
\]
Inversion of $\Psi$ here takes place modulo $p^3$, where the inverse of
$1+(\Psi-1)$ is $1-(\Psi-1)+(\Psi-1)^2$.

Let $s=p-1-r$. Taking the logarithmic derivative of the product
defining $\Psi$ uses only denominators of the form $a+pz$
with $a=r-j$ a unit, $z=q$ or $z=q+1$. The identity
\[
 \frac1{a+pz}=\frac1a-\frac{pz}{a^2}+
             \frac{p^2z^2}{a^2(a+pz)}
\]
retains the first two terms modulo $p^2$. For $b=1,2$ we have
$\sum_{0\le j<p,\ j\ne r}(r-j)^{-b}
 =H_r^{(b)}+(-1)^bH_s^{(b)}$ by separating $j<r$ and $j>r$.
It follows that
\begin{align*}
 L&=p\sum_{\substack{0\le j<p\\j\ne r}}
     \left(\frac1{r-j+pq}+\frac1{r-j+p(q+1)}\right)\\
 &\equiv 2p(H_r^{(1)}-H_s^{(1)})
       -p^2(2q+1)(H_r^{(2)}+H_s^{(2)})\pmod{p^3}.
\end{align*}
By the harmonic sums in Lemma~\ref{lem:localreciprocal},
$H_{p-1}^{(1)}\equiv0\pmod{p^2}$ and $H_{p-1}^{(2)}\equiv0\pmod p$.
Remove the last $r$ terms from each sum, using
$(p-i)^{-1}\equiv-i^{-1}-pi^{-2}\pmod{p^2}$ and
$(p-i)^{-2}\equiv i^{-2}\pmod p$. We obtain
\[
 H_s^{(1)}\equiv H_r^{(1)}+pH_r^{(2)}\pmod{p^2},\qquad
 H_s^{(2)}\equiv-H_r^{(2)}\pmod p,\qquad
 L\equiv-2p^2H_r^{(2)}\pmod{p^3}.
\]
In particular the second term of the expansion of $L$ is a multiple of
$p^3$, and $2p(H_r^{(1)}-H_s^{(1)})\equiv-2p^2H_r^{(2)}\pmod{p^3}$.
Replacing $\dot\Psi$ by $\Psi L$ and $\dot A$ by $-AL$ in the
determinant gives
\begin{align*}
 A\dot B-B\dot A
 &=A(\dot A+\dot B)-(A+B)\dot A\\
 &\equiv 2(2q+1)A\Psi+\bigl(2q(q+1)A\Psi+(A+B)A\bigr)L\\
 &\equiv 2(2q+1)+2\bigl(1+2q(q+1)\bigr)L\pmod{p^3}.
\end{align*}
The last step uses $A\Psi\equiv1\pmod{p^3}$ and, only in the coefficient
of $L$, $A\equiv1$ and $A+B\equiv2+2q(q+1)\pmod p$. Multiplying by
$p^2/(2w)$ and using the congruence for $L$ gives
\[
 \Mom_{1,p}(t)\equiv\frac{p^2(2q+1)}w
   +\frac{p^2}{w}\bigl(1+2q(q+1)\bigr)(-2p^2H_r^{(2)})
   \pmod{p^5}.
\]
The modulus is $p^5$ because the determinant was known modulo $p^3$
and $2w$ is a unit. This proves \eqref{eq:ordinary-first-five}.

For the second assertion, $t+i$ is a unit for $1-m\le i\le m$,
since $2(t+i)=w+2i-1$. In particular $m\le r\le p-1-m$.
Indeed if $r<m$ the choice $i=-r$ would violate the unit condition,
and if $r>p-1-m$ the choice $i=p-r$ would do so. Thus all shifts
$t+j$ with $|j|\le m$ have quotient $q$ and representative $r+j$.
Write $\Psi^{[j]}=\Psi_{r+j}(t+j)$ and use the same superscript for
$A$ and $B$ evaluated at this shift. By the consecutive ratio
in Lemma~\ref{lem:localreciprocal},
\[
 \frac{\Psi^{[j]}}\Psi
 =\prod_{i=1}^{j}\frac{t+i+p}{t+i-p}
 \equiv1+2p\sigma_j^{(1)}(t)\pmod{p^2}\qquad(j>0).
\]
For $j<0$ this ratio is
\[
 \prod_{i=0}^{-j-1}\frac{t-i-p}{t-i+p}
 \equiv\prod_{i=0}^{-j-1}\left(1-\frac{2p}{t-i}\right)
 \equiv1-2p\sum_{i=0}^{-j-1}\frac1{t-i}
 =1+2p\sigma_j^{(1)}(t)\pmod{p^2}.
\]
For either sign let $\sigma_{[j]}=\sigma_j^{(1)}(t)$ locally.
Use $(1+2p\sigma_{[j]})^{-1}\equiv1-2p\sigma_{[j]}\pmod{p^2}$ and
$A^{[j]}\Psi^{[j]}\equiv A\Psi\equiv1\pmod{p^3}$. Since $A$ and
$\Psi$ both reduce to $1$, the successive differences modulo $p^2$ are
\begin{align*}
 \Psi^{[j]}-\Psi&\equiv 2p\sigma_{[j]}\Psi\equiv 2p\sigma_{[j]},\\
 A^{[j]}-A&\equiv -2p\sigma_{[j]}A\equiv-2p\sigma_{[j]},\\
 (A^{[j]}+B^{[j]})-(A+B)&\equiv 2q(q+1)(\Psi^{[j]}-\Psi)
                         \equiv4pq(q+1)\sigma_{[j]},\\
 B^{[j]}-B&\equiv 4pq(q+1)\sigma_{[j]}+2p\sigma_{[j]}
              =2p(1+2q(q+1))\sigma_{[j]}.
\end{align*}
The terms containing $p^2J_0$ disappear in the third line.
Put $\tau_q=1+2q(q+1)$, so $B\equiv\tau_q\pmod p$ by subtracting
$A$ from $A+B$ modulo $p$. Consequently
\begin{align*}
 BA^{[j]}-AB^{[j]}
 &=B(A^{[j]}-A)-A(B^{[j]}-B)\\
 &\equiv\tau_q(-2p\sigma_{[j]})-2p\tau_q \sigma_{[j]}
 =-4p\tau_q \sigma_{[j]}\pmod{p^2}.
\end{align*}
For $0<|j|\le m$, $j$ and $w+j$ are units since $m<p$ and
$m\le2m-1$. Dividing by $\xi(t)-\xi(t+j)=-2j(w+j)$
and multiplying by $p^3$ in \eqref{eq:CDxy} gives
\[
 \Kern_p(t,t+j)\equiv
 \frac{2p^4(1+2q(q+1)) \sigma_j^{(1)}(t)}{j(w+j)}\pmod{p^5}.
\]
The exact shift expansion is
$\Mom_{2m+1,p}(t)=\sum_{|j|\le m}C_{m,j}(t)\Kern_p(t,t+j)$.
Each denominator encountered on a path is a factor $w+2i$ with
$|i|\le m-1$, hence a unit. The $j=0$ term is
$\rho_m(\xi(t))\Mom_{1,p}(t)$ by \eqref{eq:unified-rho}.
The remaining terms sum modulo $p^5$ to
\[
 2p^4\tau_q\sum_{0<|j|\le m}
 \frac{C_{m,j}(t)\sigma_j^{(1)}(t)}{j(w+j)}
 =2p^4\tau_q D_m^{\rm ord}(t),
\]
which proves
\eqref{eq:ordinary-m-five}. All inversions made in the proof involve
polynomials reducing to nonzero constants. This proves the asserted
coefficientwise precision.
\end{proof}

\begin{corollary}[A simple zero on each eligible disk]\label{cor:ordinary-zero}
Assume the hypotheses of \eqref{eq:ordinary-first-five} if $m=0$
and of \eqref{eq:ordinary-m-five} if $1\le m<p$. If $\rho_m(\xi(r))$ is a unit,
then $\Mom_{2m+1,p}$ has a unique zero $t_*=r+pq_*$ on $r+p\Zp$.
Moreover
\[
 q_*\equiv-\frac12+p^2\left(
 \frac{H_r^{(2)}}2-\frac{(2r+1)D_m^{\rm ord}(r)}{2\rho_m(\xi(r))}
 \right)\pmod{p^3},\qquad
 \operatorname{ord}_p\Mom_{2m+1,p}(r+pq)
     =2+\operatorname{ord}_p(q-q_*).
\]
For $m=0$ this applies on every disk with $2r+1\not\equiv0\pmod p$.
\end{corollary}
\begin{proof}
Let $\mathscr G(q)=\Mom_{2m+1,p}(r+pq)/p^2$. Before division
by $p^2$, Theorem~\ref{thm:ordinary-fifth} shows that multiplying
the moment polynomial by a common denominator puts every coefficient
in $p^2\Zp$. Write that denominator as $a+pD(q)$, with $a\in\Zp^\times$
and $D\in\Zp[q]$. Its inverse modulo $p^2$ is
$a^{-1}-pa^{-2}D(q)$, so already $\mathscr G\in\Zp[q]$.
To compute the zero, put $\rho^*(q)=\rho_m(\xi(r+pq))$ and use $w=2(r+pq)+1$.
The two formulas of that theorem, after division by $p^2$, give
\begin{align*}
 \mathscr G(q)\equiv{}&\frac{\rho^*(q)}w(2q+1)\\
 &+2p^2(1+2q(q+1))
 \left(D_m^{\rm ord}(r+pq)-\frac{\rho^*(q)}{w}H_r^{(2)}\right)
 \pmod{p^3}.
\end{align*}
This includes $m=0$, with $\rho^*=1$ and $D_0^{\rm ord}=0$.
As every denominator reduces to a nonzero constant, we have
$\rho^*(q)\equiv \rho^*(0)\pmod p$ coefficientwise. Hence
$\mathscr G(q)\equiv \rho^*(0)(2q+1)/(2r+1)\pmod p$. Its slope
$2\rho^*(0)/(2r+1)$ is a unit, so the sole residue root $-1/2$ lifts
uniquely to $q_*$ by Hensel's lemma. For $j\ge1$,
$(q^j-q_*^j)/(q-q_*)=\sum_{i=0}^{j-1}q^{j-1-i}q_*^i$.
The divided difference of $\mathscr G$ thus reduces to that same
unit slope. Multiplying back by $p^2$ gives the valuation statement.

In the congruence for $\mathscr G(q_*)$, the correction term is a
multiple of $p^2$ and $\rho^*(q_*)/w$ is a unit, so
$2q_*+1\equiv0\pmod{p^2}$. Write $q_*=-1/2+p^2\nu$. Then
\[
 2q_*+1=2p^2\nu,\qquad 1+2q_*(q_*+1)=1/2+2p^4\nu^2 .
\]
Divide the congruence modulo $p^3$ at $q_*$ by $p^2$.
All rational factors in the remaining terms may be reduced at $t=r$.
Thus
\[
 0\equiv \frac{\rho^*(0)}{2r+1}(2\nu-H_r^{(2)})+D_m^{\rm ord}(r)
 \pmod p,\qquad
 \nu\equiv\frac{H_r^{(2)}}{2}
     -\frac{(2r+1)D_m^{\rm ord}(r)}{2\rho^*(0)}\pmod p.
\]
Substitution into $q_*=-1/2+p^2\nu$ gives the stated precision.
\end{proof}

\subsection{A fifth-digit polynomial kernel and zeros beyond the shift-unit range}
\label{sec:kernel-five-full}
The restrictions on the shifts in Theorem~\ref{thm:ordinary-fifth} arise in its
short harmonic expression. The following divided differences give a uniform
fifth digit directly in the two independent polynomial variables. For
$A,B\in\Zp[X]$ define the alternating divided difference
\[
 \mathcal B(A,B)(x,y)=\frac{A(x)B(y)-B(x)A(y)}{x-y}.
\]
For monomials $A=X^i$, $B=X^j$ and $i>j$, division gives
\[
 \mathcal B(X^i,X^j)(x,y)
 =(xy)^j\sum_{\ell=0}^{i-j-1}x^{i-j-1-\ell}y^\ell .
\]
For $i=j$ the result is zero, and for $i<j$ interchange the two
indices and reverse the sign. Thus the quotient belongs to
$\Zp[x,y]$ by bilinearity, with diagonal value
$A'(x)B(x)-B'(x)A(x)$. With the Newton basis $P_j^*$ of
Section~\ref{sec:product} and the harmonic numbers $H_j^{(2)}$ of
Section~\ref{sec:setting}, put
\[
 \Upsilon_p(X)=\sum_{j=1}^{p-1}\frac{(-1)^j}{j}P_j^*(X),\qquad
 \Upsilon^{(2)}_p(X)=\sum_{j=1}^{p-1}
       \frac{(-1)^{j+1}H_{j-1}^{(2)}}jP_j^*(X).
\]
The superscript $(2)$ records the factor $H_{j-1}^{(2)}$ in the second polynomial. Here $\Upsilon_p(\xi(t))=\Upsilon(t)$ from the proof of
Theorem~\ref{thm:unified-nonsplit}.
Recall $b_p,G_p,\mathfrak H_p,\mathfrak B_p$ and $\mathcal L_y$ from
Theorem~\ref{thm:allweights}.

\begin{theorem}[A coefficientwise fifth digit]\label{thm:kernel-five-full}
For every odd prime $p$ and every $F\in\Zp[Z]$, the following congruence
holds in $\Zp[x,y]$ modulo $p^5$:
\begin{align*}
 &\sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)v_n(x)v_n(y)\\
 &\quad\equiv p b_p F(\mathcal L_y)\mathfrak B_p(x,y)\\
 &\qquad{}+p^4 F(\mathcal L_y)
   \bigl(2\mathcal B(1,\Upsilon_p)+b_p\mathcal B(G_p,\Upsilon^{(2)}_p)\bigr)(x,y).
\end{align*}
The polynomial multiplying $p^4$ needs only its reduction modulo $p$.
Hence the correction to the displayed fourth-power kernel has the same
value on all lifts of each pair $(\bar x,\bar y)\in\Fp^2$.
\end{theorem}
\begin{proof}
For $1\le j<p$ put $D_{j-1}=\prod_{i=1}^{j-1}(1-p^2/i^2)$.
The binomial definition of $\mathfrak a_j$ gives two exact products:
\begin{align*}
 \mathfrak a_j(p)&=(-1)^{j-1}(p/j)(1+p/j)D_{j-1},\\
 \mathfrak a_j(p-1)&=(-1)^j(p/j)(1-p/j)D_{j-1}.
\end{align*}
Indeed $\binom pj=(p/j)(-1)^{j-1}\prod_{i<j}(1-p/i)$,
$\binom{p+j}j=(1+p/j)\prod_{i<j}(1+p/i)$,
$\binom{p-1}j=(-1)^j(1-p/j)\prod_{i<j}(1-p/i)$, and
$\binom{p-1+j}j=(p/j)\prod_{i<j}(1+p/i)$, where each product
starts with $i=1$. Every $i$ is a unit, so the terms of the product
$D_{j-1}$ that select two or more nonconstant factors are divisible by
$p^4$. Thus $D_{j-1}\equiv1-p^2H_{j-1}^{(2)}\pmod{p^4}$.
The constant Newton term is $1$ in both endpoint polynomials. In
$p^2v_p$ the final term is $b_pG_p$. For $1\le j<p$ the two multipliers
of $P_j^*$ are, modulo $p^4$,
\begin{align*}
 p^2\mathfrak a_j(p)
 &\equiv(-1)^{j-1}\frac{p^3}{j}(1+p/j)(1-p^2H_{j-1}^{(2)})
 \equiv(-1)^{j-1}\frac{p^3}{j},\\
 \mathfrak a_j(p-1)
 &\equiv(-1)^j\left(\frac pj-\frac{p^2}{j^2}\right)(1-p^2H_{j-1}^{(2)})\\
 &\equiv(-1)^j\left(\frac pj-\frac{p^2}{j^2}
                    -\frac{p^3}jH_{j-1}^{(2)}\right).
\end{align*}
Substituting into
\eqref{eq:Newtonv} and retaining terms of order less than four gives
\begin{align*}
 p^2v_p &\equiv b_pG_p+p^2-p^3\Upsilon_p,\\
 v_{p-1}&\equiv \mathfrak H_p+p^3\Upsilon^{(2)}_p
              \pmod{p^4\Zp[X]}.
\end{align*}
The kernel for $F=1$ is exactly
$p\mathcal B(p^2v_p,v_{p-1})$ by Lemma~\ref{lem:CD}.
The exact product of the two retained endpoint expressions also
has cross terms $p^5\mathcal B(1,\Upsilon_p^{(2)})$ and
$-p^6\mathcal B(\Upsilon_p,\Upsilon_p^{(2)})$, both zero modulo $p^4$.
An alternating numerator divisible by $p^4$ retains that
divisibility upon division by $x-y$. Indeed, if this numerator
is $p^4W(x,y)$, then $W(y,y)=0$ in $\Zp[y]$, so monic division
gives an integral quotient $W/(x-y)$. Bilinearity and
$\mathfrak H_p\equiv1+p\Upsilon_p\pmod{p^2}$ now give, modulo $p^4$,
\begin{align*}
 \mathcal B(p^2v_p,v_{p-1})
 &\equiv b_p \mathfrak B_p+b_pp^3\mathcal B(G_p,\Upsilon^{(2)}_p)
     +p^2\mathcal B(1,\mathfrak H_p)-p^3\mathcal B(\Upsilon_p,\mathfrak H_p)\\
 &\equiv b_p \mathfrak B_p+p^3\bigl(b_p\mathcal B(G_p,\Upsilon^{(2)}_p)
                       +2\mathcal B(1,\Upsilon_p)\bigr).
\end{align*}
The coefficient $2$ comes from $\mathcal B(1,\mathfrak H_p)\equiv
p\mathcal B(1,\Upsilon_p)\pmod{p^2}$ and
$\mathcal B(\Upsilon_p,1)=-\mathcal B(1,\Upsilon_p)$. Multiply by $p$ and
apply $F(\mathcal L_y)$. This operator preserves $p^5\Zp[x,y]$
and multiplies $v_n(y)$ by $F((2n+1)^2)$.
Evaluation modulo $p$ of the polynomial multiplying $p^4$ depends
only on the two residues, which proves the final assertion.
\end{proof}

We can also dispense with the intermediate shift-unit assumptions in
a root criterion. Fix $p\ge5$, $0\le r<p$, put $b=r-h$ and
$t_c=r-p/2=b-1/2$. Write
$t=t_c+p u=r+p(u-1/2)$; thus $u\in\Zp$ parametrizes the disk.
For $F\in\Zp[Z]$ write $R=\sum_{j=0}^{p-1}r_jZ^j$ for its
remainder modulo the exact spectral polynomial $P_p^{\rm sp}$ and
put $\rho_{[R]}=\sum_jr_j\rho_j$. As in the shift coefficients,
the brackets mark a polynomial weight. In particular
$\rho_{[1]}=\rho_0$ and $\rho_{[Z]}=\rho_1$.
With the weighted moments $\mathcal M_p(F;x)$ of Section~\ref{sec:nonsplit-moments}, define
\[
 g_b(T)=
 \begin{cases}
 \dfrac{T}{b+T}\rho_{[R]}(\xi(t_c+T)),&b\ne0,\\[4pt]
 \rho_{[R]}(\xi(t_c+T)),&b=0.
 \end{cases}
\]
The value and the derivative of $g_b$ at zero are taken after canceling
the possible pole, as justified below.

\begin{corollary}[Root criterion on a full parameter disk]\label{cor:all-simple-disks}
For every $t\in t_c+p\Zp$, the moment $\mathcal M_p(F;\xi(t))$ has valuation one if $g_b(0)$ is a unit. If $g_b(0)\in p\Zp$ and $g_b'(0)$ is a unit, there is
exactly one root $t_c+p u_*$ on this disk, and
\[
 \operatorname{ord}_p \mathcal M_p(F;\xi(t_c+pu))=2+\operatorname{ord}_p(u-u_*).
\]
In particular take $F(Z)=Z^m$, $0\le m<p$, $2|b|>m$, and
$\rho_m(X_{|b|})\in\Zp^\times$. Then the preceding root satisfies
\[
 u_*\equiv -p^2\frac{b}{\rho_m(X_{|b|})}
                   \frac{\mathcal M_p(F;X_{|b|})}{p^4}\pmod{p^3}.
\]
The quotient $\mathcal M_p(F;X_{|b|})/p^4$ is integral. Its reduction is given by
Theorem~\ref{thm:kernel-five-full} on taking $x=y=X_{|b|}$ after applying
the weight operator.
\end{corollary}
\begin{proof}
By \eqref{eq:unified-integral} the denominator of
each $\rho_j$ can be taken as the product of
$2X-1-4s^2$ for $1\le s\le\lfloor j/2\rfloor$.
Since $j<p$, all the $s$ lie in $[1,h]$. The residues $s^2$ are
distinct there. Thus at $X=X_{|b|}$ only the factor $s=|b|$ can have
nonunit constant term. For $b=0$ no such factor occurs. For $b\ne0$,
\[
 2\xi(t_c+T)-1-4b^2=4T(2b+T).
\]
The factor $T$ is canceled in $g_b$, and $2b+T$ and $b+T$ are units
in $\Zp[[T]]$. All remaining denominators have unit constant term.
Therefore $g_b\in\Zp[[T]]$.

Set $P_F(T)=\mathcal M_p(F;\xi(t_c+T))/p$. Theorem~\ref{thm:allweights} gives
$P_F\in\Zp[T]$. The coefficientwise specialization argument in the
proof of Theorem~\ref{thm:singular-all-orders}, with $k=l=|b|$,
gives $P_F(pu)\equiv g_b(pu)\pmod{p^3}$ coefficientwise in $u$.
For $b<0$ reflect $t_c+pu$ into $|b|-1/2-pu$; the factor on the
right is then $(-pu)/(|b|-pu)=pu/(b+pu)$. For $b=0$ that factor
is $1$. The coefficientwise congruence uses the exact remainder
$R$, since the summands for $F$ and $R$ are equal before reduction.
If the denominator after cancellation is $D(T)$, then
$D(pu)=D(0)+pE(u)$ with $D(0)$ a unit. Modulo $p^3$ its inverse is
\[
 D(0)^{-1}-pE(u)D(0)^{-2}+p^2E(u)^2D(0)^{-3}.
\]
To compare coefficients, write
$P_F(T)-g_b(T)=\sum_{j\ge0}e_jT^j$ in $\Zp[[T]]$. Substitution $T=pu$ yields $\sum_{j\ge0}p^je_ju^j$. The denominator after cancellation has unit constant term, so this expansion agrees modulo $p^3$ with the coefficientwise specialization above. Comparing coefficients of $u^j$ gives $p^je_j\in p^3\Zp$ for every $j$. In particular
\[
 P_F(0)\equiv g_b(0)\pmod{p^3},\qquad
 P_F'(0)\equiv g_b'(0)\pmod{p^2}.
\]
If $g_b(0)$ is a unit, then $P_F(pu)\equiv g_b(0)\pmod p$, giving
the first assertion. Otherwise $P_F(0)\in p\Zp$, and the polynomial
$f(u)=P_F(pu)/p$ is integral, with
\[
 f(u)\equiv P_F(0)/p+P_F'(0)u\pmod p
\]
coefficientwise. A unit $g_b'(0)$ makes this an affine polynomial
with unit slope. Its unique residue root is $\lambda_1\equiv-(P_F(0)/p)/P_F'(0)\pmod p$. If $\lambda_a$ is a solution modulo $p^a$,
then $f(\lambda_a+p^a \nu)\equiv f(\lambda_a)+p^a \nu f'(\lambda_a)\pmod{p^{a+1}}$.
Since $f'(\lambda_a)\equiv g_b'(0)\not\equiv0\pmod p$, the unique successful
digit is $\nu\equiv-(f(\lambda_a)/p^a)/f'(\lambda_a)\pmod p$. The compatible lifts
converge in $\Zp$ to the unique root $u_*$.  For each monomial use
$(u^j-u_*^j)/(u-u_*)=\sum_{i=0}^{j-1}u^{j-1-i}u_*^i$.
Thus the divided difference of $f$ is integral and reduces to the
same nonzero slope for every $u$. Since $\mathcal M_p(F;\xi(t_c+pu))=p^2 f(u)$,
the valuation formula follows.

Under $2|b|>m$ there is no factor $s=|b|$ in the denominator of
$\rho_m$, so $g_b(0)=0$ and $g_b'(0)=\rho_m(X_{|b|})/b$.
Hence $P_F(0)\in p^3\Zp$, so
$\mathcal M_p(F;X_{|b|})=pP_F(0)\in p^4\Zp$ and
$f(0)=P_F(0)/p\in p^2\Zp$. Write $f(u)-f(u_*)=(u-u_*)D_*(u)$
with $D_*(u)$ the divided difference above. Since $D_*(0)$ is a unit,
$f(0)=-u_*D_*(0)$
implies $u_*\in p^2\Zp$. In $f(u_*)=0$ the terms of degree $j\ge2$
are multiples of $p^{j-1}u_*^j$, hence vanish modulo $p^3$.
Since $P_F'(0)-\rho_m(X_{|b|})/b\in p^2\Zp$, replacing
$P_F'(0)$ by $\rho_m(X_{|b|})/b$ in its product with $u_*$
costs an element of $p^4\Zp$. Consequently
\[
 0\equiv p^2\frac{\mathcal M_p(F;X_{|b|})}{p^4}
       +\frac{\rho_m(X_{|b|})}{b}u_*\pmod{p^3}.
\]
Dividing by the unit $\rho_m(X_{|b|})/b$ gives the claimed residue.
\end{proof}

For an example outside the shift-unit range take $p=11$, $m=2$, $r=9$.
Here $w=2t+1$ satisfies $w+3\equiv2r+4=22\equiv0\pmod{11}$,
whereas $b=4$ and $2b>m$. At $X_4=65/2\equiv5\pmod{11}$ we have
\[
 \rho_2(X_4)\equiv
 \frac{3\cdot125-5\cdot25-7\cdot5+2}{10-5}
 =\frac{217}{5}\equiv8\cdot9\equiv6\pmod{11}.
\]
For $t_c=7/2$ the argument is $X_4$. We start with
$v_0=1$, $v_1=65/2\equiv80558$ modulo $11^5=161051$. For
$1\le n\le9$ multiply the numerator in \eqref{eq:vrec} by the
inverse of $(n+1)^3$ modulo $11^5$. This gives the rows of $v_n$
below, followed by the contributions $(2n+1)^5v_n^2$ in the same modulus.
\[
\begin{array}{c|rrrrrr}
n&0&1&2&3&4&5\\ \hline
v_n&1&80558&75913&156489&142051&3955\\
(2n+1)^5v_n^2&1&55355&151826&88871&59783&0\\[2pt]
n&6&7&8&9&10&\\ \hline
v_n&20974&103216&16392&44555&8086&\\
(2n+1)^5v_n^2&123301&95885&148782&25154&85579&
\end{array}
\]
The contributions sum to $834537=5\cdot161051+29282$.
Since $29282=2\cdot11^4$, division by $11^4$ gives residue $2$ modulo
$11$. As $6^{-1}\equiv2\pmod{11}$, the root satisfies
\[
 u_*\equiv-11^2\cdot4\cdot2/6
 \equiv11^2(-16)\equiv11^2\cdot6=726\pmod{11^3}.
\]
When both $g_b(0)$ and $g_b'(0)$ vanish modulo $p$, the preceding
affine test does not distinguish an empty disk from a disk containing
multiple roots. We give a finite criterion directly from the exact
moment. It applies to every center and every polynomial weight.

\smallskip
\phantomsection\label{par:disk-rule}
\noindent\textit{A finite test and exact valuations on singular disks.}
Fix an odd prime $p$, $F\in\Zp[Z]$ and $t_0\in\Zp$. We treat the polynomial
\[
 \mathscr T(U)=\sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)
              v_n(\xi(t_0+pU))^2
\]
and also its version on an argument disk, obtained by replacing
$\xi(t_0+pU)$ by $x_0+pU$ with $x_0\in\Zp$. The latter includes
the nonsplit and ramified disks without a choice of a square root.
The Newton expansion gives integral coefficients since $n<p$.
The squares without their scalar weights have distinct degrees $4n$
in the parameter case and $2n$ in the argument case. Indeed $v_n$
has degree $n$ with nonzero leading coefficient and the substituted
argument has degree two or one. Consequently $\mathscr T=0$ exactly
when $F((2n+1)^2)=0$ for $0\le n<p$. In that case every point is a
root. A nonzero constant has finite valuation at every point, independent of $U$.

For nonconstant $\mathscr T$ put $v=\operatorname{ord}_p$ and write
\[
 \mathscr T=p^c\varepsilon\prod_{j\in I}Q_j^j,\qquad
 Q=\prod_{j\in I}Q_j,\qquad \varepsilon\in\Zp^\times.
\]
Here $c$ is the minimum valuation of its coefficients, $I$ is the
set of positive multiplicities of its irreducible factors over
$\Q_p$, and $Q_j$ is the product of the distinct factors occurring
with multiplicity $j$, scaled to have integral coefficients with at
least one unit coefficient. Such a polynomial is called primitive.
Products of primitive polynomials are primitive because their reductions
have nonzero product over $\Fp$. This proves the asserted normalization.
The primitive square-free part $Q$ is coprime to $Q'$ in characteristic
zero. The construction uses exact coefficients. A fixed finite precision
on $\mathscr T$ alone need not distinguish repeated roots from nearby
simple roots.

For a polynomial $P$ of degree $n\ge1$ with leading coefficient $a$
and roots $\beta_1,\dots,\beta_n$ counted with multiplicities in
an algebraic closure, use the discriminant
\[
 \operatorname{disc}(P)=a^{2n-2}\prod_{i<j}(\beta_i-\beta_j)^2 .
\]
In degree one it is $1$. Set
\[
 d=v(\operatorname{disc}(Q)),\qquad
 L=\lfloor d/2\rfloor+1,\qquad
 \ell_s^{\mathrm{der}}=v(Q'(s))\quad(0\le s<p^L).
\]
Thus $s$ runs over integers representing the $p^L$ disks in $\Zp$.
Call $s$ passing if
\[
 \ell_s^{\mathrm{der}}<L\qquad\text{and}\qquad v(Q(s))\ge L+\ell_s^{\mathrm{der}} .
\]
The required values of $Q$ and $Q'$ can be tested modulo $p^{2L-1}$
and $p^L$, respectively, since a finite $\ell_s^{\mathrm{der}}<L$ is at most $L-1$.

\smallskip
\noindent\textit{Disk rule.}
Each passing disk $s+p^L\Zp$ contains exactly one distinct root
$\alpha_s$ of $\mathscr T$. There is exactly one index $a_s\in I$
with $Q_{a_s}(s)\equiv0\pmod{p^L}$, and the root has multiplicity $a_s$.
Define
\[
 C_s=c+a_s v(Q_{a_s}'(s))+
             \sum_{\substack{j\in I\\j\ne a_s}}j\,v(Q_j(s)).
\]
Then $v(\mathscr T(U))=C_s+a_s v(U-\alpha_s)$ throughout this disk. On every other disk
the valuation is constant, equal to $v(\mathscr T(s))<\infty$.

\begin{proof}
We first justify the discriminant bound used in the rule.
For $n\ge2$ the discriminant is a polynomial with integer coefficients
in the coefficients of $P$. Indeed the resultant of $P,P'$ is the
Sylvester determinant, with rows the shifted coefficient vectors
of $P$ and $P'$ in descending degree. The product formula for the
resultant gives
\[
 \operatorname{resultant}(P,P')=a^{n-1}\prod_i P'(\beta_i)
 =(-1)^{n(n-1)/2}a\,\operatorname{disc}(P).
\]
For completeness, the first equality follows by eliminating the
top $n-1$ degrees with the shifted rows of $P$, whose pivots are all
$a$. The remaining determinant is that of multiplication by $P'$
on the quotient by $P$, in the basis of degrees $n-1$ down to $0$.
For distinct roots the evaluation matrix is invertible by the
Vandermonde determinant and diagonalizes this multiplication. For a
repeated root the common factor makes the multiplication singular,
and both sides vanish. The second equality uses
$P'(\beta_i)=a\prod_{j\ne i}(\beta_i-\beta_j)$.
In the universal Sylvester matrix the first column has entries
$a,na$ and zeros. Dividing the determinant by $a$ therefore leaves
a polynomial over $\Z$. In particular $d$ is a finite nonnegative integer.

If $v(Q(s))>d$, translate to $Q(s+Z)$ and remove its constant term,
writing $Q(s+Z)-Q(s)=Z R_s(Z)$. Translation preserves the discriminant,
since it preserves differences of roots. In degree at least two,
polynomial dependence on the coefficients and the product over root
differences give
\[
 \operatorname{disc}(Q)
 \equiv\operatorname{disc}(Z R_s)
 =R_s(0)^2\operatorname{disc}(R_s)
 =Q'(s)^2\operatorname{disc}(R_s)\pmod{p^{d+1}}.
\]
The factor $R_s(0)^2$ comes from the differences with the added
root $0$, including the extra square of the leading coefficient.
The left side has valuation $d$. The modulus $p^{d+1}$ therefore
forces the same valuation on the right. As $R_s$ has integral coefficients,
\[
 d=2\ell_s^{\mathrm{der}}+v(\operatorname{disc}(R_s))
 \ge 2\ell_s^{\mathrm{der}}.
\] In degree one, primitivity and
$Q(s)\equiv0\pmod p$ force its slope to be a unit, giving the same bound.

For a passing $s$ write $Q(s+Z)=Q(s)+Q'(s)Z+\sum_{i\ge2}b_iZ^i$
with $b_i\in\Zp$. Then
\[
 \frac{Q(s+p^L Z)}{p^{L+\ell_s^{\mathrm{der}}}}
 =\frac{Q(s)}{p^{L+\ell_s^{\mathrm{der}}}}+\frac{Q'(s)}{p^{\ell_s^{\mathrm{der}}}}Z
    +\sum_{i\ge2}p^{(i-1)L-\ell_s^{\mathrm{der}}} b_i Z^i .
\]
The constant term is integral by the passing test. The linear
coefficient is a unit, and for $i\ge2$ one has
$(i-1)L-\ell_s^{\mathrm{der}}\ge L-(L-1)=1$. Thus the reduction
is affine with unit slope.
The digit argument in Corollary~\ref{cor:all-simple-disks} uses only this unit slope, so it also applies at $p=3$ and gives a
unique integral zero in the $Z$ coordinate, hence a unique root
$\alpha_s$ in the disk. Since $\alpha_s\equiv s\pmod{p^L}$,
$v(Q'(\alpha_s))=\ell_s^{\mathrm{der}}<L$. There is a unique $a_s$ such that
$Q_{a_s}(\alpha_s)=0$, by coprimality of the factors. Differentiation
of the product yields
\[
 \ell_s^{\mathrm{der}}=v(Q_{a_s}'(\alpha_s))+
               \sum_{j\ne a_s}v(Q_j(\alpha_s)).
\]
Each summand is nonnegative and less than $L$, so replacing $\alpha_s$
by $s$ or by $U$ in this disk leaves these valuations unchanged.
Also $Q_{a_s}(s)\equiv0\pmod{p^L}$. The polynomial
$Q_{a_s}(U)/(U-\alpha_s)$ has integral coefficients by monic division
and takes the value $Q_{a_s}'(\alpha_s)$ at $\alpha_s$. Its valuation
throughout the disk is therefore $v(Q_{a_s}'(s))$. Multiplication of
the factors proves the formula with the stated multiplicity.

If $s$ fails and $\ell_s^{\mathrm{der}}<L$, then $v(Q(s))<L+\ell_s^{\mathrm{der}}<2L$.
If $\ell_s^{\mathrm{der}}\ge L$, the discriminant bound gives $v(Q(s))\le d<2L$.
The linear coefficient has valuation $L+\ell_s^{\mathrm{der}}$
and all higher coefficients have valuation at least $2L$. Thus in
both cases the constant coefficient of $Q(s+p^L Z)$ has strictly
smaller valuation than every nonconstant coefficient. To see the
consequence for each factor, divide $Q_j(s+p^L Z)$ by the power of
$p$ given by the minimum valuation of its coefficients. The product
of these normalized polynomials is primitive, so the sum of the
removed exponents is $v(Q(s))$. The reduction of the product is a
nonzero constant. Its individual reductions must then be nonzero
constants because degrees add in $\Fp[Z]$. Hence every $Q_j$ has
constant finite valuation throughout the disk. This proves the remaining
assertion for $\mathscr T$.
\end{proof}

In particular this one subdivision gives all the congruence counts.
For each $e\ge1$ let $\mathfrak N_e$ be the number of $U\bmod p^e$ with
$\mathscr T(U)\equiv0\pmod{p^e}$, and write $I_+$ for the passing
representatives and $I_-$ for the others. Then
\[
 \frac{\mathfrak N_e}{p^e}
 =\frac{\#\{s\in I_-:v(\mathscr T(s))\ge e\}}{p^L}
  +\sum_{s\in I_+}
    p^{-\max\{L,\lceil(e-C_s)/a_s\rceil\}} .
\]
Indeed on a passing disk the required distance from $\alpha_s$ is
specified by $v(U-\alpha_s)\ge\max\{L,\lceil(e-C_s)/a_s\rceil\}$.
Put $D=\max(e,L)$ and $k_s=\max\{L,\lceil(e-C_s)/a_s\rceil\}$
for a passing $s$. Since $C_s\ge0$ and $a_s\ge1$ we have $k_s\le D$.
Modulo $p^D$ there are $p^{D-k_s}$ representatives of the prescribed
class modulo $p^{k_s}$. A failing disk contributes all $p^{D-L}$
of its representatives if $v(\mathscr T(s))\ge e$, and none otherwise.
Each solution modulo $p^e$ has $p^{D-e}$ lifts, whence
\[
 p^{D-e}\mathfrak N_e
 =p^{D-L}\#\{s\in I_-:v(\mathscr T(s))\ge e\}
  +\sum_{s\in I_+}p^{D-k_s}.
\]
Dividing by $p^D$ proves the formula, including the case $e<L$.

\smallskip
\noindent\textit{A shorter subdivision.}
One can obtain the same counts while inspecting at most
$1+pL\lfloor(\deg Q)/2\rfloor$ disks, even if $p^L$ is large. Start with $s=k=0$,
representing the whole disk $\Zp$. On a disk $U=s+p^k Z$ let
$c_{j,s,k}$ be the minimum coefficient valuation of $Q_j(s+p^k Z)$
and form the primitive polynomials
\[
 R_j^{\rm loc}(Z)=p^{-c_{j,s,k}}Q_j(s+p^k Z),\qquad
 R(Z)=\prod_{j\in I}R_j^{\rm loc}(Z),\qquad
 B_{s,k}=c+\sum_{j\in I}j c_{j,s,k}.
\]
Write a bar for reduction modulo $p$. If $\deg\bar R=0$, every
$\bar R_j^{\rm loc}$ is a nonzero constant, so the valuation of $\mathscr T$
is $B_{s,k}$ on the disk. If $\deg\bar R=1$, exactly one factor
$\bar R_a^{\rm loc}$ has degree one and all others are nonzero constants.
Its lift $R_a^{\rm loc}$ has a unique root $Z_*$ and the divided difference
at $Z_*$ reduces to the nonzero linear coefficient. Consequently
\[
 v(\mathscr T(s+p^k Z))=B_{s,k}+a\,v(Z-Z_*)
 =B_{s,k}-ak+a\,v(U-(s+p^k Z_*)).
\]
In either case stop on this disk. In the count above its contribution
uses depth $k$ in place of $L$, with $C_s=B_{s,k}-ak$ on an affine
leaf. Here $c_{a,s,k}\ge k$ since the linear coefficient of
$Q_a(s+p^k Z)$ is $p^k Q_a'(s)$ and attains the minimum valuation,
so $B_{s,k}-ak\ge0$. All branches stop by depth $L$, since the proof of the disk
rule gives constant or affine reduction there after normalizing $Q$.

If $\deg\bar R\ge2$, inspect its $p$ children $Z=i+pY$,
$0\le i<p$. Let $m_i$ be the multiplicity of $i$ in $\bar R$,
with $m_i=0$ at a nonroot. Write $R(i+Y)=\sum_r b_rY^r$.
The coefficient $b_{m_i}$ is a unit. In $R(i+pY)$ the minimum
coefficient valuation is thus at most $m_i$, while for $r>m_i$
the coefficient $p^rb_r$ has larger valuation. The primitive
reduction on that child has degree at most $m_i$. Normalizing the
factors separately gives the same reduction as normalizing their
product, by primitivity of the product. Since
$\sum_i m_i\le\deg\bar R$, induction bounds the sum of the reduced
degrees at each depth by $\deg Q$. Every disk requiring subdivision contributes at least two to that sum, so at most $\lfloor(\deg Q)/2\rfloor$ of them can occur at that depth. There are at most $L$ subdividing
levels, which proves the bound, including the initial disk.

The isolation depth is attained by moment polynomials. For $n\ge1$
and $b\in\Zp^\times$ prescribe
\[
 F(1)=-3p^{2n+3}b,\qquad F(9)=p,\qquad
 F((2j+1)^2)=0\quad(2\le j<p).
\]
These values are all zero modulo $p$, so an integral weight exists
by \eqref{eq:integral-weight-tables}. On $x=pU$, only $v_0=1$ and
$v_1(x)=x$ contribute, giving
\[
 \mathscr T(U)=3p^3(U^2-p^{2n}b),\qquad
 Q(U)=U^2-p^{2n}b,\qquad \operatorname{disc}(Q)=4p^{2n}b.
\]
For $b=1$ the two roots $\pm p^n$ agree modulo $p^n$ and separate
modulo $p^{n+1}$ since $p$ is odd. Here $L=n+1$. A nonsquare unit
$b$ gives no integral root, although $Q$ has the same coefficients
modulo $p^{2n}$ as in the case $b=1$. Thus the precision $2L-1$
for the primitive square-free part can also be necessary.

For example let $p=5$, $t_0=-3/2$ and
$F(Z)=(Z-1)(Z-25)(Z-49)(Z-81)$. All the spectral nodes except $9$
are zeros of $F$. The term $n=1$ gives
\[
 \mathscr T(U)=3F(9)\left[\frac52(1-8U+20U^2)\right]^2,
 \qquad F(9)=8(-16)(-40)(-72).
\]
Here $1-8U+20U^2$ reduces to $1+2U$ modulo $5$, with root
$U\equiv2\pmod5$ and unit derivative. Its root $U_*$ lifts uniquely,
and the divided difference at $U_*$ is $-8+20(U+U_*)$, a unit.
As $\operatorname{ord}_5 F(9)=1$, this gives the exact valuation
$\operatorname{ord}_5\mathscr T(U)=3+2\operatorname{ord}_5(U-U_*)$.
To compute the first three digits let $Q(U)=1-8U+20U^2$. Substitution gives
\[
 Q(2+5a)/5=13+72a+100a^2\equiv 3+2a\pmod5.
\]
Thus $a\equiv1$ and $U_*\equiv7\pmod{25}$. At the next digit
\[
 Q(7+25a)/25=37+272a+500a^2\equiv2+2a\pmod5,
\]
so $2a\equiv-2\pmod5$, $a\equiv4\pmod5$, and
$U_*\equiv7+25\cdot4=107\pmod{125}$. The unit derivative of $Q$ makes this a simple root of $Q$ and a double root of $\mathscr T$.
Here the primitive square-free part is already affine modulo $5$,
so subdivision stops on the initial disk. The condition
$3+2\operatorname{ord}_5(U-U_*)\ge e$ fixes exactly
$\max(0,\lceil(e-3)/2\rceil)$ digits of $U$, giving
$5^{e-\max(0,\lceil(e-3)/2\rceil)}$ solutions modulo $5^e$.

\subsection{Two endpoint polynomials at any precision and the dyadic case}
\label{sec:all-precision-endpoints}
The two products in the proof of Theorem~\ref{thm:kernel-five-full}
give a second way to evaluate the kernel at every precision. The
precision bounds the number of nonconstant factors selected in
each retained summand, independently of $p$. For $1\le j<p$ let
\[
 \mathfrak e_{j-1,0}=1,\qquad
 \mathfrak e_{j-1,r}=\sum_{1\le i_1<\cdots<i_r<j}(i_1\cdots i_r)^{-2}
       \quad(r\ge1).
\]
An empty sum has value zero. For integers $c,e\ge1$ put
$\mathfrak d_j(c,e)=\sum_{r\ge0,\,c+2r<e}(-p^2)^r \mathfrak e_{j-1,r}$.
In the notation of \S\ref{sec:kernel-five-full} define
\begin{align*}
 \mathcal U^{+}_{p,e}(X)&=b_pG_p(X)+p^2+
 \sum_{j=1}^{p-1}\frac{(-1)^{j-1}p^3}{j}(1+p/j)\mathfrak d_j(4,e)P_j^*(X),\\
 \mathcal U^{-}_{p,e}(X)&=1+
 \sum_{j=1}^{p-1}\frac{(-1)^jp}{j}(1-p/j)\mathfrak d_j(2,e)P_j^*(X).
\end{align*}
\begin{corollary}[Endpoint truncation at arbitrary precision]\label{cor:endpoints-any-e}
For every odd prime $p$, integer $e\ge1$, and $F\in\Zp[Z]$,
\[
 \sum_{n=0}^{p-1}(2n+1)F((2n+1)^2)v_n(x)v_n(y)
 \equiv pF(\mathcal L_y)\mathcal B(\mathcal U^{+}_{p,e},\mathcal U^{-}_{p,e})(x,y)
              \pmod{p^e\Zp[x,y]} .
\]
\end{corollary}
\begin{proof}
Expanding the product by the subset of its nonconstant factors gives
$\prod_{i=1}^{j-1}(1-p^2/i^2)=\sum_{r=0}^{j-1}(-p^2)^r \mathfrak e_{j-1,r}$.
Since $j<p$, both $\mathfrak e_{j-1,r}$ and the coefficients of $P_j^*$ are
$p$-integral. In $p^2v_p$, a term of order $r$ in this product is
multiplied by $(-1)^{j-1}p^3(1+p/j)/j$. If $4+2r\ge e$, its
valuation is at least $e-1$. In $v_{p-1}$ the corresponding prefactor
is $(-1)^jp(1-p/j)/j$, giving valuation at least $e-1$ when
$2+2r\ge e$. The terms with $j=0,p$ in the first endpoint and $j=0$
in the second are included exactly. Thus $p^2v_p-\mathcal U^{+}_{p,e}$ and
$v_{p-1}-\mathcal U^{-}_{p,e}$ belong to $p^{e-1}\Zp[X]$.
Call these two differences $\delta^+$ and $\delta^-$. Bilinearity gives
\begin{align*}
 &\mathcal B(p^2v_p,v_{p-1})-
  \mathcal B(\mathcal U^{+}_{p,e},\mathcal U^{-}_{p,e})\\
 &\qquad=\mathcal B(\delta^+,v_{p-1})
   +\mathcal B(\mathcal U^{+}_{p,e},\delta^-)\in p^{e-1}\Zp[x,y],
\end{align*}
since monic division by $x-y$ preserves the coefficient ideal.
The exterior factor $p$ raises the precision from $e-1$ to $e$,
and $F(\mathcal L_y)$ preserves $p^e\Zp[x,y]$.
\end{proof}

\smallskip
\noindent\textit{An additional digit at every odd truncation order.}\phantomsection\label{par:parity}
The endpoint products can be grouped by parity. This gives the
next digit from the leading residue when the first argument is split.
Fix an odd prime $p$ and $F\in\Zp[Z]$. Define $\mathsf E_{p,0}=1$ and
\begin{align*}
 \mathsf E_{p,i}(X)
 &=(-1)^i\sum_{j=1}^{p-1}
   \frac{(-1)^j\mathfrak e_{j-1,i-1}}{j^2} P_j^*(X) &&(i\ge1),\\
 \mathsf O_{p,i}(X)
 &=(-1)^i\sum_{j=1}^{p-1}
   \frac{(-1)^j\mathfrak e_{j-1,i}}{j} P_j^*(X) &&(i\ge0).
\end{align*}
Put $\mathbf E_p=\sum_{i\ge0}p^{2i}\mathsf E_{p,i}$ and
$\mathbf O_p=\sum_{i\ge0}p^{2i}\mathsf O_{p,i}$. Both sums are finite:
$\mathfrak e_{j-1,i}=0$ for $i\ge j$. In the products in the proof
of Theorem~\ref{thm:kernel-five-full} the multipliers of
$\prod_{k=1}^{j-1}(1-p^2/k^2)P_j^*$ for $1\le j<p$ are
\[
 (-1)^j(-p^3/j-p^4/j^2),\qquad
 (-1)^j(p/j-p^2/j^2)
\]
in the two endpoints $p^2v_p$ and $v_{p-1}$, respectively. Consequently
\[
 p^2v_p=b_pG_p+p^2(\mathbf E_p-p\mathbf O_p),\qquad
 v_{p-1}=\mathbf E_p+p\mathbf O_p.
\]
Since $\mathcal B$ is alternating,
$\mathcal B(\mathbf E_p-p\mathbf O_p,\mathbf E_p+p\mathbf O_p)
=2p\mathcal B(\mathbf E_p,\mathbf O_p)$. Multiplication by $p$ and
application of $F(\mathcal L_y)$ give the exact identity
\begin{align*}
 \M_p(F;x,y)=F(\mathcal L_y)\bigl\{&
 p b_p\mathcal B(G_p,\mathbf E_p)
 +p^2 b_p\mathcal B(G_p,\mathbf O_p)
 +2p^4\mathcal B(\mathbf E_p,\mathbf O_p)\bigr\}(x,y).
\end{align*}
For an integer $e\ge1$ let $\mathscr A_{p,e}(F;x,y)$ be
\begin{align*}
 F(\mathcal L_y)\Bigg\{&
 b_p\sum_{1+2i<e}p^{1+2i}\mathcal B(G_p,\mathsf E_{p,i})
 +b_p\sum_{2+2i<e}p^{2+2i}\mathcal B(G_p,\mathsf O_{p,i})\\
 &+2\sum_{4+2i+2j<e}p^{4+2i+2j}
       \mathcal B(\mathsf E_{p,i},\mathsf O_{p,j})\Bigg\}(x,y),
\end{align*}
where all indices are nonnegative and $b_p$ is retained exactly.
For $F\in\Zp[Z]$ the discarded terms belong to $p^e\Zp[x,y]$.
Write $\mathfrak k_p(F;x,y)$ for the reduction modulo $p$ of
$b_p F(\mathcal L_y)\mathcal B(G_p,1)(x,y)$. The exact identity
shows that it equals $\M_p(F;x,y)/p\bmod p$. For example, when
$x\equiv X_s$ and $y\equiv X_l\pmod p$ with $0\le s,l\le h$ and $F=\sum_m f_mZ^m$,
it is the reduction of $\sum_m f_m K_{m;s,l}$ by
Theorem~\ref{thm:rational-table}.

For every split $x\in\Zp$, every $y\in\Zp$ and $e=2r+1$ with $r\ge1$,
we claim
\begin{equation}\label{eq:odd-exponent-digit}
 \M_p(F;x,y)\equiv \mathscr A_{p,e}(F;x,y)
 +p^e\mathsf E_{p,r}(x)\,\mathfrak k_p(F;x,y)\pmod{p^{e+1}},
\end{equation}
where any lift of $\mathfrak k_p$ may be used, since a change by a multiple
of $p$ affects the expression by a multiple of $p^{e+1}$. The second
and third sums have only even exponents. In the first sum the only
index with $1+2i=e$ is $i=r$, so
\[
 \M_p(F;x,y)-\mathscr A_{p,e}(F;x,y)
 \equiv p^e b_p F(\mathcal L_y)\mathcal B(G_p,\mathsf E_{p,r})(x,y)
 \pmod{p^{e+1}}.
\]
Expansion of the two numerators gives
\[
 \mathcal B(G_p,\mathsf E_{p,r})(x,y)=
 \mathsf E_{p,r}(x)\mathcal B(G_p,1)(x,y)
 +G_p(x)\mathcal B(1,\mathsf E_{p,r})(x,y).
\]
The identity holds on the diagonal by polynomial division.
Choose the unique $0\le a\le h$ with $x\equiv\xi(a)\pmod p$,
using the two representatives $a$ and $p-1-a$ of a pair
interchanged by reflection, or their common value $h$.
The factor $x-1-2a(a+1)$ of the numerator of $G_p$ shows that
$G_p(x)\equiv0\pmod p$. Both factors depending only on $x$ commute
with $F(\mathcal L_y)$, which preserves integral coefficients.
Consequently the summand with factor $G_p(x)$ vanishes after
application of the operator and reduction modulo $p$. This gives
\[
 b_p F(\mathcal L_y)\mathcal B(G_p,\mathsf E_{p,r})(x,y)
 \equiv\mathsf E_{p,r}(x)\,\mathfrak k_p(F;x,y)\pmod p.
\]
Multiplication by $p^e$ proves \eqref{eq:odd-exponent-digit},
even coefficientwise in $y$.

The correction vanishes whenever $\mathfrak k_p=0$ or $r>a$.
Indeed $P_j^*(x)\equiv\binom aj\binom{a+j}j\equiv0\pmod p$
for $a<j<p$, and $\mathfrak e_{j-1,r-1}=0$ for $j<r$.
For $r=a\ge1$ only $j=a$ remains, giving
\[
 \mathsf E_{p,a}(x)\equiv
 \frac{1}{a^2((a-1)!)^2}\binom{2a}a\not\equiv0\pmod p
\]
because $2a\le p-1$.

At $e=5$, the truncation is exactly the right side of
Theorem~\ref{thm:kernel-five-full}. Indeed $1+2i<5$ and $2+2i<5$ both
allow $i=0,1$, while $4+2i+2j<5$ forces $i=j=0$. Use
$1+p\mathsf O_{p,0}+p^2\mathsf E_{p,1}=\mathfrak H_p$,
$\mathsf O_{p,0}=\Upsilon_p$ and
$\mathsf O_{p,1}=\Upsilon_p^{(2)}$.
For $F=1$ and $x=y=\xi(-1/d)$, $d=3,4,6$, $p>3$,
choose $0\le s\le h$ with $1-2/d\equiv\pm2s\pmod p$.
As $1-2/d$ is a unit, $s>0$, and $x\equiv X_s\pmod p$.
Thus $\mathfrak k_p(1;x,x)=K_{0,s}\bmod p=0$ and the same
kernel formula holds modulo $p^6$.
This gain concerns the polynomial kernel. Replacing it by a numerical
Bernoulli or Euler expression modulo $p^5$ need not preserve that digit.
At $x=y=X_0$ one has $K_{0,0}=1$, so the term can be necessary.
For instance at $p=5$ we have $a=2$ and $\mathsf E_{5,2}(X_0)
\equiv6/4\equiv4\pmod5$. The values of $v_n(X_0)$ for $0\le n\le4$
are $1,1/2,11/32,17/64,1787/8192$ by \eqref{eq:vrec}.
Squaring, multiplying by $1,3,5,7,9$ and reducing modulo $5^6=15625$ gives
\[
 \M_{5,0}(X_0)\equiv 1+3907+1145+6413+4789
 =16255\equiv630\pmod{5^6}.
\]
To check the truncation, take
$P_0^*(X_0)=1$ and $(P_0^*)'(X_0)=0$. For $1\le j\le5$ put
$c_j=-(2j-1)^2/4$. Differentiating the Newton product gives
\begin{align*}
 j^2P_j^*(X_0)&=c_jP_{j-1}^*(X_0),\\
 j^2(P_j^*)'(X_0)&=c_j(P_{j-1}^*)'(X_0)+P_{j-1}^*(X_0)/2 .
\end{align*}
Use $G_5=25P_5^*$ before reduction. Substitution in $A'B-AB'$
at $X_0$ gives
\begin{align*}
 \mathcal B(G_5,\mathfrak H_5)(X_0,X_0)
 &=52048041539/77309411328\equiv2063\pmod{5^5},\\
 \mathcal B(1,\Upsilon_5)(X_0,X_0)
 &=171415/221184\equiv10\pmod{25},\\
 \mathcal B(G_5,\Upsilon_5^{(2)})(X_0,X_0)
 &=-1583076097/77309411328\equiv1\pmod{25}.
\end{align*}
Since $b_5=252$, the truncated residue is
$5\cdot252\cdot2063+5^4(2\cdot10+252)\equiv3755\pmod{5^6}$.
Restoring the omitted term gives $3755+4\cdot5^5\equiv630\pmod{5^6}$.

\begin{proposition}[The remaining prime in the bilinear moment and its period]
\label{prop:dyadic-two-nodes}
For $p=2$, write $\Z_2$ for the dyadic integers, and normalize
$\operatorname{ord}_2(2)=1$, $\operatorname{ord}_2(0)=+\infty$.
For $x,y\in\Z_2$, $F\in\Z_2[Z]$, and integers $e\ge1$, $m\ge0$,
\begin{align*}
 \sum_{n=0}^{1}(2n+1)F((2n+1)^2)v_n(x)v_n(y)
     &=F(1)+3xy F(9),\\
 \M_{2,m}(x,y)&=1+3xy\,9^m.
\end{align*}
A prescribed pair $(f_0,f_1)\in\Z_2^2$ is the value pair
$(F(1),F(9))$ exactly when $f_1-f_0\in8\Z_2$.
The sequence of monomial moments modulo $2^e$ is periodic from $m=0$.
Its least period is one if $xy=0$ and otherwise equals
$2^{\max(0,e-3-\operatorname{ord}_2(xy))}$.
\end{proposition}
\begin{proof}
Only $v_0(x)=1$ and $v_1(x)=x$ occur. Substitution gives the two
identities, the second by setting $F(Z)=Z^m$.
The polynomial difference $F(9)-F(1)$ is divisible by $9-1=8$.
Conversely the polynomial $f_0+(f_1-f_0)(Z-1)/8$ is integral under
the stated condition and has the two required values.
A shift $T\ge1$ changes the monomial moment by $3xy\,9^m(9^T-1)$.
If $xy=0$ every shift works. Otherwise write $T=2^aT_0$ with $T_0$
odd. Since $9^{T_0}-1=8\sum_{j=0}^{T_0-1}9^j$ and the sum is odd,
$\operatorname{ord}_2(9^{T_0}-1)=3$. By successive factorizations,
\[
 9^T-1=(9^{T_0}-1)\prod_{j=0}^{a-1}(9^{2^jT_0}+1).
\]
Each factor in the product is $2$ modulo $8$, hence of valuation one.
As $3$ and $9^m$ are units, the valuation of the shift difference
is $\operatorname{ord}_2(xy)+3+a$. Thus the shift works for all $m$
exactly when $a\ge\max(0,e-3-\operatorname{ord}_2(xy))$.
Taking $T_0=1$ and the smallest such $a$ gives the least period.
\end{proof}

\subsection{The remaining first moments of Sun's Remark 4.3}
The positive half-integral case follows from \eqref{eq:M1plusHalf}.
The following two results supply the four fifth-power evaluations
in the same remark.

\begin{corollary}[The three ordinary fifth digits of Sun's Remark~4.3]
\label{cor:sun-remark-ordinary}
With the Euler numbers $E_j$ of Section~\ref{sec:setting}, for every prime $p>3$,
\begin{align*}
 \Mom_{1,p}(-1/3)&\equiv \chiThree(p)p^2
 -\tfrac53p^4 B_{p-2}(1/3),\\
 \Mom_{1,p}(-1/4)&\equiv \chiFour(p)p^2-10p^4 E_{p-3},\\
 \Mom_{1,p}(-1/6)&\equiv \chiThree(p)p^2
 -\tfrac{65}{12}p^4 B_{p-2}(1/3)\pmod{p^5}.
\end{align*}
These are the three ordinary first moments conjectured in
\cite[Remark~4.3, p.~26]{Sun2026}.
\end{corollary}

\begin{proof}
Take $d\in\{3,4,6\}$, $t=-1/d$, $r\in\{0,\ldots,p-1\}$ with
$r\equiv t\pmod p$, and put $q=(t-r)/p$.
Since $dr+1=\ell p$ with $1\le\ell<d$ and $\ell p\equiv1\pmod d$,
we have $q=-\ell/d$. For each of $3,4,6$ the only invertible classes
modulo $d$ are $1,-1$, both their own inverses. Hence $\ell=1$
when $p\equiv1\pmod d$ and $\ell=d-1$ when $p\equiv-1\pmod d$.
In the first case $2q+1=1-2/d$, in the second $2q+1=2/d-1$.
Both give $q(q+1)=-(d-1)/d^2$.
Thus, with $w=2t+1=(d-2)/d$,
\[
 \frac{2q+1}{w}=
 \begin{cases}1,&p\equiv1\pmod d,\\-1,&p\equiv-1\pmod d,\end{cases}
 \qquad
 1+2q(q+1)=\frac{d^2-2d+2}{d^2}.
\]
The sign is $\chiThree(p)$ for $d=3,6$ and $\chiFour(p)$ for $d=4$.
For $d=6$ the sign is determined by the class modulo $3$,
as $p$ is odd. The numbers $d$ and $d-2$ have no prime divisors
above $3$, so $w$ is a unit. Denote the sign by $\varepsilon_d$.
Substitution into \eqref{eq:ordinary-first-five} gives
\[
 \Mom_{1,p}(-1/d)\equiv
 \varepsilon_d p^2-
 \frac{2p^4(d^2-2d+2)}{d(d-2)}H_r^{(2)}\pmod{p^5}.
\]
It suffices to compute $H_r^{(2)}$ modulo $p$ because its multiplier
lies in $p^4\Zp$.

Let $k=p-2$, an odd integer at least three. The coefficients of
$B_k(X)$ are $p$-integral: the recursion defining the Bernoulli numbers
determines $B_i$ from the earlier numbers by division by $i+1$, a unit
for $0\le i\le k$ (with $B_0=1$). To see both Bernoulli identities used here, subtract the series at
$y$ from the series at $y+1$, then replace $u$ by $-u$ in the series at $y$.
The two generating functions become $ue^{yu}$ and
$(-u)e^{-yu}/(e^{-u}-1)=ue^{(1-y)u}/(e^u-1)$, respectively. Taking
coefficients gives $B_k(y+1)-B_k(y)=ky^{k-1}$ and
$B_k(1-y)=(-1)^kB_k(y)=-B_k(y)$.
The first identity at $y=0$ and the second give $B_k(1)=B_k(0)=0$.
Since $r+1\equiv1-1/d\pmod p$, reduction of $B_k(r+1)$ gives
$B_k(1-1/d)=-B_k(1/d)$. For each $1\le j\le r<p$,
$j^{-2}\equiv j^{p-3}=j^{k-1}\pmod p$. Consequently Fermat's theorem and telescoping give
\[
 H_r^{(2)}\equiv\sum_{j=1}^r j^{p-3}
 =\frac{B_k(r+1)-B_k(1)}{k}
 \equiv\frac{-B_k(1/d)}{-2}
 =\tfrac12 B_k(1/d)\pmod p.
\]
Substituting in \eqref{eq:ordinary-first-five}, the coefficient of
$p^4$ is therefore congruent to
$-(d^2-2d+2)B_k(1/d)/(d(d-2))$ modulo $p$.

The numerical multipliers are
\[
 -\frac{9-6+2}{3\cdot1}=-\frac53,\qquad
 -\frac{16-8+2}{4\cdot2}=-\frac54,\qquad
 -\frac{36-12+2}{6\cdot4}=-\frac{13}{12}.
\]
The first gives the $d=3$ clause. For $d=6$,
the generating function gives the duplication identity
$B_k(y)+B_k(y+1/2)=2^{1-k}B_k(2y)$:
on adding the series its generating function is
$ue^{yu}/(e^{u/2}-1)$. Taking $y=1/6$ and using
$B_k(2/3)=-B_k(1/3)$ gives
$B_k(1/6)=(1+2^{1-k})B_k(1/3)\equiv5B_k(1/3)\pmod p$.
Here $2^{1-k}=2^{3-p}=4/2^{p-1}\equiv4\pmod p$, so the
multiplier of $B_k(1/3)$ becomes $-13\cdot5/12=-65/12$.

For $d=4$ subtract the Bernoulli generating functions at $3/4$ and $1/4$:
\[
 \sum_{j\ge0}\bigl(B_j(3/4)-B_j(1/4)\bigr)\frac{u^j}{j!}
 =\frac{u(e^{3u/4}-e^{u/4})}{e^u-1}
 =\frac{u}{e^{u/4}+e^{-u/4}}
 =\frac u2\sum_{j\ge0}E_j\frac{(u/4)^j}{j!}.
\]
At the odd index $k$, reflection makes the left coefficient
$-2B_k(1/4)/k!$. The right coefficient is
$E_{k-1}/(2\cdot4^{k-1}(k-1)!)$. Multiplication by $-k!/2$ gives
$B_k(1/4)=-k4^{-k}E_{k-1}\equiv8E_{p-3}\pmod p$ since
$k\equiv-2$ and $4^{-k}\equiv4\pmod p$. The prefactor $-5/4$ gives
$-10E_{p-3}$, proving the middle line.
\end{proof}

For comparison with the original normalization, denote Sun's sequence
$U_j$ by $U_j^{\mathrm{Sun}}$ here, to distinguish it from the functions
of Section~\ref{sec:rational-towers}. Its defining recurrence
\cite{SunEulerSequence} is
\[
 U_0^{\mathrm{Sun}}=1,\qquad
 U_j^{\mathrm{Sun}}=-2\sum_{i=1}^{\lfloor j/2\rfloor}
       \binom j{2i}U_{j-2i}^{\mathrm{Sun}}\qquad(j\ge1).
\]
Indeed the two terms involving Bernoulli polynomials in the corollary
are exactly the corrections $-10p^4 U_{p-3}^{\mathrm{Sun}}$ and
$-(65/2)p^4 U_{p-3}^{\mathrm{Sun}}$ modulo $p^5$ in
\cite[Remark~4.3]{Sun2026}. To prove this, multiply the exponential
generating series of the recurrence by
$e^u+e^{-u}-1=1+2\sum_{i\ge1}u^{2i}/(2i)!$. For $j\ge1$ the coefficient
of $u^j/j!$ in this product is
$U_j^{\mathrm{Sun}}+2\sum_{i=1}^{\lfloor j/2\rfloor}
\binom j{2i}U_{j-2i}^{\mathrm{Sun}}=0$. Its constant term is $1$.
Using $(z+1)(z^2-z+1)=z^3+1$ with $z=e^u$ and then
$1/(w+1)=1/(w-1)-2/(w^2-1)$ with $w=e^{3u}$ gives
\begin{align*}
 \sum_{j\ge0}U_j^{\mathrm{Sun}}\frac{u^j}{j!}
 &=\frac{1}{e^u+e^{-u}-1}
   =\frac{e^u+e^{2u}}{e^{3u}+1}\\
 &=\frac{e^u+e^{2u}}{e^{3u}-1}
    -2\frac{e^u+e^{2u}}{e^{6u}-1}.
\end{align*}
In the last line the two principal parts are $2/(3u)$ and $-4/(6u)$.
For $a\ne0$ and $j\ge0$, the generating function gives
\[
 j![u^j]\frac{e^{bu}}{e^{au}-1}
 =\frac{j!}{a}[u^{j+1}]\sum_{i\ge0}B_i(b/a)\frac{(au)^i}{i!}
 =\frac{a^j}{j+1}B_{j+1}(b/a).
\]
For even $j\ge2$ put $k=j+1$. Comparing the coefficients of $u^j/j!$
and using the reflection and duplication identities just proved gives
\begin{align*}
 U_j^{\mathrm{Sun}}
 &=\frac{3^j}{k}\bigl(B_k(1/3)+B_k(2/3)\bigr)
 -\frac{2\cdot6^j}{k}\bigl(B_k(1/6)+B_k(1/3)\bigr)\\
 &=-\frac{2\cdot6^j}{k}(2+2^{-j})B_k(1/3)
 =-\frac{2\cdot3^j(2^{j+1}+1)}{j+1}B_{j+1}(1/3).
\end{align*}
At $j=p-3$ we have $3^j\equiv1/9$, $2^{j+1}\equiv1/2$ and
$j+1\equiv-2\pmod p$. The coefficient of $B_{p-2}(1/3)$ reduces to
$-2(1/9)(1/2+1)/(-2)=1/6$. Thus
\[
 U_{p-3}^{\mathrm{Sun}}\equiv\frac16 B_{p-2}(1/3)\pmod p .
\]
Multiplication by $-10p^4$ and $-(65/2)p^4$, respectively, yields
the two asserted corrections.

\begin{corollary}[The negative half-integral clause of Sun's Remark 4.3]
\label{cor:negative-half-bernoulli}
For every prime $p>3$,
\[
 \Mom_{1,p}(-1/2)\equiv p-\frac73p^4B_{p-3}\pmod{p^5}.
\]
\end{corollary}
\begin{proof}
With $X_0=1/2$ put $u_n=v_n(X_0)$, $u'_n=v_n'(X_0)$,
$B=B_{p-3}$, and $b_p=\binom{2p}{p}$. Formula~\eqref{eq:singularCD}
gives the exact identity
$\Mom_{1,p}(-1/2)=p^3(u_{p-1}u'_p-u_pu'_{p-1})$.

\emph{Separate the term with a nonunit denominator.}
For $n=p-1,p$ put $W_{p,n}(X)=\sum_{j=0}^{p-1}\mathfrak a_j(n)P_j^*(X)$.
Then $v_{p-1}=W_{p,p-1}$ and $v_p=W_{p,p}+b_pP_p^*$, since
$\mathfrak a_p(p)=\binom pp\binom{2p}p=b_p$.
The first step of Proposition~\ref{prop:mao-independent} below proves
\eqref{eq:lower-derivatives} directly from the Newton products,
independently of this corollary. The lower coefficients are
$(-1)^jp/j$ and $-(-1)^jp/j$ modulo $p^2$ for $1\le j<p$.
The constant term in the Newton basis has zero derivative. Thus, for
$\Upsilon_p(X)=\sum_{j=1}^{p-1}(-1)^jP_j^*(X)/j$, the two derivatives
of the lower sums at $X_0$ are congruent to $p\Upsilon_p'(X_0)$ and
$-p\Upsilon_p'(X_0)$ modulo $p^2$. Both vanish at this precision
because $\Upsilon_p'(X_0)\in p\Zp$. Only the derivative of the last
term of $v_p$ remains. To evaluate it, put $\Omega_p=\sum_{i=1}^p(2i-1)^{-2}$ as in \eqref{eq:deltaProduct}. The Newton product gives
\begin{align*}
 P_p^*(X_0)
 &=\frac{(-1)^p}{4^p(p!)^2}\left(\prod_{i=1}^p(2i-1)\right)^2
 =-\frac{b_p^2}{16^p},\\
 \frac{(P_p^*)'(X_0)}{P_p^*(X_0)}
 &=\sum_{i=1}^p\frac{2}{2X_0-1-(2i-1)^2}=-2\Omega_p .
\end{align*}
Here $\prod_{i=1}^p(2i-1)=(2p)!/(2^p p!)$. Multiplying the value by its Newton coefficient $\mathfrak a_p(p)=b_p$ gives $-b_p^3/16^p$; multiplying once more by the logarithmic derivative gives the contribution to $u'_p$. Therefore
\[
 u'_{p-1}\equiv0,\qquad
 u'_p-2b_p^3\Omega_p/16^p\equiv0\pmod{p^2}.
\]
The two terms in the second congruence lie in $\mathbb Q_p$ and their difference belongs to $p^2\Zp$. Both $u_p$ and $u_{p-1}$ are integral: for $j<p$ all Newton denominators $(j!)^2$ are units, and the additional $j=p$ value $-b_p^3/16^p$ is integral as well. In the identity for
$\Mom_{1,p}(-1/2)/p$, each derivative is multiplied by $p^2$,
so both discarded derivative errors contribute multiples of $p^4$.
The surviving product is $2b_p^3u_{p-1}p^2\Omega_p/16^p$;
rewriting $2/16^p=1/(8\cdot16^{p-1})$ gives
\begin{equation}\label{eq:half-five-product}
 \frac{\Mom_{1,p}(-1/2)}p
 \equiv \left(\frac{b_p}{2}\right)^3
 \frac{16^{p-1}u_{p-1}}{256^{p-1}}\,p^2\Omega_p\pmod{p^4}.
\end{equation}

\emph{The three factors at precision $p^4$.}
The odd nodes other than $p$ are $p-2j,p+2j$ for $1\le j\le h$.
Write $S$ for the sum of their inverse squares. Since $2j$ is a unit,
$(1\pm y)^{-2}\equiv1\mp2y\pmod{p^2}$ at $y=p/(2j)$. This gives
\begin{align*}
 (p-2j)^{-2}+(p+2j)^{-2}
 &\equiv \frac{1}{4j^2}\bigl(1+p/j+1-p/j\bigr)
 =\frac{1}{2j^2}\pmod{p^2},\\
 S&\equiv\tfrac12 H_h^{(2)}
 \equiv\tfrac76pB\pmod{p^2},\\
 p^2\Omega_p&=p^2(p^{-2}+S)\equiv1+\tfrac76p^3B\pmod{p^4},
\end{align*}
where the second line uses \eqref{eq:mao-harmonic}.
By \eqref{eq:mao-binomial} and Mao's first congruence
\cite[Theorem~1.1]{Mao2021}, proved here in
Proposition~\ref{prop:mao-independent}, the other factors satisfy
\begin{align*}
 (b_p/2)^3&\equiv(1-\tfrac23p^3B)^3
          \equiv1-3\cdot\tfrac23p^3B=1-2p^3B\pmod{p^4},\\
 \frac{16^{p-1}u_{p-1}}{256^{p-1}}
 &\equiv 1-\frac{3p^3B}{2\cdot256^{p-1}}
 \equiv 1-\tfrac32p^3B\pmod{p^4}.
\end{align*}
Indeed $256^{p-1}\equiv1\pmod p$, so its reciprocal may be replaced
by $1$ in the correction of order three. In the cube and in the
product of the three factors, every product of two corrections
belongs to $p^6\Zp$. Therefore \eqref{eq:half-five-product} gives
\[
 \frac{\Mom_{1,p}(-1/2)}p
 \equiv 1+\frac{-12-9+7}{6}p^3B
 =1-\tfrac73p^3B\pmod{p^4}.
\]
Multiplication by $p$ carries the error into $p^5\Zp$.
\end{proof}

\smallskip
\phantomsection\label{par:extra-half}
\noindent\textit{An extra digit for the three half-integral cubic and quintic cases.}
For every prime $p>3$, write $B=B_{p-3}$. We use
$u_n=v_n(1/2)$, $w_n=v_n(5/2)$ and $u_{-1}=0$ as in \eqref{eq:uw}. Then
\begin{align*}
 \Mom_{3,p}(-1/2)&\equiv-\frac p2+p^4\left(1+\frac76 B\right),\\
 \Mom_{5,p}(-1/2)&\equiv\frac{19p}{32}
              -p^4\left(\frac{41}{16}+\frac{133}{96}B\right),\\
 \Mom_{5,p}(1/2)&\equiv\frac p{64}
              -p^4\left(\frac{947}{32}+\frac7{192}B\right)\pmod{p^5}.
\end{align*}
For the first two lines sum \eqref{eq:tel3minus} and \eqref{eq:tel5minus}.
Both lower boundary terms vanish since their coefficients contain
$n^4$. By \eqref{eq:uendpoints}, $u_{p-1}\equiv1$ and
$u_p\equiv1/2\pmod p$. After removing $p^4$ from
\eqref{eq:F3minus} and \eqref{eq:F5minus} the coefficients are integral, and
\begin{align*}
 F_p^{3,-}/p^4&=2p^2(u_p^2+u_{p-1}^2)-2(2p^2-1)u_pu_{p-1}
 \equiv 2\cdot\tfrac12=1\pmod p,\\
 8F_p^{5,-}/p^4&=p^2(8p^2-8p-17)u_p^2+p^2(8p^2+8p-17)u_{p-1}^2\\
 &\qquad -(16p^4-74p^2+41)u_pu_{p-1}
 \equiv-41/2\pmod p .
\end{align*}
Multiply by $p^4$ and divide the second formula by the unit $8$.
Substituting Corollary~\ref{cor:negative-half-bernoulli} gives
\begin{align*}
 \Mom_{3,p}(-1/2)
 &=F_p^{3,-}-\tfrac12\Mom_{1,p}(-1/2)\\
 &\equiv p^4-\tfrac12(p-\tfrac73p^4B)
 =-\tfrac p2+p^4(1+\tfrac76 B)\pmod{p^5},\\
 \Mom_{5,p}(-1/2)
 &=F_p^{5,-}+\tfrac{19}{32}\Mom_{1,p}(-1/2)\\
 &\equiv-\tfrac{41}{16}p^4+\tfrac{19}{32}(p-\tfrac73p^4B)
 =\tfrac{19p}{32}-p^4(\tfrac{41}{16}+\tfrac{133}{96}B)\pmod{p^5}.
\end{align*}

For the positive half-integral quintic we give a further telescoping
identity. Define polynomials $P,R$ by
\begin{align*}
 48P(n)&=12288n^6+12288n^5-18944n^4-23552n^3
                      +5768n^2+15224n+7039,\\
 48R(n)&=-24576n^8+50176n^6-36624n^4+4522n^2-2841
\end{align*}
and let $F_n^{5,+}=n^6P(n)u_n^2+n^4R(n)u_nu_{n-1}+n^6P(-n)u_{n-1}^2$.
As in Lemma~\ref{lem:telescopers}, put $q=2n+1$, $L=q(q^2+1)/4$,
$g_n=q(q^2-q+1)$, $P_+=P(n+1)$ and $R_+=R(n+1)$.
Substituting $(n+1)^3u_{n+1}=Lu_n-n^3u_{n-1}$ into the shifted form gives
\begin{align*}
 F_{n+1}^{5,+}
 &=P_+(Lu_n-n^3u_{n-1})^2+(n+1)R_+(Lu_n-n^3u_{n-1})u_n\\
 &\quad +(n+1)^6P(-n-1)u_n^2 .
\end{align*}
To compute the three coefficients of the difference, use the polynomials
$A^{+}(q)=48P((q+1)/2)$ and $D^{+}(q)=96(q+1)R((q+1)/2)$.
Thus $48P(-n)=A^{+}(-q)$ and $192nR(n)=-D^{+}(-q)$, the last equality
using $R(-n)=R(n)$. Each monomial $c n^i$ of $48P$ contributes
$c\,2^{-i}\binom{i}{k}$ at $q^k$ in $A^{+}$.
For a monomial of $48R$ the corresponding contribution to $D^{+}$ is
$c\,2^{1-i}\binom{i+1}{k}$. Adding these coefficients gives
\begin{align*}
 A^{+}(q)&=192q^6+1536q^5+3616q^4-7774q^2+12541,\\
 D^{+}(q)&=-192q^9-1728q^8-5344q^7-5152q^6+4158q^5+7798q^4\\
     &\qquad-4767q^3-12981q^2-12541q-6623 .
\end{align*}
In $A^{+}(q)-A^{+}(-q)$ only $2\cdot1536q^5$ remains. In $8LA^{+}(q)$
the odd part is $384q^9+7616q^7-8316q^5+9534q^3+25082q$,
and the even part is $3072(q^8+q^6)$. Adding $D^{+}(q)-D^{+}(-q)$
leaves $-3072q^7$ in the odd part. Consequently
\begin{align*}
 P_+-P(-n)&=(A^{+}(q)-A^{+}(-q))/48=64q^5,\\
 2P_+L+(n+1)R_++nR(n)
 &=\bigl(8LA^{+}(q)+D^{+}(q)-D^{+}(-q)\bigr)/192\\
 &=16(q^8-q^7+q^6)=16q^5g_n .
\end{align*}
For the coefficient of $u_n^2$ write
\[
 I=P_+L^2+(n+1)R_+L,\qquad
 J=(n+1)^6P(-n-1)-n^6P(n).
\]
The arguments in $A^{+}$ giving $48P(-n-1)$ and $48P(n)$ are
$-q-2$ and $q-2$, respectively. Hence
\begin{align*}
 768I&=(q^3+q)^2 A^{+}(q)+(q^3+q)D^{+}(q),\\
 768J&=\bigl((q+1)^6 A^{+}(-q-2)-(q-1)^6 A^{+}(q-2)\bigr)/4.
\end{align*}
The second line is odd. The even part of the first line is
$-1536(q^{10}+q^8)$, from the odd part of $D^{+}$ and the even part of $A^{+}$.
For the odd coefficients put $A^{+}_i=[q^i]A^{+}(q)$ and $D^{+}_i=[q^i]D^{+}(q)$.
Set both coefficients to zero outside their degree ranges.
The first line contributes
$A^{+}_{k-6}+2A^{+}_{k-4}+A^{+}_{k-2}+D^{+}_{k-3}+D^{+}_{k-1}$ at degree $k$.
For odd $k$ the second contributes
$\tfrac12\sum_{i=0}^6 A^{+}_i(-1)^i\sum_{a=0}^{\min(i,k)}
\binom ia2^{i-a}\binom6{k-a}$, by expanding $(q+1)^6(-q-2)^i$.
This gives
\[
 \begin{array}{c|rrrrrr}
 k&11&9&7&5&3&1\\ \hline
 {}[q^k]768I&-192&-3808&4182&-5183&-19604&-6623\\
 {}[q^k]768J&960&6112&-3414&5183&19604&6611\\ \hline
 {}[q^k]768(I+J)&768&2304&768&0&0&-12
 \end{array}
\]
and therefore
\[
 I+J=q^{11}-2q^{10}+3q^9-2q^8+q^7-q/64
 =q^5g_n^2-q/64 .
\]
Multiplying the two coefficients involving $P_+-P(-n)$ and $R_+$ by $n^6u_{n-1}^2$ and
$-n^3u_nu_{n-1}$, respectively, and $I+J$ by $u_n^2$ gives
\[
 F_{n+1}^{5,+}-F_n^{5,+}
 =q^5(g_nu_n-8n^3u_{n-1})^2-\tfrac q{64}u_n^2
 =q^5 w_n^2-\tfrac q{64}u_n^2
\]
by \eqref{eq:contig}. Since $F_0^{5,+}=0$, summation yields
$\Mom_{5,p}(1/2)=\Mom_{1,p}(-1/2)/64+F_p^{5,+}$.
The two pure squares in $F_p^{5,+}$ vanish modulo $p^5$ because
their factors are divisible by $p^6$. As $48$ is a unit and
$R(p)\equiv R(0)=-2841/48=-947/16\pmod p$, we get
\begin{align*}
 F_p^{5,+}&\equiv p^4(-947/16)(1/2)=-947p^4/32\pmod{p^5},\\
 \Mom_{5,p}(1/2)&\equiv(p-\tfrac73p^4B)/64-947p^4/32\\
 &=p/64-p^4(947/32+7B/192)\pmod{p^5}.
\end{align*}

\smallskip
\noindent\textit{The first moments at $p=3$.}\phantomsection\label{par:first-three}
The parameters $1/2,-1/2,-1/4$ are the three from Sun's remark that
belong to $\mathbb Z_3$. Put $X=\xi(t)$. The recurrence at $n=1$ gives
$8v_2(X)=3(2+X)X-1$. The three terms in the moment are
$1,3X^2,5v_2(X)^2$. Their numerators over the indicated common
denominators give
\[
 \begin{array}{c|ccc|c}
 t&X&8v_2(X)&v_2(X)&\Mom_{1,3}(t)\\ \hline
 1/2&5/2&135/4-1&131/32&(1024+19200+85805)/1024\\
 -1/2&1/2&15/4-1&11/32&(1024+768+605)/1024\\
 -1/4&5/8&315/64-1&251/512&(262144+307200+315005)/262144
 \end{array}
\]
Thus the numerators are $106029,2397,884349$, respectively.
The proposed right sides at $p=3$ are
$-2\cdot3^4+19\cdot3^6=13689$, $3-(7/3)3^4B_0=-186$ and
$-3^2-10\cdot3^4 E_0=-819$, since $B_0=E_0=1$ and $\chiFour(3)=-1$.
Subtracting gives respectively
\[
 -\frac{3^7\cdot6361}{1024},\qquad
 \frac{3^4\cdot2381}{1024},\qquad
 \frac{3^4\cdot2661485}{262144}.
\]
The three displayed quotients after removal of the indicated powers
are $3$-adic units. Hence the positive half-integral clause extends
to $p=3$ at its full seventh-power precision, whereas the other two
have fourth-power precision there.

\begin{corollary}[The fifth digit on the central parameter disk]
\label{cor:central-bilinear-fifth}
Let $p$ be an odd prime, and let $z_1,z_2$ be independent
indeterminates. For $p>3$ the following congruence holds in $\Zp[z_1,z_2]$:
\[
 \M_{p,0}(X_0+p^2z_1,X_0+p^2z_2)
 \equiv p-\frac{7}{3}p^4(1+z_1+z_2)B_{p-3}\pmod{p^5}.
\]
For $p=3$ the corresponding polynomial is
$\M_{3,0}(X_0+9z_1,X_0+9z_2)\equiv219-27(z_1+z_2)\pmod{243}$.
In particular, for $p>3$ and $\eta\in\Zp$,
\[
 \Mom_{1,p}(-1/2+p\eta)
 \equiv p-\frac{7}{3}p^4(1+4\eta^2)B_{p-3}\pmod{p^5}.
\]
Together with \eqref{eq:ordinary-first-five}, this gives the fifth digit
of the first moment for every $t\in\Zp$ when $p>3$. For $p>3$, on the displayed bilinear disk the moment is congruent to $p$ modulo $p^5$ everywhere
if $7B_{p-3}\in p\Zp$. Otherwise its locus is exactly
$z_1+z_2\equiv-1\pmod p$. For $p=3$ its locus is $z_1+z_2\equiv8\pmod9$.
\end{corollary}
\begin{proof}
Put $N(X,Y)=\M_{p,0}(X,Y)/p$. This is a symmetric polynomial over
$\Zp$. Indeed, in the two-variable version of the reflection argument
of Lemma~\ref{lem:lift}, the summands indexed by $n$ and $p-1-n$
cancel modulo $p$, since their weights are opposite modulo $p$ and the squares
of these weights agree modulo $p$ in
\eqref{eq:universal}; the middle summand has weight $p$.
Write $N_0(X)=N(X,X)$. Symmetry and the polynomial chain rule give
$\partial_X N(X_0,X_0)=\partial_Y N(X_0,X_0)=N_0'(X_0)/2$.
To see the precision coefficientwise, write $N(X,Y)=\sum c_{ab}X^aY^b$.
For every pair $i,j\ge0$ the translated coefficient is
\[
 [z_1^iz_2^j]N(X_0+p^2z_1,X_0+p^2z_2)
 =p^{2(i+j)}\!\sum_{a\ge i,\,b\ge j}c_{ab}
 \binom ai\binom bj X_0^{a+b-i-j}.
\]
The inner sum is integral since $2$ is a unit and every $c_{ab}\in\Zp$.
All terms of total degree at least two in the expansion of
$N(X_0+p^2z_1,X_0+p^2z_2)$ are divisible coefficientwise by $p^4$.
Multiplication by $p$ therefore gives, for every odd prime,
\[
 \M_{p,0}(X_0+p^2z_1,X_0+p^2z_2)
 \equiv \M_{p,0}(X_0)+\frac{p^3}{2}N_0'(X_0)(z_1+z_2)\pmod{p^5}.
\]
For $p>3$, put $S=\sum_{0\le n<p,\,n\ne h}(2n+1)^{-2}$.
The derivative calculation in the proof of Theorem~\ref{thm:ramified-fourth}
and the paired sums in Corollary~\ref{cor:negative-half-bernoulli} give
\[
 N_0'(X_0)\equiv p a_p=-4S
 \equiv-4\cdot\tfrac12 H_h^{(2)}
 \equiv-\tfrac{14}{3}pB_{p-3}\pmod{p^2}.
\]
Thus $(p^3/2)N_0'(X_0)\equiv-(7/3)p^4B_{p-3}\pmod{p^5}$.
Adding the constant $p-(7/3)p^4 B_{p-3}$ from the same corollary proves the first
formula. Since $\xi(-1/2+p\eta)=X_0+2p^2\eta^2$, the diagonal formula follows
by taking $z_1=z_2=2\eta^2$. The ordinary formula applies on every other
parameter class, where $2t+1$ is a unit. The criterion for the moment
to equal $p$ modulo $p^5$ follows by division of its difference from
$p$ by $p^4$ and reduction modulo $p$. The resulting equation is
$7B_{p-3}(1+z_1+z_2)=0$ in $\Fp$ after multiplication by $-3$.
If $7B_{p-3}$ vanishes, all pairs solve it. Otherwise multiplication
by its inverse gives $z_1+z_2=-1$ in $\Fp$.

When $p=3$, the recurrence gives $v_2(X)=(3X^2+6X-1)/8$, so that
$v_2(X_0)=11/32$ and $v_2'(X_0)=9/8$. The three summands give
\begin{gather*}
 \M_{3,0}(X_0)=1+3/4+5(11/32)^2=2397/1024,\\
 \partial_X\M_{3,0}(X_0,X_0)=3/2+5(9/8)(11/32)=879/256.
\end{gather*}
The numerator differences are
$2397-219\cdot1024=-913\cdot243$ and
$9\cdot879-216\cdot256=-195\cdot243$. The denominators are units.
Modulo $243$ the constant is $219$ and nine times the displayed
partial derivative is $216\equiv-27$. Substitution into the same
polynomial expansion gives the formula for $p=3$. In particular $219-27(z_1+z_2)\equiv3\pmod{243}$ is equivalent after division by $27$ to $8-(z_1+z_2)\equiv0\pmod9$.
\end{proof}

The precision in the diagonal formula cannot be raised uniformly with
the same right-hand side. For $p=5$ and $\eta=1$, the parameter is $9/2$
and $\xi(9/2)=101/2$. Modulo $5^6=15625$, recurrence \eqref{eq:vrec}
starts at $v_0=1$, $v_1=101/2\equiv7863$. Here $2\cdot7863=15625+101$.
Abbreviate $v_n=v_n(101/2)$ and put
$r_n=(2n+1)(n(n+1)+7863)v_n-n^3v_{n-1}$ modulo $15625$.
Each divisor $(n+1)^3$ for $1\le n\le3$ is a unit. Successive
multiplication by its inverse gives
\[
 \begin{array}{c|rrr}
 n&r_n&(n+1)^{-3}&v_{n+1}\\ \hline
 1&11859&13672&11248\\
 2&5281&9838&1353\\
 3&14804&1709&3161
 \end{array}
\]
The weighted squares therefore sum to
\begin{align*}
 1+3\cdot7863^2+5\cdot11248^2+7\cdot1353^2+9\cdot3161^2
 &\equiv 1+11557+9395+1763+5414\\
 &=28130\equiv12505\pmod{15625}.
\end{align*}
Since $1+4\eta^2=5$ and $B_2=1/6$, the proposed right-hand side is
$5-7\cdot5^5/18\equiv3130\pmod{15625}$. Indeed
$18\cdot3130-(18\cdot5-7\cdot5^5)=5\cdot15625$.
The difference is $9375=3\cdot5^5$.

\appendix

\section{First counterexamples}\label{sec:appendix}
Table~\ref{tab:first} gives the first prime in Sun's range for the parity family when $2\le m\le5$. In each row $\xi(a)=2a(a+1)+1$ is the integer representative at which the sum was evaluated. The constant $K$ is the entry $K_{m,s}$ of \eqref{eq:rational-table} for the class $X_s$ of $\xi(a)$, so that $\M_{p,m}(\xi(a))\equiv pK\pmod{p^2}$.

\begin{table}[htbp]\caption{First counterexamples in the two parity families.}\label{tab:first}
\centering\small
\begin{tabular}{@{}r r r r r r r@{}}
\toprule
$m$ & $K$ & $p$ & class of $x$ & $a$ & $\xi(a)$ & $\M_{p,m}(\xi(a))\bmod p^2$\\
\midrule
2 & $1/64$ & 11 & $5/2$ & 4 & 41 & 55\\
3 & $-11/128$ & 13 & $5/2$ & 5 & 61 & 156\\
4 & $729/16384$ & 17 & $17/2$ & 6 & 85 & 153\\
5 & $-32805/32768$ & 23 & $17/2$ & 9 & 181 & 23\\
\bottomrule
\end{tabular}
\end{table}

In every row take $s=\lfloor m/2\rfloor$ and $a=(p-1)/2-s$.
Then $2a+1=p-2s$, and the equality
$2\xi(a)-1=(p-2s)^2$ shows that $\xi(a)\equiv X_s\pmod p$.
The two possible values $s=1,2$ have $2s^2+1=3,9$, respectively,
so all rows are admissible. The leading coefficients in the even
and odd families of Theorem~\ref{thm:classification} are related by
\[
 K_{2s,s}=L_s^2,\qquad
 K_{2s+1,s}=-\frac{(2s+1)((2s+1)^2+2)}6\,L_s^2 .
\]
To obtain the equalities over $\Q$ use \eqref{eq:rational-series}.
Only $j=0,1$ contribute to the constant and linear terms, giving
\begin{align*}
 [z^0]U_s&=1,\\
 [z]U_s&=4\sum_{i=1}^s i^2-\frac{4(s+1/2)^4}{2s+1}
 =\frac{2s(s+1)(2s+1)}3-\frac{(2s+1)^3}4\\
 &=-\frac{(2s+1)((2s+1)^2+2)}{12}.
\end{align*}
Thus $[z^0]\mathcal A_s^2=L_s^2$ and
$[z]\mathcal A_s^2=2L_s^2[z]U_s$. Formula~\eqref{eq:rational-inputs} gives
$L_1=2^3/2^6=1/8$ and $L_2=24^3/(2^{12}2^4)=27/128$.
The odd multipliers are $-11/2$ and $-45/2$. In order of increasing
$m$ the reductions of the fractions $K$ in Table~\ref{tab:first} are
\[
 \frac19\equiv5\pmod{11},\qquad
 \frac2{11}\equiv12\pmod{13},\qquad
 \frac{15}{13}\equiv9\pmod{17},\qquad
 \frac{16}{16}\equiv1\pmod{23}.
\]
For example $13^{-1}\equiv4\pmod{17}$ gives $15\cdot4\equiv9$.
Multiplying these residues by their respective primes gives the last column.

We also compute from the Newton basis and from the original sum.
For $p=11$, $m=2$, the coefficients $\nu_k(4)$ of \eqref{eq:RaNewton}
are $1,5,45/32,35/576,35/73728$. Hence
\begin{align*}
 73728 R_4(Y)&=73728+368640(Y-1)+103680(Y-1)(Y-9)\\
 &\quad+4480(Y-1)(Y-9)(Y-25)\\
 &\quad+35(Y-1)(Y-9)(Y-25)(Y-49).
\end{align*}
The denominator $73728$ reduces to $6$ with inverse $2$ modulo $11$.
Collecting coefficients gives
\begin{align}
 R_4(Y)&=(35Y^4+1540Y^3+15970Y^2+40100Y+16083)/73728\notag\\
       &\equiv4Y^4+7Y^2+10Y+2\pmod{11}.\label{eq:R4explicit}
\end{align}
Only the product of the two leading terms has degree eight, so
$[Y^8]R_4^2\equiv4^2\equiv5\pmod{11}$. For the direct sum, the first
nontrivial recurrence step at $x=41$ gives
\[
 8v_2(41)=3(2+41)41-1=5288,\qquad v_2(41)=661.
\]
The terms at $n=0,1,2$ are respectively $1$, $3^5\cdot41^2$ and
$5^5\cdot661^2$, with residues $1,108,89$ modulo $121$.
Their running sum is $198\equiv77\pmod{121}$. Continuing the same recurrence
through $n=10$, as displayed in Table~\ref{tab:sum}, gives
\begin{equation}\label{eq:explicit}
 \M_{11,2}(41)=1825801828986337678201=121\cdot15089271313936675026+55.
\end{equation}
For $p=13$, $m=3$, use \eqref{eq:lambda} and \eqref{eq:sublead} to obtain
\begin{align*}
 \operatorname{lc}(R_5)&=\frac{10!}{4^5(5!)^4}=\frac7{409600}
    \equiv 7\cdot9^{-1}\equiv7\cdot3\equiv8\pmod{13},\\
 [Y^4]R_5&=\frac{5(2\cdot5^2+1)}3\operatorname{lc}(R_5)
          =85\operatorname{lc}(R_5),\\
 [Y^9]R_5^2&=2\operatorname{lc}(R_5)[Y^4]R_5
          \equiv170\cdot8^2\equiv1\cdot12\equiv12\pmod{13}.
\end{align*}
The exact sum is
\[
 \M_{13,3}(61)=23669783683080939794594365057\equiv156\pmod{169}.
\]
Table~\ref{tab:sum} lists the summands for both computations.
For $m=4,5$ define the block sums
$J_{i,j}=\sum_{n=i}^j(2n+1)^{2m+1}v_n(\xi(a))^2$.
The residues of the summands in each block, in increasing order of $n$,
are obtained from \eqref{eq:vrec}. For the first two steps one obtains
$v_2(85)=(3\cdot87\cdot85-1)/8=2773$ and
$v_2(181)=(3\cdot183\cdot181-1)/8=12421$.
The following entries are reduced modulo $p^2$.
\begingroup\small
\[
\begin{array}{c|l|l}
 n & (m,p)=(4,17)&(m,p)=(5,23)\\ \hline
 0,\ldots,5 &(1,0,31,139,70,99)&(1,400,390,421,47,442)\\
 6,\ldots,11 &(220,101,0,205,205,3)&(141,410,88,228,180,0)\\
 12,\ldots,p-1 &(83,167,207,0,67)&(257,416,487,234,43,202,275,453,93,14,91)
\end{array}
\]
\endgroup
For example $220+101+205+205+3=734\equiv156\pmod{289}$.
Adding all the blocks gives
\[
 \begin{array}{c|rrr|r}
 (m,p,a)& J_{0,5}&J_{6,11}&J_{12,p-1}&J_{0,p-1}\pmod{p^2}\\ \hline
 (4,17,6)&51&156&235&442-289=153\\
 (5,23,9)&114&518&449&1081-2\cdot529=23 .
 \end{array}
\]
Each of the first three data columns is reduced modulo the indicated $p^2$.

\begin{table}[htbp]\caption{Direct sums. In each block, $v_n(x)$ is the exact recurrence value, the column ``term'' gives the residue of $(2n+1)^{2m+1}v_n(x)^2$ modulo $p^2$, and the column ``sum'' its running sum modulo $p^2$.}\label{tab:sum}
\centering\small
\begin{tabular}{@{}r rrr@{\qquad}rrr@{}}
\toprule
&\multicolumn{3}{c}{$p=11$, $m=2$, $x=41$}&\multicolumn{3}{c}{$p=13$, $m=3$, $x=61$}\\
\cmidrule(lr){2-4}\cmidrule(l){5-7}
$n$ & $v_n(x)$ & term & sum & $v_n(x)$ & term & sum\\
\midrule
0&1&1&1&1&1&1\\
1&41&108&109&61&139&140\\
2&661&89&77&1441&149&120\\
3&5741&98&54&17861&123&74\\
4&33001&56&110&142001&114&19\\
5&142001&0&110&819005&115&134\\
6&494341&76&65&3713305&0&134\\
7&1465661&1&66&13980205&158&123\\
8&3833941&54&120&45432805&68&22\\
9&9073501&57&56&131091505&85&107\\
10&19789001&120&55&342981013&59&166\\
11& & & &826861993&17&14\\
12& & & &1859914733&142&156\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{A common prime witnessing the precision of the fifteen evaluations}
For $r=3,5$ let $\mathrm{rhs}_{r,p}(t)$ be the right-hand side of the corresponding
clause of Theorem~\ref{thm:ten}. For $r=1$ use \eqref{eq:M1plusHalf}
at $t=1/2$, Corollary~\ref{cor:negative-half-bernoulli} at $t=-1/2$,
and Corollary~\ref{cor:sun-remark-ordinary} at the three ordinary parameters.
Denote the asserted exponent of $p$ by $e=e(r,t)$. Thus $e=7$ for
$t=1/2$ and $r\in\{1,3\}$, $e=5$ for the other first moments,
and $e=4$ in the remaining cases. For each of the fifteen formulas the
exponent $e$ is best possible uniformly in $p$ with this right-hand side. We prove that
\[
 \operatorname{ord}_{19}\bigl(\Mom_{r,19}(t)-\mathrm{rhs}_{r,19}(t)\bigr)=e(r,t).
\]
The table below lists the residues used in this verification. Write $s_r$ for the least
nonnegative residue of $\Mom_{r,19}(t)$ modulo $19^{e(r,t)+1}$ and
$c_r$ for the residue of $(s_r-\mathrm{rhs}_{r,19}(t))/19^{e(r,t)}$ modulo $19$.
\[
\begin{array}{c|rrr|rrr}
t &s_1&s_3&s_5&c_1&c_3&c_5\\ \hline
  1/2 &10726200226&13549995654&1101620&11&5&4\\
 -1/2 &390982&2410929&2374297&3&9&1\\
 -1/3 &21112363&1896694&1404290&3&4&12\\
 -1/4 &23066456&1221985&165338&14&7&9\\
 -1/6 &45091427&224181&1301766&5&7&2
\end{array}
\]
To obtain the first three columns put $x=2t(t+1)+1$ and work modulo
$19^8$ in each row. Start with $v_0(x)=1$ and $v_1(x)=x$. Equation~\eqref{eq:vrec}
determines the residues of $v_2(x),\ldots,v_{18}(x)$ through
\[
 v_{n+1}(x)\equiv\bigl((2n+1)(n(n+1)+x)v_n(x)-n^3v_{n-1}(x)\bigr)((n+1)^3)^{-1}
 \pmod{19^8}\quad(1\le n\le17).
\]
All inverses exist since $n+1<19$. More explicitly, put
$\mathfrak m_r=19^{e(r,t)+1}$ and form the running sums
\[
 S_{r,-1}=0,\qquad S_{r,n}\equiv S_{r,n-1}+(2n+1)^r v_n(x)^2\pmod{\mathfrak m_r}
 \quad(0\le n\le18).
\]
Reduction from $19^8$ to $\mathfrak m_r$ is valid since $e(r,t)+1\le8$.
Then $S_{r,18}\equiv s_r\pmod{\mathfrak m_r}$. For the last three columns,
$\chiThree(19)=1$, $\chiFour(19)=-1$ and the required special values are
\[
 B_{16}=-3617/510,\qquad B_{17}(1/3)=-2145998417/129140163,
 \qquad E_{16}=19391512145 .
\]
To compute these entries from the series in Section~\ref{sec:setting},
multiply each generating function by its denominator and compare coefficients.
This yields $B_0=E_0=1$ and, for $k\ge1$,
\[
 B_k=-\frac1{k+1}\sum_{i=0}^{k-1}\binom{k+1}{i}B_i,
 \qquad E_{2k}=-\sum_{i=0}^{k-1}\binom{2k}{2i}E_{2i}.
\]
Multiplication by $e^{u/3}$ gives
$3^{17}B_{17}(1/3)=\sum_{j=0}^{17}\binom{17}j3^j B_j=-2145998417$.
For a first-moment term multiplied by $19^4$, precision $19^6$
requires the coefficient only modulo $19^2=361$. In this order,
$B_{16}$, $B_{17}(1/3)$ and $E_{16}$ reduce to $281,298,45$.
For example $510\cdot281\equiv-3617\pmod{361}$.
For $t=-1/2,-1/3,-1/4,-1/6$ the four coefficients of $19^4$ are
\[
 -\tfrac73\cdot281,\quad -\tfrac53\cdot298,\quad
 -10\cdot45,\quad -\tfrac{65}{12}\cdot298
 \ \equiv\ 307,\ 105,\ 272,\ 251\pmod{361},
\]
respectively. Thus the third of these rows, for instance, has first-moment
right side $-19^2+272\cdot19^4=35446951$ modulo $19^6$.
As an intermediate check, the first three columns below give the
partial sums through $n=11$ and the last three give the residues
$b_r=\mathrm{rhs}_{r,19}(t)\bmod \mathfrak m_r$. The denominators here are units at $19$.
\begingroup\small
\[
\begin{array}{c|rrr|rrr}
t&S_{1,11}&S_{3,11}&S_{5,11}&b_1&b_3&b_5\\ \hline
 1/2&5516776429&33583144&1695501&893611097&9080636959&580336\\
 -1/2&946907&898783&502859&40008566&1238040&2243976\\
 -1/3&12908789&1305534&345609&13684066&1375410&2316537\\
 -1/4&41412572&855057&936040&35446951&309738&1468548\\
 -1/6&46446917&2240103&1757019&32710932&1788033&1041124
\end{array}
\]
\endgroup
In each column $c_r\equiv(s_r-b_r)/19^{e(r,t)}\pmod{19}$. Changing
$b_r$ by a multiple of $\mathfrak m_r$ changes this quotient by a multiple of $19$.
For example, the first row for $r=5$ gives
$64s_5-19=70503661=541\cdot19^4$. Since $541\equiv9$ and
$64\equiv7\pmod{19}$, the normalized difference is $9/7\equiv4$.
All fifteen final residues are nonzero. Higher precision therefore
requires a correction term or a restriction on the primes.

For the two clauses originally expressed using $U_{p-3}^{\mathrm{Sun}}$
one should also check sharpness before the change of normalization.
The recurrence following Corollary~\ref{cor:sun-remark-ordinary}
gives the following even-indexed values through $16$ in increasing order.
\[
 1,-2,22,-602,30742,-2523002,303692662,-50402079002,11030684333782.
\]
Here $U_{16}^{\mathrm{Sun}}\equiv341\pmod{361}$ and
$-10\cdot341\equiv200$, $-(65/2)\cdot341\equiv289\pmod{361}$.
At $p=19$, subtracting $10p^4 U_{16}^{\mathrm{Sun}}$ and
$(65/2)p^4 U_{16}^{\mathrm{Sun}}$ from $p^2$ yields the respective
residues $26064561$ and $37663130$ modulo $19^6$. Hence
\[
 \frac{21112363-26064561}{19^5}=-2,\qquad
 \frac{45091427-37663130}{19^5}=3.
\]
These are again units. The leading congruences agree even though the
normalized discrepancies depend on the chosen representatives.

\smallskip
\noindent\textit{Sharpness after adding the correction terms.}
Write $A_{r,p}=\Mom_{r,p}(1/2)$ and
$A_{*,p}=A_{3,p}+3A_{1,p}$. Let $D_{1,p},D_{3,p}$ denote the
respective right-hand sides in Corollary~\ref{cor:eighth-half},
and $D_{*,p}$ the right-hand side for their combination modulo $p^{10}$
following that corollary. For $p=19$ we have
$q_{19}(16)=(16^{18}-1)/19$ and $B_{16}=-3617/510$.
To reproduce the right sides set $p=19$, $q=q_{19}(16)$ and $B=B_{16}$.
Reducing the coefficients $a_2,a_3$ of the
\hyperref[par:extra-ten]{combined formula} at the common precision $19^5$
gives
\[
 (q,B,a_2,a_3)\equiv(1457255,257313,2455972,1503434)\pmod{19^5}.
\]
For the two single moments it suffices to use $19^2$ in the
coefficients of $19^7$, and for the combination we need $19^5$ in the
coefficient of $19^6$. In fact
\begin{align*}
 18q-24-7B&\equiv144,\qquad 21B-46q+52\equiv176\pmod{19^2},\\
 \frac{16}3\left(\frac74+p\left(\frac32q-\frac{15}4\right)+p^2a_2+p^3a_3\right)
 &\equiv505289\pmod{19^5}.
\end{align*}
For example $D_{*,19}\equiv505289\cdot19^6=23771766164609\pmod{19^{11}}$.
With the same recurrence and running sums as above, now computed
modulo $19^{11}$ at $x=5/2$, the two residues in each row are
reduced modulo $19^{e+1}$. The last column is their integer
difference divided by $19^e$.
\[
 \begin{array}{c|r|rr|r}
 r&e&A_{r,19}&D_{r,19}&\text{quotient}\\ \hline
 1&8&180561830636&129611141513&3\\
 3&8&319254130392&47517121736&16\\
 *&10&42164964938012&23771766164609&3
 \end{array}
\]
All three quotients are units at $19$. The combined value is computed
before reducing the individual sums to precision $19^9$. Explicitly,
\[
 A_{*,19}\equiv29683834628281+3\cdot81820549368723
 \equiv42164964938012\pmod{19^{11}}.
\]

For the three fifth-power refinements following
Corollary~\ref{cor:negative-half-bernoulli}, take $p=11$,
$B_8=-1/30$, and denote the corresponding corrected right sides by
$\widetilde D_{r,11}(t)$. Reducing the coefficients of $11^4$ in
the indicated row order gives
\[
 1-\frac7{180}\equiv46,\qquad
 -\frac{41}{16}+\frac{133}{2880}\equiv65,\qquad
 -\frac{947}{32}+\frac7{5760}\equiv90\pmod{121}.
\]
The modulus $121$ suffices because $11^4\cdot121=11^6$.
Substitution of $x=1/2,5/2$ in the recurrence through
$n=10$ gives the following residues modulo $11^6$.
\[
 \begin{array}{cc|rr|r}
 t&r&\Mom_{r,11}(t)&\widetilde D_{r,11}(t)&\text{difference}/11^5\\ \hline
 -1/2&3&754006&1559261&-5\\
 -1/2&5&1741828&453420&8\\
  1/2&5&1758064&791758&6
 \end{array}
\]
Again the three quotients are units, proving optimality for each
of the displayed corrected right sides.

\section{Hypergeometric identities for the signs of the split coefficients}\label{sec:special-identities}
We derive the instances of Pfaff's transformation and Clausen's identity used in Theorem~\ref{thm:tower-sign}. Let $a>0$, $b=a+1/2$ and $c=2a+1/2$. For $\mu,\nu>0$ let
$\mathrm B(\mu,\nu)=\int_0^1 s^{\mu-1}(1-s)^{\nu-1}\,ds$ be the beta integral. For the hypergeometric notation of
Theorem~\ref{thm:tower-sign}, the series in use is
\[
 {}_2F_1(a,b;c;x)=\sum_{j=0}^\infty
       \frac{(a)_j(b)_j}{(c)_j j!}x^j.
\]
All analytic powers near $x=0$ are taken on the branch with value one
at zero. The binomial expansion
$(1-xs)^{-a}=\sum_{j\ge0}(a)_j x^j s^j/j!$
gives, for $|x|<1$,
\[
 {}_2F_1(a,b;c;x)=\frac{1}{\mathrm B(b,c-b)}
 \int_0^1 s^{b-1}(1-s)^{c-b-1}(1-xs)^{-a}\,ds,
\]
where the denominator is the integral at $x=0$. Indeed, the $j$th term contributes $(a)_j x^j \mathrm B(b+j,c-b)/j!$ before normalization.
For $|x|\le\varrho<1$ and $0\le s\le1$ the series of absolute values is
bounded termwise by the convergent series with sum $(1-\varrho)^{-a}$.
The weight is integrable at both endpoints because $b,c-b>0$,
justifying termwise integration.
Integration of $(s^\mu(1-s)^\nu)'$ over $[0,1]$ gives $\mu\mathrm B(\mu,\nu+1)=\nu\mathrm B(\mu+1,\nu)$, while
$\mathrm B(\mu,\nu)=\mathrm B(\mu+1,\nu)+\mathrm B(\mu,\nu+1)$ follows by writing $1=s+(1-s)$.
Thus $\mathrm B(\mu+1,\nu)/\mathrm B(\mu,\nu)=\mu/(\mu+\nu)$. Iteration gives
\[
 \frac{\mathrm B(b+j,c-b)}{\mathrm B(b,c-b)}
   =\prod_{i=0}^{j-1}\frac{b+i}{c+i}=\frac{(b)_j}{(c)_j}.
\]
Now set $s=1-\sigma$. The weight becomes
$\sigma^{c-b-1}(1-\sigma)^{b-1}$, reversing the limits cancels
the minus sign of $ds$, and
\[
 1-x(1-\sigma)=(1-x)\left(1-\frac{x}{x-1}\sigma\right).
\]
Also $\mathrm B(b,c-b)=\mathrm B(c-b,b)$ by the same substitution.
For $|x|<1/2$ we have $|x/(x-1)|\le |x|/(1-|x|)<1$, so we can
use the integral formula a second time to obtain
\[
 {}_2F_1(a,b;c;x)=(1-x)^{-a}{}_2F_1\bigl(a,c-b;c;x/(x-1)\bigr)
\]
near zero. In our application $c-b=a$.

For the square identity put $f(x)={}_2F_1(a,a;c;x)$ and $g=f^2$. To obtain its differential equation, write
$f=\sum_{j\ge0}f_jx^j$. Then $f_0=1$ and
\[
 \frac{f_{j+1}}{f_j}
 =\frac{(a+j)^2}{(j+1)(c+j)}.
\]
Termwise differentiation and coefficient extraction give
\begin{align*}
 [x^j]\bigl(x(1-x)f''+(c-(2a+1)x)f'-a^2f\bigr)
 &=\bigl((j+1)j+c(j+1)\bigr)f_{j+1}\\
 &\quad-\bigl(j(j-1)+(2a+1)j+a^2\bigr)f_j\\
 &=(j+1)(j+c)f_{j+1}-(j+a)^2f_j=0 .
\end{align*}
Hence $f''+Pf'+Qf=0$ on the punctured disk $0<|x|<1$, where
\[
 P=\frac{c-(2a+1)x}{x(1-x)},\qquad Q=-\frac{a^2}{x(1-x)}.
\]
Since $g'=2ff'$, substitution of the second-order equation gives
$g''=2(f')^2-Pg'-2Qg$. Differentiate once more and replace
$4f'f''$ by $-4P(f')^2-2Qg'$. Using
$2(f')^2=g''+Pg'+2Qg$, we find
\begin{align*}
 g'''&=4f'f''-Pg''-(P'+2Q)g'-2Q'g\\
 &=-2P(g''+Pg'+2Qg)-2Qg'-Pg''-(P'+2Q)g'-2Q'g .
\end{align*}
Moving all terms to the left yields
\[
 g'''+3P g''+(2P^2+P'+4Q)g'+(4PQ+2Q')g=0.
\]
Write $\theta_x=x\,d/dx$. To pass to the Euler operator, use
$x^2g''=\theta_x(\theta_x-1)g$ and
$x^3g'''=\theta_x(\theta_x-1)(\theta_x-2)g$.
To exhibit the cancellation of the denominators put
$D=x(1-x)$ and $J=c-(2a+1)x$. Then $P=J/D$,
$P'=(J'D-JD')/D^2$ and $Q'=a^2D'/D^2$. Thus
\begin{align*}
 D^2(2P^2+P'+4Q)
 &=2J^2+J'D-JD'-4a^2D\\
 &=8a^2+2a-(20a^2+8a+1)x+(12a^2+6a+1)x^2\\
 &=(1-x)\{4ac-(12a^2+6a+1)x\},\\
 D^2(4PQ+2Q')
 &=-4a^2J+2a^2D'= -8a^3(1-x).
\end{align*}
Since $x^3(1-x)/D^2=x/(1-x)$, the denominators cancel.
With $c=2a+1/2$ the coefficients of $g''',g'',g',g$ after multiplication
by $x^3(1-x)$ are, respectively,
\[
 x^3(1-x),\quad x^2\{3c-3(2a+1)x\},\quad
 x\{4ac-(12a^2+6a+1)x\},\quad -8a^3x .
\]
For the operator comparison, $\theta_x^2g=x^2g''+xg'$ and
$\theta_x^3g=x^3g'''+3x^2g''+xg'$.
For the $g'$ coefficient, the constant-in-$x$ part after removal of $x$
is $1+(4a+c-2)+(4a-1)(c-1)=4ac$.
The coefficient of $-x$ after the same removal is
$1+6a+12a^2$. For $g''$ the corresponding terms after removal of $x^2$
are $3+4a+c-2=3c$ and $3+6a=3(2a+1)$.
The undifferentiated term is $-x(2a)^3g$.
Thus the four coefficients above are exactly those in
\[
 \theta_x(\theta_x+4a-1)(\theta_x+c-1)g=x(\theta_x+2a)^3g.
\]
For $g=\sum_{j\ge0}g_jx^j$ it follows that $g_0=1$ and
\[
 j(j+4a-1)(j+c-1)g_j=(j-1+2a)^3g_{j-1}\qquad(j\ge1).
\]
The factors multiplying $g_j$ are positive for $j\ge1$.
Multiplying the ratios from $1$ to $j$ and using $g_0=1$ gives
\[
 g_j=\prod_{i=1}^j\frac{(i-1+2a)^3}{i(i-1+4a)(i-1+c)}
     =\frac{(2a)_j^3}{j!(4a)_j(c)_j}.
\]
The cleared differential equation has analytic coefficients at zero,
so the coefficient recurrence applies there by continuity.
With $s\ge0$ integral and $a=(2s+1)/4$ we have
$2a=s+1/2$, $4a=2s+1$ and $c=s+1$. Substituting
$x=-\sinh^2\eta$ and multiplying by $\kappa_s^2(\sinh\eta)^{2s}$
gives \eqref{eq:tower-clausen}.

\section{Diagonal and endpoint congruences for the moment proofs}\label{sec:arithmetic}
When $2t+1$ is a unit, Sun's congruence gives the diagonal value of
the kernel modulo $p^4$ \cite[Corollaries~4.2 and~4.3]{Sun2026}.
Li and Sun state it for $p$-integral rational $t$ in
\cite[Lemma~3.2]{LiSun2026}. At $t=-1/2$, the proof in
Section~\ref{sec:halfIntegral} uses the residues of $V_{p-1}(-1/2)$
and $V_p(-1/2)$ modulo $p$ and their product modulo $p^3$. We obtain
all three from the two endpoint congruences modulo $p^3$ below.
These congruences follow from stronger results
of Mao \cite[Theorems~1.1 and~1.3]{Mao2021}. Here we prove both the
diagonal and the endpoint congruences directly from the defining sum.
Throughout this appendix $p$ is an odd prime. At $-1/2$ we assume $p>3$ both for
Proposition~\ref{prop:arithmetic-endpoints} and for the refinement
modulo $p^4$ proved in Proposition~\ref{prop:mao-independent}.
We take $\mathfrak a_k(T)$ as in \eqref{eq:Ak}, and
$V_n(T)=\sum_{k=0}^n \mathfrak a_k(n)\mathfrak a_k(T)$.

\subsection{Two harmonic sums}
The sums below, written with the harmonic numbers $H_a$ of Section~\ref{sec:setting}, arise from the terms in $1/k$ and $1/k^2$ when we
expand $\mathfrak a_k(p-1)$ and $\mathfrak a_k(p)$ modulo $p^3$.

\begin{lemma}\label{lem:arith-harmonic}
For every integer $a\ge0$,
\[
 \sum_{k=1}^a \frac{(-1)^k \mathfrak a_k(a)}{k}=-2H_a,\qquad
 \sum_{k=1}^a \frac{(-1)^k \mathfrak a_k(a)}{k^2}=-2H_a^2 .
\]
\end{lemma}
\begin{proof}
For $a\ge1$ set $r_a(X)=\prod_{j=1}^a (j-X)/(j+X)$.
It has simple poles at $-1,\ldots,-a$ and its polynomial part is the
constant $(-1)^a$. The coefficient of $(X+k)^{-1}$ at $-k$ is
\[
 \frac{(a+k)!/k!}{(-1)^{k-1}(k-1)!(a-k)!}
   =(-1)^{k-1}k\mathfrak a_k(a).
\]
In fact the numerator at $-k$ is the product of the consecutive
integers $k+1,\ldots,k+a$. The remaining denominator is the product
of $1-k,\ldots,-1$ and $1,\ldots,a-k$. Thus
\[
 r_a(X)=(-1)^a+\sum_{k=1}^a
           \frac{(-1)^{k-1} k\mathfrak a_k(a)}{X+k}.
\]
The difference of the two sides has no finite poles and tends to
zero at infinity, so it is the zero polynomial. Differentiating the
partial-fraction expansion once and twice at zero
gives
\[
 r_a'(0)=\sum_{k=1}^a\frac{(-1)^k\mathfrak a_k(a)}k,\qquad
 r_a''(0)=-2\sum_{k=1}^a\frac{(-1)^k\mathfrak a_k(a)}{k^2}.
\]
On the other hand, $r_a(0)=1$ and
\[
 \frac{r_a'(X)}{r_a(X)}
 =-\sum_{j=1}^a\left(\frac1{j-X}+\frac1{j+X}\right).
\]
The logarithmic derivative is even in $X$ and equals $-2H_a$ at zero.
Its derivative there is zero, and consequently
\[
 r_a''(0)=r_a(0)\left[
       \left(\frac{r_a'}{r_a}\right)'(0)
       +\left(\frac{r_a'(0)}{r_a(0)}\right)^2\right]=4H_a^2.
\]
Comparing with the partial fractions gives the second sum as
$-4H_a^2/2=-2H_a^2$. For $a=0$ both sums are empty.
\end{proof}

For $1\le k<p$, pair the factors $p-j$ and $p+j$ in the binomial products.
Extracting $p(p-k)$ or $p(p+k)$ from
the two numerators leaves $\prod_{j=1}^{k-1}(p-j)(p+j)$ in either case.
Each such pair equals $-j^2(1-p^2/j^2)$ and
$((k-1)!)^2/(k!)^2=k^{-2}$. Thus
\begin{align*}
 \mathfrak a_k(p-1)&=(-1)^k\frac pk\left(1-\frac pk\right)
            \prod_{j=1}^{k-1}\left(1-\frac{p^2}{j^2}\right),\\
 \mathfrak a_k(p)&=(-1)^{k-1}\frac pk\left(1+\frac pk\right)
            \prod_{j=1}^{k-1}\left(1-\frac{p^2}{j^2}\right).
\end{align*}
Both coefficients lie in $p\Zp$, and the product over $j$ is
$1$ modulo $p^2$. More explicitly, expanding the product by the
number of selected factors gives
\[
 \prod_{j=1}^{k-1}(1-p^2/j^2)
 =1-p^2H_{k-1}^{(2)}+p^4\cdot \sigma_k^{\mathrm{pair}},\qquad \sigma_k^{\mathrm{pair}}\in\Zp,
\]
since a product of two or more nonconstant factors belongs to
$p^4\Zp$. The factor $p/k$ raises the valuation of the discarded
part by one. In particular,
\begin{align*}
 \mathfrak a_k(p-1)&\equiv(-1)^k(p/k-p^2/k^2)\pmod{p^3},\\
 \mathfrak a_k(p)&\equiv(-1)^{k-1}(p/k+p^2/k^2)\pmod{p^3}.
\end{align*}

\subsection{The ordinary diagonal}
For $t\in\Zp$, write $t=a+pq$ with $a\in\{0,\ldots,p-1\}$ and
$q\in\Zp$. In differentiating the sum for $V_p$, we treat $k=p$
separately because $\mathfrak a'_p(t)$ can have negative $p$-adic valuation.

\begin{proposition}\label{prop:arithmetic-diagonal}
For every odd prime $p$ and $t=a+pq\in\Zp$ as above, if $2t+1\in\Zp^\times$, then
\[
 \Kern_p(t,t)\equiv p^2\frac{2q+1}{2t+1}\pmod{p^4}.
\]
\end{proposition}
\begin{proof}
A prime on $V_j$ or $\mathfrak a_j$ denotes differentiation with respect to its
argument $T$. In \eqref{eq:CD}, put $N=p$ and
$s=t+\varepsilon$. The linear term of the determinant is
$\varepsilon(V_pV_{p-1}'-V_{p-1}V_p')(t)$, and the linear term of the
denominator is $-2(2t+1)\varepsilon$. Write
$\mathcal W_p(t)=(V_{p-1}V_p'-V_pV_{p-1}')(t)$. After canceling
$\varepsilon$ and setting $\varepsilon=0$, we obtain
\[
  \Kern_p(t,t)=\frac{p^2}{2(2t+1)}\,p\mathcal W_p(t).
\]
The denominator is a unit, so it suffices to compute $p\mathcal W_p(t)$
modulo $p^2$.

For $k<p$, $k!$ is a unit, so $\mathfrak a_k$ and $\mathfrak a_k'$ have coefficients in
$\Zp$.
In particular, by polynomial division or the difference of powers,
$\mathfrak a_k(t)-\mathfrak a_k(a)\in (t-a)\Zp\subset p\Zp$,
and $\mathfrak a_k(a)=0$ for $k>a$. For each $1\le k<p$ the
two replacements in the product are justified separately by
\begin{align*}
 &\mathfrak a_k(p-1)\mathfrak a_k(t)
   -\frac{(-1)^kp}{k}\mathfrak a_k(a)\\
 &\qquad=\left(\mathfrak a_k(p-1)-\frac{(-1)^kp}{k}\right)\mathfrak a_k(t)
    +\frac{(-1)^kp}{k}\bigl(\mathfrak a_k(t)-\mathfrak a_k(a)\bigr)
      \in p^2\Zp.
\end{align*}
Also $\mathfrak a_k(p-1)\mathfrak a_k'(t)\in p\Zp$.
The term $k=0$ contributes one to the value and zero to the derivative.
Summation and Lemma~\ref{lem:arith-harmonic} give
\[
 V_{p-1}(t)\equiv 1+p\sum_{k=1}^a\frac{(-1)^k \mathfrak a_k(a)}k
              =1-2pH_a\pmod{p^2},
 \qquad V'_{p-1}(t)\in p\Zp.
\]
In $V'_p(t)$ the terms with $1\le k<p$ also lie in $p\Zp$, since
$\mathfrak a_k(p)$ is divisible by $p$ and $\mathfrak a'_k(t)$ is integral. Multiplying by
$p$ and reducing modulo $p^2$ therefore gives
\[
  pV'_p(t)\equiv\binom{2p}{p}\,p\mathfrak a'_p(t)\pmod{p^2}.
\]

To evaluate $p\mathfrak a'_p(t)$, fix the residue $a$ and recall the polynomials
\[
 \psi_a(T)=\frac{1}{(p-1)!}\prod_{\substack{0\le j<p\\j\ne a}}(T-j),
 \qquad \Psi_a(T)=\psi_a(T)\psi_a(T+p)
\]
of Lemma~\ref{lem:localreciprocal}. These polynomials are also defined for $p=3$.
Indeed the factors indexed by $a$ in the two binomial
products give
\[
 \binom{T}p=\frac{T-a}{p}\psi_a(T),\qquad
 \binom{T+p}p=\frac{T-a+p}{p}\psi_a(T+p).
\]
Their product is $\mathfrak a_p(T)=p^{-2}(T-a)(T-a+p)\Psi_a(T)$.
At $T=a$, the $a$ positive and $p-1-a$ negative differences yield
$\prod_{j\ne a}(a-j)=(-1)^{p-1-a}a!(p-1-a)!$.
Since $p$ is odd, $(-1)^{p-1-a}=(-1)^a$. Furthermore
$(1-p/j)^{-1}=1+p/j+p^2/(j(j-p))$ whenever $1\le j<p$.
It follows that
\[
 \psi_a(a)=\frac{(-1)^a}{\binom{p-1}a}
     =\prod_{j=1}^a(1-p/j)^{-1}\equiv1+pH_a\pmod{p^2}.
\]
Moreover $\psi_a'(a)/\psi_a(a)=\sum_{j\ne a,\,0\le j<p}(a-j)^{-1}\equiv0\pmod p$,
because the differences $a-j$ and their inverses each run through all
nonzero residues, whose sum is zero modulo $p$.
All denominators of $\psi_a$ divide $(p-1)!$. Hence its translated
polynomial has an exact expansion
\[
 \psi_a(a+Z)=\psi_a(a)+Z\psi_a'(a)+Z^2\mathfrak r_a(Z),
 \qquad \mathfrak r_a(Z)\in\Zp[Z].
\]
With $Z=pb$ and $b\in\Zp$, the linear term vanishes modulo $p^2$
because $\psi_a'(a)\in p\Zp$. The other terms shown after the constant
are multiples of $p^2$. Differentiating before substitution gives
\[
 \psi_a'(a+pb)=\psi_a'(a)+2pb\,\mathfrak r_a(pb)
                  +p^2 b^2\mathfrak r_a'(pb)\equiv0\pmod p.
\]
At $b=q,q+1$ the two factors in $\Psi_a(t)$ are congruent to
$1+pH_a$ modulo $p^2$, and the derivative of each is divisible by $p$.
Since $(1+pH_a)^2=1+2pH_a+p^2H_a^2$, the product rule gives
\[
 \Psi_a(t)\equiv1+2pH_a\pmod{p^2},\qquad \Psi_a'(t)\equiv0\pmod p .
\]
Differentiate the factorization of $\mathfrak a_p(T)$ with $a$ fixed, substitute
$T=t$, and multiply by $p$. Since $(t-a)/p=q$, the product rule gives
\[
 p\mathfrak a'_p(t)=(2q+1)\Psi_a(t)+p q(q+1)\Psi_a'(t)
       \equiv (2q+1)(1+2pH_a)\pmod {p^2}.
\]
In particular $p\mathfrak a'_p(t)\in\Zp$. Since
$\sum_{j=1}^{p-1}j^{-1}\equiv0\pmod p$, expansion of
$\binom{2p}{p}=2\prod_{j=1}^{p-1}(1+p/j)$ gives
$\binom{2p}{p}\equiv2\pmod{p^2}$. Also $V_p(t)$ is integral by
\eqref{eq:AkIntegral}. It follows that $pV_p(t)V'_{p-1}(t)\in p^2\Zp$
and
\[
 p\mathcal W_p(t)\equiv
  (1-2pH_a)\,2(2q+1)(1+2pH_a)
  \equiv 2(2q+1)\pmod{p^2}.
\]
Here the product $(1-2pH_a)(1+2pH_a)=1-4p^2H_a^2$ is
congruent to $1$ modulo $p^2$. Thus, for some $w\in\Zp$,
\[
 \Kern_p(t,t)=\frac{p^2}{2(2t+1)}
               \bigl(2(2q+1)+p^2w\bigr)
       =p^2\frac{2q+1}{2t+1}+p^4\frac{w}{2(2t+1)}.
\]
The final fraction is integral by the hypothesis on $2t+1$.
\end{proof}

For $p>3$ the proposition gives Lemma~\ref{lem:diagonal} upon taking
$t=-1/3,-1/4,-1/6$. Sun's Corollary~4.2 states the ordinary diagonal for rational
$p$-integral arguments at all odd primes. The argument above gives the same
range on $\Zp$ because the required sum $\sum_{j=1}^{p-1}1/j$ vanishes modulo
$p$ also at $p=3$. For $t=1/2,3/2$ the least nonnegative residue is
$a=t+p/2$ for $p\ge5$, so $q=-1/2$ and both diagonal values vanish
modulo $p^4$. At $t=-1/2$ we have $2t+1=0$.
Lemma~\ref{lem:singularFirstMoment} evaluates that diagonal separately.

\subsection{The two endpoint values at \texorpdfstring{$-1/2$}{-1/2}}
The two product evaluations in the proof give Morley's central binomial
congruence \cite{Morley} and the binomial form of Wolstenholme's theorem
\cite{Wolstenholme}. We derive both modulo $p^3$.

\begin{proposition}\label{prop:arithmetic-endpoints}
Put $u_n=V_n(-1/2)$. For every prime $p>3$,
\[
 u_{p-1}\equiv16^{p-1},\qquad u_p\equiv\frac{1}{2\cdot16^{p-1}}
 \pmod{p^3}.
\]
\end{proposition}
\begin{proof}
Write $h=(p-1)/2$. For each $1\le j\le k$ the paired factors of
the binomial products satisfy
$4(T-j+1)(T+j)=(2T+1)^2-(2j-1)^2$. The resulting factorization
\[
 \mathfrak a_k(T)=\frac{1}{4^k(k!)^2}\prod_{j=1}^k
 \bigl((2T+1)^2-(2j-1)^2\bigr)
\]
has denominator prime to $p$ for $k<p$. For $T=h$ the numerator
is the product of $p^2-(2j-1)^2$, while for $T=-1/2$ the corresponding
factors are $-(2j-1)^2$. Expanding the former product shows that
every term of the difference has at least one factor $p^2$. Hence
$\mathfrak a_k(-1/2)\equiv\mathfrak a_k(h)\pmod{p^2}$ for $k<p$. In either endpoint sum each term with $1\le k<p$ has an
additional factor $p$ from $\mathfrak a_k(p-1)$ or $\mathfrak a_k(p)$. We may therefore
replace $\mathfrak a_k(-1/2)$ by $\mathfrak a_k(h)$ in these terms modulo $p^3$.
The terms with $h<k<p$ then vanish because $\mathfrak a_k(h)=0$. For the
remaining term of $V_p$ with $k=p$, that reduction is unavailable
because $p!$ is divisible by $p$. Instead use
$\prod_{j=1}^k(2j-1)=(2k)!/(2^k k!)$ in the exact product at $T=-1/2$.
Since $\mathfrak a_p(p)=\binom{2p}p$ and $(-1)^p=-1$, this yields
\[
 \mathfrak a_p(p)\mathfrak a_p(-1/2)=-\binom{2p}p^3/16^p,
 \qquad \mathfrak a_k(-1/2)=(-1)^k\binom{2k}k^2/16^k.
\]
For $i=1,2$ let $S_i=\sum_{k=1}^h (-1)^k \mathfrak a_k(h)/k^i$. Substituting the product
formulas for $\mathfrak a_k(p-1)$ and $\mathfrak a_k(p)$ and applying
Lemma~\ref{lem:arith-harmonic} gives, modulo $p^3$,
\begin{align*}
 u_{p-1}&\equiv 1+pS_1-p^2S_2
       =1-2pH_h+2p^2H_h^2=:L,\\
 u_p&\equiv 1-pS_1-p^2S_2-\frac{\binom{2p}p^3}{16^p}
       =1+2pH_h+2p^2H_h^2-\frac{\binom{2p}p^3}{16^p}.
\end{align*}
Putting $z=pH_h$, the product of $L$ and the polynomial part of the
second line is $(1-2z+2z^2)(1+2z+2z^2)=1+4z^4\equiv1\pmod{p^3}$.

To evaluate $L$, we first show $H_h^{(2)}\equiv0\pmod p$. Since $p>3$,
we can take $c=2$, for which $c^2-1=3\not\equiv0\pmod p$.
Multiplication by $c$ permutes the nonzero residues, so the sum of
their inverse squares equals $c^{-2}$ times itself modulo $p$. Hence
$(1-c^{-2})H_{p-1}^{(2)}\equiv0\pmod p$. The first factor is a
unit. Pairing $j$ with $p-j$ now gives
\[
 0\equiv H_{p-1}^{(2)}
 =\sum_{j=1}^h\left(\frac{1}{j^2}+\frac1{(p-j)^2}\right)
 \equiv 2H_h^{(2)}\pmod p.
\]
Since $2$ is a unit, $H_h^{(2)}\in p\Zp$. Put
\[
 Q_1=\prod_{j=1}^h(1-p/j),\qquad Q_2=\prod_{j=1}^h(1-p/(2j)).
\]
For $Q_1$ the numerator after clearing $h!$ is
$(-1)^h(2h)(2h-1)\cdots(h+1)$, giving $Q_1=(-1)^h\binom{2h}h$.
The integers $p-2j$ run through the positive odd numbers below $2h$,
so
\[
 Q_2=(-1)^h\frac{1\cdot3\cdots(2h-1)}{2\cdot4\cdots2h}
    =(-1)^h\frac{(2h)!}{(2^h h!)^2}=\frac{Q_1}{4^h}.
\]
For $y=p/j$ the identity $(1-y/2)^2=1-y+y^2/4$ gives
\[
 \frac{1-y}{(1-y/2)^2}
 =1-\frac{y^2}{4(1-y/2)^2}\equiv1-\frac{y^2}4\pmod{p^3}.
\]
The discarded part is divisible by $p^3$ because $y^2\in p^2\Zp$
and $(1-y/2)^{-2}-1\in p\Zp$. Every product of two terms
$p^2/(4j^2)$ belongs to $p^4\Zp$, hence
\[
 \frac{4^{2h}}{Q_1}=\frac{Q_1}{Q_2^2}
 \equiv1-\frac{p^2}4 H_h^{(2)}\equiv1\pmod{p^3}.
\]
All factors are units, so $Q_1\equiv4^{2h}\pmod{p^3}$.
In the expansion of $Q_1$ the quadratic coefficient is
$\sum_{1\le i<j\le h}(ij)^{-1}=(H_h^2-H_h^{(2)})/2$.
Consequently
\begin{align*}
 Q_1&\equiv 1-pH_h+\tfrac12p^2(H_h^2-H_h^{(2)})\pmod{p^3},\\
 Q_1^2&\equiv 1-2pH_h+p^2H_h^2+p^2(H_h^2-H_h^{(2)})
      \equiv L\pmod{p^3}.
\end{align*}
Thus $L\equiv4^{4h}=16^{p-1}\pmod{p^3}$.

For the term $k=p$ we use the harmonic numbers $H_{p-1}^{(i)}$ of Section~\ref{sec:setting}.
We have already shown $H_{p-1}^{(2)}\in p\Zp$. Pairing the terms $j$ and $p-j$
in $H_{p-1}^{(1)}$ gives
$H_{p-1}^{(1)}=p\sum_{j=1}^{h}1/[j(p-j)]\equiv-pH_h^{(2)}\equiv0\pmod{p^2}$.
Expanding the product $2\prod_{j=1}^{p-1}(1+p/j)$ now gives
\[
 \binom{2p}p
 \equiv 2\bigl(1+pH_{p-1}^{(1)}+\tfrac12p^2\bigl((H_{p-1}^{(1)})^2-H_{p-1}^{(2)}\bigr)\bigr)
 \equiv2\pmod{p^3}.
\]
The linear harmonic term has valuation at least $1+2=3$ and
the quadratic term has valuation at least $2+1=3$.
The polynomial part of $u_p$ is congruent to $L^{-1}$ because its
product with $L$ equals $1+4z^4$ and $L\equiv1\pmod p$. Therefore
\begin{align*}
 u_{p-1}&\equiv L\equiv16^{p-1}\pmod{p^3},\\
 u_p&\equiv L^{-1}-\binom{2p}p^3/16^p
 \equiv16^{1-p}-8/16^p=\frac{16-8}{16^p}
 =\frac{1}{2\cdot16^{p-1}}\pmod{p^3}.
\end{align*}
\end{proof}

\subsection{The next digit at both endpoints}\label{sec:mao-proof}

Let $p>3$ be prime and $h=(p-1)/2$. The replacement of $-1/2$ by $h$ in the preceding proof has a
termwise error in $p^3\Zp$. To go one digit further we sum the lower
Newton terms before making this replacement. The linear error in
their sum is divisible by $p^4$.

\begin{proposition}[Fourth-power endpoint congruences]\label{prop:mao-independent}
Let $p>3$ be prime, $u_n=V_n(-1/2)$ and $B=B_{p-3}$. Then
\begin{align*}
 16^{p-1}u_{p-1}&\equiv256^{p-1}-\tfrac32p^3B\pmod{p^4},\\
 16^p u_p&\equiv8+40p^3B\pmod{p^4}.
\end{align*}
\end{proposition}

These are the congruences of Mao~\cite[Theorems~1.1 and~1.3]{Mao2021}
in the normalization of Section~\ref{sec:halfIntegral}. We derive them
from the defining recurrence and the Newton products.

\begin{proof}
\emph{Step 1. The derivatives of the lower terms.}
For $n=p-1,p$ define the polynomial
\[
 W_{p,n}(X)=\sum_{j=0}^{p-1}\mathfrak a_j(n)P_j^*(X)
 \in\Zp[X].
\]
All denominators here are units since $j<p$. In particular
$W_{p,p-1}=v_{p-1}$, while
$v_p=W_{p,p}+b_pP_p^*$ with $b_p=\binom{2p}p$.
The two binomial products, paired at the factors $p-i$ and $p+i$,
give for $1\le j<p$
\begin{align*}
 \mathfrak a_j(p-1)&=\frac{(-1)^jp}{j}
 \left(1-\frac pj\right)\prod_{i=1}^{j-1}(1-p^2/i^2),\\
 \mathfrak a_j(p)&=\frac{(-1)^{j-1}p}{j}
 \left(1+\frac pj\right)\prod_{i=1}^{j-1}(1-p^2/i^2).
\end{align*}
The unpaired factors in the numerators are $p(p-j)$
and $p(p+j)$, respectively. The paired factors have product
$(-1)^{j-1}((j-1)!)^2\prod_{i=1}^{j-1}(1-p^2/i^2)$.
Division by $(j!)^2$ gives the displayed expressions.
Define
\[
 \Upsilon_p(X)=\sum_{j=1}^{p-1}\frac{(-1)^j}j P_j^*(X),
 \qquad \Upsilon(T)=\Upsilon_p(\xi(T)).
\]
Thus $W_{p,p-1}\equiv1+p\Upsilon_p$ and
$W_{p,p}\equiv1-p\Upsilon_p$ modulo $p^2\Zp[X]$.
We show that $\Upsilon_p'(X_0)$ is divisible by $p$.
For the translation needed here, put
$\varphi_j=(-1)^j\mathfrak a_j(T)(T+j+1)/(T+1)^2$ for $j\ge0$.
Working in $\Q(T)$ before any specialization, cancelling common factors for $1\le j<p$ gives
\[
 \frac{\mathfrak a_j(T+1)}{\mathfrak a_j(T)}=\frac{T+1+j}{T+1-j},
 \qquad
 \frac{\mathfrak a_{j-1}(T)}{\mathfrak a_j(T)}
 =\frac{j^2}{(T+1-j)(T+j)} .
\]
Subtracting one from the first ratio and using the second for
the backward index in $\varphi_{j-1}$ yields
$\mathfrak a_j(T+1)-\mathfrak a_j(T)=2j\mathfrak a_j(T)/(T+1-j)$ and
$\varphi_j-\varphi_{j-1}=(-1)^j\mathfrak a_j(T)/(T+1-j)$: the latter numerator
simplifies by $(T+j+1)(T-j+1)+j^2=(T+1)^2$.
On summing, $\Upsilon(T+1)-\Upsilon(T)=2(\varphi_{p-1}-\varphi_0)$.
Here $\varphi_0=1/(T+1)$ and
\[
 \varphi_{p-1}=\frac{G_p(\xi(T))}{(T+1)^2(T+1-p)},\qquad
 G_p(\xi(T))=\frac{\prod_{i=0}^{p-1}(T-i)(T+1+i)}{((p-1)!)^2}.
\]
The last expression is $(T^p-T)^2$ modulo $p$, since each list of
roots represents $\Fp$ and $((p-1)!)^2\equiv1\pmod p$.
This recovers \eqref{eq:unified-upsilon} and gives in $\Fp(T)$
\[
 \Upsilon(T+1)-\Upsilon(T)=-\frac2{T+1}
              +\frac{2(T^p-T)^2}{(T+1)^3}.
\]
At $T=r\in\{0,\ldots,p-2\}$ each denominator is a unit. The
polynomial $T^p-T$ vanishes at $r$ and has derivative $-1$.
Writing $D(T)=T^p-T$, we have $(D^2)'(r)=0$ and
$(D^2)''(r)=2D'(r)^2+2D(r)D''(r)=2$. All products in which
a derivative hits the denominator of the second fraction therefore
vanish at $r$. The second derivatives of the two terms at $r$ are
$-4/(r+1)^3$ and $4/(r+1)^3$, respectively. Consequently
$\Upsilon''(r+1)=\Upsilon''(r)$ in $\Fp$ for all such $r$.
At the origin the product
\[
 \mathfrak a_j(T)=(-1)^{j-1}(T/j)(1+T/j)
              \prod_{i=1}^{j-1}(1-T^2/i^2)
\]
has quadratic coefficient $(-1)^{j-1}/j^2$, giving
$\Upsilon''(0)=-2\sum_{j=1}^{p-1}j^{-3}\equiv0\pmod p$
by pairing $j$ with $p-j$. Hence $\Upsilon''(-1/2)\equiv0\pmod p$
because $-1/2\equiv h\pmod p$. The chain rule and
$\xi'(-1/2)=0$, $\xi''(-1/2)=4$ give
$4\Upsilon_p'(X_0)=\Upsilon''(-1/2)$.

Division by $4$ proves the claim. Differentiating the coefficientwise
congruences for $W_{p,n}$ gives
\begin{equation}\label{eq:lower-derivatives}
 W_{p,p-1}'(X_0)\equiv p\Upsilon_p'(X_0)\equiv0,\qquad
 W_{p,p}'(X_0)\equiv-p\Upsilon_p'(X_0)\equiv0\pmod{p^2}.
\end{equation}

\emph{Step 2. Translating both lower sums to a single index.}
Since $\xi(h)=X_0+p^2/2$, the binomial theorem gives
\[
 W_{p,n}(\xi(h))-W_{p,n}(X_0)
   =\tfrac12p^2W_{p,n}'(X_0)+\tfrac14p^4 R_{p,n},\qquad R_{p,n}\in\Zp .
\]
The first term belongs to $p^4\Zp$ by \eqref{eq:lower-derivatives}.
As $\mathfrak a_j(h)=0$ for $j>h$, both values at $\xi(h)$ satisfy
\[
 W_{p,n}(\xi(h))=\sum_{j=0}^h\mathfrak a_j(n)\mathfrak a_j(h)=V_h(n).
\]
Using $V_h(p-1)=V_h(-p)$ by $\xi(-1-T)=\xi(T)$ and
$P_p^*(X_0)=\mathfrak a_p(-1/2)=-b_p^2/16^p$ from the preceding proof, we obtain
\begin{equation}\label{eq:mao-transfer}
 u_{p-1}\equiv V_h(-p),\qquad
 u_p\equiv V_h(p)-b_p^3/16^p\pmod{p^4}.
\end{equation}

\emph{Step 3. A cubic expansion for every index.}
Write $a_{n,j}=[T^j]V_n(T)$, with $a_{n,j}=0$ for $j<0$.
For $n\ge1$ define $\Delta_{n,j}=n^3(a_{n,j}-a_{n-1,j})$ and
put $\Delta_{0,j}=0$. Since $(n+1)^3+n^3=(2n+1)(n(n+1)+1)$,
substituting $\xi(T)=1+2T+2T^2$ into \eqref{eq:vrec} gives
\[
 \Delta_{n+1,j}-\Delta_{n,j}
 =2(2n+1)(a_{n,j-1}+a_{n,j-2})\qquad(n\ge0).
\]
At $n=0$ this is the equality $V_1(T)-V_0(T)=2T+2T^2$.
Starting at $V_0=1$, the equation at $j=0$ gives $a_{n,0}=1$.
The next three columns are
\[
 a_{n,1}=2H_n,\qquad a_{n,2}=2H_n^2,\qquad
 a_{n,3}=\tfrac43(H_n^3-H_n^{(3)}).
\]
To verify them, use $H_{n-1}=H_n-1/n$ and
$H_{n-1}^{(3)}=H_n^{(3)}-1/n^3$ for $n\ge1$.
The proposed first differences multiplied by $n^3$ are respectively
\begin{align*}
 2n^3/n&=2n^2,\\
 2n^3(2H_n/n-1/n^2)&=4n^2H_n-2n,\\
 \tfrac43 n^3\left(\frac{3H_n^2}{n}-\frac{3H_n}{n^2}
                     +\frac1{n^3}-\frac1{n^3}\right)
 &=4n^2H_n^2-4nH_n.
\end{align*}
They give zero at $n=0$ in their simplified forms. Substitution of
$H_{n+1}=H_n+1/(n+1)$ gives the successive differences
\begin{align*}
 2((n+1)^2-n^2)&=2(2n+1),\\
 4(2n+1)H_n+4(n+1)-2&=2(2n+1)(2H_n+1),\\
 4(2n+1)H_n^2+8(n+1)H_n-4H_n
 &=2(2n+1)(2H_n^2+2H_n).
\end{align*}
This verifies the recurrence and all initial values, which determine
the columns uniquely. Put $H=H_h$, $J=H_h^{(2)}$ and $K=H_h^{(3)}$.
The coefficients of $V_h$ are $p$-integral since $h<p$. Consequently
\begin{align*}
 V_h(\pm p)&\equiv 1\pm 2pH+2p^2H^2
                   \pm\tfrac43p^3(H^3-K)\pmod{p^4},\\
 V_h(p)V_h(-p)&\equiv(1+2p^2H^2)^2-
                \left(2pH+\tfrac43p^3(H^3-K)\right)^2
                   \equiv1\pmod{p^4}.
\end{align*}

\emph{Step 4. Harmonic factors at the required precisions.}
By Fermat's theorem $j^{-3}\equiv j^{p-4}\pmod p$ for $1\le j\le h$.
For $a=p-3\ge2$ the difference formula
$B_a(x+1)-B_a(x)=ax^{a-1}$ follows by subtracting the two
generating functions. In particular $B_a(1)=B_a(0)$.
Addition at $x=0,1/2$ gives
$B_a+B_a(1/2)=2^{1-a}B_a$, since
$u(1+e^{u/2})/(e^u-1)=u/(e^{u/2}-1)$.
The recurrence for the Bernoulli numbers uses divisors at most
$p-2$ through index $a$, so we may reduce at $h+1\equiv1/2$.
It follows that
\[
 K\equiv\frac{B_a(h+1)-B_a(1)}a
 \equiv\frac{2^{4-p}-2}{p-3}B
 \equiv\frac{8-2}{-3}B=-2B\pmod p .
\]
Write $S_i^\circ=H_{p-1}^{(i)}$ for $i=1,2,3$ in this step.
For a $p$-adic unit $c$, expanding $(1-p/c)^{-2}$ gives
$(p-c)^{-2}\equiv c^{-2}+2pc^{-3}\pmod{p^2}$.
Pair the summands first at $j,p-j$ and then at $2j,p-2j$.
The latter pairing covers each even and each odd index once. Thus
\begin{align*}
 S_2^\circ&\equiv\sum_{j=1}^h(2j^{-2}+2pj^{-3})=2J+2pK\pmod{p^2},\\
 S_2^\circ&\equiv\sum_{j=1}^h(2(2j)^{-2}+2p(2j)^{-3})
 =\tfrac12J+\tfrac p4K\pmod{p^2}.
\end{align*}
Four times the second congruence minus the first gives
$3S_2^\circ\equiv-pK\equiv2pB\pmod{p^2}$.
Substituting in $2J\equiv S_2^\circ-2pK$ gives
\begin{equation}\label{eq:mao-harmonic}
 S_2^\circ\equiv\tfrac23pB,\qquad
 J\equiv\tfrac12(\tfrac23+4)pB=\tfrac73pB\pmod{p^2},
 \qquad K\equiv-2B\pmod p .
\end{equation}

Pairing $j$ with $p-j$ gives $S_3^\circ\equiv0\pmod p$. Summing
$(p-j)^{-1}\equiv-j^{-1}-pj^{-2}-p^2j^{-3}\pmod{p^3}$
over $1\le j<p$ yields
$2S_1^\circ\equiv-pS_2^\circ-p^2S_3^\circ\equiv-pS_2^\circ\pmod{p^3}$.
Thus $S_1^\circ\in p^2\Zp$.
For any finite list $y_i$ with power sums $s_d=\sum_i y_i^d$,
the coefficients through degree three in $\prod_i(1+y_i z)$ are
\[
 1,\quad s_1,\quad (s_1^2-s_2)/2,\quad
 (s_1^3-3s_1s_2+2s_3)/6.
\]
In $s_1^2$ remove the equal pairs. In $s_1^3$ subtract the three
sums having one specified equal pair, then add twice the sum of
the all-equal triples. Each unordered choice of distinct indices
occurs $2$ or $6$ times, respectively. Both divisors are units.
Using $y_j=1/j$ for $1\le j<p$ and $z=p$ gives
\begin{align}
 \frac{b_p}2
 &=\prod_{j=1}^{p-1}(1+p/j)\notag\\
 &\equiv1+pS_1^\circ+\frac{p^2}2((S_1^\circ)^2-S_2^\circ)
       +\frac{p^3}6((S_1^\circ)^3-3S_1^\circ S_2^\circ+2S_3^\circ)\notag\\
 &\equiv1-\tfrac12p^2S_2^\circ-\tfrac12p^2S_2^\circ
 \equiv1-\tfrac23p^3B\pmod{p^4}.
 \label{eq:mao-binomial}
\end{align}
Here $p^2 (S_1^\circ)^2\in p^6\Zp$ and the cubic numerator lies in $p\Zp$.
This also proves the binomial refinement of Glaisher given in
\cite[Lemma~2.1]{MaoSunGlaisher}.

\emph{Step 5. Comparing the midpoint value with a binomial square.}
Use $Q_1=\prod_{j=1}^h(1-p/j)$ and
$Q_2=\prod_{j=1}^h(1-p/(2j))=Q_1/4^h$ from the preceding proof.
For $y\in p\Zp$ the identity
\[
 \frac{1-y}{(1-y/2)^2}
 =1-\frac{y^2}{4(1-y/2)^2}
 \equiv1-\frac{y^2}4-\frac{y^3}4\pmod{p^4}
\]
uses $(1-y/2)^{-2}\equiv1+y\pmod{p^2}$. Each nonconstant
contribution has valuation at least two, so products of two
such contributions vanish modulo $p^4$. By \eqref{eq:mao-harmonic},
\[
 \frac{4^{p-1}}{Q_1}=\frac{Q_1}{Q_2^2}
 \equiv1-\tfrac14p^2J-\tfrac14p^3K
 \equiv1-\tfrac14(\tfrac73-2)p^3B
 =1-\tfrac1{12}p^3B\pmod{p^4}.
\]
Inversion and squaring give
$Q_1^2\equiv16^{p-1}(1+p^3B/6)\equiv16^{p-1}+p^3B/6\pmod{p^4}$,
where the final replacement uses $16^{p-1}\equiv1\pmod p$.

On the other hand the product expansion in Step~4, now for
$j\le h$ and $z=-p$, gives
\begin{align*}
 Q_1&\equiv1-pH+\tfrac12p^2(H^2-J)
      -\tfrac16p^3(H^3-3HJ+2K)\pmod{p^4},\\
 Q_1^2&\equiv1-2pH+p^2(2H^2-J)
         +p^3(-\tfrac43H^3+2HJ-\tfrac23K)\pmod{p^4}.
\end{align*}
Here the cubic coefficient of the square is
$-(H^3-3HJ+2K)/3-H(H^2-J)$. Subtracting the second line from
the expansion of $V_h(-p)$ in Step~3 and using $J\in p\Zp$ yields
\[
 V_h(-p)-Q_1^2
 \equiv p^2J+p^3(2K-2HJ)
 \equiv(\tfrac73-4)p^3B=-\tfrac53p^3B\pmod{p^4}.
\]
Hence $V_h(-p)\equiv16^{p-1}+(1/6-5/3)p^3B
=16^{p-1}-3p^3B/2\pmod{p^4}$.
By \eqref{eq:mao-transfer} this is also $u_{p-1}$ modulo $p^4$.
Multiplying by $16^{p-1}$ and reducing that multiplier modulo $p$
in the correction gives the first assertion.

\emph{Step 6. The other endpoint.}
Put $A=16^{p-1}$. The product congruence in Step~3 and $A\equiv1\pmod p$
give
\[
 V_h(p)\equiv(A-\tfrac32p^3B)^{-1}
 \equiv A^{-1}+\tfrac32p^3BA^{-2}
 \equiv A^{-1}+\tfrac32p^3B\pmod{p^4}.
\]
By \eqref{eq:mao-binomial}, the terms of order two or higher in
the cube of $1-\tfrac23p^3B$ have valuation at least six. Hence
\[
 \frac{b_p^3}{16^p}
 \equiv\frac{8(1-2p^3B)}{16A}
 \equiv\frac1{2A}-p^3B\pmod{p^4}.
\]
Subtraction in \eqref{eq:mao-transfer} gives
$u_p\equiv1/(2A)+(5/2)p^3B\pmod{p^4}$.
Multiplication by $16^p=16A$ gives
$16^pu_p\equiv8+40Ap^3B\equiv8+40p^3B\pmod{p^4}$, as claimed.
\end{proof}

\section{Exact endpoint reduction in every degree}\label{sec:exact-endpoints}
The factors in the two identities of Li and Sun
\cite[Theorems~2.2 and~2.4]{LiSun2026} admit an exact extension
to every odd weight. The truncation length need not be prime.
Let $N\ge1$ and $m\ge0$ be integers, and let $Z,X$ be independent
indeterminates. For $F(Z)=\sum_{j=0}^m f_jZ^j\in\Q[Z]$ put
\[
 \mathscr M_N(F;X)=
 \sum_{n=0}^{N-1}(2n+1)F((2n+1)^2)v_n(X)^2.
\]
Set $\rho_{[F]}(X)=\sum_{j=0}^m f_j\rho_j(X)$ and
$\mathscr D_m(X)=\prod_{j=1}^m(j^2+1-2X)$. All identities below
are first taken in $\Q(X)$. For $F\in\Z[Z]$ and $N=p$ the sum
$\mathscr M_p(F;X)$ is exactly $\mathcal M_p(F;X)$ from
Section~\ref{sec:nonsplit-moments}, with the weight variable
there denoted by $Y$. Write $\Z[1/(2m!)]$ for the subring of $\Q$
generated over $\Z$ by $1/(2\cdot m!)$.

\begin{theorem}[Exact quadratic endpoint forms]\label{thm:exact-endpoints}
There are explicitly computable polynomials
$A_F(n),B_F(n)\in\Q(X)[n]$, with $B_F$ even, such that
\begin{align*}
 \mathscr M_N(F;X)-\rho_{[F]}(X)\mathscr M_N(1;X)
 &= N^6 A_F(N)v_N(X)^2+N^4 B_F(N)v_N(X)v_{N-1}(X)\\
 &\quad+N^6 A_F(-N)v_{N-1}(X)^2 .
\end{align*}
For $m\ge1$, $\deg_n A_F\le2m-2$ and $\deg_n B_F\le2m$.
For constant $F$ take $A_F=B_F=0$.
If $F\in\Z[Z]$, the coefficients of $A_F,B_F,\rho_{[F]}$ become
polynomials in $X$ over $\Z[1/(2m!)]$ upon multiplication by
$\mathscr D_m(X)$. The cleared identity therefore specializes at every
$X$ in characteristic zero.
\end{theorem}

\begin{proof}
For each $d\ge0$ let
${\mathsf P}_d(n)=(n(n-1))^d$ and $L_X(n)=(2n+1)(n(n+1)+X)$.
Construct a polynomial ${\mathsf Q}_d$ of degree at most $2d+3$ by
\[
 {\mathsf Q}_d(n+1)+{\mathsf Q}_d(n)=-2{\mathsf P}_d(n+1)L_X(n).
\]
The map $Q\mapsto Q(n+1)+Q(n)$ is triangular in the monomial basis
with diagonal entries $2$. Equating coefficients from the highest
degree down gives a unique solution over $\Z[1/2][X]$. Since
${\mathsf P}_d(-n)={\mathsf P}_d(n+1)$ and $L_X(-1-n)=-L_X(n)$, the polynomial
$-{\mathsf Q}_d(-n)$ solves the same equation. In detail, substitution
of $-1-n$ followed by multiplication by $-1$ gives
\[
 -{\mathsf Q}_d(-n)-{\mathsf Q}_d(-1-n)
 =2{\mathsf P}_d(-n)L_X(-1-n)
 =-2{\mathsf P}_d(n+1)L_X(n).
\]
By uniqueness $\mathsf Q_d(n)=-{\mathsf Q}_d(-n)$. Therefore ${\mathsf Q}_d(n)=n{\mathsf R}_d(n)$
with ${\mathsf R}_d$ an even polynomial of degree at most $2d+2$.
Explicitly, writing $q_i=[n^i]\mathsf Q_d(n)$ and
$g_i=[n^i](-2\mathsf P_d(n+1)L_X(n))$, the descending recursion is
\[
 q_i=\frac12\left(g_i-\sum_{j=i+1}^{2d+3}\binom ji q_j\right)
 \quad(i=2d+3,\ldots,0).
\]
Indeed the coefficient of $n^i$ in $\mathsf Q_d(n+1)$ is
$\sum_{j=i}^{2d+3}\binom ji q_j$. For each $n\ge0$ put
\[
 T_d(n)=n^6{\mathsf P}_d(n)v_n(X)^2+n^4{\mathsf R}_d(n)v_n(X)v_{n-1}(X)
                   +n^6{\mathsf P}_d(-n)v_{n-1}(X)^2.
\]
In $T_d(n+1)$ replace $(n+1)^3v_{n+1}(X)$ by
$L_X(n)v_n(X)-n^3v_{n-1}(X)$. Suppressing the argument $X$ on
the $v_i$, and using $(n+1){\mathsf R}_d(n+1)={\mathsf Q}_d(n+1)$,
we obtain
\begin{align*}
 T_d(n+1)
 &= {\mathsf P}_d(n+1)\bigl(L_X(n)^2v_n^2
        -2n^3L_X(n)v_nv_{n-1}+n^6v_{n-1}^2\bigr)\\
 &\quad+{\mathsf Q}_d(n+1)\bigl(L_X(n)v_n^2-n^3v_nv_{n-1}\bigr)
     +(n+1)^6{\mathsf P}_d(-n-1)v_n^2 .
\end{align*}
In the difference $T_d(n+1)-T_d(n)$
the coefficients of $v_{n-1}^2$ and $v_nv_{n-1}$ are respectively
\[
 n^6({\mathsf P}_d(n+1)-{\mathsf P}_d(-n)),\qquad
 -n^3\{2{\mathsf P}_d(n+1)L_X(n)+{\mathsf Q}_d(n+1)+{\mathsf Q}_d(n)\}.
\]
The first vanishes by reflection of $\mathsf P_d$ and the second by
the equation defining $\mathsf Q_d$. The coefficient ${\mathsf J}_d(n)$ of $v_n^2$ is
\begin{align*}
 {\mathsf J}_d(n)&={\mathsf P}_d(n+1)L_X(n)^2+{\mathsf Q}_d(n+1)L_X(n)
        +(n+1)^6{\mathsf P}_d(-n-1)-n^6{\mathsf P}_d(n)\\
 &=\tfrac12 L_X(n)\bigl({\mathsf Q}_d(n+1)-{\mathsf Q}_d(n)\bigr)
        +(n+1)^6{\mathsf P}_d(-n-1)-n^6{\mathsf P}_d(n).
\end{align*}

The second equality replaces $\mathsf P_d(n+1)L_X(n)$
by $-({\mathsf Q}_d(n+1)+{\mathsf Q}_d(n))/2$.

We compute the leading term. Write $z=n+1/2$, $c=X-1/4$,
$k=2d+3$ and $a(z)=(z+1/2)^{d+6}(z+3/2)^d$.
Since $n(n+1)=z^2-1/4$, we have $L_X(n)=2z(z^2+c)$.
The last two terms are obtained from
$(n+1)^6{\mathsf P}_d(-n-1)=(n+1)^{d+6}(n+2)^d=a(z)$
and $n^6{\mathsf P}_d(n)=n^{d+6}(n-1)^d=a(-z)$, where
$(-1)^{2d+6}=1$. Thus
\[
 {\mathsf J}_d(n)=z(z^2+c)\bigl({\mathsf Q}_d(z+1/2)-{\mathsf Q}_d(z-1/2)\bigr)+a(z)-a(-z).
\]
Under $z\mapsto-z$ the difference of the two shifted
$\mathsf Q_d$ is fixed because $\mathsf Q_d$ is odd. Both
$z(z^2+c)$ and $a(z)-a(-z)$ change sign. Hence the displayed
expression is odd in $z$.
Write $A=[n^k]{\mathsf Q}_d$ and $B=[n^{k-2}]{\mathsf Q}_d$.
The defining equation for ${\mathsf Q}_d$ in the variable $z$ has right side
$-4z(z^2+c)(z^2-1/4)^d$.
For any integer $j\ge0$ the binomial theorem gives
\[
 (z+1/2)^j\pm(z-1/2)^j
 =\sum_{i=0}^j\binom ji\bigl(1\pm(-1)^i\bigr)2^{-i}z^{j-i}.
\]
In the sum of the shifts, the term of degree $k-2$ comes from
$i=2$ at degree $k$ and $i=0$ at degree $k-2$.
The two highest coefficients on the right are $-4$ and
$-4(c-d/4)$ because the first two coefficients of
$(z^2-1/4)^d$ in descending even powers are $1,-d/4$
(with the second interpreted as zero for $d=0$). Thus
\[
 2A=-4,\qquad 2B+\tfrac12\binom{k}{2}A=-4(c-d/4),
 \qquad B=-2c+d/2+\tfrac12\binom{k}{2}.
\]
In $a(z)$ the coefficient one place below the leading term is
$(d+6+3d)/2=k$, and the coefficient three places below it, obtained by selecting
three constant factors among the $d+6$ copies of $z+1/2$ and the
$d$ copies of $z+3/2$, is
\[
 a_{[3]}=\tfrac18\left(\binom{d+6}{3}+3d\binom{d+6}{2}
                     +9(d+6)\binom d2+27\binom d3\right).
\]
For the difference of the shifts, the odd values $i=1,3$ in the
same binomial formula give
\begin{align*}
 {\mathsf Q}_d(z+1/2)-{\mathsf Q}_d(z-1/2)
 &=Akz^{k-1}+\left(\tfrac A4\binom k3+B(k-2)\right)z^{k-3}\\
 &\quad+\text{terms of degree at most }k-5,
\end{align*}
where the last group is empty for $k=3$. The degree of $a$ is $k+3$,
which is even, so the first two terms of $a(z)-a(-z)$ are
$2kz^{k+2}+2a_{[3]}z^k$. The coefficient of $z^{k+2}$ in
$\mathsf J_d(z-1/2)$ is $Ak+2k=0$. For its next coefficient,
the terms independent of $c$ simplify using
\begin{align*}
 -\tfrac12\binom k3
   &=-\tfrac23 d^3-2d^2-\tfrac{11}6d-\tfrac12,\\
 \left(\tfrac d2+\tfrac12\binom k2\right)(k-2)
   &=2d^3+7d^2+6d+\tfrac32,\\
 2a_{[3]}&=\tfrac83d^3+7d^2+\tfrac{59}6d+5.
\end{align*}
The terms in $c$ sum to $-2ck-2c(k-2)=-4c(k-1)$. We obtain
\begin{align*}
 [z^k]{\mathsf J}_d(z-1/2)
 &=Ack+\tfrac A4\binom k3+B(k-2)+2a_{[3]}\\
 &= -4c(k-1)+4d^3+12d^2+14d+6\\
 &=4(d+1)\bigl((d+1)^2+1-2X\bigr).
\end{align*}
Thus ${\mathsf J}_d(n)=(2n+1){\mathsf W}_d((2n+1)^2)$ where
${\mathsf W}_d\in\Z[1/2][X,Z]$ has degree $d+1$ in $Z$ and leading
coefficient
\[
 \Lambda_d^\ast=2^{-2d-1}(d+1)\bigl((d+1)^2+1-2X\bigr).
\]
Indeed $2z=2n+1$ and the highest power is $k=2(d+1)+1$,
so passing from $z^k$ to $(2n+1)^k$ contributes $2^{-k}$.
All coefficients are dyadic polynomials in $X$ since the substitutions
and the recursion for $\mathsf Q_d$ divide only by powers of two.
We have thus proved the single-step identity
\[
 T_d(n+1)-T_d(n)=(2n+1){\mathsf W}_d((2n+1)^2)v_n(X)^2.
\]

Starting with $F_m=F$, for $j=m,m-1,\ldots,1$ set
\[
 b_j=\frac{[Z^j]F_j}{\Lambda_{j-1}^\ast},\qquad
 F_{j-1}=F_j-b_j{\mathsf W}_{j-1}.
\]
Since $[Z^j]{\mathsf W}_{j-1}=\Lambda_{j-1}^\ast\ne0$ in
$\Q(X)$, we have $[Z^j]F_{j-1}=[Z^j]F_j-b_j\Lambda_{j-1}^\ast=0$.
Thus $\deg_Z F_{j-1}\le j-1$ and the recursive equalities give
$F=F_0+\sum_{j=1}^m b_j {\mathsf W}_{j-1}$ with $F_0$ independent of $Z$.
Multiply the single-step identity with $d=j-1$ by $b_j$, then sum over
$j$ and over $0\le n<N$. The intermediate terms cancel in pairs, giving
\[
 \mathscr M_N(F;X)-F_0\mathscr M_N(1;X)
   =\sum_{j=1}^m b_j\bigl(T_{j-1}(N)-T_{j-1}(0)\bigr).
\]
Every $T_d(0)$ vanishes by its powers of $n$ and the boundary convention
$v_{-1}=0$. Define
\[
 A_F(n)=\sum_{j=1}^m b_j{\mathsf P}_{j-1}(n),\qquad
 B_F(n)=\sum_{j=1}^m b_j{\mathsf R}_{j-1}(n).
\]
The terms with $v_N^2$, $v_Nv_{N-1}$ and $v_{N-1}^2$ now have the
three asserted coefficients. In each sum the individual degree bounds
are $2j-2$ and $2j$, respectively, and every $\mathsf R_{j-1}$ is even.
For $m=0$ the sums are empty and $\rho_0=1$.

For integer input, put $R=\Z[1/(2m!)]$ and
$D_{>j}=\prod_{i=j+1}^m(i^2+1-2X)$. We prove by descent that
$D_{>j}F_j\in R[X,Z]$. This holds at $j=m$ as $D_{>m}=1$.
If it holds at $j\ge1$, then
\[
 D_{>(j-1)}b_j=\frac{2^{2j-1}}{j}\,[Z^j](D_{>j}F_j)\in R[X],
\]
since $D_{>(j-1)}=(j^2+1-2X)D_{>j}$ and $j$ divides $m!$.
The same multiplication in $F_{j-1}=F_j-b_j{\mathsf W}_{j-1}$
proves the next step. Since every $D_{>(j-1)}$ divides
$D_{>0}=\mathscr D_m$, the latter clears the variable denominators
of all $b_j$ and of $F_0$, and hence those of $A_F,B_F$.

It remains to identify $F_0$. We may multiply $F$ by a common integer
denominator, so take $F\in\Z[Z]$. Use the identity with $N=p$ for
any odd prime $p>m$. By the Newton expansion, $v_{p-1}$ and $p^2v_p$
are in $\Zloc[X]$, since the only additional denominator at $n=p$
is the factor $p^2$ from $(p!)^2$. Write $\mathcal J_p(X)=p^2v_p(X)$.
Since $p>m$ is odd, $R\subset\Zloc$. After multiplication
by $\mathscr D_m$, the boundary terms are
\begin{align*}
 p^6\mathscr D_m A_F(p)v_p^2 &=p^2(\mathscr D_m A_F(p))\mathcal J_p^2,\\
 p^4\mathscr D_m B_F(p)v_pv_{p-1}
   &=p^2(\mathscr D_m B_F(p))\mathcal J_pv_{p-1},\\
 p^6\mathscr D_m A_F(-p)v_{p-1}^2
   &=p^6(\mathscr D_m A_F(-p))v_{p-1}^2 .
\end{align*}
All lie in $p^2\Zloc[X]$. Theorem~\ref{thm:nonsplit-classification}
places each moment on the left in $p\Zp[X]$. Division by $p$ therefore
leaves the right side zero modulo $p$. Apply
\eqref{eq:nonsplit-global} for the weights $F$ and $1$. Since
$Z(Z^h-1)^2$ is monic of degree $2h+1=p>\deg F$,
the two remainders are $F$ and $1$. Their rational factors
are $\rho_{[F]}$ and $\rho_0=1$, respectively, so
\[
 \mathscr D_m(X)\bigl(1-(2X-1)^h\bigr)\bigl(\rho_{[F]}(X)-F_0(X)\bigr)=0
 \qquad\text{in } \Fp(X).
\]
The first prefactor has leading coefficient $(-2)^m$ and
the second has leading coefficient $-2^h$. Both are nonzero in $\Fp$.
Cancelling in $\Fp(X)$ thus shows that $\rho_{[F]}-F_0$ reduces to zero
for every such $p$.
A nonzero rational function over $\Q$ has nonzero reduction at all
but finitely many primes, as is seen by clearing its denominators and
choosing a nonzero coefficient of its numerator and denominator.
Consequently $F_0=\rho_{[F]}$ in $\Q(X)$. The construction is linear in
$F$ at each subtraction, so division by the common integer denominator
recovers the assertion for $F\in\Q[Z]$.
\end{proof}

\smallskip
\noindent\textit{Evaluation at the exceptional arguments.}
To recover the moment itself at the zeros of the common denominator,
let $\widehat\rho_{[F]}=\mathscr D_m\rho_{[F]}$ and let $\widehat T_{F,N}(X)$
be the right side of Theorem~\ref{thm:exact-endpoints} after multiplication
by $\mathscr D_m$. Both are polynomials. For $1\le j\le m$
put $x_j^*=(j^2+1)/2$. At this point
\[
 \mathscr D_m'(x_j^*)=-2\prod_{\substack{1\le i\le m\\i\ne j}}(i^2-j^2)
 \ne0.
\]
The product rule gives
\[
 \partial_X(\mathscr D_m\mathscr M_N(F;X))
 =\mathscr D_m'\mathscr M_N(F;X)+\mathscr D_m\partial_X\mathscr M_N(F;X).
\]
At $X=x_j^*$ the second term vanishes. Differentiating the other
side of the cleared identity and dividing by $\mathscr D_m'(x_j^*)$
therefore gives
\[
 \mathscr M_N(F;x_j^*)=
 \left.
 \frac{\widehat\rho_{[F]}'\mathscr M_N(1;X)
       +\widehat\rho_{[F]}\partial_X\mathscr M_N(1;X)+\widehat T_{F,N}'}
      {\mathscr D_m'}
 \right|_{X=x_j^*}.
\]
By \eqref{eq:CDxy} on the diagonal,
$\mathscr M_N(1;X)=N^3(v_{N-1}v_N'-v_Nv_{N-1}')$.
Its derivative is $N^3(v_{N-1}v_N''-v_Nv_{N-1}'')$, since the
two products of first derivatives cancel. The derivative of each
summand $C(X)v_i(X)v_j(X)$ of $\widehat T_{F,N}$ is
$C'v_iv_j+C(v_i'v_j+v_iv_j')$. Thus the exceptional arguments
require only the two endpoint polynomials and their first two
derivatives. In particular this specialization works when $j$ is
even and $x_j^*=X_{j/2}$ is an actual pole of $\rho_m$.

\smallskip
\noindent\textit{The fifth digit at the central argument in every degree.}
For a prime $p>3$ and $F\in\Z[Z]$ of degree $m<p$,
put $b_F=B_F(0)|_{X=1/2}$, the value of the even polynomial above
at $n=0$ and $X=1/2$. Since $\mathscr D_m(1/2)=(m!)^2$ is a unit,
all endpoint coefficients and $\rho_{[F]}(1/2)$ are integral.
Set $X=1/2$ throughout the next calculation, so that $v_n(1/2)=u_n$.
Taking $N=p$ in Theorem~\ref{thm:exact-endpoints} gives
\begin{align*}
 \mathcal M_p(F;1/2)
 &=\rho_{[F]}(1/2)\Mom_{1,p}(-1/2)+p^4B_F(p)u_pu_{p-1}\\
 &\quad+p^6\bigl(A_F(p)u_p^2+A_F(-p)u_{p-1}^2\bigr).
\end{align*}
Lemma~\ref{lem:endpointValues} gives $u_p\equiv1/2$ and
$u_{p-1}\equiv1\pmod p$. Hence the last line belongs to $p^6\Zp$.
Since $B_F$ is even,
\[
 B_F(p)-b_F=\sum_{j=1}^m p^{2j}[n^{2j}]B_F(n)\in p^2\Zp,
 \qquad p^4 B_F(p)u_pu_{p-1}\equiv p^4 b_F/2\pmod{p^5}.
\]
Substitute $\Mom_{1,p}(-1/2)\equiv p-\frac73p^4B_{p-3}\pmod{p^5}$
from Corollary~\ref{cor:negative-half-bernoulli} and collect terms to obtain
\[
 \mathcal M_p(F;1/2)\equiv
 p\rho_{[F]}(1/2)+p^4\left(\frac{b_F}{2}
        -\frac73 B_{p-3}\rho_{[F]}(1/2)\right)\pmod{p^5}.
\]
The identities for monomials extend by linearity to $F\in\Zp[Z]$.
In arbitrary degree divide $F$ by the monic $P_p^{\mathrm{sp}}$ of
Theorem~\ref{thm:singular-all-orders} to get
$F=G P_p^{\mathrm{sp}}+R$ with $G,R\in\Zp[Z]$ and $\deg R<p$.
For every $0\le n<p$,
\[
 (F-R)((2n+1)^2)=G((2n+1)^2)\prod_{i=0}^{p-1}
          \bigl((2n+1)^2-(2i+1)^2\bigr)=0
\]
by the factor $i=n$. Therefore $\mathcal M_p(F;1/2)=\mathcal M_p(R;1/2)$,
and the preceding congruence applies with $\rho_{[R]}$ and $b_R$.
For $F=Z,Z^2$ the two endpoint forms
in \eqref{eq:F3minus} and \eqref{eq:F5minus} give
$b_F=2,-41/8$, respectively, recovering the two negative
half-integral refinements of Section~\ref{sec:all-residues}.

\subsection*{An additional digit for the six ordinary clauses}
We use the first two steps of Theorem~\ref{thm:exact-endpoints}
to compute the next digit of the six ordinary moments in
Theorem~\ref{thm:ten}. Let $p>3$ be prime. For $d=3,4,6$ put
$t_d=-1/d$, $x_d=\xi(t_d)$ and define $\varepsilon_d$, $\eta_d$ and
$\vartheta_d$ by the table
\[
\begin{array}{c|ccc|c}
 d&x_d&\varepsilon_d&\eta_d&\vartheta_d\\ \hline
 3&5/9&\chiThree(p)&-\tfrac53B_{p-2}(1/3)&-556/189\\
 4&5/8&\chiFour(p)&-10E_{p-3}&-661/192\\
 6&13/18&\chiThree(p)&-\tfrac{65}{12}B_{p-2}(1/3)&-14495/3456
\end{array}
\]
By Corollary~\ref{cor:sun-remark-ordinary},
$\Mom_{1,p}(t_d)\equiv p^2\varepsilon_d+p^4\eta_d\pmod{p^5}$.
Define
\[
 \delta_{d,p}=
 \begin{cases}
 0,&(d,p)=(3,5)\text{ or }(4,5),\\
 1,&(d,p)=(3,7),\\
 \rho_2(x_d)\eta_d+\vartheta_d,&\text{otherwise}.
 \end{cases}
\]
\begin{corollary}[Ordinary cubic and quintic moments modulo $p^5$]\label{cor:ord-digit}
For every $p>3$ we have
\begin{align*}
 \Mom_{3,p}(t_d)&\equiv -p^2\varepsilon_d x_d
                     +p^4 x_d(2-\eta_d),\\
 \Mom_{5,p}(t_d)&\equiv p^2\varepsilon_d\rho_2(x_d)
                     +p^4\delta_{d,p}\pmod{p^5}.
\end{align*}
The second right-hand side is interpreted in $\Q_p$ after cancellation
of any factor $p$ in the denominator against the factor $p^2$.

\end{corollary}
\begin{proof}
Let $t_d=r+pq$ with $0\le r<p$. For $d=3,4,6$ every prime $p>3$
satisfies $p\equiv\pm1\pmod d$. The equation $dr+1=-dpq$ gives
\[
 (r,q)=
 \begin{cases}
 ((p-1)/d,-1/d),&p\equiv1\pmod d,\\
 (((d-1)p-1)/d,-(d-1)/d),&p\equiv-1\pmod d.
 \end{cases}
\]
Indeed each numerator defining $r$ is divisible by $d$ and lies
between $0$ and $dp-1$. Both values give
$q(q+1)=-(d-1)/d^2=t_d(t_d+1)$, so $1+2q(q+1)=x_d$.
Write
$U=V_p(t_d)$ and $W=V_{p-1}(t_d)$. The exact factorization
$\mathfrak a_p(t_d)=q(q+1)\Psi_r(t_d)$ in
Lemma~\ref{lem:localreciprocal} has $\Psi_r(t_d)\equiv1\pmod p$.
Thus \eqref{eq:Vp} and \eqref{eq:Vpminus1} give
\[
 U\equiv1+2q(q+1)=x_d,\qquad W\equiv1\pmod p.
\]

For completeness, the first two solutions of the polynomial recurrence
in Theorem~\ref{thm:exact-endpoints}, after dividing by $n$, are
\[
 {\mathsf R}_0(n)=2(1-X)-2n^2,\qquad
 {\mathsf R}_1(n)=-2n^4+(6-2X)n^2+2X-4.
\]
For the verification write $y=n(n+1)$, so $(2n+1)^2=4y+1$.
With $\mathsf Q_i(n)=n\mathsf R_i(n)$ define
\begin{align*}
 \mathsf D_i&=\frac{\mathsf Q_i(n+1)+\mathsf Q_i(n)}{2n+1},
 &\Delta_i^*&=\mathsf Q_i(n+1)-\mathsf Q_i(n),\\
 \mathsf C_i&=\frac{(n+1)^6\mathsf P_i(-n-1)-n^6\mathsf P_i(n)}{2n+1}.
\end{align*}
To expand these expressions, use $(n+1)^2=n+1+y$, $n^2=y-n$.
In particular, with $\ell_j=((n+1)^j-(-n)^j)/(2n+1)$, the two roots
$n+1,-n$ of $w^2=w+y$ give $\ell_0=0$, $\ell_1=1$ and
$\ell_{j+2}=\ell_{j+1}+y\ell_j$. Hence
\begin{align*}
 (\ell_2,\ell_3,\ell_4,\ell_5)&=(1,1+y,1+2y,1+3y+y^2),\\
 (\ell_6,\ell_7,\ell_8)&=(1+4y+3y^2,1+5y+6y^2+y^3,1+6y+10y^2+4y^3).
\end{align*}
When $j$ is odd,
\[
 \begin{aligned}
 (2n+1)(\ell_{j+1}+y\ell_{j-1})
 &=(n+1)^{j+1}-n^{j+1}+n(n+1)((n+1)^{j-1}-n^{j-1})
 \\&=(2n+1)((n+1)^j-n^j).
 \end{aligned}
\]
Thus, for example, $\mathsf D_1=-2\ell_5+(6-2X)\ell_3+(2X-4)\ell_1$
and $\mathsf C_1=\ell_8+\ell_7$. The resulting polynomials are
\[
\begin{array}{c|ccc}
 i&\mathsf D_i&\Delta_i^*&\mathsf C_i\\ \hline
 0&-2(y+X)&-2X-6y&3y^2+4y+1\\
 1&-2y(y+X)&-10y^2+(8-6X)y&5y^3+16y^2+11y+2
\end{array}
\]
The first column verifies the defining recurrence since
$\mathsf P_i(n+1)=y^i$ and $L_X(n)=(2n+1)(y+X)$.
The other two give
\begin{align*}
 {\mathsf W}_i(4y+1)&=\tfrac12(y+X)\Delta_i^*+\mathsf C_i,\\
 {\mathsf W}_0(4y+1)&=-(y+X)(X+3y)+3y^2+4y+1\\
 &=(1-X)(4y+1+X),\\
 {\mathsf W}_1(4y+1)&=(y+X)(-5y^2+(4-3X)y)+5y^3+16y^2+11y+2\\
 &=(20-8X)y^2+(11+4X-3X^2)y+2 .
\end{align*}
Replace $y$ by $(Z-1)/4$ to obtain
\begin{align*}
 {\mathsf W}_0(Z)&=(1-X)(Z+X),\\
 4{\mathsf W}_1(Z)&=(5-2X)Z^2+(-3X^2+8X+1)Z+3X^2-6X+2.
\end{align*}
Put $c_1(X)=-3X^2+8X+1$ and $c_0(X)=3X^2-6X+2$ locally.
Solving first for $Z$ and then for $Z^2$ gives
\begin{align*}
 Z&=-X+\frac{{\mathsf W}_0}{1-X},\\
 (5-2X)Z^2&=4{\mathsf W}_1-\frac{c_1(X)}{1-X}{\mathsf W}_0+c_1(X)X-c_0(X).
\end{align*}
The two constant remainders after division are
$\rho_1(X)=-X$ and $\rho_2(X)=(-3X^3+5X^2+7X-2)/(5-2X)$.
Use the same linear combinations of $\mathsf R_0,\mathsf R_1$ for
the even endpoint coefficients. Their values at $n=0$ are
\begin{align*}
 B_Z(0)&={\mathsf R}_0(0)/(1-X)=2,\\
 B_{Z^2}(0)&=\frac{4{\mathsf R}_1(0)-(-3X^2+8X+1)B_Z(0)}{5-2X}
           =\frac{2(-3X^2+4X+9)}{2X-5}.
\end{align*}
At the three arguments this yields
\[
\begin{array}{c|ccc}
 d&3&4&6\\\hline
 \rho_2(x_d)&709/945&1841/1920&8813/6912\\
 x_dB_{Z^2}(0)|_{X=x_d}&-556/189&-661/192&-14495/3456
\end{array}
\]
The second row is exactly $\vartheta_d$.

To track denominators, put $X=x_d$ and note that $1-X=2(d-1)/d^2$.
For $p>3$ this has valuation zero except at $(d,p)=(6,5)$, where
its valuation is one. The three values of $2X-5$ are respectively
$-35/9,-15/4,-32/9$. For the cubic we need only the first divisor
$1-X$. For the quintic, first suppose $2X-5$ is a unit. In either
calculation all coefficients of $A_F,B_F$ have valuation at least
$-1$ by the two divisions above. More precisely,
\[
 p^6A_F(\pm p)\in p^5\Zp,\qquad
 B_F(p)-B_F(0)=p^2\sum_{j=1}^{\deg F}p^{2j-2}[n^{2j}]B_F(n)\in p\Zp.
\]
The constant $B_F(0)$ is integral, including at $(6,5)$ by its
explicit formula. Since $U,W$ are integral and $UW\equiv x_d\pmod p$,
\begin{align*}
 p^4 B_F(p)UW-p^4 B_F(0)x_d
 &=p^4(B_F(p)-B_F(0))UW+p^4 B_F(0)(UW-x_d)\\
 &\in p^5\Zp.
\end{align*}
The corresponding $\rho_{[F]}(x_d)$ is integral in the cases under
consideration. Applying Theorem~\ref{thm:exact-endpoints} at $N=p$
and inserting the first moment now gives, modulo $p^5$,
\begin{align*}
 \Mom_{3,p}(t_d)
 &\equiv -x_d(p^2\varepsilon_d+p^4\eta_d)+2p^4x_d\\
 &=-p^2\varepsilon_dx_d+p^4x_d(2-\eta_d),\\
 \Mom_{5,p}(t_d)
 &\equiv \rho_2(x_d)(p^2\varepsilon_d+p^4\eta_d)+p^4\vartheta_d\\
 &=p^2\varepsilon_d\rho_2(x_d)+p^4(\rho_2(x_d)\eta_d+\vartheta_d).
\end{align*}
Only the quintic calculation requires $2x_d-5$ to be a unit.

For the three exceptional quintics, $\rho_2(x_d)$ has valuation $-1$,
so multiplying the first-moment formula by this value would lose
one digit. Instead use \eqref{eq:vrec} modulo $p^5$ at $x_d$.
Starting at $v_0=1$, $v_1=x_d\bmod p^5$, compute
\[
 v_{n+1}\equiv((2n+1)(n(n+1)+x_d)v_n-n^3v_{n-1})((n+1)^3)^{-1}
     \pmod{p^5}\qquad(1\le n\le p-2).
\]
For $p=5$, the successive inverses are $1172,463,1709$.
For $p=7$, the corresponding list is $2101,1245,10767,7664,10660$.
The recurrence gives
\[
\begin{array}{cc|l}
 d&p&(v_0,\ldots,v_{p-1})\bmod p^5\\ \hline
 3&5&(1,695,1968,640,2566)\\
 4&5&(1,2735,2448,1730,1466)\\
 3&7&(1,1868,13695,3830,9432,8637,8163)
\end{array}
\]
For instance $9\cdot695=2\cdot3125+5$, and
$3\cdot697\cdot695-1\equiv119\equiv8\cdot1968\pmod{3125}$.
Put $\tau_n=(2n+1)^5v_n^2\bmod p^5$ and
$H^*=p^2\varepsilon_d\rho_2(x_d)$. Squaring, weighting and summing gives
\begingroup\small
\[
\begin{array}{cc|l|r|rr}
 d&p&(\tau_0,\ldots,\tau_{p-1})&\sum \tau_n&\sum \tau_n\bmod p^5&H^*\bmod p^5\\ \hline
 3&5&(1,75,0,325,3069)&3470&345&345\\
 4&5&(1,925,0,1550,144)&2620&2620&2620\\
 3&7&(1,75,3170,0,14848,7919,2071)&28084&11277&8876
\end{array}
\]
\endgroup
The values of $H^*$ after cancellation are $-3545/189$, $9205/384$
and $4963/135$ in that order. The denominators have inverses
$959,2889$ modulo $3125$ and $249$ modulo $16807$, respectively.
Thus the last column follows from
\begin{align*}
 -3545\cdot959&\equiv345,\qquad 9205\cdot2889\equiv2620\pmod{3125},\\
 4963\cdot249&\equiv8876\pmod{16807}.
\end{align*} Subtracting the last column from the
preceding one gives $0,0,2401=7^4$, as required.
\end{proof}

The exponent five is sharp for all six corrected right-hand sides.
Take $p=11$, for which $B_9(1/3)=-809/19683$ and $E_8=1385$.
For $r=3,5$ write $s_r=\Mom_{r,11}(t_d)\bmod11^6$ and $a_r$ for
the residue of its corrected right side modulo $11^6$.
Since $11\equiv-1\pmod d$ in each row, $\varepsilon_d=-1$.
Reduce the coefficients of $11^2$ modulo $11^4$ and those of
$11^4$ modulo $11^2$ to get
\[
\begin{array}{c|rr|rrr}
 d&x_d&-\rho_2(x_d)&\eta_d&x_d(2-\eta_d)&\rho_2(x_d)\eta_d+\vartheta_d\\ \hline
 3&11388&1688&52&26&12\\
 4&5491&4887&65&6&5\\
 6&8948&7584&48&34&20
\end{array}
\]
For instance the first row gives
$a_3\equiv121\cdot11388+14641\cdot26\equiv1758614$ and
$a_5\equiv121\cdot1688+14641\cdot12\equiv379940\pmod{11^6}$.
Using the running sums of Appendix~\ref{sec:appendix} through $n=10$ gives
\[
 \begin{array}{c|rrr|rrr}
 d&s_3&a_3&(s_3-a_3)/11^5&s_5&a_5&(s_5-a_5)/11^5\\ \hline
 3&309155&1758614&-9&1507297&379940&7\\
 4&913308&752257&1&20328&664532&-4\\
 6&1258400&1580502&-2&888382&1210484&-2
 \end{array}
\]
All six quotients are units modulo $11$. Together with the last
table of Appendix~\ref{sec:appendix}, this proves sharpness at a
single prime for the nine cubic and quintic refinements modulo $p^5$.

\smallskip
\noindent\textit{A worked specialization at a genuine pole.}
Take $F=Z^2$, $N=3$ and $x_*=5/2$. Here $1-X$ is a unit in the
local ring at $x_*$, so it suffices to multiply the identity by
$5-2X$. Put $g(X)=(-3X^2+8X+1)/(1-X)$. In the notation of
Corollary~\ref{cor:ord-digit}, eliminating the linear term in
$4{\mathsf W}_1$ amounts to subtracting $g(X){\mathsf W}_0$.
Consequently the three coefficients after multiplication are
\begin{align*}
 R_*(X)&=(5-2X)\rho_2(X)=-3X^3+5X^2+7X-2,\\
 A_*(n)&=(5-2X)A_{Z^2}(n)=4n(n-1)-g(X),\\
 B_*(n)&=(5-2X)B_{Z^2}(n)=4{\mathsf R}_1(n)-g(X){\mathsf R}_0(n).
\end{align*}
Write $S(X)=\mathscr M_3(1;X)=1+3X^2+5v_2(X)^2$.
The recurrence gives
$8v_2=3X^2+6X-1$ and $27v_3=5(6+X)v_2-8X$.
Use primes for differentiation with respect to $X$ at fixed $n$.
The quotient and product rules give
\begin{align*}
 g'&=\frac{(-6X+8)(1-X)+(-3X^2+8X+1)}{(1-X)^2},\\
 R_*'&=-9X^2+10X+7,\qquad A_*'(n)=-g',\\
 B_*'(n)&=4(2-2n^2)-g'\mathsf R_0(n)+2g,\\
 8v_2'&=6X+6,\qquad 27v_3'=5v_2+5(6+X)v_2'-8,\\
 S'&=6X+10v_2v_2'.
\end{align*}
At $x_*$, $g=(9/4)/(-3/2)=-3/2$ and
$g'=(21/2+9/4)/(9/4)=17/3$. Substitution gives
\[
\begin{array}{c|rrrrrrr}
 &R_*&A_*(3)&B_*(3)&A_*(-3)&v_2&v_3&S\\ \hline
 \text{value}&-1/8&51/2&-1279/2&99/2&131/32&365/64&106029/1024\\
 \text{derivative}&-97/4&-17/3&52&-17/3&21/8&147/32&15675/128
\end{array}
\]
The four terms in the cleared right side, in order, are
$R_*S$, $3^6 A_*(3)v_3^2$, $3^4 B_*(3)v_3v_2$ and
$3^6 A_*(-3)v_2^2$. Denote them by $T_1^*,\ldots,T_4^*$.
Their derivatives are
\begin{align*}
 (T_1^*)'&=R_*'S+R_*S',\\
 (T_2^*)'&=729\bigl(A_*'(3)v_3^2+2A_*(3)v_3v_3'\bigr),\\
 (T_3^*)'&=81\bigl(B_*'(3)v_3v_2+B_*(3)(v_3'v_2+v_3v_2')\bigr),\\
 (T_4^*)'&=729\bigl(A_*'(-3)v_2^2+2A_*(-3)v_2v_2'\bigr).
\end{align*}
Evaluating these expressions and clearing constant denominators gives
\[
 \begin{array}{c|rrrr}
 i&1&2&3&4\\ \hline
 8192T_i^*(x_*)&-106029&4953172275&-9907172370&4954106124\\
 4096(T_i^*)'(x_*)&-10347513&3439326015&-6763563666&2893110372
 \end{array}
\]
The first row sums to zero, as required. The second sums to
$-441474792$. Since $(5-2X)'=-2$, the specialization gives
\[
 \mathscr M_3(Z^2;x_*)=\frac{-441474792}{-2\cdot4096}
 =\frac{55184349}{1024}
 =1+3^5(5/2)^2+5^5(131/32)^2.
\]

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{odd\_moments/} of that
archive, and the paths below are relative to it.

The supplementary archive contains the exact checks and reference
outputs. From the directory containing \texttt{run\_cpu.py}, run
\texttt{python run\_cpu.py} with assertions enabled, then
\texttt{python replay\_grid.py} with a C++17 compiler available.
The first command runs fourteen tests, including independent checks
of the normalization and the endpoint formulas. The second reconstructs
all $18\,805\,705$ entries in the archived CUDA moment grid on the CPU.
The reference streams can also be regenerated on a compatible device
with \texttt{gpu\_moments.py} and \texttt{gpu\_precision.py}, then
compared by \texttt{compare\_gpu.py}. The proofs of the uniform
congruences do not infer a general statement from these grids.

The directory \texttt{independent/} contains three scripts written for the
revision of December 2026 without reference to the programs above. With
exact rational arithmetic \texttt{check\_odd\_moments.py} confirms the
residue of $\M_{11,2}(41)$ modulo $121$, the congruences of
Theorems~\ref{thm:ten} and~\ref{thm:firstmoments} and of
Corollaries~\ref{cor:sun-remark-ordinary}
and~\ref{cor:negative-half-bernoulli} in $270$ tests with $5\le p\le71$,
$455$ entries of the table in Theorem~\ref{thm:introA}, the families of
Theorem~\ref{thm:classification} in $149$ cases, the failure set of
Theorem~\ref{thm:introB} on $1149$ residue classes, the criterion of
Theorem~\ref{thm:simultaneous} for $p\le17$ and Theorem~\ref{thm:introC}
in $710$ cases. The script \texttt{check\_sections\_9\_13.py} tests every
numbered statement of Sections~\ref{sec:endpoints}--\ref{sec:all-residues}
and of Appendices~\ref{sec:arithmetic} and~\ref{sec:exact-endpoints} in
forty-nine groups. The script
\texttt{check\_identities\_and\_examples.py} proves by computer algebra
the identities established in the text by tables of coefficients
(Lemma~\ref{lem:telescopers}, the form $F_n^{5,+}$ of
Section~\ref{sec:all-residues}, Theorem~\ref{thm:exact-endpoints} for
$d\le4$) and recomputes the tables of the worked examples. No
discrepancy occurs.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical exploration, preparation
of the text, revision of arguments and computational checks. Claude assisted with
an independent verification pass in December 2026 and with the programs
in \texttt{independent/}. The
supplement records the scope of the calculations. The manuscript
does not claim formal verification of the proofs.

\end{document}